\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[final]{microtype}
\usepackage[letterpaper,margin=1.12in,headsep=16pt]{geometry}
\usepackage{amssymb,mathtools,bm}
\usepackage{enumitem}
\usepackage{booktabs,array,multirow}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc,positioning,arrows.meta}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{caption}
\definecolor{ink}{HTML}{1F3A5F}
\definecolor{brick}{HTML}{9C3D2E}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=brick,urlcolor=ink,
  pdftitle={The finest visible partition of a sparse network},
  pdfauthor={Tianhao Huang}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=4pt}
\newcommand{\step}[1]{\medskip\noindent\emph{#1}\enspace}
\makeatletter
\newcommand{\needlines}[1]{\par\penalty-100\begingroup
  \dimen@=#1\baselineskip \dimen@ii=\pagegoal \advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii \ifdim\dimen@ii>\z@ \vfil\fi \break \fi\endgroup}
\makeatother

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\KL}[2]{D(#1\,\Vert\,#2)}

\newcommand{\avg}{\operatorname*{avg}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\bra}[1]{\langle #1\rangle}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\had}{\odot}

\newcommand{\Bx}{\mathsf{B}}              
\newcommand{\Pp}{\mathcal{M}_p}           
\newcommand{\Types}{\mathfrak{B}}         
\newcommand{\nse}{\mathfrak{n}}           
\newcommand{\Rt}{\mathcal{R}}             
\newcommand{\Mx}{\mathfrak{M}}            
\newcommand{\A}{\mathcal{A}}              
\newcommand{\J}{\mathsf{J}}               
\newcommand{\Pj}{\mathsf{P}}              
\newcommand{\V}{\mathcal{V}}              
\newcommand{\Tw}{\mathcal{T}}             
\newcommand{\Er}{\mathcal{E}}             
\newcommand{\muh}{\hat\mu}
\newcommand{\mub}{\bar\mu}
\newcommand{\pe}{\preceq}                 
\newcommand{\lep}{\le_{\Lambda}}          
\newcommand{\eps}{\varepsilon}

\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\endtrivlist}{%
  \par\vskip3\p@
  {\normalfont\footnotesize
   \href{mailto:tianhaohuang44@gmail.com}{\texttt{tianhaohuang44@gmail.com}}\par
   ORCID: \href{https://orcid.org/0009-0001-1221-3172}{0009-0001-1221-3172}\par}%
  \endtrivlist}{}{\errmessage{The author block could not be patched}}
\makeatother

\title[The finest visible partition of a sparse network]
      {The finest visible partition\\ of a sparse network}
\author{Tianhao Huang}
\date{January 2, 2027}

\begin{document}
\begin{abstract}
A sparse random network is observed once. Its vertices carry hidden labels, and its relations, among two or more vertices and of finitely many types, appear independently with probabilities that depend on the labels. We determine the finest partition of the set of labels whose classes can be recognised in the network. At a given density it
can be read from a single number, the limiting relative entropy per vertex: it is the coarsest equitable partition whose classes can be merged without changing this number. Its classes, and no finer ones, can be told apart with probability tending to one. A single estimator, which knows nothing about the model, finds their number, their
proportions and the probabilities of relations between them, with an error of the optimal order $n^{-1/2}$.

The partition changes at finitely many densities. At such a density a second partition, finer than or equal to the first, describes what can be recovered with positive probability. Where the two differ, the change takes place in a window of width $n^{-1/2}$; where they agree, the new classes emerge continuously above the critical density. For the
block model with $q\ge5$ symmetric communities, assortative or not, the recovery threshold lies strictly below the Kesten--Stigum value, and at the threshold itself the optimal probability of success stays away from $0$ and from $1$. For graphs we also show that the network is contiguous to the network in which the labels of each class are merged,
unless the density is critical.

The proofs use a cancellation along palindromic paths, which separates fixed points of belief propagation that are not ordered, and a comparison of finite networks with their limit whose error $O(n^{-1/2})$ is uniform through critical densities.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
{\vspace{-2.1em}\footnotesize\linespread{.93}\selectfont\tableofcontents}
\section{Introduction}\label{sec:intro}

\subsection{The question}

A large network is observed once. Its vertices belong to hidden groups, and the chance that several vertices are related depends on the groups to which they belong. The network is sparse: a vertex takes part in a bounded number of relations on average, so many vertices carry no information at all, and no method can classify all vertices
correctly. Which groups can be recognised at all? How can they be found when not even their number is known? Why is a finer division impossible? And what happens at the critical densities, where the answer changes?

For graphs these questions have been studied since the predictions of Decelle, Krzakala, Moore and Zdeborov\'a \cite{DKMZ11}, mostly for models in which all vertices have the same expected degree and nothing at all is visible below a single threshold. In general some groups are visible at every density, for instance because their degrees differ, and they are divided
further, step by step, as the density increases. For hierarchies of communities and for small communities such successive transitions have been described in the physics literature \cite{PS24,LP26}, but a general description of the visible groups was not known. The behaviour at a critical density was known only for some models whose threshold is the Kesten--Stigum value, most of
them symmetric; there nothing is recovered \cite{MNS15,MSS23,OpenAI3}. For the symmetric block model with at least three communities the optimal accuracy at every density, critical or not, was found independently by Q.~Gu \cite{Gu27}.

We answer the four questions for all models with finitely many labels, finitely many types of relations among any numbers of vertices, and positive probabilities. We assume no symmetry, and nothing about the degrees or the signs of the interactions.

In short, the answers are as follows. The visible groups are the classes of a partition of the labels, the coarsest one whose classes can be merged without changing the relative entropy per vertex of the network, a number for which there is a formula. One estimator, which knows nothing about the model, finds these groups, their sizes and the intensities of the relations between them, with an error of the optimal order
$n^{-1/2}$. Outside finitely many critical densities, labels in the same group cannot be told apart even with a small probability; for graphs the whole network is then contiguous to one in which the labels of each group are merged. At a critical density a second partition, finer than or equal to the first, describes what can be recognised with positive probability. If it is strictly finer, the passage from one partition to the other takes place in a window of width $n^{-1/2}$. If the two are equal, as for
two symmetric communities, nothing new can be recognised at the critical density itself, and the finer groups emerge continuously above it. For the symmetric block model with at least five communities, assortative or not, the critical density lies strictly below the Kesten--Stigum value, and at this density recovery succeeds with a probability that stays away from $0$ and
from $1$.

\subsection{The model and its quotients}\label{subsec:model}

Labels $\sigma_1,\dots,\sigma_n$ are drawn independently from $[q]=\{1,\dots,q\}$ with a law $p$, $p_a>0$. There is a finite non-empty set $\Types$ of types of relations. A type $b$ has an arity $k_b\ge2$ and a symmetric table $B_b:[q]^{k_b}\to(0,\infty)$. Given the labels, every set $I$ of $k_b$ vertices is joined by a relation of type $b$ with probability
\begin{equation}\label{eq:model}
  t\,B_b(\sigma_I)\Big/\binom{n-1}{k_b-1},
\end{equation}
independently for all types and sets; here $n$ is so large that these numbers are at most one. The number $t>0$ is the \emph{density}, and $\theta=(p,(B_b)_{b\in\Types})$ is the \emph{model}. We observe the relations with their types, but not the labels. If there is one type and its arity is two, the network is a sparse graph with edge probabilities $tB_{\sigma_i\sigma_j}/(n-1)$, that is, a stochastic
block model. The \emph{null model} is the network in which all tables are equal to one.

A partition $\mathcal P$ of $[q]$ is \emph{equitable} if the labels of a class cannot be distinguished by mean values: for every $b$ and all classes $A_2,\dots,A_{k_b}$ the conditional expectation
\[
  \E\big[B_b(a,\sigma_2,\dots,\sigma_{k_b})\mid\sigma_2\in A_2,\dots,\sigma_{k_b}\in A_{k_b}\big]
\]
depends on the label $a$ only through its class. For graphs, partitions that are externally equitable in expectation, a weaker condition that leaves the edges inside a group free, were used in \cite{SLP23} to define hierarchies of communities. Given an equitable partition we can merge the labels of each class. The \emph{quotient} $\theta/\mathcal P$ is the model whose labels are the classes, with the probabilities $\bar p_A=\sum_{a\in A}p_a$ and the tables $\bar B_b(A_1,\dots,A_{k_b})=\E[B_b(\sigma_1,\dots,\sigma_{k_b})\mid\sigma_j\in A_j\text{ for all }j]$. The partition into
single labels is equitable. There is a coarsest equitable partition $\mathcal P_0$; it has one class if and only if for every type all labels have the same expected degree. Two labels $a,a'$ are \emph{twins} if $B_b(a,a_2,\dots,a_{k_b})=B_b(a',a_2,\dots,a_{k_b})$ for all $b$ and all $a_2,\dots,a_{k_b}$, and $\Tw$ denotes the partition into classes of twins. We say that $\mathcal P$ is \emph{finer than or equal to} $\mathcal P'$, and
write $\mathcal P\le\mathcal P'$, if every class of $\mathcal P$ is contained in a class of $\mathcal P'$.

Whether the labels of a class can be merged without loss is decided by the relative entropy per vertex
\[
  F_\theta(t)=\lim_{n\to\infty}\frac1n\,D\big(\text{network of density }t\,\big\Vert\,\text{null model}\big).
\]
The limit exists, and it is given by a formula: $F_\theta(t)$ is the largest value of an explicit functional, the Bethe potential, on the set of solutions of the equation of belief propagation (Theorem~\ref{thm:limit}; for graphs see \eqref{eq:pairF}). The function $F_\theta$ is convex, and $F_{\theta/\mathcal P}\le F_\theta$ for every equitable $\mathcal P$.

\needlines{9}
\subsection{The visible partitions}

\begin{theorem}\label{thm:partition}
Let $\theta$ be a model.
\begin{enumerate}
\item For every $t>0$ there is a coarsest partition among the equitable partitions $\mathcal P$ with $F_{\theta/\mathcal P}(t)=F_\theta(t)$. We call it $\V_{t-}$. Among those for which the right derivatives $F'_{\theta/\mathcal P}(t+)$ and $F'_\theta(t+)$ agree as well there is also a coarsest one, which we call $\V_t$.
\item The partitions become finer as the density increases: for $0<s<t$
\begin{equation}\label{eq:chainV}
  \V_t\le\V_{t-}\le\V_s\le\V_{s-},
\end{equation}
and $\V_{t-}=\V_s$ if $s<t$ is close to $t$. For small $t$ both partitions equal $\mathcal P_0$, and for large $t$ both equal $\Tw$. So they change at most $|\Tw|-|\mathcal P_0|$ times, where $|\mathcal P|$ is the number of classes of $\mathcal P$.
\end{enumerate}
\end{theorem}

A density $t$ is called a \emph{splitting density} if $\V_s$ is not constant for $s$ near $t$. As we shall see now, $\V_{t-}$ consists of the groups that are visible with high probability, and $\V_t$ of those that are visible with positive probability.

\begin{example}\label{ex:four}
Let $q=4$, write the labels as pairs of signs $(x_1,x_2)$ with equal probabilities, and let $B=(1+\frac12x_1y_1)(1+\frac14x_2y_2)$. All vertices have the same expected degree $t$. By Proposition~\ref{prop:doubling} there are two splitting densities, $4$ and $16$; see Figure~\ref{fig:four}. At density $10$ one can find two communities with relative
intensities $\frac32$ and $\frac12$. That each of them is a union of two cannot be seen: by Theorem~\ref{thm:contig} no test distinguishes the network from one with two communities with error probabilities tending to zero.
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\newcommand{\cell}[5]{\fill[ink!#5!white] (#1,#2) rectangle ++(#3,#3); \node[text=\ifnum#5>45 white\else black\fi] at ($(#1,#2)+(0.5*#3,0.5*#3)$) {$#4$};}
\draw[-{Latex[length=2.4mm]},thick] (-0.2,0)--(14.0,0) node[right,font=\small]{$t$};
\foreach \x/\l in {4.2/4,8.9/16}{\draw[thick] (\x,.13)--(\x,-.13) node[below,font=\small]{$\l$};}
\node[font=\small] at (2.0,-.42){one class};
\node[font=\small] at (6.55,-.42){two classes};
\node[font=\small] at (11.4,-.42){four classes};
\begin{scope}[shift={(0.3,.5)}]\cell{0}{0}{3.4}{1}{36}\end{scope}
\begin{scope}[shift={(4.85,.5)}]
 \cell{0}{1.7}{1.7}{1.5}{58}\cell{1.7}{1.7}{1.7}{0.5}{15}\cell{0}{0}{1.7}{0.5}{15}\cell{1.7}{0}{1.7}{1.5}{58}
 \draw[white,line width=.8pt](1.7,0)--(1.7,3.4)(0,1.7)--(3.4,1.7);\end{scope}
\begin{scope}[shift={(9.7,.5)}]
 \foreach \r/\a/\b/\c/\d in {0/1.875/1.125/0.625/0.375, 1/1.125/1.875/0.375/0.625, 2/0.625/0.375/1.875/1.125, 3/0.375/0.625/1.125/1.875}{
  \foreach \v [count=\k from 0] in {\a,\b,\c,\d}{
   \pgfmathsetmacro{\sh}{int(4+38*\v)}
   \fill[ink!\sh!white] ({.85*\k},{2.55-.85*\r}) rectangle ++(.85,.85);
   \pgfmathparse{\sh>52?1:0}
   \ifnum\pgfmathresult=1 \node[text=white] at ({.85*\k+.425},{2.975-.85*\r}){$\v$};\else \node at ({.85*\k+.425},{2.975-.85*\r}){$\v$};\fi}}
 \foreach \z in {.85,1.7,2.55}{\draw[white,line width=.6pt](\z,0)--(\z,3.4)(0,\z)--(3.4,\z);}
\end{scope}
\end{tikzpicture}
\caption{The visible quotient of the model in Example~\ref{ex:four}. The squares show the relative intensities of edges between the visible classes, which an estimator finds from one network without knowing the model. The coarser description is valid at the splitting densities $4$ and $16$ themselves.}
\label{fig:four}
\end{figure}

\begin{example}\label{ex:triples}
Relations among three vertices can hide their information from every pair of members. Take $q=4$ equally likely labels, the functions $f=(-1,1,0,0)$ and $g=(-1,-1,1,1)$ on them, and one type of triples with the table
$2+\frac12[f(x)g(y)g(z)+g(x)f(y)g(z)+g(x)g(y)f(z)]$. The mean over one of the arguments is constant. So the label of one partner of a vertex says nothing about the vertex, and there is no Kesten--Stigum threshold. Nevertheless the classes $\{1\},\{2\},\{3,4\}$ become visible, all at the same density: these are the classes of twins, and every equitable partition that does
not separate them has a constant quotient.
\end{example}

\subsection{Recovery, learning, and the critical window}

A \emph{score} is a function of the network, possibly randomised, with values in $[-1,1]^n$. For a function $f$ on the labels with $\sum_ap_af(a)=0$ we measure the success of a score by
\[
  S_n(x)=\Big|\frac1n\sum_{i=1}^nx_i\,f(\sigma_i)\Big| .
\]
For instance, $f=\one_a/p_a-\one_{a'}/p_{a'}$ compares the mean scores of the vertices with labels $a$ and $a'$. The mean of $f$ on a class $A$ is $\bar p_A^{-1}\sum_{a\in A}p_af(a)$.

\begin{theorem}[Recovery]\label{thm:recovery}
Let $\theta$ be a model and $t>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $f$ has a non-zero mean on some class of $\V_{t-}$, there are scores with $\P(S_n(x)>\eps)\to1$ for some $\eps>0$.
\item If $f$ has mean zero on all classes of $\V_{t-}$, but not on all classes of $\V_t$, then for all small $\eps>0$
\[
  0<\liminf_n\,\sup_x\P(S_n(x)>\eps)\le\limsup_n\,\sup_x\P(S_n(x)>\eps)<1 .
\]
\item If $f$ has mean zero on all classes of $\V_t$, then $\sup_x\E S_n(x)\to0$.
\end{enumerate}
The suprema are over all scores, which may depend on the model.
\end{theorem}

So two labels can be told apart with probability tending to one if and only if they lie in different classes of $\V_{t-}$. Every pair of labels has its own threshold, and so has every direction $f$. We call the quotient $\theta/\V_{t-}$ the \emph{visible quotient}. It can be learned from one network.

\begin{theorem}[Learning]\label{thm:learning}
There is a sequence of deterministic maps, depending only on $n$, that assign to every network on $n$ vertices a number $\hat m$, a probability vector $\hat p$ on $[\hat m]$, tables $\hat D_b$ on $[\hat m]^{k_b}$ and vectors $V_1,\dots,V_n$ in the simplex $\Delta_{\hat m}$, such that the following holds for every model and every density $t>0$.
\begin{enumerate}
\item The number $\hat m$ equals the number of classes of $\V_{t-}$ with probability tending to one, and, after a permutation of the classes,
\[
  \max_A|\hat p_A-\bar p_A|+\max_{b,\bm A}\big|\hat D_b(\bm A)-t\bar B_b(\bm A)\big|=O_{\P}(n^{-1/2}).
\]
This rate cannot be improved: for every sequence of estimators and every $\theta$, the error is $o_{\P}(n^{-1/2})$ for at most countably many densities $t$.
\item There is a law $\nu$ on the simplex such that, for the same permutation as in \textup{(i)}, every class $A$, every label $a\in A$ and every continuous $g$
\[
  \frac1n\sum_{i=1}^n\one_{\{\sigma_i=a\}}\,g(V_i)\longrightarrow\frac{p_a}{\bar p_A}\int v_A\,g(v)\,\nu(dv)\qquad\text{in probability.}
\]
\end{enumerate}
\end{theorem}

Here the number of labels, their probabilities, the tables and the density are all unknown. Part (ii) says that $V_i$ behaves like the vector of the posterior probabilities of the classes for the vertex $i$. Rounding the $V_i$ classifies vertices with an accuracy that is optimal, even among estimators that know the model, for all but countably many densities
(Theorem~\ref{thm:accuracy}). What cannot be estimated is the number of labels: at every given density, every model has refinements with more labels, no two of them twins, whose networks are contiguous to those of the model (Proposition~\ref{prop:refine}).

The last general theorem compares finite networks with their limit, also near a critical density. Let $h_\theta=\sum_bk_b^{-1}\E\Lambda(B_b(\sigma_1,\dots,\sigma_{k_b}))$ with $\Lambda(x)=x\log x-x+1$.

\begin{theorem}[Finite networks and the critical window]\label{thm:window}
\begin{enumerate}
\item Uniformly for $t$ in compact sets,
\[
  \frac1nD(\text{network}\,\Vert\,\text{null model})=F_\theta(t)+O(n^{-1/2}),\qquad
  \frac1nI(\sigma;\text{network})=t\,h_\theta-F_\theta(t)+O(n^{-1/2}).
\]
\item Let $f$ be as in Theorem~\ref{thm:recovery}\textup{(b)} at the density $t$, let $t_n\to t$ and $b_n=\sqrt n\,(t_n-t)$. For small $\eps>0$ the optimal probability $\sup_x\P_{t_n}(S_n(x)>\eps)$ tends to $0$ if $b_n\to-\infty$ and to $1$ if $b_n\to+\infty$. It stays away from $0$ and $1$ if $b_n$ is bounded.
\end{enumerate}
\end{theorem}

At a splitting density $t$ three partitions meet. Let $\V_{t+}$ be the common value of $\V_s$ for $s>t$ close to $t$; then $\V_{t+}\le\V_t\le\V_{t-}$ by \eqref{eq:chainV}. The outer two describe what is visible just above and just below $t$, and $\V_t$ decides what happens at $t$ itself. Part (ii) of the theorem applies only if $\V_t\ne\V_{t-}$. What is not visible at $t$ itself emerges continuously above $t$; see Corollary~\ref{cor:continuous}. The recovery threshold of the symmetric
block model (\S\ref{subsec:sbm}) shows both extreme cases. For at most three communities $\V_t=\V_{t-}$ there: nothing is recovered at the threshold, and the communities emerge continuously above it. For at least five communities $\V_t=\V_{t+}$: at the threshold itself the communities are recovered with a probability that stays away from $0$ and from $1$.

\subsection{The symmetric block model}\label{subsec:sbm}

Consider a graph with $q$ equally likely communities, mean degree $d$, and edge probabilities
\begin{equation}\label{eq:sbm}
  \frac d{n-1}\Big(1+\lambda\big(q\one_{\{\sigma_i=\sigma_j\}}-1\big)\Big),\qquad-\frac1{q-1}<\lambda<1,\quad\lambda\ne0 .
\end{equation}
For $\lambda>0$ the communities are assortative. Let $A_n$ be the largest fraction of vertices, over all permutations of the names, that a labelling classifies correctly; the trivial value is $\frac1q$. \emph{Weak recovery} means $A_n\ge\frac1q+\eta$ with a fixed $\eta>0$. Efficient algorithms achieve this if $d\lambda^2>1$, above the Kesten--Stigum
threshold \cite{Mas14,MNS18,BLM18,AS18}. Decelle, Krzakala, Moore and Zdeborov\'a \cite{DKMZ11} predicted that for many communities it is possible at lower degrees; in \cite[Conjecture~1.2]{MSS23} this is stated for $q\ge5$ and some $\lambda$.

\needlines{14}
\begin{theorem}\label{thm:sbm}
For every $q\ge2$ and $\lambda$ as above there is a number $d_*=d_*(q,\lambda)\in(0,\lambda^{-2}]$ such that weak recovery succeeds with probability tending to one if $d>d_*$, and $A_n\to\frac1q$ in probability for every estimator if $d<d_*$. It is the infimum of all $d$ for which the equation of belief propagation has a non-trivial solution with non-negative Bethe potential.
Moreover:
\begin{enumerate}
\item If $q\ge5$, then $d_*<\lambda^{-2}$ for every $\lambda$, and at $d=d_*$ the optimal probability of $A_n\ge\frac1q+\eta$ is bounded away from $0$ and from $1$ for all small $\eta>0$.
\item If $q\le3$, or if $q=4$ and $\lambda>0$, then $d_*=\lambda^{-2}$, and $A_n\to\frac1q$ in probability for every estimator also at $d=d_*$. If $q=4$ and $\lambda<0$, the same is true for small $|\lambda|$, whereas $d_*<\lambda^{-2}$ for some $\lambda$; see Table~\ref{tab:sbm}.
\item We have $d_*\ge1/|\lambda|$. As $\lambda\to0$ from either side, $\lambda^2d_*(q,\lambda)\to\tau_q$, where $\tau_q$ is given by a maximisation over one real variable, and $0<\tau_q<1$ for $q\ge5$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
communities & threshold & at $d=d_*$ & source\\
\midrule
$q=2$ & $d_*=\lambda^{-2}$ & nothing recovered & \cite{MNS15,Mas14,MNS18}\\
$q=3$ & $d_*=\lambda^{-2}$ & nothing recovered & \cite{OpenAI3}; large $d$: \cite{MSS23}\\
$q=4$, $\lambda>0$ & $d_*=\lambda^{-2}$ & nothing recovered & \cite{OpenAI4}; large $d$: \cite{MSS23}\\
$q=4$, $\lambda<0$ & $d_*=\lambda^{-2}$ if $\lambda^{-2}\ge d_0$ & nothing recovered & \cite{MSS23}\\
 & $d_*<\lambda^{-2}$ for some $\lambda$ & probability in $(0,1)$ & \cite{AS18}; Theorem~\ref{thm:recovery}\\
$q\ge5$ & $d_*<\lambda^{-2}$ for all $\lambda$ & probability in $(0,1)$ & Theorem~\ref{thm:sbm}; see also \cite{Gu27}\\
\bottomrule
\end{tabular}
\caption{Weak recovery in the symmetric block model. For $q=3$ see \cite[Corollary~1.2]{OpenAI3}. For $q=4$, $\lambda>0$ the cited theorem concerns reconstruction on trees, and the passage to networks is \cite[Theorem~2.1]{MSS23} or Proposition~\ref{prop:trees}. For $q=3,4$ and $\lambda>0$ see also \cite{Shm26}. The manuscripts \cite{OpenAI3,OpenAI4,Shm26} have not been refereed; for large $d$ they are not needed.}
\label{tab:sbm}
\end{table}

Numerically $\tau_5\approx0.982$, $\tau_{10}\approx0.781$, $\tau_{20}\approx0.537$ and $\tau_{100}\approx0.175$. The analogous theorem holds for communities of equal size (Theorem~\ref{thm:balanced}).

For $\lambda<0$ the recovery threshold had been determined in \cite[Theorem~1.3]{COKPZ18}, by a formula that can be written as a maximum over fixed points. For $\lambda>0$ the description of $d_*$ by fixed points was found independently in \cite{Eri26}, without the critical density. Recovery below the Kesten--Stigum threshold was known for $q\ge11$ and all $\lambda<0$, and for some
parameters with $5\le q\le10$, $\lambda<0$ and with $q\ge11$, $\lambda>0$ \cite{AS18,BMNN16}; a recent manuscript treats $q\ge5$, $\lambda>0$ and sufficiently large degrees \cite{ITC26}. Statement (i) confirms the prediction for all $q\ge5$ and every $\lambda$. The inequality $d_*<\lambda^{-2}$ was proved independently by Q.~Gu \cite{Gu27}, also for both signs of $\lambda$, together with the fact that the limit of the optimal expected accuracy at $d=d_*$ exceeds $\frac1q$.
The bound $d_*\ge1/|\lambda|$ in (iii) is not new and not the best one known; see \S\ref{subsec:trees}.

For $q\ge5$ and $\lambda>0$ Theorem~\ref{thm:sbm}, except for the variational characterisation of $\tau_q$, has been verified in the proof assistant Lean~4. So have the main parts of Theorems~\ref{thm:partition}, \ref{thm:recovery}--\ref{thm:window} and \ref{thm:contig}
for graphs with one type of edge; see Remark~\ref{rem:lean} for the exact scope.

\subsection{What is new in the proofs}\label{subsec:ideas}

The starting point is standard. The vector of posterior probabilities of the labels of a typical vertex has a law $\mu$ on the simplex; in the limit it is a fixed point of belief propagation, and $F$ is the maximum of the Bethe potential over fixed points. The difficulties begin when there are several maximisers, as is the case at a splitting density of the kind in
Theorem~\ref{thm:recovery}(b), or when one asks how far a finite network is from its limit.

\step{Laws that are not ordered.} Fixed points are usually compared in the order of experiments: $\mu$ is below $\nu$ if an observation of the first kind is a randomised function of one of the second kind. Ordered fixed points are easy to separate, because the energy is strictly convex between them. But the laws of finite networks at a critical density and the limiting laws
are in general not ordered. First-order conditions give only an inequality between the values of certain convex functionals. Section~\ref{sec:paths} shows that this is enough. The difference $\eta$ of two such laws with equal energy and equal potential satisfies
\[
  \iint\Lambda(u\T Mv)\,\eta(du)\,\eta(dv)=0
\]
for every matrix $M$ that describes a path of the recursion. Long products of positive matrices are nearly of rank one, so that each identity alone is weak. We apply it to a path followed by its reversal. Then $M=NDN\T$ with a positive diagonal matrix $D$, the quadratic part of the identity becomes a sum of squares, and a power of the small distance from rank one is gained. This gain beats the growth of the number of paths, which
is controlled by a stability property of laws that are limits of finite networks. For the symmetric block model Q.~Gu \cite{Gu27} independently found another way to separate two maximisers that are not ordered. It does not even need an inequality between the functionals; it compares the network with one that consists of two populations, and it uses that for pairs the energy is a quadratic form and that
the fixed points of this model have a large support. The argument with palindromes needs neither property and applies to all tables and arities; see the end of \S\ref{subsec:equal}.

\step{The error $n^{-1/2}$.} Two consequences of this separation are used in Section~\ref{sec:finite} to compare the divergence of a finite network with $F$. At the point where a suitably penalised difference is largest, the two laws are shown to be close, and then the penalty cannot be balanced. The comparison allows the smoothing width to vary, because a fixed width would lose a power of $n$. The
exponent $\frac12$ is essential: $n^{-1/2}$ is also the scale on which the network law changes with the density. So a network at a critical density can be compared with networks slightly to the left and slightly to the right, which resemble the limits from the left and from the right. This gives all statements about critical densities.

\step{The smallest maximiser.} Why does the visible partition depend on the given density only? We show that among all maximisers there is a smallest one in the order of experiments, and that it is the limit of the laws at lower densities (Theorem~\ref{thm:least}). The proof couples copies of the network along a half-line and uses a given maximiser as its boundary condition.

\step{Counting classes by prediction.} To learn the quotient we hide a few relations and predict them from the rest. For a given vertex the prediction is a mixture over its unknown label, and labels in the same class contribute the same component. So the number of visible classes is the number of components of this mixture. A model with fewer components is rejected, and one with more is never
needed (Section~\ref{sec:learning}).

\subsection{Further results}

The symmetric block model is a special case of models with relations of several arities. For each $r$ in a finite set of arities let sets of $r$ vertices be joined with probability $t\,d_r\big(1+\lambda_r(q^{r-1}\one_{\{\text{all labels agree}\}}-1)\big)/\binom{n-1}{r-1}$, where $d_r>0$, $-1/(q^{r-1}-1)<\lambda_r<1$ and the signs of the $\lambda_r$ may differ, and let $D_{\rm KS}=\sum_r(r-1)d_r\lambda_r^2>0$.

\begin{theorem}\label{thm:higher}
\begin{enumerate}
\item There is a number $t_*$ with $\big(\sum_r(r-1)d_r|\lambda_r|\big)^{-1}\le t_*\le1/D_{\rm KS}$ such that weak recovery succeeds with probability tending to one if $t>t_*$, and $A_n\to\frac1q$ in probability for every estimator if $t<t_*$. If $t_*<1/D_{\rm KS}$, then at $t=t_*$ the optimal probability of weak recovery is bounded away from $0$ and $1$. We have $t_*<1/D_{\rm KS}$ if $q\ge5$, and also if $q=4$ and $\lambda_r\ne0$ for some $r\ge3$.
\item Let $r$ be the only arity, $d_r=1$ and $\lambda_r=\lambda$. As $\lambda\to0$, $\lambda^2t_*$ converges to a number $\tau_{q,r}\le\frac1{r-1}$, which is given by a maximisation over one real variable. Equality $\tau_{q,r}=\frac1{r-1}$ holds if and only if $r=2$ and $q\le4$, or $r=3$ and $q\le3$, or $4\le r\le6$ and $q=2$. For fixed $q$ and $r\to\infty$
\[
  \tau_{q,r}\sim\frac{2r\log q}{q^{r-1}-1}.
\]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:recovery} concerns labels. Could the network show in some other way that the visible classes are divided further? For graphs it can do so only at a splitting density, and only if the division is visible immediately above it, that is, if it is a division into classes of $\V_{t+}$.

\begin{theorem}\label{thm:contig}
Let all relations be pairs and let $t>0$. Let $\mathbf P_n$ be the law of the network of density $t$ for the model $\theta$, without labels, and $\mathbf Q_n$ the corresponding law for the quotient $\theta/\V_{t+}$. Then $D(\mathbf P_n\,\Vert\,\mathbf Q_n)=O(1)$, and the two sequences are mutually contiguous: if the probabilities of a sequence of events tend to zero under one of them, they do so under the other.
\end{theorem}

If $t$ is not a splitting density, then $\V_{t+}=\V_{t-}$ and $\mathbf Q_n$ belongs to the visible quotient. So at such a density no test distinguishes the network from that of its visible quotient with error probabilities tending to zero, and every parameter that can be estimated consistently in all models is a function of the visible quotient. At a splitting density one cannot in general replace $\V_{t+}$ by $\V_{t-}$, as the
example in \S\ref{subsec:cycles} shows. If nothing is visible and the quotient is the homogeneous graph, contiguity is a theorem of Mossel, Sly and Sohn \cite{MSS25}. The new case is that in which some groups are visible and others are not. The proof exchanges edges for observations at vertices that carry exactly the same messages.

\subsection{Related work}\label{subsec:related}

\step{Block models.} Stochastic block models were introduced in \cite{HLL83}. The sparse regime became a mathematical subject with the predictions of \cite{DKMZ11}; Abbe \cite{Abb18} surveys the development. For two communities the threshold was determined in \cite{MNS15,Mas14,MNS18}. For general models efficient recovery above the Kesten--Stigum threshold is due to
\cite{BLM18,AS18}. Recovery below it by inefficient methods was shown in \cite{NN14} for two communities of unequal size and in \cite{AS18,BMNN16} for communities of equal size. The survey \cite{Abb18} lists the exact information-theoretic threshold for more than two communities and the learning of general sparse models among the open problems, and Le and Levina \cite{LL22} ask for the exact condition under which the number of communities can be
estimated. Theorems~\ref{thm:partition}--\ref{thm:learning} answer these questions when all probabilities are positive, without regard to computing time. In particular the estimator $\hat m$ returns the number of communities, with probability tending to one, if and only if $\V_{t-}$ separates all labels. For graphs one cannot do better outside splitting densities: by
Theorem~\ref{thm:contig}, an estimator that is consistent for the visible quotient returns the number of visible classes also for the model itself.

Models with several thresholds were studied in physics. Schaub, Li and Peel \cite{SLP23} define hierarchies of communities by nested partitions that are externally equitable in expectation. Kawamoto and Kabashima \cite{KK17} derive the detectability threshold of general modular patterns from the linear stability of belief propagation. Peel and Schaub \cite{PS24} and Li and Peel \cite{LP26} use the further eigenvalues of the matrix of mean degrees to predict when the
levels of a hierarchy, or the members of a group of small communities, can be told apart. These thresholds are of Kesten--Stigum type and concern efficient algorithms. Above them the corresponding differences between labels are visible in the sense of Theorem~\ref{thm:recovery}, by Proposition~\ref{prop:KSgeneral}. They may be visible earlier, because $\V_{t-}$ describes what is possible without regard to computing time.

\step{Formulas for the mutual information.} For disassortative models and a class of random factor graphs Coja-Oghlan, Krzakala, Perkins and Zdeborov\'a \cite{COKPZ18} proved the variational formula by interpolation and determined the recovery threshold; contiguity below it is due to \cite{COEJ18}; see also \cite{COHK21,PP22}. The assortative case resisted this method. An approach by reduction to trees was
developed in \cite{ACGP21}. It led to the formula for two equal communities \cite{YP24} and, where the fixed point is unique, for $q$ communities \cite{GuP23a}. Dominguez and Mourrat \cite{DM24,DM26} studied the problem with Hamilton--Jacobi equations. Mossel, Sly and Sohn \cite{MSS25} showed that weak recovery, testing and the mutual information have the same threshold, away from the critical point, in a large class of models in which nothing is visible below it. For large degrees the formulas become finite-dimensional \cite{DAM17,LM19,RMV19}, and the phase diagram was
described in \cite{LKZ17,RTSZ19}. Our proof of the lower bound uses spatial coupling, which was developed in coding theory \cite{KRU11} and turned into a proof technique in \cite{GMU16}. The idea of adding a small amount of information at the vertices goes back at least to \cite{Mon08}.

\step{Reconstruction on trees.} The Kesten--Stigum bound \cite{KS66} is sharp for reconstruction on trees with two symmetric states \cite{BRZ95,EKPS00}. For more states see \cite{MM06,Sly11,MSS23,GuP23a,GuP23c}. For $q\ge5$ states it is not sharp \cite{Sly11}; for Galton--Watson trees and both signs of $\lambda$ this is \cite[Theorem~1.13]{MSS23}. Recovery in the network requires reconstruction on the tree, but in general more than that; so this supports Theorem~\ref{thm:sbm}(i) but does not imply it. Recently the bound was shown to be
sharp for the symmetric channel with three states \cite{OpenAI3} and for the ferromagnetic channel with four states \cite{OpenAI4}, for all Poisson trees and including the critical case; see also \cite{OpenAIcap}, and \cite{Shm26} for the ferromagnetic channels with three and four states on all Galton--Watson trees whose offspring has a finite mean. We use these theorems for the entries of Table~\ref{tab:sbm} with $q=3$ and $q=4$; they are recent manuscripts that have not yet been refereed, but for large degrees the entries follow from \cite{MSS23}.

\step{Hypergraphs.} The Kesten--Stigum threshold for hypergraphs appears in \cite{ACKZ15}, and efficient algorithms above it in \cite{PZ21,SZ24}, for several arities in \cite{FSZ26}. For two communities Y.~Gu and Polyanskiy \cite{GuP23b}, Y.~Gu and Pandey \cite{GP24} and Y.~Gu \cite{Gu26} studied when it is sharp. Theorem~\ref{thm:higher}(ii) determines the order of the threshold for many vertices, where the bounds
of \cite{GP24} for $q=2$ differed by a factor of order $r$.

\step{Independent work.} Several recent manuscripts overlap with parts of this paper. We claim no priority for the statements that they contain.

Erichsen \cite{Eri26} proves the formula for the mutual information, that is Theorem~\ref{thm:limit}, for one type of relations of any arity, with an arbitrary label law, a table that need not be symmetric and may contain zeros, and additional observations at the vertices. That paper also contains the sign of the mixed
differences (Lemma~\ref{lem:mixed}), the monotonicity of the potential along ordered iterations (Lemma~\ref{lem:ascent}), the one-sided bounds that follow from it, the maximiser that is largest for all probes (the first statement of Proposition~\ref{prop:canonical}), and for symmetric models the equivalence of uniqueness and differentiability. Together with \cite{MSS25} it identifies
the threshold $d_*$ of the symmetric block model; the critical density is left open. We keep our own proof of the formula, because its construction is needed again for Theorem~\ref{thm:least}; for relations among more than two vertices we learned the short route through Lemmas~\ref{lem:mixed} and \ref{lem:ascent} from \cite{Eri26}.

Q.~Gu \cite{Gu27} starts from this formula and studies the symmetric block model with $q\ge3$ communities. The main theorem gives the limit of the optimal expected accuracy at every density. If several fixed points maximise the Bethe potential, one of them is selected by a Gaussian process, and the limit is the mean accuracy of the selected law. Where the maximiser is unique, this agrees with Theorem~\ref{thm:accuracy}. For $q\ge5$ and both signs of $\lambda$ the paper also proves
$0<d_*<\lambda^{-2}$, and then the limit exceeds $\frac1q$ at $d=d_*$. This is Theorem~\ref{thm:sbm}(i), with the expected accuracy in place of the probability of success. The limit is more precise than our statements about the critical density, which give only bounds. The paper also contains, for this model, the first estimate of Theorem~\ref{thm:window}(i), a limit formula for the mean of the logarithm of
the likelihood ratio in the window $t+b/\sqrt n$, and the separation of maximisers mentioned in \S\ref{subsec:ideas}. It does not treat models without symmetry, relations among more than two vertices, estimators that do not know the model, or contiguity. The two papers were written independently; \cite{Gu27} was made public first.

The Information Theory Collaboration \cite{ITC26} proves that for $q\ge5$ and $\lambda>0$ weak recovery is possible below the Kesten--Stigum threshold if the degree is sufficiently large, with explicit values of $\lambda^2d$, and with explicit degrees for $q=9,10$. It gives corresponding results for hypergraphs with $q\ge4$ and $r=3$ and with $q\ge3$ and $4\le r\le6$; the case $q=r=3$ is left open. The
manuscript also shows that nothing can be recovered if $(r-1)\lambda d\le1$. This is also contained in Proposition~\ref{prop:trees}(ii); for graphs there are earlier sources, see the remarks after that proposition.

\subsection{Organisation and conventions}

Section~\ref{sec:formula} defines the potential, the limit formula and the canonical law. Sections~\ref{sec:ordered} and \ref{sec:paths} compare laws that are ordered and laws that are not. Section~\ref{sec:partitions} proves Theorem~\ref{thm:partition}, and Section~\ref{sec:finite} the error bound $O(n^{-1/2})$. Theorem~\ref{thm:learning} is proved in Sections~\ref{sec:learning}
and \ref{sec:rootn}, Theorems~\ref{thm:recovery} and \ref{thm:window} in Sections~\ref{sec:learning} and \ref{sec:critical}. Section~\ref{sec:limits} discusses accuracy, the Kesten--Stigum bound for general graphs, examples and refinements. Symmetric models are treated in Section~\ref{sec:symmetric}, their limit for large degrees in Section~\ref{sec:dense}, and Theorem~\ref{thm:contig} in Section~\ref{sec:contiguity}. The
appendices contain the proof of the limit formula, the passage from multigraphs to simple networks, a finite recursion that computes $F$ and the thresholds with explicit error bounds, a computer-assisted inequality that is used only for $q=r=3$, and the estimate of correlations inside classes that is used in Section~\ref{sec:contiguity}.

Logarithms are natural, $D(\cdot\Vert\cdot)$ is the relative entropy, also called divergence, and $I$ the mutual information. For a vector $|v|=\sum_i|v_i|$, and $|v|_2$ is the Euclidean norm. $C$ and $c$ denote positive constants that may change from line to line. Unless stated otherwise they depend only on the model and on bounds for the density.

\section{One vertex at a time: the scalar formula}\label{sec:formula}

This section defines the function $F$ and the canonical law of posterior vectors from which
both visible partitions are read. The only result whose proof is postponed is the limit theorem,
Theorem~\ref{thm:limit}; it is proved in Appendix~\ref{app:limit}.

\subsection{Networks with roles and marks}\label{subsec:marks}

We carry out all proofs for a Poisson version of the model in which the slots of a relation may
play different roles. Fix the label law $p$ on $[q]$, $p_a>0$, and a finite set $\Types$ of types.
A type $b$ has an arity $k_b\ge2$, a coefficient $c_b>0$ and a table
$W_b:[q]^{k_b}\to(0,\infty)$, not necessarily symmetric. Write $(n)_k=n(n-1)\cdots(n-k+1)$. In the
\emph{Poisson network} of density $t\ge0$ every type $b$ and every ordered $k_b$-tuple
$I=(i_1,\dots,i_{k_b})$ of distinct vertices carries, given the labels, an independent count
\begin{equation}\label{eq:poisson}
  Y_{b,I}\sim\Pois\Big(\frac{n\,t\,c_b}{(n)_{k_b}}\,W_b(\sigma_I)\Big).
\end{equation}
Each unit of a count is a \emph{relation} of type $b$, and $i_j$ fills its slot $j$. The symmetric
network \eqref{eq:model} corresponds to $c_b=1/k_b$ and $W_b=B_b$, with the members of each relation
listed in uniformly random order. Appendix~\ref{app:simple} shows that replacing Poisson counts by
indicators changes the divergences below by $O(1)$ and affects none of the statements of the
introduction. Until then, \emph{network} means Poisson network. The \emph{null model} has all tables
equal to $1$.

Fix $0<l<1<L$ such that all entries of all tables lie in the open interval $(l,L)$, and put
$\Bx=[l,L]^q$. Let $y$ be a finite Borel measure on $\Bx$, of total mass $|y|$. In addition to the
network we allow \emph{marks}: given the labels, vertex $i$ receives an independent Poisson process
on $\Bx$ with intensity $w_{\sigma_i}\,y(dw)$; in the null model the intensity is $y(dw)$. We call $y$
a \emph{field}. Marks are a device of proof and are always removed at the end. The box $\Bx$ may be
enlarged when convenient.

Let $\ell_n$ be the logarithm of the likelihood ratio of all data with respect to the null model and
\[
  f_n(t,y)=\tfrac1n\E\ell_n
\]
the divergence per vertex. Expectations without further specification refer to the true model.
Sometimes each type is given its own density $t_b$; then $f_n$ is a function of $((t_b),y)$.

\subsection{Message laws and their order}\label{subsec:order}

Let $\Delta$ be the simplex of probability vectors on $[q]$, with vertices $e_a$. We write
$\Pp$ for the set of Borel probability measures $\mu$ on $\Delta$ with $\int u\,\mu(du)=p$ and call
its elements \emph{message laws}. If a vertex has label law $p$ and is observed through any
experiment, the law of its posterior vector belongs to $\Pp$, and every $\mu\in\Pp$ arises in this
way: given the label $a$, report $u$ with law $u_a\mu(du)/p_a$. The two extreme message laws are
$\delta_p$ (no information) and $\pi=\sum_ap_a\delta_{e_a}$ (the label is revealed).

For $\alpha,\beta\in\Pp$ we write $\alpha\pe\beta$ if there are $U\sim\alpha$, $V\sim\beta$ with
$\E[V\mid U]=U$. By a theorem of Strassen \cite{Str65} this holds if and only if
$\int g\,d\alpha\le\int g\,d\beta$ for every continuous convex $g$ on $\Delta$; so $\pe$ is the convex order. In terms
of experiments it is the order of Blackwell \cite{Bla53}: $\alpha\pe\beta$ if and only if an experiment with message law
$\alpha$ is a function, possibly randomised, of an experiment with message law $\beta$. The order is preserved by weak limits and by mixtures with common weights,
$\delta_p\pe\mu\pe\pi$ for all $\mu\in\Pp$, and monotone sequences converge weakly, because
differences of convex functions are dense in $C(\Delta)$.

Put $\Lambda(x)=x\log x-x+1$ for $x\ge0$. Tables are extended to probability vectors multilinearly,
\[
  W_b(u_1,\dots,u_k)=\sum_{a_1,\dots,a_k}W_b(a_1,\dots,a_k)\prod_ju_{j,a_j}.
\]
For $\mu\in\Pp$, $h\in(0,\infty)^q$ and a finite measure $\gamma$ on $(0,\infty)^q$ let
\begin{equation}\label{eq:energy}
  \begin{gathered}
  \Lambda_h(\mu)=\int\Lambda(h\cdot u)\,\mu(du),\qquad
  \Lambda_\gamma(\mu)=\int\Lambda_h(\mu)\,\gamma(dh),\\
  H_b(\mu)=\int\Lambda(W_b)\,d\mu^{\otimes k_b},\qquad
  H(\mu)=\sum_bc_bH_b(\mu),\qquad H^*(\mu)=\sum_bc_b(k_b-1)H_b(\mu).
  \end{gathered}
\end{equation}
We call $\Lambda_h$ a \emph{probe} and $H$ the \emph{energy}. Finally let $M_{bj}(\mu)$ be the law of
the random vector
\[
  \big(W_b(u_1,\dots,e_a\text{ in slot }j,\dots,u_{k_b})\big)_{a\in[q]}
\]
when the other $k_b-1$ entries are independent with law $\mu$, and
\begin{equation}\label{eq:M}
  M(\mu)=\sum_bc_b\sum_{j=1}^{k_b}M_{bj}(\mu),\qquad R=|M(\mu)|=\sum_bc_bk_b .
\end{equation}
This is the intensity of the messages which a vertex receives from its relations when the other
members report independently with law $\mu$. By definition
\begin{equation}\label{eq:euler}
  \Lambda_{M(\mu)}(\mu)=\sum_bc_bk_bH_b(\mu)=H(\mu)+H^*(\mu).
\end{equation}

\subsection{The root experiment and the limit theorem}

Consider one vertex with label law $p$ that receives marks with field $\gamma$, where $\gamma$ is a
finite measure on $\Bx$. Let $N$ be a Poisson process of intensity $\gamma$ under $\P_0$ and
\begin{equation}\label{eq:root}
  z_a=p_a\exp\Big\{-\int(w_a-1)\,\gamma(dw)\Big\}\prod_{w\in N}w_a,\qquad Z=\sum_az_a .
\end{equation}
Then $\E_0Z=1$. Let $\Rt(\gamma)\in\Pp$ be the law of the posterior $z/Z$ under the true measure
$Z\,d\P_0$, and $\psi(\gamma)=\E_0\Lambda(Z)$ the divergence of the marks from the null. Both are
weakly continuous in $\gamma$ on sets of bounded mass: for a fixed number of points the integrands
are continuous, and the tails are controlled by exponential moments of Poisson variables. The belief
propagation operator and the Bethe potential are
\begin{equation}\label{eq:bp}
  K_{t,y}\,\mu=\Rt\big(y+tM(\mu)\big),\qquad
  \Phi_{t,y}(\mu)=\psi\big(y+tM(\mu)\big)-t\,H^*(\mu).
\end{equation}
The exponent in \eqref{eq:root} with $\gamma=y+tM(\mu)$ is the same for all $\mu\in\Pp$, because it depends on $\mu$ only
through the mean.
A \emph{fixed point} is a $\mu\in\Pp$ with $K_{t,y}\mu=\mu$. Put
\begin{equation}\label{eq:F}
  F(t,y)=\max\{\Phi_{t,y}(\mu):\ \mu\in\Pp,\ K_{t,y}\mu=\mu\},\qquad F(t)=F(t,0),
\end{equation}
and let $\Mx_{t,y}$ be the set of maximisers. Fixed points exist by Lemma~\ref{lem:ascent} below, the
set of fixed points is compact and $\Phi_{t,y}$ is continuous, so the maximum is attained.

\begin{theorem}\label{thm:limit}
For all $t\ge0$ and all fields $y$, $\lim_nf_n(t,y)=F(t,y)$, uniformly for $t$ and $|y|$ bounded.
The mutual information between the labels and all data satisfies, for every $n$,
\begin{equation}\label{eq:mutual}
  \tfrac1nI(\sigma;\text{data})
    =t\,H(\pi)+\sum_ap_a\int\Lambda(w_a)\,y(dw)-f_n(t,y).
\end{equation}
\end{theorem}

Formula \eqref{eq:mutual} is the chain rule: the divergence from the null given all labels is a sum
over tuples and marks, and its mean is exactly $ntH(\pi)+n\sum_ap_a\int\Lambda(w_a)\,dy$; the number $h_\theta$ of
Theorem~\ref{thm:window} is $H(\pi)$. For one
type of relations the limit theorem is due independently to Erichsen \cite[Theorems~1 and~5]{Eri26}, for
every field $y$ and for tables that need not be symmetric and may contain zeros; see
Section~\ref{subsec:related}. Our proof in Appendix~\ref{app:limit} obtains the lower bound by spatial coupling, and the same construction is used again in
Section~\ref{sec:partitions}.

For pair interactions with a symmetric matrix $B$, normalised as in \eqref{eq:model}, we have
$c=\tfrac12$ and
\[
  H(\mu)=H^*(\mu)=\tfrac12\iint\Lambda(u\T Bv)\,\mu(du)\mu(dv),
\]
and $M(\mu)$ is the law of $Bu$ with $u\sim\mu$. Then \eqref{eq:F} reads
\begin{equation}\label{eq:pairF}
  F(t)=\max_{\mu=K_t\mu}\Big\{\E_0\Lambda(Z)-\frac t2\iint\Lambda(u\T Bv)\,d\mu\,d\mu\Big\},\qquad
  z_a=p_ae^{-t((Bp)_a-1)}\prod_{i=1}^{N}(Bu_i)_a,
\end{equation}
with $N\sim\Pois(t)$ and $u_i$ independent with law $\mu$: the offspring of a vertex in a Poisson
Galton--Watson tree, each sending its posterior.

\subsection{Derivatives}

Let $\bra{\cdot}$ denote expectation under the posterior law of all labels given all data,
$U_i=\bra{e_{\sigma_i}}$ the posterior vector of vertex $i$, and
\begin{equation}\label{eq:emp}
  \muh_n=\frac1n\sum_{i=1}^n\delta_{U_i},\qquad \mub_n=\E\muh_n\in\Pp .
\end{equation}

\begin{lemma}\label{lem:deriv}
For finite measures $\gamma$ on $\Bx$ and with $I$ a uniformly random tuple of distinct vertices,
\begin{gather}
  \partial_\gamma\psi=\Lambda_\gamma(\Rt),\qquad
  \frac{d}{ds}H(\mu+s\eta)\Big|_{s=0}=\Lambda_{M(\mu)}(\eta),\label{eq:d1}\\
  \partial_\gamma f_n=\Lambda_\gamma(\mub_n),\qquad
  \partial_{t_b}f_n=c_b\,\E\,\Lambda\big(\bra{W_b(\sigma_I)}\big),\label{eq:d2}
\end{gather}
where $\Rt$ is taken at the current field. The derivatives of $\psi$ and $f_n$ are non-decreasing in every density
and every field. In particular $f_n$ and $\psi$ are convex in each non-negative direction, and their
mixed second derivatives along non-negative directions are non-negative.
\end{lemma}

\begin{proof}
Add to the data an independent count whose null mean is $\delta$ and whose true mean, given the
labels, is $\delta\rho(\sigma)$. Given the old data the predicted mean is $\delta r$ with
$r=\bra{\rho(\sigma)}$. The event of no occurrence contributes $(1-r)\delta$ to the divergence, one
occurrence contributes $\delta r\log r$, and the rest is $O(\delta^2)$; the sum is
$\delta\Lambda(r)+O(\delta^2)$. By the chain rule this is the increment of the total divergence. This
proves \eqref{eq:d2} and the first formula in \eqref{eq:d1}; the second is the definition of $M$.
Increasing a parameter means adding independent data, so every predicted ratio $r$ is a martingale,
and $\Lambda$ is convex.
\end{proof}

Along a segment of fields $y_s=(1-s)y+sy'$ the derivative of $f_n$ is the linear functional
$\int\Lambda_h(\mub_n)\,(y'-y)(dh)$. Since $h\mapsto\Lambda_h(\mu)$ is bounded and Lipschitz on $\Bx$,
uniformly in $\mu$, the functions $f_n$ are equicontinuous in $y$ for the weak topology. This gives
the uniformity in Theorem~\ref{thm:limit} once pointwise convergence is known.

\subsection{Ordered messages and mixed differences}

If $\alpha\pe\beta$ then $K_{t,y}\alpha\pe K_{t,y}\beta$, and $\Rt(\gamma)\pe\Rt(\gamma+\gamma')$.
The second statement is clear. For the first, produce the reports of law $\beta$ in the root
experiment and degrade each of them independently by the reversed martingale coupling. By
multilinearity the degraded messages have exactly the intensities of the experiment with law
$\alpha$.

Expanding \eqref{eq:energy}, for signed measures $\eta,\eta'$ of mass zero and mean zero,
\begin{equation}\label{eq:H2}
  H''(\rho)[\eta,\eta']=\sum_bc_b\sum_{i\ne j}\int\Lambda(W_b)\;
     \eta(du_i)\,\eta'(du_j)\prod_{r\ne i,j}\rho(du_r).
\end{equation}

\begin{lemma}[Mixed differences]\label{lem:mixed}
Let $S(u,v)=u\T Av$ with a matrix $A$ whose entries lie in $[l,L]$, and let $(U,U')$ and $(V,V')$ be
independent pairs of random elements of\/ $\Delta$ with $\E[U'\mid U]=U$ and $\E[V'\mid V]=V$. Write
$S_{00}=S(U,V)$, $S_{10}=S(U',V)$, $S_{01}=S(U,V')$, $S_{11}=S(U',V')$. Then
\begin{equation}\label{eq:mixed}
  \E\big[\Lambda(S_{11})-\Lambda(S_{10})-\Lambda(S_{01})+\Lambda(S_{00})\big]
  =\E\Big[S_{11}\log\frac{S_{11}S_{00}}{S_{10}S_{01}}\Big]
  \ \ge\ c\,\E\Big(S_{11}-\frac{S_{10}S_{01}}{S_{00}}\Big)^2
\end{equation}
with $c=c(l,L)>0$. Consequently $H''(\rho)[\beta-\alpha,\beta'-\alpha']\ge0$ whenever
$\alpha\pe\beta$ and $\alpha'\pe\beta'$.
\end{lemma}

\begin{proof}
The linear parts of $\Lambda$ cancel, and $\E[S_{11}\log S_{10}]=\E[S_{10}\log S_{10}]$, because
$S_{10}$ is the conditional mean of $S_{11}$ given $(U',V)$; similarly for the other terms. This
proves the identity. Given $(U,V)$ and relative to the product of the two conditional laws,
$S_{11}/S_{00}$ and $S_{10}S_{01}/S_{00}^2$ are probability densities, the second being the product
of the marginals of the first. The conditional expectation is therefore $S_{00}$ times a relative
entropy of two densities with values in a fixed compact subinterval of $(0,\infty)$, and is bounded
below by a multiple of their squared distance. The last claim follows by applying \eqref{eq:mixed} to
each term of \eqref{eq:H2}, for fixed values of the other slots.
\end{proof}

So $H$ is convex along segments joining ordered laws and non-decreasing in the order; nothing of this
kind is claimed for other segments. The derivative of the potential along $\mu_s=\mu+s\eta$ is
\begin{equation}\label{eq:dPhi}
  \frac{d}{ds}\Phi_{t,y}(\mu_s)=t\,H''(\mu_s)\big[K_{t,y}\mu_s-\mu_s,\ \eta\big],
\end{equation}
by \eqref{eq:d1}: the message intensity changes by replacing one report by $\eta$, which contributes
$tH''(\mu_s)[K\mu_s,\eta]$, and the derivative of $tH^*$ is $tH''(\mu_s)[\mu_s,\eta]$.

\begin{lemma}[Monotone iteration]\label{lem:ascent}
If $\mu\pe K_{t,y}\mu$ or $K_{t,y}\mu\pe\mu$, then the iterates $K_{t,y}^j\mu$ converge monotonically
to a fixed point and $\Phi_{t,y}(K_{t,y}^j\mu)$ is non-decreasing in $j$. In particular
$\Phi_{t,y}(\mu)\le F(t,y)$.
\end{lemma}

\begin{proof}
Write $K=K_{t,y}$. Let $\mu\pe K\mu$ and $\mu_s=\mu+s(K\mu-\mu)$. Then
$\mu\pe\mu_s\pe K\mu\pe K\mu_s$, so both arguments in \eqref{eq:dPhi} are ordered differences and the
derivative is non-negative by Lemma~\ref{lem:mixed}. In the other case both differences change sign.
Iterate and use continuity.
\end{proof}

Applied to $\delta_p\pe K\delta_p$ the lemma produces a fixed point. We say that $\mu$ is a
\emph{subsolution} or a \emph{supersolution} at $(t,y)$ in the two cases of the lemma. If $\mu$ is a
fixed point at $(t,y)$, then for $s\ge0$ and $\gamma\ge0$ it is a subsolution at $(t+s,y+\gamma)$ and a supersolution at
$(t-s,y-\gamma)$, as long as these parameters are non-negative.

\subsection{The canonical law}\label{subsec:canonical}

The maximum \eqref{eq:F} may be attained at several fixed points, and the symmetries of a model may
hide the relevant one from the networks themselves. The following selection settles both problems.

\begin{proposition}[Canonical law]\label{prop:canonical}
For every $(t,y)$ there is a unique $\xi(t,y)\in\Mx_{t,y}$ with
\[
  \Lambda_h(\xi(t,y))=\max_{\mu\in\Mx_{t,y}}\Lambda_h(\mu)\qquad\text{for all }h\in(0,\infty)^q .
\]
\begin{enumerate}
\item $\xi(t,y)$ is non-decreasing for $\pe$ and right-continuous in $t$ and along every non-negative
  field direction.
\item For $\gamma\ge0$ the right derivative of $F$ in direction $\gamma$ is $\Lambda_\gamma(\xi(t,y))$.
\item If $t>0$ and $\xi_-(t,y)=\lim_{s\uparrow t}\xi(s,y)$, then $\xi_-(t,y)\in\Mx_{t,y}$ and
\begin{equation}\label{eq:slopes}
  \partial_{t}^-F(t,y)=H(\xi_-(t,y))\le H(\mu)\le H(\xi(t,y))=\partial_{t}^+F(t,y)
  \qquad(\mu\in\Mx_{t,y}).
\end{equation}
\item Let $\mathfrak m$ be a probability measure on $\Bx$ whose atoms are dense in a neighbourhood of\/ $\one$.
  Then $\mub_n(t,y+s\mathfrak m)\to\xi(t,y)$ weakly when first $n\to\infty$ and then $s\downarrow0$.
\end{enumerate}
\end{proposition}

We write $\xi_t=\xi(t,0)$ and $\xi_{t-}=\xi_-(t,0)$. For one type of relations the existence of a maximiser that is largest for all probes is also proved in \cite{Eri26}, as are Lemmas~\ref{lem:mixed} and \ref{lem:ascent}.

\begin{proof}
Two facts are used repeatedly. First, if $\mu_j$ are maximisers at parameters converging to $(t,y)$,
then every weak limit of $\mu_j$ belongs to $\Mx_{t,y}$, by continuity of $K$, $\Phi$ and $F$; the function $F$ is continuous as
a locally uniform limit of the equicontinuous functions $f_n$. Second,
$h\mapsto\Lambda_h(\mu)$ for $h$ near $\one$ determines $\mu\in\Pp$: for small $s$,
\begin{equation}\label{eq:moments}
  \Lambda_{\one+sv}(\mu)=\sum_{m\ge2}\frac{(-s)^m}{m(m-1)}\int(v\cdot u)^m\mu(du),
\end{equation}
so all moments are determined.

\step{Field derivatives.} Let $\gamma\ge0$ be a field and $\mu\in\Mx_{t,y}$. At $(t,y+s\gamma)$ the
law $\mu$ is a subsolution, so by Lemma~\ref{lem:ascent}, \eqref{eq:d1} and convexity
\begin{equation}\label{eq:support}
  F(t,y+s\gamma)\ge\Phi_{t,y+s\gamma}(\mu)\ge F(t,y)+s\Lambda_\gamma(\mu).
\end{equation}
If $\mu^s\in\Mx_{t,y+s\gamma}$, then $\mu^s$ is a supersolution at $(t,y)$ and
$F(t,y)\ge\Phi_{t,y}(\mu^s)\ge F(t,y+s\gamma)-s\Lambda_\gamma(\mu^s)$, because the derivative of
$\psi$ along the ray is largest at its end point, where it equals $\Lambda_\gamma(\mu^s)$. Letting
$s\downarrow0$ we get
\begin{equation}\label{eq:maxprobe}
  \partial^+_\gamma F(t,y)=\max_{\mu\in\Mx_{t,y}}\Lambda_\gamma(\mu).
\end{equation}

\step{Simultaneous maximisation.} Let $\mathfrak m=\sum_i\mathfrak m_i\delta_{h_i}$ with $\mathfrak m_i>0$, $\sum_i\mathfrak m_i=1$ and
$(h_i)$ dense in the interior of $\Bx$. For $s>0$ let $\mu^s\in\Mx_{t,y+s\mathfrak m}$. The field $y+s\mathfrak m$ has an
atom at $h_i$, so it may be decreased in this direction. As in \eqref{eq:support}, with $\mu^s$ now a
supersolution, for small $r>0$
\[
  \Lambda_{h_i}(\mu^s)\ge\frac{F(t,y+s\mathfrak m)-F(t,y+s\mathfrak m-r\delta_{h_i})}{r}
  \ge\frac{F(t,y+r\delta_{h_i})-F(t,y)}{r}\ge\partial^+_{\delta_{h_i}}F(t,y).
\]
The middle inequality holds because increments of $f_n$ in one field direction are non-decreasing in
the field, by Lemma~\ref{lem:deriv}, and $f_n\to F$. Let $s\downarrow0$ along a sequence for which
$\mu^s$ converges to some $\xi$. Then $\xi\in\Mx_{t,y}$ and
$\Lambda_{h_i}(\xi)\ge\max_{\Mx_{t,y}}\Lambda_{h_i}$ for all $i$. By continuity in $h$ the law $\xi$
maximises all probes in $\Bx$ simultaneously, and by \eqref{eq:moments} it is the only one that does.
Enlarging $\Bx$ does not change it, so it maximises $\Lambda_h$ for all $h\in(0,\infty)^q$. Now (ii)
is \eqref{eq:maxprobe}.

\step{Finite networks, monotonicity, continuity.} By Lemma~\ref{lem:deriv},
$\Lambda_{h_i}(\mub_n(t,y+s\mathfrak m))=\partial_{\delta_{h_i}}f_n$ lies between backward and forward difference
quotients of $f_n$ at $y+s\mathfrak m$, and these converge to those of $F$. Let $n\to\infty$, then the increment
to zero, then $s\downarrow0$; by the previous step every limit point $\mu$ of $\mub_n(t,y+s\mathfrak m)$
satisfies $\Lambda_{h_i}(\mu)=\max_{\Mx_{t,y}}\Lambda_{h_i}$: the lower bound was just shown, and
the upper bound follows from \eqref{eq:maxprobe} and closedness. This proves (iv) for this $\mathfrak m$, and
the argument uses only density of the atoms near $\one$. For each $n$ the law $\mub_n$ is
non-decreasing in $t$ and in the field, since more data produce larger message laws; hence so is
$\xi$. If $(t_j,y_j)\downarrow(t,y)$ along such a direction, a limit point $\xi'$ of $\xi(t_j,y_j)$
lies in $\Mx_{t,y}$ and dominates $\xi(t,y)$. Its probes are at least those of $\xi(t,y)$, which are
maximal, so $\xi'=\xi(t,y)$.

\step{Time derivatives.} For $\mu\in\Mx_{t,y}$, \eqref{eq:d1} and \eqref{eq:euler} give
\[
  \frac{\partial}{\partial t'}\Phi_{t',y}(\mu)\Big|_{t'=t}
   =\Lambda_{M(\mu)}(\mu)-H^*(\mu)=H(\mu),
\]
and $t'\mapsto\Phi_{t',y}(\mu)$ is convex. Since $\mu$ is a subsolution for $t'>t$ and a
supersolution for $t'<t$, Lemma~\ref{lem:ascent} gives
\begin{equation}\label{eq:supportt}
  F(t',y)\ge F(t,y)+(t'-t)H(\mu)\qquad(t'\ge0).
\end{equation}
Hence $\partial_t^-F\le H(\mu)\le\partial_t^+F$. As $F$ is convex in $t$ and $\xi$ is right-continuous,
\begin{align*}
  \partial_t^+F(t,y)&=\lim_{s\downarrow t}\partial_t^-F(s,y)\le\lim_{s\downarrow t}H(\xi(s,y))=H(\xi(t,y)),\\
  \partial_t^-F(t,y)&=\lim_{s\uparrow t}\partial_t^+F(s,y)\ge\lim_{s\uparrow t}H(\xi(s,y))=H(\xi_-(t,y)).
\end{align*}
The limit $\xi_-$ exists by monotonicity and belongs to $\Mx_{t,y}$.
\end{proof}

\section{Ordered laws: what an energy gap controls}\label{sec:ordered}

For two message laws in convex order we bound their distance by the second difference of the energy
along the segment joining them. The bound must be quadratic with constants independent of the laws,
and it must tolerate laws that are fixed points only approximately. The difficulty is specific to
relations among three or more vertices, for which the energy need not be strongly convex along
ordered segments (Remark~\ref{rem:noconvex}).

Throughout, $t$ and $|y|$ stay in a fixed bounded range and $C,c$ denote positive constants depending
only on the model and this range. We assume $\Types\ne\emptyset$.

\subsection{A norm and two linearisations}

Fix an integer $k>q+2$; its value will be chosen in Lemma~\ref{lem:compress}. For a finite signed measure $\eta$ on $\Delta$ let
\begin{equation}\label{eq:norm}
  \norm{\eta}=\sup\Big\{\Big|\int g\,d\eta\Big|:\ g\in C^k(\R^q),\ \norm g_{C^k}\le1\Big\}.
\end{equation}
On message laws this metrises weak convergence. If $G$ is a smooth function of several variables in
$\Delta$, integrating it against signed measures $\eta_1,\dots,\eta_m$ in $m$ of them costs at most
$C_G\prod_j\norm{\eta_j}$. In Section~\ref{sec:finite} we replace
\eqref{eq:norm} by an equivalent norm; only the equivalence class matters here. Write
\[
  r(\mu)=r_{t,y}(\mu)=\norm{\mu-K_{t,y}\mu}
\]
for the \emph{residual} of $\mu$.

Given $\rho\in\Pp$, a type $b$ and an ordered pair of slots $i\ne j$, fill the other slots with
independent vectors of law $\rho$. This gives a random $q\times q$ matrix
\[
  A_{aa'}=W_b(\dots,e_a\text{ in slot }i,\dots,e_{a'}\text{ in slot }j,\dots).
\]
Let $\A_\rho$ be the sum over $b$ and $i\ne j$ of $c_b$ times its law. It is invariant under
$A\mapsto A\T$ and has mass $\sum_bc_bk_b(k_b-1)>0$. For a matrix $A$ and vectors $w,u$ put
$D_w=\diag(w)$, $|u|=\sum_a|u_a|$, $|A|=\sum_{a,a'}|A_{aa'}|$, and
\begin{equation}\label{eq:TA}
  x_A(u)=\frac{Au}{|Au|},\qquad T_Ag(u)=|Au|\,g\big(x_A(u)\big),\qquad
  [\eta,\eta']_A=\iint\Lambda(u\T Av)\,\eta(du)\,\eta'(dv).
\end{equation}
The operator $T_A$ preserves convexity and maps affine functions to affine functions, and
$T_AT_{A'}=T_{A'A}$.

\begin{lemma}\label{lem:linear}
Let $\alpha,\beta\in\Pp$, $\rho_s=(1-s)\alpha+s\beta$ and $K=K_{t,y}$. Then
$H''(\rho)[\eta,\eta']=\int[\eta,\eta']_A\,\A_\rho(dA)$ and, for smooth $g$,
\begin{equation}\label{eq:Kdiff}
  \int g\,d(K\beta-K\alpha)
   =t\int_0^1\!\!\iint\Big(\int T_{D_wA}g\;d(\beta-\alpha)\Big)\,K\rho_s(dw)\,\A_{\rho_s}(dA)\,ds .
\end{equation}
Consequently $\norm{K\beta-K\alpha}\le Ct\norm{\beta-\alpha}$, and adding a field of mass $\delta$
changes $K\alpha$ by at most $C\delta$ in norm.
\end{lemma}

\begin{proof}
The first formula is \eqref{eq:H2}. For the second let $G(z)=|z|g(z/|z|)$, so that
$\int g\,dK\rho=\E_0G(z)$ with $z$ from \eqref{eq:root} and $\gamma=y+tM(\rho)$. Differentiating the
Poisson series in $s$ adds one point $w'$ to the configuration, distributed according to the
derivative of $tM(\rho_s)$; the compensator does not change because $\beta-\alpha$ has mean zero. The
new point is $w'=Au$, where $u$ is the report that has been varied and $A$ collects the other slots
of the same relation. Finally $G(z\had w')=Z\,T_{D_{z/Z}A}g(u)$, where $\had$ is the entrywise product, and $z/Z$ has law $K\rho_s$ under
$Z\,d\P_0$, independently of $(A,u)$. Since $|D_wAu|\ge l$, the functions $T_{D_wA}g$ are bounded in
$C^k$ by a multiple of $\norm g_{C^k}$.
\end{proof}

\subsection{The midpoint gap}

\begin{lemma}\label{lem:gap}
Let $\alpha\pe\beta$ in $\Pp$ and let $r(\alpha),r(\beta)$ be computed with the same $K_{t,y}$. Then
\begin{equation}\label{eq:gap}
  \norm{\beta-\alpha}^2\le C\Big\{\tfrac12\big[H(\alpha)+H(\beta)\big]
     -H\big(\tfrac12(\alpha+\beta)\big)+r(\alpha)^2+r(\beta)^2\Big\}.
\end{equation}
In particular, if $t>0$ and $\alpha\ne\beta$ are fixed points at $(t,y)$ with $\alpha\pe\beta$, then
$H(\alpha)<H(\beta)$ and $H(\beta)-H(\alpha)-\Lambda_{M(\alpha)}(\beta-\alpha)>0$.
\end{lemma}

\begin{proof}
Put $\eta=\beta-\alpha$, $r=r(\alpha)+r(\beta)$, $\rho=\frac12(\alpha+\beta)$ and $\A_*=\A_\rho$. Since
$\rho_s\le2\rho$ and arities are bounded, $\A_{\rho_s}\le C\A_*$ for all $s$, and
$\A_{\rho_s}\ge c\A_*$ for $\frac14\le s\le\frac34$. Let $(U,U')$ be a martingale pair with laws
$\alpha,\beta$, independent of the matrices, and put
\[
  V=\int\E\big|x_A(U')-x_A(U)\big|_2^2\;\A_*(dA).
\]

\step{Upper bound for $\norm\eta$ by $V$.} Write $T_{D_wA}g(u)=|Au|\,b_w(x_A(u))$ with
$b_w(x)=|D_wx|\,g(D_wx/|D_wx|)$, which is bounded in $C^2$ on the relevant compact convex set. Expand
$b_w(x_A(U'))$ around $x_A(U)$. The random variables
\[
  |AU'|-|AU|\qquad\text{and}\qquad|AU'|\big(x_A(U')-x_A(U)\big)=A(U'-U)-\big(|AU'|-|AU|\big)\,x_A(U)
\]
have conditional mean zero given $U$, so only the quadratic remainder survives. With \eqref{eq:Kdiff} this gives
$\norm{K\beta-K\alpha}\le CtV$, hence
\begin{equation}\label{eq:etaV}
  \norm\eta\le r+CtV .
\end{equation}

\step{Lower bound for the second derivative.} Let $\tilde\eta=K\beta-K\alpha$. The identity
$a\Lambda(x/a)=\Lambda(x)-x\log a+a-1$ shows that
$T_{D_wA}$, applied to $v\mapsto\Lambda(u\T A'v)$, equals
$\Lambda(u\T A'D_wAv)$ up to a function affine in $u$. Therefore Lemma~\ref{lem:linear} gives
\[
  H''(\rho)[\eta,\tilde\eta]
   =t\int_0^1\!\!\iiint[\eta,\eta]_{A'D_wA}\;K\rho_s(dw)\,\A_{\rho_s}(dA)\,\A_*(dA')\,ds .
\]
All brackets are non-negative by Lemma~\ref{lem:mixed}. Let $w_0$ be the posterior of a root without
any message or mark. It is an interior point of $\Delta$ that does not depend on $s$, and $K\rho_s$
gives it a mass bounded below. Keep only $w=w_0$ and $\frac14\le s\le\frac34$. By the symmetry of
$\A_*$,
\begin{equation}\label{eq:VV}
  H''(\rho)[\eta,\tilde\eta]\ge ct\iint[\eta,\eta]_{(A')\T D_{w_0}A}\,\A_*(dA)\A_*(dA')\ge c't\,V^2 .
\end{equation}
For the last inequality let $(A',\tilde U,\tilde U')$ be an independent copy of $(A,U,U')$, with
matrices drawn from $\A_*$ normalised. Put $x=x_{A'}(\tilde U)$, $x+\zeta=x_{A'}(\tilde U')$,
$x'=x_A(U)$, $x'+\zeta'=x_A(U')$ and $(v,v')_0=v\T D_{w_0}v'$. The bracket in the lower bound of
\eqref{eq:mixed} is a factor bounded below times
\[
  (\zeta,\zeta')_0-\frac{(\zeta,x')_0\,(x,\zeta')_0}{(x,x')_0}.
\]
If $x=x'$ and $\zeta,\zeta'$ have the same direction $e$, $|e|_2=1$, the coefficient of
$|\zeta|_2|\zeta'|_2$ is $(e,e)_0-(e,x)_0^2/(x,x)_0$. It is positive by Cauchy--Schwarz, since
$\sum_ae_a=0$ and $\sum_ax_a=1$, and bounded below by compactness. Hence the set of pairs
$(x,\zeta/|\zeta|_2)$ can be divided into finitely many cells, $N$ say, such that the coefficient
keeps half of this bound when both pairs lie in the same cell. By independence the left side of
\eqref{eq:VV} is at least $ct$ times
$\sum_{\text{cells}}\big(\E|\zeta|_2^2\one_{\rm cell}\big)^2\ge N^{-1}(\E|\zeta|_2^2)^2$, and
$\E|\zeta|_2^2$ is proportional to $V$.

\step{Conclusion.} The energy difference in \eqref{eq:gap}, without the residuals, equals
\[
  G=\int_0^1\tfrac12\min(s,1-s)\,H''(\rho_s)[\eta,\eta]\,ds .
\]
The integrand is non-negative, and for
$\frac14\le s\le\frac34$ it is at least $c\,H''(\rho)[\eta,\eta]$. Since
$\norm{\eta-\tilde\eta}\le r$,
\[
  CG\ge H''(\rho)[\eta,\eta]\ge H''(\rho)[\eta,\tilde\eta]-Cr\norm\eta\ge c'tV^2-Cr\norm\eta .
\]
Insert this in \eqref{eq:etaV}, use $t^2\le Ct$ and absorb $r\norm\eta$. This proves \eqref{eq:gap}.
If $\alpha\ne\beta$ are fixed points, then $G>0$; hence $s\mapsto H(\rho_s)$ is convex, not affine,
with initial slope $\Lambda_{M(\alpha)}(\eta)\ge0$, and both strict inequalities follow.
\end{proof}

\begin{remark}\label{rem:noconvex}
The residuals in \eqref{eq:gap} cannot be omitted. Let the labels be fair signs and let one type of
triples have the table $1+\frac12x_1x_2x_3$. For $\mu_s=(1-s)\delta_p+s\pi$ a relation is informative
only if all three members are revealed, so
$H(\mu_s)=\frac{c}{2}\,[\Lambda(\frac32)+\Lambda(\frac12)]\,s^3$. Between $\mu_0$ and $\mu_s$ the
midpoint gap is of order $s^3$ while the squared distance is of order $s^2$. The proof above uses
that the increment $K\beta-K\alpha$ has passed through a complete relation, and therefore pairs well
with $\beta-\alpha$.
\end{remark}

\subsection{Averages along a chain}

In Section~\ref{sec:finite} finite networks will be smoothed in the direction of a field. The next
statement says that the smoothed law is still an approximate fixed point.

\begin{corollary}\label{cor:chain}
Let $(\alpha_s)_{|s|\le1}$ be message laws, non-decreasing in $s$ for $\pe$, let $S$ be a random
variable in $[-1,1]$, $\nu=\E\alpha_S$ and $\mathcal J=\E H(\alpha_S)-H(\nu)$. Let $\zeta$ be a
probability measure on $\Bx$, $h\ge0$ and $y\ge h\zeta$, and put
$r_1^2=\E\norm{\alpha_S-K_{t,y+Sh\zeta}\,\alpha_S}^2$. Then $\mathcal J\ge0$ and
\begin{equation}\label{eq:chain}
  \E\norm{\alpha_S-\nu}^2+\Var\Lambda_\zeta(\alpha_S)+r_{t,y}(\nu)^2
   \le C(\mathcal J+r_1^2+h^2).
\end{equation}
\end{corollary}

\begin{proof}
Let $S'$ be an independent copy of $S$. We claim that
\begin{equation}\label{eq:merge}
  \E H\big(\tfrac12(\alpha_S+\alpha_{S'})\big)\ge H(\nu).
\end{equation}
The energy $H_b(\nu)$ is the expectation of $\int\Lambda(W_b)$ with slots filled from
$\alpha_{S_1},\dots,\alpha_{S_k}$ for independent copies $S_i$ of $S$. Let two disjoint blocks of
slots carry independent parameters $S_1,S_2$, and let $Q(s_1,s_2)$ be the corresponding integral,
averaged over the other slots. For $s_1<s_2$ the combination
$Q(s_1,s_1)+Q(s_2,s_2)-Q(s_1,s_2)-Q(s_2,s_1)$ is a sum of mixed differences, one for each pair of
slots in the two blocks, hence non-negative. So giving both blocks the same parameter does not
decrease the expectation. Starting from independent slots we reach, for every colouring of the slots
with two colours, the configuration in which one colour has parameter $S$ and the other $S'$. The
average over all colourings is the left side of \eqref{eq:merge}. The same argument with one colour
gives $\mathcal J\ge0$.

By \eqref{eq:merge} the expected midpoint gap of the ordered pair $\alpha_S,\alpha_{S'}$ is at most
$\mathcal J$. Apply Lemma~\ref{lem:gap} with $K_{t,y}$; replacing the field $y+sh\zeta$ by $y$
changes the residual by at most $Ch$. Hence $\E\norm{\alpha_S-\alpha_{S'}}^2\le C(\mathcal J+r_1^2+h^2)$,
which bounds the first term of \eqref{eq:chain} by Jensen's inequality and the second because
$\Lambda_\zeta$ is a smooth probe. Finally $r_{t,y}(\nu)\le\E r_{t,y}(\alpha_S)+C\,\E\norm{\alpha_S-\nu}$ by
Lemma~\ref{lem:linear}.
\end{proof}

\section{Laws that are not ordered: cancellation along paths}\label{sec:paths}

At a critical density the message law of a finite network and the canonical law of the limit cannot be
compared in convex order. What one does obtain, from first-order conditions, is an inequality between
all probes. For $\alpha,\beta\in\Pp$ write
\[
  \alpha\lep\beta\qquad\Longleftrightarrow\qquad
  \Lambda_h(\alpha)\le\Lambda_h(\beta)\ \text{ for all }h\in\Bx .
\]
This is weaker than $\alpha\pe\beta$, and mixed differences of probe-ordered laws have no sign. The
main result of this section, Proposition~\ref{prop:equal}, nevertheless separates two fixed points
that are probe-ordered and have the same energy and the same potential, provided that one of them is a
limit of canonical laws. Lemma~\ref{lem:near} is a quantitative version for approximate fixed points.

The idea is as follows. The difference $\eta$ of the two laws is reproduced by the linearised
recursion, and the equalities of energy and potential force
$\iint\Lambda(u\T Mv)\,\eta(du)\eta(dv)=0$ for every matrix $M$ that describes a path in the recursion.
Long products $M$ of positive matrices are nearly of rank one, so a single identity carries little
information. But a path followed by its own reversal is again a path, and for such palindromes the
quadratic part of the identity is a sum of squares. This gains a factor which, by the stability of
canonical laws, beats the growth of the number of paths.

\subsection{Second-order stability}\label{subsec:stability}

Let $t>0$. For $\rho\in\Pp$ let $\Gamma_\rho(dw,dA)=t\,K_{t,y}\rho(dw)\,\A_\rho(dA)$ be the
\emph{step measure}, and for a measure $\Gamma$ on pairs $(w,A)$ let
$\mathcal S_\Gamma g=\int T_{D_wA}g\,d\Gamma$, acting on functions, with adjoint $\mathcal S_\Gamma^*$
on distributions. For a non-negative matrix $C\ne0$ put
\begin{equation}\label{eq:omega}
  \omega(C)=\frac{\norm{\wedge^2C}_F^2}{|C|^3},
\end{equation}
where $\wedge^2C$ is the matrix of $2\times2$ minors. It measures the distance of $C$ from rank one
and has the homogeneity of $|C|$. We say that $\Gamma$ is \emph{second-order stable} if
\begin{equation}\label{eq:stable}
  \limsup_{m\to\infty}\Big(\int\omega(D_{w_m}A_m\cdots D_{w_1}A_1)\,d\Gamma^{\otimes m}\Big)^{1/m}
  \le1 .
\end{equation}
The measure $\Gamma^{\otimes m}$ is not normalised; \eqref{eq:stable} compares the growth of the number
of paths with the loss along each path. The condition is preserved if a fixed matrix with entries
in a compact subset of $(0,\infty)$ is multiplied from the left or from the right, since
$\norm{\wedge^2(EC)}_F\le\norm{\wedge^2E}\,\norm{\wedge^2C}_F$ and $|EC|\ge c_E|C|$.

\begin{lemma}\label{lem:stable}
If $\xi$ is a canonical law at $(t,y)$, $t>0$, then $\Gamma_\xi$ is second-order stable. The same holds
if $\xi$ is a weak limit of canonical laws at parameters converging to $(t,y)$.
\end{lemma}

\begin{proof}
Choose a \emph{noise measure}: for a fixed $\varsigma\in(0,1)$ let
\begin{equation}\label{eq:noise}
  \nse=\frac1q\sum_{j=1}^q\delta_{w^{(j)}},\qquad w^{(j)}=\one+\varsigma(qe_j-\one).
\end{equation}
Its mean is $\one$, so the number of $\nse$-marks is independent of the label, and the vectors
$w^{(j)}$ span $\R^q$. Let $\xi=\xi(t,y)$ and $\xi^s=\xi(t,y+s\nse)$ for $s>0$. By
Proposition~\ref{prop:canonical}, $\xi\pe\xi^s$ and $\xi^s\to\xi$. By \eqref{eq:Kdiff},
\begin{equation}\label{eq:recur}
  \eta^s:=\xi^s-\xi=\mathcal S^*_{\Gamma(s)}\eta^s+\big(K_{t,y+s\nse}\xi^s-K_{t,y}\xi^s\big),\qquad
  \Gamma(s)=\int_0^1\Gamma_{(1-r)\xi+r\xi^s}\,dr .
\end{equation}
Both terms on the right are non-negative on convex functions. Moreover the second term dominates, on
convex functions, a multiple $c_s>0$ of
\[
  \Xi=\sum_ja_j\delta_{r_j}-\delta_r .
\]
Here $r\in\Delta$ is the posterior of a root that has received nothing, $r_j$ is its posterior after
exactly one mark $w^{(j)}$, and $a_j>0$ are the predicted probabilities of the types, so that
$\sum_ja_jr_j=r$. Indeed it suffices to use the new marks only if there is exactly one of them and no
other observation. The vectors $r_j-r$ span $\{v:\sum_av_a=0\}$.

Iterate \eqref{eq:recur} and test with the convex function $g(v)=|v|_2^2$. For each product of the form
$C=D_{w_m}A_m\cdots D_{w_1}A_1$ we have
\begin{equation}\label{eq:XiT}
  \int T_Cg\,d\Xi=\sum_ja_j\frac{|QC(r_j-r)|_2^2}{|Cr_j|}\ \ge\ c\,\frac{\norm{QC}^2}{|C|}\ \ge\
  c'\,\omega(C),\qquad Q=I-\frac{Cr}{|Cr|}\one\T .
\end{equation}
The equality holds because $\sum_ja_j|Cr_j|\,x_C(r_j)=|Cr|\,x_C(r)$ and $QCr=0$. The first inequality
uses that the $r_j-r$ span and $QCr=0$; the second that $C-QC$ has rank one, whence
$\norm{\wedge^2C}\le C''|C|\norm{QC}$. Since $\int g\,d\eta^s<\infty$ we conclude that
\[
  \sup_m\int\omega(C_m)\,d\Gamma(s)^{\otimes m}<\infty,\qquad C_m=D_{w_m}A_m\cdots D_{w_1}A_1,
\]
with a bound depending on $s$.

To let $s\downarrow0$, fix a block length $m$ and consider, for any $\Gamma$, the positive linear map
\[
  \mathcal D_\Gamma(X)=\int(\wedge^2C_m)\,X\,(\wedge^2C_m)\T\,|C_m|^{-3}\,d\Gamma^{\otimes m}
\]
on symmetric matrices. From $|CC'|\le|C||C'|$ we get
$\tr\mathcal D_\Gamma^j(I)\le\int\omega(C_{jm})\,d\Gamma^{\otimes jm}$, so for $\Gamma=\Gamma(s)$ the
spectral radius of $\mathcal D_\Gamma$ is at most $1$. For fixed $m$ the map depends continuously on
$\Gamma$, hence its spectral radius is at most $1$ also for $\Gamma_\xi$, and for the step measure of any
limit of canonical laws. Conversely, the rightmost factor $A_1$ of a product has positive entries, so its
column sums are comparable and $|CC'|\ge c_0|C||C'|$. Therefore
$\int\omega(C_{jm})\,d\Gamma^{\otimes jm}\le c_0^{-3(j-1)}\tr\mathcal D_\Gamma^j(I)$. Taking roots and letting
$j\to\infty$, the left side of \eqref{eq:stable} is at most $c_0^{-3/m}$ (lengths that are not multiples
of $m$ cost a bounded factor). Let $m\to\infty$.
\end{proof}

\subsection{The palindrome lemma}\label{subsec:palindrome}

\begin{lemma}\label{lem:palin}
Let $\mathsf A$ be a family of $q\times q$ matrices with entries in a fixed compact subset of
$(0,\infty)$, closed under transposition, and let $\mathsf S\subset\Delta$ contain an interior point
$w_0$. Let $\Gamma$ be a finite measure on $\mathsf S\times\mathsf A$. Let $\eta$ be a distribution of finite order on $\Delta$ that vanishes on affine
functions, and suppose that
\begin{equation}\label{eq:palin}
  \eta=\mathcal S_\Gamma^*\eta,\qquad
  \iint\Lambda(u\T Mv)\,\eta(du)\,\eta(dv)=0
\end{equation}
for all $M=A_0D_{w_1}A_1\cdots D_{w_m}A_m$ with $m\ge0$, $A_i\in\mathsf A$ and $w_i\in\mathsf S$. If for
every fixed $A_0\in\mathsf A$
\begin{equation}\label{eq:growth}
  \limsup_{m\to\infty}\Big(\int\omega(A_0D_{w_1}A_1\cdots D_{w_m}A_m)\,d\Gamma^{\otimes m}\Big)^{1/m}\le1,
\end{equation}
then $\eta=0$.
\end{lemma}

\begin{proof}
For $h\in(0,\infty)^q$ put $g(h)=\int\Lambda(u\cdot h)\,\eta(du)$. Since
$\Lambda(sx)-s\Lambda(x)$ is affine in $x$, the function $g$ is homogeneous of degree one. Let
$Q(h)=\nabla^2g(h)=\int\frac{uu\T}{u\cdot h}\,\eta(du)$; then $Q(h)h=0$.

\step{Step 1: a palindrome.} Fix $M$ as in \eqref{eq:palin} and normalise $N=M/|M|$. The entries of $N$ are
bounded above and below, and $\varrho:=\norm{\wedge^2N}_F\le C\chi^m$ for some $\chi<1$: each
positive matrix contracts the oscillation of logarithmic ratios by a factor bounded away from one,
and multiplication by $D_w$ with a positive $w$ does not increase it; for $w$ with zero entries the bound follows by continuity. The matrix $ND_{w_0}N\T$ is, up to a scalar, a path
followed by its reversal, hence again a matrix as in \eqref{eq:palin}; scalars only add terms that are
affine in one variable. Put
\[
  E=ND_{w_0}N\T,\qquad z=\frac{E\one}{\sqrt{\one\T E\one}},\qquad R=E-zz\T .
\]
Then $z$ has entries bounded below. If $N_j$ denotes the $j$th column and $s_j=|N_j|$, then
$R=\sum_jw_{0,j}(N_j-s_jz')(N_j-s_jz')\T$, where $z'$ is the multiple of $z$ with $|z'|=1$: indeed
$z'=\sum_iw_{0,i}s_iN_i\big/\sum_iw_{0,i}s_i^2$. Every $N_j-s_jz'$ is a combination of the vectors
$s_iN_j-s_jN_i$, whose entries are sums of minors. So $R\succeq0$ and $\norm R\le C\varrho^2$.

Insert $u\T Ev=(u\cdot z)(v\cdot z)+u\T Rv$ in \eqref{eq:palin} and expand $\Lambda$ around
$X=(u\cdot z)(v\cdot z)$. The terms $\Lambda(X)$ and $u\T Rv\log X$ are sums of products in which one
factor is affine in $u$ or in $v$, and vanish. The quadratic term $(u\T Rv)^2/(2X)$ gives
$\frac12\tr(Q(z)RQ(z)R)$, and the remainder is $O(\norm R^3)$. Since $Q(z)z=0$ we may replace $R$ by $E$:
\begin{equation}\label{eq:square}
  \big\lVert D_{w_0}^{1/2}N\T Q(z)N\,D_{w_0}^{1/2}\big\rVert_F^2=\tr\big(Q(z)EQ(z)E\big)=O(\varrho^6).
\end{equation}
As $w_0$ is an interior point, $\norm{N\T Q(z)N}\le C\varrho^3$.

\step{Step 2: all base points.} Let $v\in\Delta$ and let $\bar z$ be the multiple of $z$ with
$|\bar z|=|Nv|$. Then $|\bar z-Nv|\le C\varrho$, and $\norm{N\T Q(\bar z)N}\le C\varrho^3$ by homogeneity.
Put $\tilde N=N-Nv\,\one\T N/|Nv|$; its columns are $O(\varrho)$. Since $Q(Nv)Nv=0$,
\[
  N\T Q(Nv)N=\tilde N\T Q(Nv)\tilde N=\tilde N\T Q(\bar z)\tilde N+O(\varrho^3)=O(\varrho^3);
\]
in the last step expand $\tilde N$ and note that $N\T Q(\bar z)Nv=O(\varrho^3)$ as well. Returning to
$M=|M|N$ and using $\omega(M)=|M|\varrho^2$,
\begin{equation}\label{eq:hess}
  \sup_{v\in\Delta}\norm{\nabla_v^2\,g(Mv)}\le C|M|\varrho^3\le C\chi^m\,\omega(M).
\end{equation}

\step{Step 3: iteration.} Let $A\in\mathsf A$. By the first equation in \eqref{eq:palin} and the identity
$a\Lambda(x/a)=\Lambda(x)-x\log a+a-1$, $g(Av)=\int g(B\T D_wAv)\,d\Gamma(w,B)$ up to a function affine in
$v$. Iterating,
\[
  g(Av)=\int g\big(B_m\T D_{w_m}\cdots B_1\T D_{w_1}Av\big)\,d\Gamma^{\otimes m}+\text{affine}.
\]
The transpose of the matrix on the right is $A\T D_{w_1}B_1\cdots D_{w_m}B_m$, and $\omega$ is invariant
under transposition. By \eqref{eq:hess} and \eqref{eq:growth} the Hessian of $v\mapsto g(Av)$ is bounded by
$C\chi^m(1+o(1))^m\to0$. Hence $g(Av)$ is affine in $v$ for every $A\in\mathsf A$.

Evaluate the derivatives of order $j\ge2$ of this function at $v=\one/q$ in a direction $e$ with
$\sum_ae_a=0$. Writing $u\T Av=|A\T u|\,x_{A\T}(u)\cdot v$ we find that
$\int|A\T u|\,(x_{A\T}(u)\cdot e)^j\,\eta(du)=0$; for $j=0,1$ this is true because $\eta$ kills affine
functions. So the image of $|A\T u|\,\eta(du)$ under $x_{A\T}$ vanishes on polynomials, hence on smooth
functions, and in particular $\int T_{D_wA\T}f\,d\eta=0$ for all smooth $f$ and all $w$. As $\mathsf A$ is
closed under transposition, the first equation in \eqref{eq:palin} gives $\eta=0$.
\end{proof}

\subsection{Fixed points of equal energy and potential}\label{subsec:equal}

\begin{proposition}\label{prop:equal}
Let $t>0$ and let $\mu,\nu$ be fixed points at $(t,y)$ with $\mu\lep\nu$, $H(\mu)=H(\nu)$ and
$\Phi_{t,y}(\mu)=\Phi_{t,y}(\nu)$. If $\Gamma_\mu$ or $\Gamma_\nu$ is second-order stable, then $\mu=\nu$.
\end{proposition}

\begin{proof}
The equalities of energy and potential will show that the probes of $\mu$ and $\nu$ agree at many points, and
Lemma~\ref{lem:palin} then gives $\mu=\nu$. Steps~2 and~4 are needed only because the laws on the segment between $\mu$ and
$\nu$ are in general not fixed points. Step~2 shows that the difference of the probes vanishes at every vector that a path
built from these laws can reach, and Step~4 carries the growth bound \eqref{eq:growth} from the step measure of $\mu$ or
$\nu$ over to the segment. In Lemma~\ref{lem:near}, where both laws are close to one fixed point, neither step is needed.

Let $\eta=\nu-\mu$ and $g(h)=\Lambda_h(\eta)$, so $g\ge0$ on $\Bx$. Write
$\mathcal I=\{\rho\in\Pp:\mu\lep\rho\lep\nu\}$, a convex set, and
\[
  \mathsf S=\overline{\bigcup\nolimits_{\rho\in\mathcal I}\supp K\rho},\qquad K=K_{t,y}.
\]
Let $\mathsf A$ be the set of all matrices that arise from a type $b$ and an ordered pair of slots when the
other slots are filled with arbitrary elements of $\mathsf S$. It is closed under transposition.

\step{Step 1: probes and the recursion on $\mathcal I$.} Replace the slots in $H_b(\mu)$ one after the other
by $\nu$. Each step adds an average of $g$ over points of $\Bx$, which is non-negative. Since
$H(\mu)=H(\nu)$, all these averages vanish. So $H_b(\mu)=H_b(\nu)$ for every $b$, and therefore $H^*$ and
$\psi(y+tM(\,\cdot\,))$ also take the same values at $\mu$ and $\nu$. If $\alpha\lep\beta$ are in $\mathcal I$, $\rho_s=(1-s)\alpha+s\beta$ and
$g_{\alpha\beta}(h)=\Lambda_h(\beta-\alpha)$, then by \eqref{eq:d1}
\begin{equation}\label{eq:psiline}
  \frac d{ds}\psi(y+tM(\rho_s))=t\iint g_{\alpha\beta}(A\T w)\,K\rho_s(dw)\,\A_{\rho_s}(dA)\ge0,
\end{equation}
because $A\T w\in\Bx$. Since $\psi(y+tM(\cdot))$ takes the same value at both ends of $\mathcal I$, it is
constant on $\mathcal I$, and $g_{\alpha\beta}(A\T w)=0$ on the support of the integrating measure, for
every $s\in[0,1]$ by continuity. All entries of tables lie in the open interval $(l,L)$, so $A\T w$ is an
interior point of $\Bx$ and $\nabla g_{\alpha\beta}(A\T w)=0$ as well. Put $w\ast h=D_wh/(w\cdot h)$. For
$h\in(0,\infty)^q$, \eqref{eq:Kdiff} applied to $\Lambda(h\cdot u)$ gives
\begin{equation}\label{eq:Kprobe}
  \Lambda_h(K\beta-K\alpha)
   =t\int_0^1\!\!\iint(w\cdot h)\,g_{\alpha\beta}\big(A\T(w\ast h)\big)\,K\rho_s(dw)\,\A_{\rho_s}(dA)\,ds\ \ge0 .
\end{equation}
Indeed $a\Lambda(x/a)=\Lambda(x)-x\log a+a-1$ with $a=w\T Au$ and $x=(D_wh)\T Au$, and the term with the
logarithm is $-\nabla g_{\alpha\beta}(A\T w)\cdot A\T D_wh=0$. So $K\mathcal I\subset\mathcal I$, and the
differences $K\beta-K\alpha$ are non-negative on \emph{all} positive $h$. In particular
$g=\Lambda_{\,\cdot}(K\nu-K\mu)\ge0$ on $(0,\infty)^q$.

\step{Step 2: closure properties.} For $w,v\in\mathsf S$ and $A\in\mathsf A$,
\begin{equation}\label{eq:closure}
  w\ast(Av)\in\mathsf S,\qquad g(Av)=0,\qquad
  \big(h>0,\ g(h)=0\big)\Longrightarrow g\big(A(w\ast h)\big)=0 .
\end{equation}
The support of $K\rho$ is the closure of all normalised products of the posterior without observations and
finitely many vectors from $\supp y$ and $\supp M(\rho)$. Given finitely many elements of $\mathcal I$, the
average $\lambda\in\mathcal I$ of them and of their images under $K$ has a support containing theirs, and
$\supp K\lambda$ contains the supports of their images. Adding one more message to a configuration
gives the first claim. For the second, use \eqref{eq:psiline} on the two segments from $\mu$ to
$\lambda$ and from $\lambda$ to $\nu$, both at their common end $\lambda$, and add: $g(A\T w)=0$ for
$w\in\supp K\lambda$ and side slots in $\supp\lambda$. For the third, if $g(h)=0$ then both
$\Lambda_h(K\lambda-K\mu)$ and $\Lambda_h(K\nu-K\lambda)$ vanish, and \eqref{eq:Kprobe} at the common end
gives the claim in the same way. Pass to closures.

We also need, for all $A\in\mathsf A$ and $i\in[q]$,
\begin{equation}\label{eq:corner}
  g(Ae_i)=0 .
\end{equation}
Let $\mathsf L\subset\R^q$ be the span of all $\log(Bv)$, $B\in\mathsf A$, $v\in\mathsf S$, with a basis
$x_1,\dots,x_d$ from this generating set, and let $r\in\mathsf S$ be the posterior without observations. By
\eqref{eq:closure}, $g$ vanishes at $A$ applied to the normalisation of $r\had\exp(\sum_jn_jx_j)$ for all
integers $n_j\ge0$. Consider this as a function of one variable $n_j=s$ with the others fixed. It is real
analytic. Divide the exponentials by the largest one: for large $s$ it becomes an analytic function of finitely many variables
$e^{-\kappa_is}$ with $\kappa_i>0$, hence an absolutely convergent series of exponentials $e^{-\kappa s}$ with exponents $\kappa\ge0$ in a
discrete set. If it did not vanish identically, the term with the smallest exponent
would dominate, contradicting the zeros at large integers. So it vanishes for all real $s$, and
successively in all variables. Now regard the coordinates as linear functionals
$\epsilon_i:\mathsf L\to\R$, $x\mapsto x_i$. If $\epsilon_i$ is a vertex of the convex hull of
$\{\epsilon_1,\dots,\epsilon_q\}$, let $x\in\mathsf L$ expose it; then the normalisation of
$r\had\exp(sx)$ converges, as $s\to\infty$, to the restriction $r^{[i]}$ of $r$ to
$\{j:\epsilon_j=\epsilon_i\}$, normalised. Hence $g(Ar^{[i]})=0$. Since $\log(A\T u)\in\mathsf L$ for
$u\in\mathsf S$, the vector $A\T u$ is constant on this set of coordinates, so $u\cdot Ar^{[i]}=u\cdot Ae_i$
for all $u\in\supp\mu\cup\supp\nu$, and $g(Ae_i)=0$. As $g\ge0$, also
\begin{equation}\label{eq:corner2}
  \nabla g(Ae_i)=\int u\,\log(A\T u)_i\,\eta(du)=0 .
\end{equation}
Any other $\epsilon_i$ is a convex combination of vertices, so \eqref{eq:corner2} holds for all $i$, and
$g(Ae_i)=\int(A\T u)_i\log(A\T u)_i\,\eta(du)=0$.

\step{Step 3: path identities.} Let $\lambda_s=(1-s)\mu+s\nu$ and
$\Gamma=\int_0^1\Gamma_{\lambda_s}ds$, a measure on $\mathsf S\times\mathsf A$. By \eqref{eq:Kdiff},
$\eta=K\nu-K\mu=\mathcal S_\Gamma^*\eta$. For a path $M=A_0D_{w_1}\cdots D_{w_m}A_m$ with letters from
$\mathsf S$ and $\mathsf A$ and $v\in\mathsf S$, repeated use of the first claim in \eqref{eq:closure}
shows that $Mv$ is a multiple of $A_0v'$ with $v'\in\mathsf S$, so $g(Mv)=0$. Integration over $v$ gives
the second identity in \eqref{eq:palin}.

\step{Step 4: transfer of stability.} Let $\zeta\in\{\mu,\nu\}$ be the end point whose step measure is
second-order stable. We show that \eqref{eq:growth} holds for $\Gamma$ on the relevant subspace. This is not
immediate, since $\Gamma$ is not the step measure of a fixed point. Fix $A_0\in\mathsf A$, and for each step
fix a type, a pair of slots and a value $s$. Then the letters are independent, with $w_j$ of law
$K\lambda_s$ and side slots of law $\lambda_s$. We claim that for $v\in\mathsf S$ and
$e\in\mathsf S\cup\{e_1,\dots,e_q\}$ the quantities
\begin{equation}\label{eq:replace}
  \E\,\Lambda(e\T Mv)\quad\text{and}\quad\nabla_v\,\E\,\Lambda(e\T Mv)
\end{equation}
do not change when $\lambda_s$ and $K\lambda_s$ are replaced by $\zeta$ and $K\zeta=\zeta$ everywhere.
Replace one variable at a time, the others being fixed. Put $v_m=v$, $v_{j-1}=w_j\ast(A_jv_j)$, and $u_0=e$,
$u_j=w_j\ast(A_{j-1}\T u_{j-1})$; then $e\T Mv$ is a positive multiple of $u_j\T A_jv_j$ for every $j$. The vectors $v_j$, which arrive
from the right, are in $\mathsf S$. The vectors $u=u_j$, which arrive from the left, have the property that $g(Cu)=0$ for all
$C\in\mathsf A$: at the start by \eqref{eq:closure} and \eqref{eq:corner}, and then inductively by the third
claim in \eqref{eq:closure}.
\begin{itemize}
\item Replacing a side slot: as a function of the vector in this slot, $e\T Mv$ is the scalar product with a
  multiple of $Cu$ for some $C\in\mathsf A$. Now $\lambda_s-\zeta=\pm s'\eta$, and $g(Cu)=0$,
  $\nabla g(Cu)=0$.
\item Replacing $w_j$: here the test vector is a multiple of $h=(Cu)\had(Bv')$ with $B,C\in\mathsf A$,
  $v'\in\mathsf S$; it may lie outside $\Bx$. For $w\in\mathsf S$ and $A\in\mathsf A$,
  $w\ast h=w'\ast(Cu)$ with $w'=w\ast(Bv')\in\mathsf S$, so $g(A\T(w\ast h))=0$ by \eqref{eq:closure}. By
  \eqref{eq:Kprobe} for the pair $\lambda_s,\zeta$ we get $\Lambda_h(K\lambda_s-K\zeta)=0$. Since this
  difference has a constant sign on $(0,\infty)^q$, its gradient at $h$ vanishes too.
\end{itemize}
This proves the claim; afterwards one may integrate over the values of $s$.

Let $\mathsf V=\spn\mathsf S$. For $\rho\in\mathcal I$ the expansion \eqref{eq:moments} to second order gives
$\int uu\T d\rho\preceq\int uu\T d\nu$ as matrices, and $K\mathcal I\subset\mathcal I$, so $\mathsf V=\spn\supp\nu$. Call two
coordinates equivalent if they agree on all vectors in $\supp y\cup\supp M(\nu)$. Products of these vectors
span the algebra of all functions constant on classes, and the compensator in \eqref{eq:root} is such a
function, so
\[
  \mathsf V=\im\J,\qquad \J e_A=p(\,\cdot\mid A),\quad \Pj u=\Big(\sum_{a\in A}u_a\Big)_A,\quad \Pj\J=I,
\]
where $A$ runs through the classes. By multilinearity $A\J=\Pj\T\bar A$ for every $A\in\mathsf A$, with
$\bar A=\J\T A\J$, and $D_w\Pj\T=\J D_{\Pj w}$ for $w\in\mathsf V$. So $M\J=\Pj\T\bar M$, where $\bar M$ is the
product of the projected letters. Choose an interior point $e_*\in\mathsf S$ and $v_0,v_1,\dots\in\mathsf S$
such that the $\Pj v_j$, $j\ge1$, form a basis. With $d(x,x')=x\log(x/x')-x+x'$ put
\[
  \mathsf G(M)=\sum_{j\ge1}\Big[\sum_ie_{*,i}\,d\big((Mv_j)_i,(Mv_0)_i\big)
     -d\big(e_*\T Mv_j,e_*\T Mv_0\big)\Big].
\]
Since $d(x,x')=\Lambda(x)-\Lambda(x')-(x-x')\log x'$, the expectation of $\mathsf G(M)$ is a combination
of the quantities \eqref{eq:replace} and does not change under the replacement. Each bracket is
$e_*\T Mv_j$ times the relative entropy between the normalised vectors $D_{e_*}Mv_j$ and $D_{e_*}Mv_0$.
Exactly as for \eqref{eq:XiT}, and by cross multiplication for the upper bound,
\begin{equation}\label{eq:Ibounds}
  c\,\omega(\bar M)\le\mathsf G(M)\le C\,\omega(M).
\end{equation}
Therefore $\int\omega(\bar M)\,d\Gamma^{\otimes m}\le C\int\omega(M)\,d\Gamma_\zeta^{\otimes m}$, which grows
at rate at most one.

\step{Step 5: conclusion.} The measure $\bar\eta=\Pj_\#\eta$ on the simplex of classes satisfies both
identities in \eqref{eq:palin} with the projected letters, because $D_wA\J=\J D_{\Pj w}\bar A$, and
\eqref{eq:growth} was just shown. Lemma~\ref{lem:palin} gives $\bar\eta=0$. As $u=\J\Pj u$ on the supports of
$\mu$ and $\nu$, $\eta=\J_\#\bar\eta=0$.
\end{proof}

For the symmetric block model there is another approach, due to Q.~Gu \cite{Gu27}. In that model the support of
a fixed point consists of all posterior vectors that are constant on certain groups of labels
\cite[Lemma~2.2]{Gu27}. So the identities $g(Av)=0$, $v\in\mathsf S$, from Step~2 already determine all moments of
$\eta$, and palindromes are not needed. Moreover, any two different maximisers $\mu$ and $\nu$ satisfy
$H(\mu-\nu)>0$, where $H$ is regarded as a quadratic form, without an inequality between their probes
\cite[Proposition~2.3]{Gu27}. The proof compares the network with one that consists of two populations. For a general
table the support of a fixed point can be small, for instance discrete, and for relations among more than two
vertices $H$ is not a quadratic form.

\subsection{Approximate fixed points}

\begin{lemma}\label{lem:near}
Let $(t_n,y_n)\to(t,y)$, and let $\mu_n,\nu_n\in\Pp$ converge weakly to the same law $\xi$, which is a fixed
point at $(t,y)$. If $t>0$ assume that $\Gamma_\xi$ is second-order stable. Let $\eps_n\downarrow0$ and, with
residuals computed at $(t_n,y_n)$,
\begin{equation}\label{eq:nearhyp}
  r(\mu_n)+r(\nu_n)=O(\eps_n),\quad
  \Lambda_h(\nu_n-\mu_n)\ge-O(\eps_n^2)\ (h\in\Bx),\quad
  H(\nu_n)-H(\mu_n)\le O(\eps_n^2).
\end{equation}
Then $\norm{\nu_n-\mu_n}=O(\eps_n)$.
\end{lemma}

\begin{proof}
If $t=0$ the operators $K_{t_n,y_n}$ have Lipschitz constants $Ct_n\to0$ and the claim is immediate. Let
$t>0$ and suppose that $a_n=\norm{\nu_n-\mu_n}$ satisfies $\eps_n=o(a_n)$ along a subsequence. Since
$a_n\to0$ we may assume that $\eta_n=(\nu_n-\mu_n)/a_n$ converges, as a functional on $C^k$, to a
distribution $\eta$ that vanishes on affine functions. By \eqref{eq:compress} below, whose proof does not use
this section, finitely many probes control the norm up to residuals, so $\eta\ne0$. Passing to the limit in
\eqref{eq:Kdiff} we get $\eta=\mathcal S_{\Gamma_\xi}^*\eta$: for fixed smooth $g$ the functions $T_{D_wA}g$ form
a compact set in $C^k$.

It remains to prove the second identity in \eqref{eq:palin} with letters from $\supp\xi$ and from matrices
with side slots in $\supp\xi$. Put $g_n(h)=\Lambda_h(\nu_n-\mu_n)$. For a type $b$ and a slot $i$ consider
\[
  \varphi_n(v_{-i})=g_n\big((W_b(e_a\text{ in slot }i,v_{-i}))_a\big)+C\eps_n^2\ \ge0
\]
as a function of the other slots. Write $H_b(\nu_n)-H_b(\mu_n)$ as a telescoping sum in which slot $i$ is
replaced first, or last. All terms are at least $-C\eps_n^2$ and their sum over $b$ and the slots is at most
$C\eps_n^2$, so $\int\varphi_n=O(\eps_n^2)$ both when all other slots have law $\mu_n$ and when all have law
$\nu_n$. The mixed derivatives of $\varphi_n$ of any fixed order are $O(a_n)$.

Choose one other slot and replace its law by the output of $m$ iterations of $K_{t_n,y_n}$ started from
$\mu_n$, respectively $\nu_n$. This changes the integrals by $O_m(a_n\eps_n)=o(a_n^2)$. Expand the iterates
as a sum over the shapes of a tree of depth $m$, that is, over the numbers of messages and marks at each
node, with the unnormalised weights \eqref{eq:root}. Each shape contributes a non-negative amount, so for
each fixed shape
\[
  \int\tilde\varphi_n\prod_{\text{leaves}}d\mu_n=o(a_n^2),\qquad\int\tilde\varphi_n\prod_{\text{leaves}}d\nu_n=o(a_n^2),
\]
with a function $\tilde\varphi_n\ge0$ of the leaves whose mixed derivatives are $O_m(a_n)$. Expand the second integral with
$\nu_n=\mu_n+(\nu_n-\mu_n)$ at every leaf. Terms with two or more differences are $O_m(a_n^3)$. A term with
one difference is at least $-o(a_n^2)$, because replacing the law of a single leaf in the first integral
keeps it non-negative. Since the sum is $o(a_n^2)$, every such term is $o(a_n^2)$. For a distinguished leaf
at depth $m$ we moreover have
\[
  \int\Big|\int\tilde\varphi_n\,d(\nu_n-\mu_n)(\text{leaf})\Big|\prod_{\text{other leaves}}d\mu_n
  \le\int\tilde\varphi_n\,d\nu_n(\text{leaf})\prod d\mu_n+\int\tilde\varphi_n\prod d\mu_n=o(a_n^2).
\]
Divide by $a_n^2$ and let $n\to\infty$. Slot $i$, through $g_n$, and the distinguished leaf each contribute a
factor $\eta$; the other leaves and the marks converge weakly. Along the path from slot $i$ to the leaf, the
side slots give matrices $A_0,\dots,A_m$ and the other observations at the nodes give vectors
$w_1,\dots,w_m$. The normalising factors on the path are removed by
$|Cv|\,\Lambda(u\T ACv/|Cv|)=\Lambda(u\T ACv)+(\text{affine in }u)$, and the remaining weights are positive.
We obtain the second identity in \eqref{eq:palin} for almost all letters. Since all finite tree shapes are
covered and $K\xi=\xi$, the $w_i$ and the side slots range over sets that are dense in $\supp\xi$; by
continuity the identity holds on the supports. By \eqref{eq:stable} and the remark following it,
\eqref{eq:growth} holds for $\Gamma_\xi$. Lemma~\ref{lem:palin} gives $\eta=0$, a contradiction.
\end{proof}

\section{Visible partitions at a given density}\label{sec:partitions}

Proposition~\ref{prop:canonical} defines the laws $\xi_{t-}$ and $\xi_t$ through limits. In this section we
characterise them inside the set $\Mx_{t,y}$ at the given density and deduce Theorem~\ref{thm:partition}.

\subsection{The smallest maximiser}

\begin{theorem}\label{thm:least}
Let $t>0$ and let $y$ be a field. Then $\xi_-(t,y)\pe\alpha$ for every $\alpha\in\Mx_{t,y}$. On $\Mx_{t,y}$
the energy $H$ has a unique minimiser, $\xi_-(t,y)$, and a unique maximiser, $\xi(t,y)$.
\end{theorem}

In particular $F(\cdot,y)$ is differentiable at $t>0$ if and only if $\Mx_{t,y}$ has one element.

\begin{proof}[Proof of uniqueness of the maximiser]
Let $\mu\in\Mx_{t,y}$ with $H(\mu)=H(\xi)$, $\xi=\xi(t,y)$. Then $\mu\lep\xi$ by
Proposition~\ref{prop:canonical}, both are fixed points with the same potential, and $\Gamma_\xi$ is
second-order stable by Lemma~\ref{lem:stable}. Hence $\mu=\xi$ by Proposition~\ref{prop:equal}.
\end{proof}

The statement about the minimiser requires a construction in which a given maximiser $\alpha$ is used as a
boundary condition on a half-line. This is a form of spatial coupling.

\step{The half-line profile.} For an integer $w\ge1$ let $J(j)=w^{-1}\one_{\{0\le j<w\}}$. For message laws
$(m_z)_{z\in\Z}$ put
\begin{equation}\label{eq:layered}
  m[x]=\sum_jJ(j)\,m_{x+j},\qquad M_z[m]=\sum_{x\in\Z}J(z-x)\,M(m[x]).
\end{equation}
Here a relation has a \emph{centre} $x$ and each of its slots lies independently in one of the layers
$x,\dots,x+w-1$; $M_z[m]$ is the message intensity at layer $z$. Fix $\alpha\in\Mx_{t,y}$. Keep
$m_z=\alpha$ for $z\le0$; for $z\ge1$ start from $m_z^{(0)}=\delta_p$ and iterate
$m_z^{(j+1)}=\Rt(y+tM_z[m^{(j)}])$. By induction $m_z^{(j)}$ is non-decreasing in $j$, non-increasing in $z$,
and at most $\alpha$. Let $m_z$ be the limit as $j\to\infty$ and $\mu_w=\lim_{z\to\infty}m_z$, which is a fixed
point at $(t,y)$.

\begin{lemma}\label{lem:halfline}
\begin{equation}\label{eq:halfline}
  0\le\Phi_{t,y}(\alpha)-\Phi_{t,y}(\mu_w)\le\frac{t}{2w}\sum_bc_bk_b(k_b-1)H_b(\pi).
\end{equation}
\end{lemma}

\begin{proof}
The lower bound holds because $\alpha$ is a maximiser. Let $\beta_z=m_{z-1}-m_z$, an ordered difference that
vanishes for $z\le0$, and $m^s=m+s\beta$, so that $m^1_z=m_{z-1}$. Put
$\varphi_z(s)=\psi(y+tM_z[m^s])$ and $\chi_x(s)=tH^*(m^s[x])$. Since $\varphi_z(1)=\varphi_{z-1}(0)$ and
$\chi_x(1)=\chi_{x-1}(0)$,
\[
  \sum_z\big[\varphi_z(1)-\varphi_z(0)\big]-\sum_x\big[\chi_x(1)-\chi_x(0)\big]
   =\Phi_{t,y}(\alpha)-\Phi_{t,y}(\mu_w).
\]
Let $B_z=\Rt(y+tM_z[m^s])$ for all $z\in\Z$, $B[x]=\sum_jJ(j)B_{x+j}$ and $\beta[x]=\sum_jJ(j)\beta_{x+j}$. Replace the argument
$1$ on the left side by $s$. As in \eqref{eq:dPhi}, the derivative in $s$ is
\[
  t\sum_xH''(m^s[x])\big[\beta[x],\,(B-m^s)[x]\big].
\]
By monotonicity $B_z\pe m_{z-1}$ for all $z$: for $z\le0$ because $B_z\pe\alpha=m_{z-1}$, and for $z\ge1$
$B_z\pe\Rt(y+tM_{z-1}[m])\pe m_{z-1}$. Since $m_{z-1}-m^s_z=(1-s)\beta_z$, Lemma~\ref{lem:mixed} bounds the
derivative by $t(1-s)\sum_xH''(m^s[x])[\beta[x],\beta[x]]$. Now $\beta[x]=w^{-1}(m_{x-1}-m_{x+w-1})$. Use this
formula for one of the two arguments, drop the negative part, and enlarge $m_{x-1}$ and the laws in the
remaining slots to $\pi$. The negative part can be dropped because $\int\Lambda(W_b)$ is convex in the slot that carries the other
argument $\beta[x]$, an ordered difference; the other steps are allowed by Lemma~\ref{lem:mixed}. Since $\sum_x\beta[x]=\alpha-\mu_w$,
the sum over $x$ is at most $w^{-1}\sum_bc_bk_b(k_b-1)H_b(\pi)$. Integrate $1-s$ over $[0,1]$. The same
estimate with absolute values shows that all series converge absolutely and uniformly in $s$.
\end{proof}

\begin{lemma}\label{lem:trade}
For $0\le a\le t$,
\begin{equation}\label{eq:trade}
  \xi\big(a,\,y+(t-a)M(\mu_w)\big)\ \succeq\ \mu_w .
\end{equation}
\end{lemma}

The left side is the canonical law of a network in which relations of total density $t-a$ have been replaced
by marks that carry messages of law $\mu_w$. The proof compares a network on many layers, where such
replacements are made, with independent copies of one layer. It uses the decoupling estimates for layered networks
and is given in Appendix~\ref{subsec:trade}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:least}]
By Lemma~\ref{lem:halfline} and compactness there is a sequence $w\to\infty$ with $\mu_w\to\mu$,
$\mu\in\Mx_{t,y}$ and $\mu\pe\alpha$. For $a<t$ take a further subsequence along which the left side of
\eqref{eq:trade} converges to some $\beta_a$. Then $\beta_a$ is a maximiser at $(a,y+(t-a)M(\mu))$, and
\[
  \beta_a\succeq\mu,\qquad\beta_a\succeq\xi(a,y),
\]
the second relation because adding marks increases the canonical law. Consider
\[
  G(a)=F\big(a,y+(t-a)M(\mu)\big)-\psi\big(y+tM(\mu)\big)+a\,H^*(\mu),\qquad0\le a\le t .
\]
At $a=0$ there are no relations and $F(0,\cdot)=\psi$; at $a=t$ we use that $\mu$ is a maximiser at $(t,y)$.
So $G(0)=G(t)=0$. The function $G$ is Lipschitz. When $a$ increases by $s$, messages with law $M(\mu)$ are
exchanged for messages with law $M(\beta_a)$, which can be degraded to them, so $\beta_a$ becomes a
subsolution. By Lemma~\ref{lem:ascent}, \eqref{eq:d1} and \eqref{eq:euler},
\begin{equation}\label{eq:Gslope}
\begin{split}
  \liminf_{s\downarrow0}\frac{G(a+s)-G(a)}s
  &\ge\Lambda_{M(\beta_a)}(\beta_a)-\Lambda_{M(\mu)}(\beta_a)-H^*(\beta_a)+H^*(\mu)\\
  &=H(\beta_a)-H(\mu)-\Lambda_{M(\mu)}(\beta_a-\mu)\ \ge0 ,
\end{split}
\end{equation}
by convexity of $H$ along ordered segments. So $G$ is non-decreasing, hence identically zero, and the last
expression vanishes for every $a<t$. Now $\mu$ is a fixed point at $(a,y+(t-a)M(\mu))$ for every $a$, and so is
$\beta_a$. For $a>0$ the strict inequality in Lemma~\ref{lem:gap} gives $\beta_a=\mu$. Therefore
$\xi(a,y)\pe\mu\pe\alpha$ for all $a<t$, and $\xi_-(t,y)\pe\alpha$. If $\alpha\ne\xi_-(t,y)$, then
$H(\xi_-(t,y))<H(\alpha)$ by Lemma~\ref{lem:gap}.
\end{proof}

\subsection{Supports and classes}

From now on $y=0$. For a partition $\mathcal P$ of $[q]$ let $\Pj=\Pj_{\mathcal P}$ and $\J=\J_{\mathcal P}$
be the projection to classes and the lift with the proportions of $p$:
\[
  (\Pj u)_A=\sum_{a\in A}u_a,\qquad \J e_A=\sum_{a\in A}\frac{p_a}{\bar p_A}e_a,\qquad \bar p=\Pj p,\qquad \Pj\J=I .
\]
In terms of tables with roles, $\mathcal P$ is equitable if, for every $b$, every slot $j$ and every choice of
classes in the other slots, the number
$W_b(\J e_{A_1},\dots,e_a\text{ in slot }j,\dots,\J e_{A_k})$ depends on $a$ only through its class. The
quotient $\theta/\mathcal P$ has label law $\bar p$, the same coefficients, and tables
$\bar W_b(A_1,\dots,A_k)=W_b(\J e_{A_1},\dots,\J e_{A_k})$. Labels $a,a'$ are twins if, for every $b$ and every slot $j$, the table
$W_b$ does not change when $a$ is replaced by $a'$ in slot $j$.

For a fixed point $\lambda$ at density $t$ let $\V(\lambda)$ be the partition of $[q]$ in which $a$ and $a'$
are in the same class if and only if $w_a=w_{a'}$ for all $w\in\supp M(\lambda)$.

\begin{lemma}\label{lem:support}
Let $\lambda$ be a fixed point at $(t,0)$, $t>0$, and $\mathcal P=\V(\lambda)$.
\begin{enumerate}
\item $\spn\supp\lambda=\im\J_{\mathcal P}$. So $u=\J\Pj u$ for $\lambda$-almost all $u$, and
  $\int(\Pj u)(\Pj u)\T\lambda(du)$ is positive definite.
\item $\mathcal P$ is equitable. An equitable partition $\mathcal Q$ is finer than or equal to $\mathcal P$ if
  and only if $\supp\lambda\subset\im\J_{\mathcal Q}$.
\item For equitable $\mathcal Q$ the map $\J_\#$ is a bijection from the fixed points of $\theta/\mathcal Q$
  onto the fixed points of $\theta$ supported in $\im\J_{\mathcal Q}$, with inverse $\Pj_\#$. It preserves
  $\Phi$, $H$ and the order. The same is true in the presence of a field on vectors that are constant on the classes of $\mathcal Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The support of $\lambda$ is the closure of all normalised products of the posterior without observations,
$r_a\propto p_a\exp\{-t\int(w_a-1)M(\lambda)(dw)\}$, with finitely many vectors from $\supp M(\lambda)$. These
vectors are constant on the classes of $\mathcal P$ and separate them, so their products span the algebra of
all functions that are constant on classes. The exponent is such a function. Hence $\spn\supp\lambda$
consists of all $p\had\phi$ with $\phi$ constant on classes, which is $\im\J$.

(ii) The vectors $\big(W_b(v_1,\dots,e_a,\dots,v_k)\big)_a$ with $v_i\in\supp\lambda$ are constant on classes.
By multilinearity this extends to $v_i\in\im\J$, which is the definition of an equitable partition. If
$\supp\lambda\subset\im\J_{\mathcal Q}$ and $\mathcal Q$ is equitable, all vectors in $\supp M(\lambda)$ are
constant on the classes of $\mathcal Q$, so $\mathcal Q$ is finer than or equal to $\mathcal P$. The converse
follows from $\im\J_{\mathcal P}\subset\im\J_{\mathcal Q}$.

(iii) If the reports are in $\im\J_{\mathcal Q}$, then all likelihood vectors are constant on classes, and the
root experiment for $\theta$ is the root experiment for $\theta/\mathcal Q$ followed by a choice of the label
inside the class with probabilities $p_a/\bar p_A$, independent of the observations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:partition}]
Put $\V_{t-}=\V(\xi_{t-})$ and $\V_t=\V(\xi_t)$.

\step{(i)} By Lemma~\ref{lem:support}(iii) and \eqref{eq:F}, $F_{\theta/\mathcal Q}\le F_\theta$ for every equitable
$\mathcal Q$. Applied to $\xi_{t-}$ it also gives $F_{\theta/\V_{t-}}(t)=F_\theta(t)$. Let $\mathcal Q$ be
equitable with $F_{\theta/\mathcal Q}(t)=F_\theta(t)$, and lift a maximiser of the quotient to
$\lambda\in\Mx_{t,0}$. Then $\int|u-\J_{\mathcal Q}\Pj_{\mathcal Q}u|^2\lambda(du)=0$. The integrand is convex and
$\xi_{t-}\pe\lambda$ by Theorem~\ref{thm:least}, so the integral with respect to $\xi_{t-}$ vanishes too, and
$\mathcal Q$ is finer than or equal to $\V_{t-}$ by Lemma~\ref{lem:support}(ii). This proves the first claim.

If in addition the right derivatives agree, lift the canonical law of the quotient. The result
$\lambda\in\Mx_{t,0}$ has energy $H(\lambda)=F'_{\theta/\mathcal Q}(t+)=F'_\theta(t+)=H(\xi_t)$, so
$\lambda=\xi_t$ by Theorem~\ref{thm:least}, and $\mathcal Q$ is finer than or equal to $\V_t$. Conversely,
projecting $\xi_t$ shows that $F_{\theta/\V_t}(t)=F_\theta(t)$ and, by \eqref{eq:slopes},
$F'_{\theta/\V_t}(t+)\ge H(\xi_t)=F'_\theta(t+)$; the reverse inequality follows from
$F_{\theta/\V_t}\le F_\theta$ with equality at $t$.

\step{(ii)} For $s<t$ we have $\xi_s\pe\xi_{t-}\pe\xi_t$. If $\alpha\pe\beta$ then
$\int uu\T d\alpha\preceq\int uu\T d\beta$ as matrices, so $\spn\supp\alpha\subset\spn\supp\beta$, and by
Lemma~\ref{lem:support}(i) $\V(\beta)$ is finer than or equal to $\V(\alpha)$. This is \eqref{eq:chainV}. As
$s\uparrow t$ the partitions $\V_s$ are eventually constant, equal to $\mathcal Q$ say, so the laws $\xi_s$
are supported in $\im\J_{\mathcal Q}$; the same is true for their limit, and $\V_{t-}=\mathcal Q$.

An equitable partition is finer than or equal to each partition that occurs when the one-class partition is
successively refined by the class averages, since averages over coarse classes are mixtures of averages over
finer ones. The refinement stops at the coarsest equitable partition $\mathcal P_0$. For small $t$ the map
$K_{t,0}$ is a contraction in the norm \eqref{eq:norm} by Lemma~\ref{lem:linear}, so its fixed point is unique
and is the lift of the one for $\theta/\mathcal P_0$; thus $\V_{t-}=\V_t=\mathcal P_0$. Twins always satisfy
$w_a=w_{a'}$, so $\Tw$ is finer than or equal to $\V(\lambda)$ for every fixed point $\lambda$. Let $\mathcal Q$ be equitable and not finer than or
equal to $\Tw$. By strict convexity of $\Lambda$,
\[
  \gamma_{\mathcal Q}=H(\pi)-H_{\theta/\mathcal Q}(\bar\pi)>0,\qquad\bar\pi=\sum_A\bar p_A\delta_{e_A},
\]
because some table is not constant on products of classes. By \eqref{eq:mutual}, $F_\theta(t)$ differs from
$tH(\pi)$ by a mutual information per vertex, which lies in $[0,\Ent(p)]$ with $\Ent(p)=-\sum_ap_a\log p_a$, and
$F_{\theta/\mathcal Q}(t)\le tH_{\theta/\mathcal Q}(\bar\pi)$. Hence
$F_\theta(t)>F_{\theta/\mathcal Q}(t)$ when $t\gamma_{\mathcal Q}>\Ent(p)$. For large $t$ only partitions finer
than or equal to $\Tw$ preserve $F$, and $\V_{t-}=\V_t=\Tw$. Along the chain from $\mathcal P_0$ to $\Tw$ the
number of classes can increase at most $|\Tw|-|\mathcal P_0|$ times.
\end{proof}

The proof gives a little more. For equitable $\mathcal Q$ the set of $t>0$ with
$F_{\theta/\mathcal Q}(t)=F_\theta(t)$ is an interval $(0,T_{\mathcal Q}]$ with $0<T_{\mathcal Q}\le\infty$ (that is, $(0,\infty)$ if
$T_{\mathcal Q}=\infty$). For
two labels $a\ne a'$ let
\begin{equation}\label{eq:Tpair}
  T_{aa'}=\max\{T_{\mathcal Q}:\ \mathcal Q\text{ equitable},\ a,a'\text{ in the same class of }\mathcal Q\},
\end{equation}
with $\max\emptyset=0$. Then $a$ and $a'$ are in different classes of $\V_{t-}$ if and only if $t>T_{aa'}$: every
pair of labels has its own threshold, and each is determined by finitely many scalar equations.

\section{Finite networks: an error of order \texorpdfstring{$n^{-1/2}$}{n to the -1/2}}
\label{sec:finite}

\begin{theorem}\label{thm:rate}
For all $T,Y<\infty$ there is a constant $C$, depending only on the model, $T$ and $Y$, such that
\[
  \sup_{0\le t\le T,\ |y|\le Y}|f_n(t,y)-F(t,y)|\le C\,n^{-1/2}
\]
for all $n$ exceeding the largest arity.
\end{theorem}

For the symmetric block model this estimate was found independently in \cite[Proposition~6.1]{Gu27}, with the lower
bound $f_n\ge F-o(n^{-1/2})$.

Both functions are bounded on the given set, so finitely many values of $n$ can be absorbed in $C$ and only
large $n$ matter. The order $n^{-1/2}$ is what makes critical densities accessible. If the derivative of $F$
jumps at $t$, the two sides of the jump are seen at distance $n^{-1/2}$ from $t$ provided the error in $f_n$ is
of the same order, and by a second moment computation this is also the distance within which events of positive
probability can be transferred from one density to another (Section~\ref{sec:critical}).

The proof has two parts. In \S\ref{subsec:delete}--\ref{subsec:fluct} we show that the mean message law
$\mub_n$ of a finite network is an approximate fixed point, up to an error $X_n$ that involves the fluctuations
of finitely many probes and one second derivative of $f_n$. In \S\ref{subsec:contact}--\ref{subsec:close} we
compare $f_n$ and $F$ at a point where their difference, suitably penalised, is maximal. The maximality bounds
the second derivative and the fluctuations, and Section~\ref{sec:paths} converts first-order conditions into
closeness of the two message laws.

\subsection{Deleting a vertex}\label{subsec:delete}

Let $\eps_n=n^{-1/2}$. Until \S\ref{subsec:contact}, $t$ and $|y|$ are bounded and constants depend only on
the bounds and on the model. Let $\nse$ be the noise measure \eqref{eq:noise}; we enlarge $\Bx$ so that its
atoms are interior points. For a probability law $\varrho$ on the labels of $N$ vertices put
$u_i=\varrho(e_{\sigma_i})$, $X_i=e_{\sigma_i}-u_i$ and
\begin{equation}\label{eq:Edef}
  \Er(\varrho)=N^{-2}\sum_{i,j}\norm{\varrho(X_i\otimes X_j)}_F^2 .
\end{equation}

\begin{lemma}\label{lem:second}
For probability measures $\zeta,\zeta'$ on $\Bx$,
\begin{equation}\label{eq:second}
  \partial_\zeta\partial_{\zeta'}f_n
   =\frac1n\sum_{i,j}\E\iint ab\,\Lambda\Big(\frac{\bra{w_{\sigma_i}w'_{\sigma_j}}}{ab}\Big)
     \zeta(dw)\,\zeta'(dw'),\qquad a=U_i\cdot w,\quad b=U_j\cdot w'.
\end{equation}
If $\zeta_0\ge\frac12\nse$ is a probability measure, then
$0\le\partial_\zeta\partial_{\zeta'}f_n\le Cn\,\E\Er(\bra\cdot)\le C'\,\partial_{\zeta_0}^2f_n\le C''n$.
\end{lemma}

\begin{proof}
By \eqref{eq:d2}, $\partial_\zeta f_n=\frac1n\sum_i\E\int\Lambda(U_i\cdot w)\,\zeta(dw)$. Add marks with field
$s\zeta'$. At an occurrence of the mark $w'$ at vertex $j$, whose predicted rate is $b\,\zeta'(dw')ds$, the
number $a$ jumps to $x/b$ with $x=\bra{w_{\sigma_i}w'_{\sigma_j}}$; between occurrences it drifts with velocity
$-\sum_j\int(x-ab)\,\zeta'(dw')$. This changes $\E\Lambda(a)$ at the rate
$b\,[\Lambda(x/b)-\Lambda(a)-\log a\,(x/b-a)]=ab\,\Lambda(x/(ab))$, summed over $j$ and integrated. For $i=j$ the
two marks are independent given the label. Next, $x-ab=w\T\bra{X_i\otimes X_j}w'$, and
$\Lambda(1+s)$ is comparable to $s^2$ for $1+s$ in a compact subset of $(0,\infty)$; this gives the upper bound by
$\E\Er$. For $\zeta=\zeta'=\nse$ we have
$(w^{(r)})\T\bra{X_i\otimes X_j}w^{(s)}=\varsigma^2q^2\bra{X_i\otimes X_j}_{rs}$, since rows and columns of
$\bra{X_i\otimes X_j}$ sum to zero, and we get a matching lower bound. Finally $\Er$ is bounded.
\end{proof}

\begin{lemma}\label{lem:slots}
Let $i_1,\dots,i_k,j$ be independent and uniform in $\{1,\dots,N\}$, and let $G:[q]^k\to\R$, $|G|\le1$, be
extended multilinearly. Then
\[
  \E_{\bm i}\big|\varrho(G(\sigma_{i_1},\dots,\sigma_{i_k}))-G(u_{i_1},\dots,u_{i_k})\big|^2
  +\E_{\bm i,j}\big|\varrho(X_j\,G(\sigma_{i_1},\dots,\sigma_{i_k}))\big|^2\le C^k\,\Er(\varrho).
\]
\end{lemma}

\begin{proof}
Let $\sigma,\tau$ be independent with law $\varrho$. For $m\ge2$ distinct slots,
\[
  \E_{\bm i}\norm{\varrho(X_{i_1}\otimes\cdots\otimes X_{i_m})}^2
  =\varrho^{\otimes2}\Big[\Big(\frac1N\sum_iX_i(\sigma)\cdot X_i(\tau)\Big)^m\Big]\le2^{m-2}\,\Er(\varrho),
\]
because the average is at most $2$ in absolute value and its second moment is $\Er(\varrho)$. Write each
$e_{\sigma_{i_r}}$ as $u_{i_r}+X_{i_r}$ and expand. Terms with exactly one centred factor vanish.
\end{proof}

Let $\mathcal Y$ denote all data and $\mathcal Y^{-i}$ the data that remain when vertex $i$ is deleted together
with all its relations and marks; the rates of the remaining relations are not changed. Let
$\bra\cdot^{-i}$ be the corresponding posterior law of the other labels, $U_j^{-i}$ its one-vertex marginals and
$m_i=(n-1)^{-1}\sum_{j\ne i}\delta_{U_j^{-i}}$. The deleted data form the \emph{star} of $i$. Under the null model
the star contains, for every type $b$ and slot $j$, a number $\Pois(tc_b)$ of relations in which $i$ fills slot $j$
and the other slots are filled by a uniformly random tuple of distinct vertices, and marks with intensity $y$.
Let $k$ denote the number of relations and marks in the star. Given the labels $\sigma$ of the other vertices and
label $a$ at $i$, the likelihood ratio of the star is
\begin{equation}\label{eq:star}
  \exp\Big\{-t\sum_{b,j}c_b\big(\avg_IW_b(\sigma_I;a,j)-1\big)-\int(w_a-1)\,dy\Big\}
  \prod_{\text{relations}}W_b(\sigma_I;a,j)\prod_{\text{marks}}w_a ,
\end{equation}
where $\avg_I$ is the average over all tuples $I$ of distinct vertices other than $i$ for the remaining slots, and
$(\sigma_I;a,j)$ means that $e_a$ is put in slot $j$. Let $D_i$ be the $\ell^1$ distance between $p$ and the
label frequencies of the other vertices. Since a posterior sample has the prior as its marginal law,
$\E\bra{D_i^2}^{-i}\le C/n$. The average in the exponent differs from its value
$W_b(p,\dots,e_a,\dots,p)$ by at most $C(D_i+1/n)$.

We extend $K=K_{t,y}$ to probability laws on $\Delta$ with arbitrary mean by keeping in \eqref{eq:root} the
exponent computed with mean $p$; the result is a finite positive measure. Let $W_1$ be the Wasserstein distance and
$\norm g_{\rm Lip}=\sup|g|+\operatorname{Lip}(g)$.

\begin{lemma}\label{lem:delete}
Let $\zeta_0\ge\frac12\nse$ be a probability measure on $\Bx$ and
$\beta_n=\eps_n\sqrt{1+\partial_{\zeta_0}^2f_n}$. For every vertex $i$ and every Lipschitz $g$ on $\Delta$,
\begin{enumerate}
\item $\E\Er(\bra\cdot^{-i})\le C\beta_n^2$ and $\E W_1(\muh_n,m_i)^2\le C\beta_n^2$;
\item $\E\big|\E[g(U_i)\mid\mathcal Y^{-i}]-\int g\,dKm_i\big|^2\le C\beta_n^2\norm g_{\rm Lip}^2$;
\item $\E\big|\int g\,d(\muh_n-K\muh_n)\big|^2\le C\beta_n\norm g_{\rm Lip}^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Consider the event that the star of $i$ is empty. Given any labels, its probability is bounded below. Given
$\mathcal Y^{-i}$ and this event, the other labels have the law $\bra\cdot^{-i}$ tilted by the average over $a$, with
weights $p_a$, of \eqref{eq:star} without products. This weight is a positive constant up to an error
$C(D_i+1/n)$. So on this event one- and two-point marginals of $\bra\cdot$ and $\bra\cdot^{-i}$ differ by at
most $C(\bra{D_i}^{-i}+1/n)$. Comparing squares of covariances and using that the event has conditional probability
at least $c$ given $\mathcal Y^{-i}$, we get $\E\Er(\bra\cdot^{-i})\le C(\E\Er(\bra\cdot)+1/n)$. Now use
Lemma~\ref{lem:second}.

Let $G_0$ be the density of the star given $\mathcal Y^{-i}$ relative to the null star, that is, the average of
\eqref{eq:star} over $a$ and $\bra\cdot^{-i}$, and let $\tilde G_0$ be obtained by replacing the exponent by
its value for mean $p$ and every $e_{\sigma_j}$ in the product by $U_j^{-i}$. Given $k$, the relations contain
at most $Ck$ other vertices, which are distinct within each relation; a uniform tuple is distinct with probability
bounded below, so Lemma~\ref{lem:slots} applies at the cost of a factor $C^k$. With $\E_0$ the average
over the null star given $k$,
\begin{equation}\label{eq:stardens}
  \E_0|G_0-\tilde G_0|^2+\E_0\frac1n\sum_{j\ne i}\big|U_j-U_j^{-i}\big|^2
  \le C^{1+k}\Big(\Er(\bra\cdot^{-i})+\bra{D_i^2}^{-i}+n^{-2}\Big),
\end{equation}
because $U_j-U_j^{-i}$ is the covariance under $\bra\cdot^{-i}$ of $e_{\sigma_j}$ and the star density, divided by
$G_0$, and all densities and their reciprocals are at most $C^{1+k}$. The true star has density $G_0\le C^{1+k}$,
and $k$ has exponential moments, so the bound holds under the true law with the right side replaced by
$C\beta_n^2$ after taking expectations. The natural coupling of $\muh_n$ and $m_i$ gives the second
claim in (i).

(ii) The posterior $U_i$ is a smooth function of the star with derivatives at most $C^{1+k}$, and the same
computation allows us to replace it by the posterior in which each vertex $j$ reports $U_j^{-i}$. Sampling the
members of a relation with replacement changes the expectation by $O(C^{1+k}/n)$. What we obtain is
$\int g\,dKm_i$.

(iii) Put $A_i=g(U_i)-\E[g(U_i)\mid\mathcal Y^{-i}]$ and $\mathcal R=\int g\,d(\muh_n-K\muh_n)$. For fixed numbers of
points the map $m\mapsto\int g\,dKm$ is Lipschitz in each report, so
$|\int g\,d(Km-Km')|\le C\norm g_{\rm Lip}W_1(m,m')$. By (i) and (ii) the distance in $L^2$ between $\mathcal R$ and
$n^{-1}\sum_iA_i$ is at most $C\beta_n\norm g_{\rm Lip}$. Let $\mathcal R_i=\int g\,d(m_i-Km_i)$, which is a function
of $\mathcal Y^{-i}$. Then $\E[A_i\mathcal R]=\E[A_i(\mathcal R-\mathcal R_i)]\le C\beta_n\norm g_{\rm Lip}^2$.
Since $|\mathcal R|\le C\norm g_{\rm Lip}$,
\[
  \E\mathcal R^2\le\frac1n\sum_i\E[A_i\mathcal R]+C\beta_n\norm g_{\rm Lip}^2\le C'\beta_n\norm g_{\rm Lip}^2.\qedhere
\]
\end{proof}

\subsection{Finitely many probes suffice}\label{subsec:compress}

We now fix the norm. Let $\mathbb T^q$ be a torus containing a neighbourhood of $\Delta$, let
$\mathsf E=\R^q/\R\one$ with the oscillation norm $\max_ax_a-\min_ax_a$, and let
$\mathsf s:\mathsf E\to\Delta$, $\mathsf s(x)_a=e^{x_a}/\sum_be^{x_b}$. For $k>q+2$ and $b_0>0$ put
\begin{equation}\label{eq:starnorm}
  \norm g_*=\max\big\{\norm{g\circ\mathsf s}_{C_b^k(\mathsf E)},\ b_0\norm g_{C^k(\mathbb T^q)}\big\}
\end{equation}
and let $\norm\cdot$ from now on be the dual norm on signed measures on $\Delta$. It is equivalent to
\eqref{eq:norm}.

\begin{lemma}\label{lem:compress}
One can choose $k$ and $b_0$, and then finitely many probability measures $\zeta_1,\dots,\zeta_J$ on $\Bx$ with
$\zeta_j\ge\frac12\nse$, such that for all $t,|y|$ in the given range and all probability laws $\alpha,\beta$ on
$\Delta$
\begin{equation}\label{eq:compress0}
  \norm{K\beta-K\alpha}\le\tfrac34\norm{\beta-\alpha}
   +C\Big(\Big|\int u\,d(\beta-\alpha)\Big|+\sum_{j=1}^J|\Lambda_{\zeta_j}(\beta-\alpha)|\Big).
\end{equation}
In particular, for $\alpha,\beta\in\Pp$,
\begin{equation}\label{eq:compress}
  \norm{\beta-\alpha}\le C\Big(r(\alpha)+r(\beta)+\sum_{j=1}^J|\Lambda_{\zeta_j}(\beta-\alpha)|\Big).
\end{equation}
\end{lemma}

\begin{proof}
Put $\eta=\beta-\alpha$. Replacing the reports in the Poisson series for $K\alpha$ one after the other by reports
of law $\beta$, we can write $\int g\,d(K\beta-K\alpha)=\int\mathcal U(g\circ\mathsf s)\,d\eta$, where
$\mathcal UG(u)$ is the sum over the slots of all reports of the expectation of $Z\,G\big([(\log z_a)_a]\big)$ when
this report equals $u$; the other reports have law $\alpha$ or $\beta$. The function is extended to a neighbourhood
of $\Delta$ by a fixed cut-off. We claim that
\begin{equation}\label{eq:Ubounds}
  \begin{split}
  \norm{\mathcal UG}_{C^k(\mathbb T^q)}&\le C_k\norm G_{C_b^k},\\
  \norm{(\mathcal UG)\circ\mathsf s}_{C^k_b}&\le C_0(1-l/L)^k\norm G_{C_b^k}+C_k\norm G_{C_b^{k-1}},
  \end{split}
\end{equation}
with $C_0$ independent of $k$, if the derivatives in the norm of $C_b^k(\mathsf E)$ are measured as multilinear forms with
respect to the oscillation norm. Only the second bound needs an argument. The report $u=\mathsf s(x)$ enters one
likelihood vector $Au$, where $A$ has entries in $[l,L]$. Modulo constant vectors, the derivative of
$x\mapsto\log(A\mathsf s(x))$ has the rows $A_{ab}\mathsf s(x)_b/(A\mathsf s(x))_a$. These are probability
vectors, all of which dominate $(l/L)\,\mathsf s(x)$, so the derivative contracts the oscillation by the factor
$1-l/L$. The only term with $k$ derivatives of $G$ contains $k$ such factors; in front of it stands the expectation
of $Z$ times the number of slots, which does not depend on $k$.

Let $\norm g_*\le1$ and $G=g\circ\mathsf s$, and let $G_\delta$ be the convolution of $G$ with a smooth kernel of
radius $\delta$ on $\mathsf E$. Then $\norm{G-G_\delta}_{C_b^{k-1}}\le C_k\delta$ and
$\norm{G-G_\delta}_{C_b^k}\le2$. Choose first $k$ large, then $b_0$ small, then $\delta$ small; by
\eqref{eq:Ubounds} we reach $\norm{\mathcal U(G-G_\delta)}_*\le\frac14$. The functions $\mathcal UG_\delta$ are
bounded in $C^{k+1}(\mathbb T^q)$, hence form a totally bounded set in $C^k$, uniformly over the parameters and over
$\alpha,\beta$. Take a finite net. On a neighbourhood of $\Delta$ each element of the net is approximated in $C^k$ by a
polynomial, and polynomials on $\Delta$ are combinations of affine functions and powers $(v\cdot u)^j$ with
$j\ge2$. Since
\[
  \partial_s^j\Lambda(1+s\,v\cdot u)\big|_{s=0}=(-1)^j(j-2)!\,(v\cdot u)^j ,
\]
finite differences approximate these powers in $C^k$ by finite combinations of functions $\Lambda(1+s\,v\cdot u)$ with small $s$,
which on $\Delta$ are equal to $\Lambda(h\cdot u)$ with $h=\one+sv$ near $\one$. Altogether $\mathcal UG_\delta$ is a combination of affine functions and finitely many
$\Lambda(h_j\cdot u)$, with bounded coefficients, up to an error of norm at most $\frac12$. The finitely many $h_j$ do
not depend on $g$. Put $\zeta_j=\frac12(\delta_{h_j}+\nse)$ and include $\nse$ itself in the list. This proves
\eqref{eq:compress0}, and \eqref{eq:compress} follows from the triangle inequality.
\end{proof}

Fix these measures and put
\begin{equation}\label{eq:Xdef}
  \zeta=\frac1J\sum_{j=1}^J\zeta_j,\qquad\kappa_n=\partial_\zeta^2f_n,\qquad
  X_n^2=\eps_n\sqrt{1+\kappa_n}+\sum_{j=1}^J\Var\Lambda_{\zeta_j}(\muh_n).
\end{equation}

\begin{lemma}\label{lem:X}
Uniformly for bounded $t$ and $|y|$ we have $X_n\le C$ and
\begin{equation}\label{eq:X}
  \E\norm{\muh_n-\mub_n}^2+r(\mub_n)^2+\big|\partial_tf_n-H(\mub_n)\big|\le C X_n^2 .
\end{equation}
Moreover, let $(t_n,y_n)\to(t,y)$, $X_n(t_n,y_n)\to0$ and $\mub_n(t_n,y_n)\to\mu$. Then
\begin{equation}\label{eq:increment}
  \limsup_n\ n\,(f_n-f_{n-1})(t_n,y_n)\le\Phi_{t,y}(\mu)-F(t,y).
\end{equation}
\end{lemma}

\begin{proof}
Let $\beta_n$ be as in Lemma~\ref{lem:delete} with $\zeta_0=\zeta$. Expand functions with $\norm g_*\le1$ in Fourier
series on $\mathbb T^q$: the coefficient of the mode $\bm j$ is at most $C(1+|\bm j|)^{-k}$ and the Lipschitz norm of
the mode at most $C(1+|\bm j|)$. Since $k>q+2$, Lemma~\ref{lem:delete}(iii) and the triangle inequality in $L^2$ give
$\E\norm{\muh_n-K\muh_n}^2\le C\beta_n$. Apply \eqref{eq:compress0} to $\muh_n$ and an independent copy. The difference
of their means is controlled by $\E|\int u\,d\muh_n-p|^2\le C/n$, since the mean of $\muh_n$ is the conditional
expectation of the label frequencies. So
\[
  \E\norm{\muh_n-\mub_n}^2\le C\Big(\beta_n+\sum_j\Var\Lambda_{\zeta_j}(\muh_n)\Big).
\]
The bound for $r(\mub_n)$ follows by averaging $\muh_n-K\muh_n$ and the Lipschitz property of $K$. By \eqref{eq:d2},
Lemma~\ref{lem:slots} and Lemma~\ref{lem:second}, $\partial_tf_n=\E H(\muh_n)+O(\beta_n)$; expanding the polynomial
$H$ around $\mub_n$, the linear term has mean zero and the others are at most $C\E\norm{\muh_n-\mub_n}^2$. Finally
$\kappa_n\le Cn$ gives $X_n\le C$.

For \eqref{eq:increment} delete one vertex from a network of $n$ vertices. The remaining network has $n-1$ vertices and
densities
\begin{equation}\label{eq:tprime}
  t'_b=t\Big(1-\frac{k_b-1}{n-1}\Big),
\end{equation}
because $\frac{n}{(n)_k}=\frac{n-1}{(n-1)_k}\cdot\frac{n-k}{n-1}$. The chain rule gives
$nf_n(t,y)=(n-1)f_{n-1}(t',y)+\E D_{\rm star}$, where $D_{\rm star}$ is the relative entropy of the star given
$\mathcal Y^{-i}$ with respect to the null star. As the partial derivatives in the densities are non-decreasing,
\[
  (n-1)\big(f_{n-1}(t,y)-f_{n-1}(t',y)\big)\ge t\sum_b(k_b-1)\,\partial_{t_b}f_{n-1}(t',y).
\]
If $X_n\to0$, then $\muh_n$ and $m_i$ converge in probability to $\mu$ and $\E\Er(\bra\cdot^{-i})\to0$. By
\eqref{eq:stardens} and continuity $\E D_{\rm star}\to\psi(y+tM(\mu))$, and the right side above tends to
$tH^*(\mu)$. Hence $\limsup[nf_n-(n-1)f_{n-1}](t_n,y_n)\le\Phi_{t,y}(\mu)$. Subtract $f_{n-1}\to F$.
\end{proof}

\subsection{Fluctuations of a probe}\label{subsec:fluct}

The variance in \eqref{eq:Xdef} will be controlled by the variation of the slope of $f_n$ over a short interval. It is
essential that the numerator of the last term in \eqref{eq:fluct} contains the short length $a$; the trivial bound
$\Var\ell_n=O(n)$ would only give $1/(na^2)$.

\begin{lemma}\label{lem:fluct}
Let $0<a\le1$, $y\ge a\zeta_j$ and
$L_j(a)=\partial_{\zeta_j}f_n(t,y+a\zeta_j)-\partial_{\zeta_j}f_n(t,y-a\zeta_j)$. Then, at $(t,y)$,
\begin{equation}\label{eq:fluct}
  \Var\Lambda_{\zeta_j}(\muh_n)\le C\Big(L_j(a)^2+\frac{a+L_j(a)}{n\,a^2}\Big).
\end{equation}
\end{lemma}

\begin{proof}
Write $\zeta'=\zeta_j$. Let the data at field $y$ be given and add marks with field $a\zeta'$; let $\Delta\ell$ be the
increment of the log-likelihood ratio. We first show that
\begin{equation}\label{eq:varinc}
  \Var\Delta\ell\le Cn\Big(a+\int_0^a\kappa_n(t,y+s\zeta')\,ds\Big).
\end{equation}
Generate all data from independent blocks, one for each vertex: block $i$ contains the label of $i$, the randomness of
its marks, and that of all tuples whose smallest index is $i$. Let $\Delta\ell^{-i}$ be the corresponding increment in
the network without vertex $i$. It does not depend on block $i$, so $\Var\Delta\ell\le\sum_i\E|\Delta\ell-\Delta\ell^{-i}|^2$ by
the Efron--Stein inequality. Observe the new marks of $i$ last; they change the logarithm by at most $C(a+N_i)$ with
$N_i$ their number, which has second moment $O(a)$. For the rest let $S_0$ be the star of $i$ at field $y$, and let
$L_0(\sigma)$ be its likelihood ratio given the other labels, averaged over the label of $i$. Let
$\varrho_s$ be the posterior law of the other labels in the network without $i$ after the other vertices have received
marks with field $s\zeta'$. The remaining difference of the two increments is
$\log\varrho_a(L_0)-\log\varrho_0(L_0)$. Relative to the null star, the true star has density $\varrho_a(L_0)$ given the
other data, and all densities are between $C^{-1-k}$ and $C^{1+k}$. So the mean square of the difference is at most the
average over the null star of $C^{1+k}\,\E|\varrho_a(L_0)-\varrho_0(L_0)|^2$. For fixed $S_0$ the process
$\varrho_s(L_0)$ is a bounded martingale. At an occurrence of the mark $w$ at vertex $j$ it jumps by
$\Cov_{\varrho_{s-}}(L_0,w_{\sigma_j})/\varrho_{s-}(w_{\sigma_j})$, hence
\[
  \E|\varrho_a(L_0)-\varrho_0(L_0)|^2\le C\int_0^a\E\sum_{j\ne i}\big|\Cov_{\varrho_s}(L_0,e_{\sigma_j})\big|^2ds .
\]
Average over the null star. By Lemma~\ref{lem:slots}, as in \eqref{eq:stardens}, the sum is at most
$C^{1+k}n\,(\Er(\varrho_s)+\varrho_s(D_i^2)+n^{-2})$, and by Lemma~\ref{lem:delete}(i) at field $y+s\zeta'$ its
expectation is at most $C^{1+k}(1+\kappa_n(t,y+s\zeta'))$. This proves \eqref{eq:varinc}.

\step{Forward.} Given $\mathcal Y$, the expected increment $\E[\Delta\ell\mid\mathcal Y]$ is the relative entropy of the
predictive law of the new marks with respect to the null marks. Replacing the predictive law by the product of Poisson
processes with the same means does not increase it, since the logarithmic density of such a product is affine in the
counts. Therefore
\begin{equation}\label{eq:forward}
  \E[\Delta\ell\mid\mathcal Y]\ge na\,\Lambda_{\zeta'}(\muh_n).
\end{equation}

\step{Backward.} Let $\Delta\ell_-$ be the increment from $y-a\zeta'$ to $y$, and attach to the last portion of marks
independent uniform times in $[0,a]$. Let $x_i(s,w)$ be the predicted value of $w_{\sigma_i}$ given everything observed
before time $s$. Given $\mathcal Y$, the last portion is obtained by selecting marks independently, a mark $w$ with a probability that
depends only on $w$; so neither the selection nor the times carry information on the labels. Compensating the marks with their
true intensities given the labels,
\[
  \Delta\ell_-=\mathcal N+\sum_i\int_0^a\!\!\int
   \big[w_{\sigma_i}\log x_i(s,w)-x_i(s,w)+1\big]\,\zeta'(dw)\,ds,\qquad\E\mathcal N^2\le Cna .
\]
Take the conditional expectation given $\mathcal Y$, the selection and the times. These determine $\Delta\ell_-$ and the $x_i$, and the
conditional mean of $w_{\sigma_i}$ is $w\cdot U_i$. Since
$x\log x'-x'+1\le\Lambda(x)$,
\begin{equation}\label{eq:backward}
  \Delta\ell_-\le\E[\mathcal N\mid\mathcal Y,\text{times}]+na\,\Lambda_{\zeta'}(\muh_n).
\end{equation}

The means of $\Delta\ell$ and $\Delta\ell_-$, divided by $na$, differ from
$\partial_{\zeta'}f_n(t,y)=\E\Lambda_{\zeta'}(\muh_n)$ by at most $L_j(a)$. So \eqref{eq:forward} and
\eqref{eq:backward} bound the positive and the negative part of the centred variable
$\Lambda_{\zeta'}(\muh_n)-\E\Lambda_{\zeta'}(\muh_n)$ in $L^2$, and its variance is at most
\[
  C\Big(L_j(a)^2+\frac{\Var\Delta\ell+\Var\Delta\ell_-+na}{n^2a^2}\Big).
\]
Insert \eqref{eq:varinc} and its analogue for $\Delta\ell_-$. By Lemma~\ref{lem:second}, $\kappa_n\le C\partial_{\zeta'}^2f_n$,
so the integrals of $\kappa_n$ are at most $CL_j(a)$.
\end{proof}

\subsection{The contact point}\label{subsec:contact}

We prove Theorem~\ref{thm:rate} by contradiction. The constants are chosen in the following order. Given $T$ and $Y$, put
\[
  B_0=R+1,\qquad M_0>B_0T+Y+3 .
\]
Apply all previous estimates in the range $t+|y|\le5(M_0+T+1)$; this fixes the probes $\zeta_j$, the measure
$\zeta$, and the constants $C,c$. Let $\phi:[0,\infty)\to[0,\infty)$ be smooth and non-decreasing, zero on
$[0,B_0T+Y]$, and at $M_0-1$ larger than all values of $F$ and $f_n$ with $t\le T$, $|y|\le M_0$. Let $S$ have the density
$\mathsf w(s)=c_0(1-s^2)^{12}$ on $[-1,1]$. Only after this a large parameter $A$ is introduced; $C$ and $c$ never
depend on $A$ or $n$.

The next ingredient is a penalty for smoothing over a width $h$. Let $\chi:[0,\infty)\to[0,1]$ be smooth,
non-increasing, equal to $1$ on $[0,\frac12]$ and to $0$ on $[1,\infty)$, and with $\eps=\eps_n$ put
\begin{equation}\label{eq:penalty}
  h_0=\sqrt{A\eps},\qquad
  b_n(h)=\sqrt A\,\Big[\Big(\frac{\eps}{\eps+h}\Big)^{4/3}+\frac{\eps^{2/3}}{(\eps+h)^{1/3}}\Big]\chi(h/h_0),\qquad
  p_n(h)=\int_h^\infty b_n .
\end{equation}
The two terms of $b_n$ are chosen with the end of the proof in mind. At the point that we shall consider, $b_n(h)$ is at most a
multiple of a small number $X$, and the two terms turn this into the two lower bounds for $h$ in \eqref{eq:lowerh}. Together these
bounds make all three terms on the right of \eqref{eq:final} small compared with $X^2$; with one of the two terms alone, this would
fail for one of the three. For $A\ge1$ we have $h_0\ge\eps$, and therefore
\begin{equation}\label{eq:pbounds}
  0\le p_n(h)\le C A^{5/6}\eps,\qquad \sup_h|p_n(h)-p_{n-1}(h)|\le CA\eps/n,
\end{equation}
where $A$ is kept fixed in the second bound; it follows by differentiating in $\log\eps$.

Let $(u,v)$ be one of the pairs $(f_n,F)$, $(F,f_n)$ and suppose that
$\sqrt n\,(u-v)$ is not bounded above on $\{t\le T,|y|\le Y\}$, uniformly in $n$. Consider
\begin{equation}\label{eq:objective}
  \Psi_A(n,t,y,h)=u(t,y)-\E v(t,y+Sh\zeta)-p_n(h)-A\eps_n(1+t)-\phi(B_0t+|y|)
\end{equation}
on the set of integers $n\ge2+\max_bk_b$ and of $(t,y,h)$ with $0\le t\le T$, $|y|\le M_0$, $h\ge0$ and $y\ge2h\zeta$.

\begin{lemma}\label{lem:contact}
For all large $A$ the function $\Psi_A$ has a positive maximum. At a suitable maximum point,
\begin{equation}\label{eq:atcontact}
  t>0,\qquad|y|<M_0-1,\qquad0<h\le h_0 ,
\end{equation}
and as $A\to\infty$ these points satisfy $n\to\infty$ and $A\eps_n\to0$.
\end{lemma}

\begin{proof}
By assumption, for every $A$ there are $n$, $t\le T$ and $|y|\le Y$ with
$u-v>C_*A\eps_n$, where $C_*>T+1+C$ with $C$ from \eqref{eq:pbounds}; then $\Psi_A(n,t,y,0)>0$. Since $v$ is convex in
the direction $\zeta$ and $S$ is symmetric, $\E v(t,y+Sh\zeta)\ge v(t,y)$, and
\[
  \Psi_A\le\sup_{t\le T,|y|\le M_0}|f_n-F|-A\eps_n .
\]
The supremum tends to zero by Theorem~\ref{thm:limit}. So if $\Psi_A$ has a value $\kappa>0$, then values $\ge\kappa$ occur for
finitely many $n$ only. For each of them the admissible $(t,y)$ form a compact set, $h$ is bounded because $y\ge2h\zeta$, and
$\Psi_A$ is continuous; so the maximum is attained. At a maximum point $A\eps_n<\sup|f_n-F|$. Since the right side is bounded
and tends to zero as $n\to\infty$, we have $n\to\infty$ and $A\eps_n\to0$ as $A\to\infty$.

At $t=0$ we have $u=v$ and $\Psi_A\le0$. If $|y|\ge M_0-1$ the last term exceeds $u$. If $h=0$, move in the admissible
direction $(y,h)+s(2\zeta,1)$: the derivative of $-p_n$ is $b_n(0)\ge\sqrt A$, and all other derivatives are bounded. For
$h>h_0$ the penalty vanishes, and $\E v(t,y+Sh\zeta)$ is non-decreasing in $h$, so $h$ may be reduced to $h_0$.
\end{proof}

From now on $(n,t,y,h)$ is such a maximum point and statements are for $A\to\infty$. Note that there is no upper
barrier for $h$: even if $h=h_0$, small variations in both directions are admissible. Let $\mu$ be the message law of
$u$ at $(t,y)$, that is, $\mub_n(t,y)$ or $\xi(t,y)$; let $\alpha_s$ be the message law of $v$ at $(t,y+sh\zeta)$; and let
\[
  \nu=\E\alpha_S,\quad g(s)=\Lambda_\zeta(\alpha_s),\quad\bar g=\E g(S),\quad
  \mathcal J=\E H(\alpha_S)-H(\nu),\quad\vartheta=\phi'(B_0t+|y|).
\]
Let $X^2$ be $X_n^2$ at $(t,y)$ if $u=f_n$, and $\E X_n(t,y+Sh\zeta)^2$ if $v=f_n$.

\begin{lemma}\label{lem:firstorder}
At the contact point
\begin{gather}
  \Lambda_w(\nu-\mu)\ge-\vartheta\quad(w\in\Bx),\label{eq:fo1}\\
  A\eps+\mathcal J+\vartheta+|H(\nu)-H(\mu)|+h^2\le CX^2,\label{eq:fo2}\\
  \E\norm{\alpha_S-\nu}^2+\Var g(S)+r(\mu)^2+r(\nu)^2\le CX^2,\label{eq:fo3}\\
  b_n(h)=2\Lambda_\zeta(\nu-\mu)+2\vartheta+\E[Sg(S)].\label{eq:fo4}
\end{gather}
\end{lemma}

\begin{proof}
Every field direction can be increased, so the right derivative of $\Psi_A$ in direction $\delta_w$ is non-positive; this
is \eqref{eq:fo1}, by \eqref{eq:d2} and Proposition~\ref{prop:canonical}(ii). Since $t>0$, time can be decreased, so the
left derivative of $\Psi_A$ in $t$ is non-negative:
\[
  A\eps+B_0\vartheta+\E\,\partial_t^-v(t,y+Sh\zeta)\le\partial_t^-u(t,y).
\]
For $f_n$ use \eqref{eq:X}. If $u=F$, then $\partial_t^-u=H(\xi_-)\le H(\mu)$. If $v=F$, then for almost all $s$ the
function $F$ is differentiable at $y+sh\zeta$ in the direction $\zeta$; the field contains a multiple of $\zeta$, so
all maximisers have the same value of $\Lambda_\zeta$, by the two-sided version of \eqref{eq:support}. As
$\zeta\ge\frac12\nse$, the function $u\mapsto\int\Lambda(h\cdot u)\,\zeta(dh)$ is strictly convex on $\Delta$, and the
ordered laws $\xi_-\pe\xi$ must coincide. So $\partial_t^-v=H(\alpha_s)$ for almost all $s$. In all cases
\[
  A\eps+\mathcal J+B_0\vartheta+H(\nu)-H(\mu)\le CX^2 .
\]
Replacing slots one at a time, \eqref{eq:fo1} gives $H(\nu)-H(\mu)\ge-R\vartheta$. As $B_0=R+1$ and $\mathcal J\ge0$, we
obtain \eqref{eq:fo2} except for $h^2$; but $h^2\le h_0^2=A\eps$. Now \eqref{eq:fo3} follows from
Corollary~\ref{cor:chain}, in which $r_1^2\le CX^2$ by \eqref{eq:X} if $v=f_n$ and $r_1=0$ if $v=F$.

The variation $(y+\tau\zeta,h+\tau/2)$ preserves $y\ge2h\zeta$ and is admissible for both signs of $\tau$. The smoothed
function $\E v$ is differentiable along it, and so is $u$: this is clear for $f_n$, and $F$ is convex along $\zeta$ and is
touched from above by a differentiable function. Setting the derivative to zero gives \eqref{eq:fo4}.
\end{proof}

\subsection{Curvature and fluctuations at the contact point}

By \eqref{eq:fo4}, $b_n(h)\le C$. If $h\le h_0/2$, the first term in \eqref{eq:penalty} gives
$\eps/(\eps+h)\le CA^{-3/8}$; otherwise $\eps/h\le2\sqrt{\eps/A}$. In all cases
\begin{equation}\label{eq:epsh}
  \eps/h\to0,\qquad |p_n''|\le C/h\ \text{ on }[h/2,2h].
\end{equation}
For the second statement, if $h<h_0/4$ then $|b_n'|\le Cb_n(h)/h$ on $[h/2,2h]$. If $h\ge h_0/4$, both terms of $b_n$
without the cut-off are at most $Ch_0$ on this interval, because
$\sqrt A(\eps/h_0)^{4/3}=\eps^{2/3}A^{-1/6}\le h_0$ and $\sqrt A\,\eps^{2/3}h_0^{-1/3}=A^{1/3}\eps^{1/2}\le h_0$; their
derivatives, and those of the cut-off, are at most $C$.

\begin{lemma}\label{lem:curvature}
Let $0<Y_1\le C_1$ satisfy
\begin{equation}\label{eq:Y1}
  h+\sqrt{\Var g(S)}\le C_1Y_1,\qquad\sup_{[h/2,2h]}|p_n''|\le C_1Y_1/h .
\end{equation}
Then for all sufficiently small $\gamma>0$, with $C$ depending on $C_1$ but not on $\gamma$,
\begin{equation}\label{eq:curv}
  X^2\le C\Big\{\eps\sqrt{1+Y_1/h}+\gamma Y_1^2+\frac{\eps^2}{\gamma^2\,Y_1^{1/4}\,h}\Big(1+\frac{Y_1}h\Big)\Big\}.
\end{equation}
\end{lemma}

\begin{proof}
\step{Case $u=f_n$.} Let $G(\tau)=\E v\big(t,y+[\tau+S(h+\tau/2)]\zeta\big)$. Integrating by parts in $s$,
\begin{equation}\label{eq:Gpp}
  G''(\tau)=-\frac1{h+\tau/2}\int_{-1}^1\frac{d}{ds}\big[(1+\tfrac s2)^2\mathsf w(s)\big]
     \Big[g\big(s+(1+\tfrac s2)\tfrac\tau h\big)-\bar g\Big]ds ,
\end{equation}
where $g$ is extended slightly beyond $[-1,1]$; this is possible since $y\ge2h\zeta$. Let
$|\tau|\le2\gamma Y_1^{1/4}h$ and $d(s)=1-|s|$. Where $d(s)\ge4|\tau|/h$, the shifted argument $s'$ has
$d(s')\ge d(s)/2$, the kernel is $O(d(s)^{11})$, and by the Cauchy--Schwarz inequality with weight $\mathsf w(s')$ this
part of the integral is at most $C\sqrt{\Var g(S)}\le CY_1$. The remaining part is at most
$C(|\tau|/h)^{12}\le CY_1$, since $g$ is bounded; this is the reason for the high order of vanishing of $\mathsf w$. So
$|G''|\le CY_1/h$. The penalty contributes at most $CY_1/h$ by \eqref{eq:Y1}, and $\phi''=O(1)=O(Y_1/h)$. As $f_n$ is
touched from above,
\[
  0\le f_n(t,y+\tau\zeta)-f_n(t,y)-\tau\partial_\zeta f_n(t,y)\le C\frac{Y_1}h\tau^2,\qquad|\tau|\le2\gamma Y_1^{1/4}h .
\]
Hence $\kappa_n(t,y)\le CY_1/h$, and by convexity $\partial_\zeta f_n$ varies by at most $C\gamma Y_1^{5/4}$ for
$|\tau|\le\gamma Y_1^{1/4}h$. Let $a=\gamma Y_1^{1/4}h/J$. Since $J\zeta\ge\zeta_j$ and all mixed second derivatives are
non-negative, $L_j(a)\le C\gamma Y_1^{5/4}$. Insert this in \eqref{eq:fluct} and \eqref{eq:Xdef}.

\step{Case $v=f_n$.} One integration by parts gives
\[
  \E\kappa_n(t,y+Sh\zeta)=-\frac1h\int\mathsf w'(s)\,(g(s)-\bar g)\,ds\le\frac Ch\sqrt{\Var g(S)}\le C\frac{Y_1}h ,
\]
which controls the first term of $X^2$ by concavity of the square root. At the point $y+sh\zeta$ use
\eqref{eq:fluct} with $a(s)=\gamma h\,d(s)/J$. Then $L_j(a(s))\le J\mathsf L(s)$ with
$\mathsf L(s)=g(s+\gamma d(s))-g(s-\gamma d(s))$, and we claim that
\begin{equation}\label{eq:Lint}
  \int\mathsf w\,\mathsf L^2\,ds\le C\gamma\Var g(S),\qquad
  \int\frac{\mathsf w\,\mathsf L}{d^2}\,ds\le C\sqrt{\Var g(S)} .
\end{equation}
Let $s_\pm=s\pm\gamma d(s)$ and let $\mathsf A_\pm$ be the squares of the positive and negative parts of $g-\bar g$. Since $g$ is
non-decreasing, $\mathsf L^2\le2[\mathsf A_+(s_+)-\mathsf A_+(s_-)+\mathsf A_-(s_-)-\mathsf A_-(s_+)]$. The maps
$s\mapsto s_\pm$ are monotone bijections of $[-1,1]$, and the images of $\mathsf w\,ds$ have densities
$(1+O(\gamma))\mathsf w$. This gives the first bound; the second follows by the Cauchy--Schwarz inequality, as
$\int\mathsf w/d^4<\infty$. Therefore
\[
  \sum_j\E\Var\Lambda_{\zeta_j}\big(\muh_n(t,y+Sh\zeta)\big)\le C\Big\{\gamma Y_1^2+\frac{\eps^2}{\gamma h}+\frac{\eps^2Y_1}{\gamma^2h^2}\Big\},
\]
which is bounded by the right side of \eqref{eq:curv}.
\end{proof}

\subsection{Closing the argument}\label{subsec:close}

\step{Step 1: $X\to0$.} By \eqref{eq:epsh} the hypothesis \eqref{eq:Y1} holds with $Y_1=1$. Let $A\to\infty$ in
\eqref{eq:curv}. Since $\eps/h\to0$, the limit superior of $X^2$ is at most $C\gamma$, and $\gamma>0$ is arbitrary.

\step{Step 2: the two message laws have the same limit.} Pass to a sequence $A\to\infty$ along which
$(t,y)\to(t_\infty,y_\infty)$, $\mu\to\mu_\infty$ and $\nu\to\nu_\infty$. By Lemma~\ref{lem:contact}, $h\to0$. By
Lemma~\ref{lem:firstorder}, $\mu_\infty$ and $\nu_\infty$ are fixed points at $(t_\infty,y_\infty)$ with
$\mu_\infty\lep\nu_\infty$ and $H(\mu_\infty)=H(\nu_\infty)$. If $t_\infty=0$ then both equal $\Rt(y_\infty)$. Let
$t_\infty>0$.

The law that belongs to $F$ is a limit of canonical laws: this is clear for $\mu$ if $u=F$, and if $v=F$ then
$\nu_\infty$ is also the limit of suitable $\alpha_s$ by \eqref{eq:fo3}. So its step measure is second-order stable by
Lemma~\ref{lem:stable}, and its potential is $F(t_\infty,y_\infty)$. We claim that the other law has the same potential.
If $u=F$, then $H_b(\mu_\infty)=H_b(\nu_\infty)$ for all $b$, as in Step~1 of Proposition~\ref{prop:equal}, and
\eqref{eq:psiline} shows $\psi(y_\infty+t_\infty M(\nu_\infty))\ge\psi(y_\infty+t_\infty M(\mu_\infty))$. So
$\Phi(\nu_\infty)\ge\Phi(\mu_\infty)=F$, with equality by definition of $F$. If $u=f_n$, we use that
$\Psi_A$ was maximised over $n$ as well. Comparing its values at $n$ and $n-1$ with the same $(t,y,h)$ and
using \eqref{eq:pbounds},
\[
  n\,(f_n-f_{n-1})(t,y)\ge-CA\eps\to0 .
\]
Since $X\to0$, \eqref{eq:increment} gives $\Phi(\mu_\infty)\ge F(t_\infty,y_\infty)$.

Now Proposition~\ref{prop:equal} applies and $\mu_\infty=\nu_\infty$.

\step{Step 3: the distance is $O(X)$.} By \eqref{eq:fo1}--\eqref{eq:fo3} the hypotheses \eqref{eq:nearhyp} hold with
$X$ in place of $\eps_n$. Lemma~\ref{lem:near} gives
\begin{equation}\label{eq:closeX}
  \norm{\nu-\mu}\le CX
\end{equation}
along the sequence chosen in Step 2. The constant may depend on this sequence, but not on its members. From now on $C$ is
allowed to depend on the sequence. By \eqref{eq:fo4}, \eqref{eq:fo2}, \eqref{eq:fo3} and $\E S=0$,
\begin{equation}\label{eq:bX}
  b_n(h)\le CX .
\end{equation}

\step{Step 4: contradiction.} The hypothesis \eqref{eq:Y1} now holds with $Y_1=X$. Indeed $h\le CX$ by
\eqref{eq:fo2}; if $h<h_0/4$ then $|p_n''|\le Cb_n(h)/h\le CX/h$ on $[h/2,2h]$, and if $h\ge h_0/4$ then
$|p_n''|\le C\le C'X/h$. So \eqref{eq:curv} holds with $Y_1=X$. Fix $\gamma$ so small that the term $C\gamma X^2$ can be absorbed in
the left side; then
\begin{equation}\label{eq:final}
  X^2\le C\Big\{\eps\sqrt{1+X/h}+\frac{\eps^2}{X^{1/4}h}+\frac{\eps^2X^{3/4}}{h^2}\Big\}.
\end{equation}
From \eqref{eq:fo2} and \eqref{eq:bX}, with \eqref{eq:penalty},
\begin{equation}\label{eq:lowerh}
  X^2\ge cA\eps,\qquad h\ge c\,\eps\Big(\frac{\sqrt A}X\Big)^{3/4},\qquad h\ge c\,\frac{A^{3/2}\eps^2}{X^3}.
\end{equation}
If $h\le h_0/2$, the last two bounds follow from the two terms of $b_n$, since $\eps/h\to0$. If $h>h_0/2$, they follow
from $X\ge c\sqrt{A\eps}$: the right sides are then at most $C\eps^{5/8}$ and $C\eps^{1/2}$, which is at most $Ch_0$.
By \eqref{eq:lowerh},
\[
  \eps\le\frac{CX^2}A,\qquad
  \eps\sqrt{\frac Xh}\le\frac{CX^2}{A^{3/4}},\qquad
  \frac{\eps^2}{X^{1/4}h}\le\frac{C\,\eps X^{1/2}}{A^{3/8}}\le\frac{C X^{5/2}}{A^{11/8}},\qquad
  \frac{\eps^2X^{3/4}}{h^2}\le\frac{CX^{9/4}}{A^{3/4}} .
\]
Since $X$ is bounded and positive, \eqref{eq:final} is impossible for large $A$. This proves
Theorem~\ref{thm:rate}.\qed

\section{Learning the visible quotient from one network}\label{sec:learning}

In this section the model is unknown. We construct a procedure that, from one network, finds the number of
classes of $\V_{t-}$, consistent estimates of all parameters of the quotient $\theta/\V_{t-}$, and a class
probability vector for every vertex. The rate $n^{-1/2}$ for the parameters is obtained in
Section~\ref{sec:rootn} by a second procedure that uses the output of this one.

Only the products $tc_bW_b$ influence the law of a network. In this section and in
Section~\ref{sec:rootn} we absorb $t$ and $c_b$ in the tables, writing $D_b=tc_bW_b$ and taking the density
equal to $1$. Changing the null model in this way adds to $F$ a function that is linear in the density and is
the same for a model and its quotients, so the partitions do not change. For the networks of the introduction $c_b=1/k_b$ and
$W_b=B_b$; so the tables in Theorem~\ref{thm:learning} are $k_b$ times those constructed here. Write $\xi_-=\xi_{1-}$, and let
$\J,\Pj$ and $\bar D_b$ belong to the partition $\V_{1-}$, which has $m$ classes. Let
\begin{equation}\label{eq:nu}
  \nu=\Pj_\#\xi_-,\qquad\mathsf C=\int vv\T\,\nu(dv),
\end{equation}
a law on the simplex $\Delta_m$ of class probabilities and its second moment matrix, which is positive definite by
Lemma~\ref{lem:support}.

\begin{theorem}\label{thm:soft}
There is a sequence of deterministic maps, depending on $n$ only, which assign to every network of $n$ vertices an
integer $\hat m$, a probability vector $\hat p$ on $[\hat m]$, tables $\hat D_b$ on $[\hat m]^{k_b}$ and vectors
$V_1,\dots,V_n\in\Delta_{\hat m}$, such that the following holds for every fixed model. With probability tending to
one $\hat m=m$, and after a suitable permutation of the classes $\hat p\to\bar p$ and $\hat D_b\to\bar D_b$ in
probability. Moreover, for the same permutation, every class $A$, every $a\in A$ and every continuous $g$ on
$\Delta_m$,
\begin{equation}\label{eq:soft}
  \frac1n\sum_{i=1}^n\one_{\{\sigma_i=a\}}\,g(V_i)\ \longrightarrow\
  \frac{p_a}{\bar p_A}\int v_A\,g(v)\,\nu(dv)\quad\text{in probability.}
\end{equation}
\end{theorem}

The model ranges over all numbers of labels, all label laws, all finite sets of types and all positive tables; the
list of the types that occur is read from the data. Statement \eqref{eq:soft} says that the pairs
$(\sigma_i,V_i)$ behave as if $V_i$ were the class posterior of $i$ under the law $\xi_-$.

The idea is to hide a small fraction of the relations and to predict them. Given the training network, the hidden
relations at a random vertex $i$ form a Poisson star whose intensity depends on the unknown label of $i$. Averaging
over that label produces a mixture of exponentials. Labels in the same class contribute the same exponent
asymptotically, and different classes contribute different exponents. So the number of classes is the number of atoms
of this mixture, and it can be found by fitting predictions with as few atoms as possible. The predictions themselves
are made by a Bayesian mixture over all small models. Its cumulative regret is $O(\log n)$, which is negligible
because we predict $n^{7/8}$ stars.

\subsection{Training network, hidden stars, and posteriors slightly below the density}\label{subsec:train}

Put $\mathsf L=\lfloor\log_2n\rfloor$ and
\[
  s=1-\tfrac1{\mathsf L},\quad\delta=\tfrac1{2\mathsf L},\quad m_0=\lfloor n^{7/8}\rfloor,\quad z_0=n^{-1/4},\quad
  y_0=n^{-1/16}.
\]
Each relation is kept in the training network with probability $s$. Otherwise it is \emph{spare}, and one of its slots
is chosen uniformly; the vertex in this slot is its centre. In the Poisson model, given the labels, the training
network and the spare stars of different centres are independent; the spare relations of type $b$ whose centre fills a
given slot have null rate $1/(k_b\mathsf L)$. Choose $m_0$ distinct centres in random order and a uniform
$J'\in\{1,\dots,m_0\}$. Let $\mathcal H$ consist of the training network, the first $J'-1$ centres with their complete
spare stars, and $J'$; the identity of the other centres is not disclosed. Let $R_0$ be the set of the vertices that
may still be the next centre.

For the analysis only, every vertex receives in addition marks $\mathcal Z$ with field $z\nse$, where $z$ is uniform in
$[z_0,2z_0]$ and known. Let $U_i$ be the posterior vector of $i$ given $\mathcal H$, $z$ and $\mathcal Z$, and let
$\muh^+$ be the empirical law of the $U_i$. Put $E=I-\J\Pj$.

\begin{lemma}\label{lem:train}
For every fixed model, $\muh^+\to\xi_-$ in probability and
\begin{equation}\label{eq:Eu}
  \E\int|Eu|_2^2\,\muh^+(du)\le C\Big(\sqrt{y_0/\delta}+y_0+\frac{z_0+m_0/n+n^{-1/2}}{y_0}\Big)
  \le C\,n^{-1/33}.
\end{equation}
Moreover $\E\Er(\bra\cdot)\le C/(nz_0)$, and for arbitrary random vectors $a_i$ with $|a_i|\le1$ that are functions of
$\mathcal H,z,\mathcal Z$ and of independent randomness,
\begin{equation}\label{eq:lln}
  \frac1n\sum_{i=1}^na_i\cdot(e_{\sigma_i}-U_i)\to0\quad\text{in probability.}
\end{equation}
\end{lemma}

\begin{proof}
Integrate the second derivative of the divergence in $z$ over $[z_0,2z_0]$; the first derivative is bounded, so
Lemma~\ref{lem:second} gives the bound for $\Er$. The conditional variance of the sum in \eqref{eq:lln} is at most
$\big(n^{-2}\sum_{i,j}\norm{\bra{X_i\otimes X_j}}_F^2\big)^{1/2}=\Er(\bra\cdot)^{1/2}$.

Let $h$ be close to $\one$. Since the vectors $w^{(j)}$ in \eqref{eq:noise} are a basis and $\one$ is a combination with
positive coefficients, so is $h$; by thinning the marks according to their types one can produce from a field $z\nse$ a
field $c_*z\,\delta_h$ with a fixed $c_*>0$. The data contain the training network, of density $s$. By monotonicity of
message laws and convexity in the field,
\begin{equation}\label{eq:lowprobe}
  \E\Lambda_h(\muh^+)\ge\frac{f_n(s,c_*z_0\delta_h)-f_n(s,0)}{c_*z_0}\ge\Lambda_h(\xi(s,0))-\frac{C}{n^{1/2}z_0}.
\end{equation}
In the second inequality we used Theorem~\ref{thm:rate} and $F(s,x\delta_h)-F(s,0)\ge x\Lambda_h(\xi(s,0))$. On the other
hand $\E\Lambda_h(\muh^+)$ is the derivative, at zero, of the divergence per vertex when a field $x\delta_h$ is added,
so it is at most the difference quotient with $x=y_0$. The marks $\mathcal Z$ and the spare stars in $\mathcal H$ change
total divergences by at most $C(nz_0+m_0)$, by the chain rule and the bound given all labels. So
\begin{equation}\label{eq:highprobe}
  \E\Lambda_h(\muh^+)\le\frac{F(s,y_0\delta_h)-F(s,0)}{y_0}+\varepsilon_h
  \le\Lambda_h(\xi(s,y_0\delta_h))+\varepsilon_h,\qquad\varepsilon_h=C\,\frac{z_0+m_0/n+n^{-1/2}}{y_0}.
\end{equation}

To compare $\xi(s,y_0\delta_h)$ with canonical laws without field, integrate \eqref{eq:slopes} over densities $a$ in
$[s,s+\delta]$:
\[
  \int_s^{s+\delta}\big[H(\xi(a,y_0\delta_h))-H(\xi(a,0))\big]da\le F(s+\delta,y_0\delta_h)-F(s+\delta,0)\le Cy_0 .
\]
The integrand is non-negative, so it is at most $Cy_0/\delta$ for some $a$. The two laws are ordered, and as an approximate
fixed point for the field $0$ the larger one has residual $O(y_0)$. The midpoint gap is at most half the difference of
the energies. By Lemma~\ref{lem:gap} their distance is at most $C(\sqrt{y_0/\delta}+y_0)$. Since $\Lambda_h$ of canonical
laws is non-decreasing in the density,
\[
  \Lambda_h(\xi(s,y_0\delta_h))\le\Lambda_h(\xi(a,y_0\delta_h))
  \le\Lambda_h(\xi(s+\delta,0))+C\big(\sqrt{y_0/\delta}+y_0\big).
\]
For large $n$ the densities $s$ and $s+\delta<1$ are so close to $1$ that $\V_{s+\delta}=\V_{1-}$. Hence $Eu=0$ almost
surely under $\xi(s+\delta,0)$. Take $h=\one+c'E\T e_j$ with small $c'>0$, so that $h\cdot u=1+c'(Eu)_j$. Then
$\Lambda_h(\xi(s+\delta,0))=\Lambda(1)=0$, and as $\Lambda(1+x)\ge cx^2$ on bounded sets, summing over $j$ gives
\eqref{eq:Eu}.

For general $h$ near $\one$ both bounds converge to $\Lambda_h(\xi_-)$, so $\E\Lambda_h(\muh^+)\to\Lambda_h(\xi_-)$. To
pass to the random law $\muh^+$, add a field $y_0\delta_h$. By \eqref{eq:forward}, applied to these data, the conditional
mean of the increment of the log-likelihood ratio is at least $ny_0\Lambda_h(\muh^+)$. Given $J'$, the centres and $z$, the mean
of this increment is at most $ny_0$ times the right side of \eqref{eq:highprobe}, and its variance is $O(n)$ by the
Efron--Stein bound \eqref{eq:varn} of Appendix~\ref{app:limit}, which applies to each of the finitely many batches of
data. Dividing by $ny_0$ we see that $\E(\Lambda_h(\muh^+)-\Lambda_h(\xi_-))_+\to0$. Together with the convergence of the
mean this implies convergence in $L^1$. The same holds for the mean vector of $\muh^+$ by the law of large numbers. Use a
countable dense set of $h$ near $\one$.
\end{proof}

\subsection{Predicting the next star}\label{subsec:predict}

Let $Q^{\rm mix}_i$ be the predictive law of the spare star of a vertex $i\in R_0$ given $\mathcal H$ and the event that $i$
is the next centre, when the model is itself random with the following law: the number of labels is uniform in
$\{1,\dots,\mathsf L\}$; given this number, the label law and all entries of the tables are uniform on grids of mesh
$n^{-2}$, with entries at most $\mathsf L$; the list of types is that of the true model. The estimator below uses the list of the types
that occur in the network; the two lists agree except with exponentially small probability. Let $Q^+_i$ be the predictive
law of the same star under the true model, given $\mathcal H$, $z$ and $\mathcal Z$.

\begin{lemma}\label{lem:regret}
For every fixed model there is a constant $C$ with
\begin{equation}\label{eq:regret}
  \E\,\frac1{|R_0|}\sum_{i\in R_0}\KL{Q_i^+}{Q_i^{\rm mix}}\le C\,\frac{nz_0+\log n}{m_0}\le C'n^{-1/8}.
\end{equation}
\end{lemma}

\begin{proof}
The mixture gives weight $n^{-C}$ to some model whose parameters differ from the true ones by $O(n^{-2})$.
Given the labels, the divergence of the true model from this one is $O(1)$. So the divergence of the joint law of the training
network and all $m_0$ stars under the true model from its law under the mixture is at most $C\log n$. By the chain rule
the sum over the $m_0$ stars of the expected divergences of the one-step predictions is at most $C\log n$. Disclosing
$\mathcal Z$ increases the sum by the mutual information between $\mathcal Z$ and the stars, which is at most the mutual
information between $\mathcal Z$ and the labels, hence at most $2nz_0\log q$. Since $J'$ is uniform, division by $m_0$
gives the average over steps. The next centre is uniform in $R_0$, independently of everything else.
\end{proof}

We describe a star through its generating function. For numbers $x=(x_{b,j,\bm l})\in[0,1]$, indexed by a type $b$, a slot
$j$ of the centre and the tuple $\bm l$ of the vertices in the other slots, let
\[
  \mathsf T_i(x)=\int\prod(1-x_{b,j,\bm l})^{N_{b,j,\bm l}}\,dQ^{\rm mix}_i ,
\]
where $N_{b,j,\bm l}$ are the numbers of spare relations. For a candidate consisting of a number $K$ of classes, tables
$D'_b$ on $[K]^{k_b}$ and vectors $V=(V_1,\dots,V_n)$ in $\Delta_K$, let
\begin{equation}\label{eq:model-T}
\begin{split}
  \lambda_A(D',V,x)&=\sum_{b,j}\frac1{k_bn^{k_b-1}}\sum_{\bm l}x_{b,j,\bm l}\,
        D'_b(V_{l_1},\dots,e_A\text{ in slot }j,\dots,V_{l_{k_b-1}}),\\
  \mathsf T'_i(x)&=\sum_{A=1}^KV_{i,A}\,\exp\{-\lambda_A(D',V,x)/\mathsf L\}.
\end{split}
\end{equation}
This is the prediction that one would make if vertex $i$ had class probabilities $V_i$ and the members of its relations
reported the vectors $V_l$. The sum over $\bm l$ includes repetitions and the centre, so that $\lambda_A$ does not
depend on $i$.

\begin{definition}[The estimator]\label{def:estimator}
Let $\tau=n^{-1/128}$. Go through the pairs $(K,H')$ with $1\le K,H'\le\mathsf L$ in lexicographic order. Stop at the first
pair for which there is a candidate with $K$ classes and table entries in $[0,H']$ such that
\begin{equation}\label{eq:fit}
  \sup_x\frac1n\sum_{i\in R_0}|\mathsf T_i(x)-\mathsf T_i'(x)|\le\tau .
\end{equation}
Return $\hat m=K$, $\hat D=D'$, the vectors $V_i$, and $\hat p=n^{-1}\sum_iV_i$. If no pair passes, return a single class and tables
that vanish.
\end{definition}

The test can be carried out in finitely many steps: candidates are restricted to a fine rational grid, the error in
\eqref{eq:fit} is computed up to a factor two, and ties are broken by a fixed rule.

\begin{lemma}\label{lem:passes}
With probability tending to one the true quotient passes the test \eqref{eq:fit}: it is satisfied, with $\tau/2$ in place of
$\tau$, by $K=m$, $D'=\bar D$ and $V_i=U_i^*:=\Pj U_i$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:regret} and Pinsker's inequality we may replace $Q_i^{\rm mix}$ by $Q_i^+$ at an expected cost of
$O(n^{-1/16})$. Under the true model the generating function is the posterior mean of
\begin{equation}\label{eq:trueexp}
  \exp\Big\{-\frac1{\mathsf L}\sum_{b,j}\frac1{k_b}\avg_{\bm l}\,x_{b,j,\bm l}\,
     D_b(\sigma_{\bm l};\sigma_i,j)\Big\},
\end{equation}
where the average is over tuples of distinct vertices different from $i$. By Lemma~\ref{lem:slots} the first two
posterior moments of each average differ from the values obtained by inserting $U_l$ for $e_{\sigma_l}$ by at most
$C(\Er(\bra\cdot)^{1/2}+1/n)$. This bound holds simultaneously for all $x$, because we may estimate the average over
$\bm l$ of the absolute errors. So in \eqref{eq:trueexp} the labels of the other vertices can be replaced by $U_l$ with a
mean error $C(\Er(\bra\cdot)^{1/4}+n^{-1/2})$, also after multiplication with $\one_{\{\sigma_i=a\}}$, whose posterior mean is
$U_{i,a}$. Next replace $U_l$ by $\J\Pj U_l$, which costs $C\int|Eu|\,\muh^+(du)$. Because $\V_{1-}$ is equitable,
\[
  D_b(\J\Pj U_{\bm l};e_a,j)=\bar D_b(\Pj U_{\bm l};e_A,j)\qquad(a\in A),
\]
and we arrive at $\mathsf T'_i(x)$ for the candidate in the statement. The total error has expectation
$O(n^{-1/66}+n^{-3/16})=o(\tau)$ by Lemma~\ref{lem:train}.
\end{proof}

\subsection{Identification}\label{subsec:identify}

\begin{proof}[Proof of Theorem~\ref{thm:soft} for a randomised estimator]
On an event of probability tending to one the returned candidate and the true quotient both satisfy \eqref{eq:fit} up to a
factor two, and $(\hat m,H')\le(m,H_0)$ lexicographically with a constant $H_0$.

\step{Moments of the exponents.} Insert $rx$ for $x$, $0\le r\le1$, and apply the forward difference of order $\alpha$ with step
$\tau^{1/(\alpha+1)}$ at $r=0$. The derivative of $r\mapsto\mathsf T'_i(rx)$ of order $\alpha$ at $0$ is
$(-\mathsf L)^{-\alpha}\sum_AV_{i,A}\lambda_A^\alpha$, and since table entries are at most $\mathsf L$ all derivatives are bounded.
Multiplying by $\mathsf L^\alpha$ we get, for every fixed $\alpha$,
\begin{equation}\label{eq:moms}
  \sup_x\frac1n\sum_{i\in R_0}\Big|\sum_{A\le\hat m}V_{i,A}\,\lambda_A(\hat D,V,x)^\alpha
     -\sum_{A\le m}U^*_{i,A}\,\lambda_A(\bar D,U^*,x)^\alpha\Big|
  \le C_\alpha\,\mathsf L^\alpha\,\tau^{1/(\alpha+1)}\to0 .
\end{equation}

\step{The number of classes.} For $\eta=(\eta_{b,j})$ with $\eta_{b,j}\in[0,1]^{[m]^{k_b-1}}$ take the weights
$x_{b,j,\bm l}=\eta_{b,j}\cdot\bigotimes_{l\in\bm l}U^*_l\in[0,1]$. Since $\muh^+\to\xi_-$, the exponents of the true
quotient converge to $\eta\cdot\bm d_A$ with
\begin{equation}\label{eq:dA}
  \bm d_A=\Big(\frac1{k_b}\,\bar D_b(e_A\text{ in slot }j,\ \mathsf C,\dots,\mathsf C)\Big)_{b,j},
\end{equation}
where a matrix in a slot means that each of its columns is inserted. The vectors $\bm d_A$ are distinct. Otherwise, since
$\mathsf C$ is invertible, two classes would have identical slices in all tables $\bar D_b$, and no vector in
$\supp M(\xi_-)$ would separate them. Choose $\eta$ such that the $m$ numbers $\eta\cdot\bm d_A$ are distinct. Averaged over
$i$, the second sum in \eqref{eq:moms} converges to the moment of order $\alpha$ of $\sum_A\bar p_A\delta_{\eta\cdot\bm d_A}$; the
$m\times m$ Hankel matrix of the moments of orders $0,\dots,2m-2$ is positive definite. The first sum gives moments of a measure
with at most $\hat m$ atoms, whose Hankel matrix has rank at most $\hat m$. So $\hat m<m$ has probability tending to zero.
Hence $\hat m=m$, and then $H'\le H_0$.

\step{Matching vertex by vertex.} Consider the joint empirical law of the pairs $(U_i^*,V_i)$ and the tables $\hat D$. Along
any subsequence there is a further subsequence along which they converge in distribution, to a random law $\lambda$ on
$\Delta_m^2$ and random tables $D^\infty$. In \eqref{eq:moms} use the weights
$x_{b,j,\bm l}=\eta_{b,j}\cdot\bigotimes_l(U^*_l,V_l)$, where now $\eta_{b,j}$ has small non-negative entries indexed by
$[2m]^{k_b-1}$. Taking a countable dense set of $\eta$, we find that for $\lambda$-almost all $(u,v)$ and all $\alpha$
\[
  \sum_{A}v_A\,(\eta\cdot\bm d'_A)^\alpha=\sum_{A}u_A\,(\eta\cdot\tilde{\bm d}_A)^\alpha .
\]
Here $\tilde{\bm d}_A$ and $\bm d'_A$ are the slopes \eqref{eq:dA} of $\bar D$ and $D^\infty$ with the leaf matrix replaced
by $\int u\otimes(u,v)\,d\lambda$ and $\int v\otimes(u,v)\,d\lambda$. Therefore the discrete measures
$\sum_Av_A\delta_{\bm d'_A}$ and $\sum_Au_A\delta_{\tilde{\bm d}_A}$ coincide. The components of $\tilde{\bm d}_A$ that
involve only $u$ are those of $\bm d_A$, so the $\tilde{\bm d}_A$ are distinct. Since $\int u_A\,d\lambda=\bar p_A>0$,
every $\tilde{\bm d}_A$ occurs among the $m$ vectors $\bm d'_{A'}$. Hence there is a permutation $\varpi$ with
$\bm d'_{\varpi(A)}=\tilde{\bm d}_A$ and $v_{\varpi(A)}=u_A$ for $\lambda$-almost all $(u,v)$. After relabelling,
$v=u$ almost surely; then all leaf matrices equal $\mathsf C$, and inverting $\mathsf C$ in every leaf slot gives
$D^\infty=\bar D$.

This shows that $\min_\varpi\big(n^{-1}\sum_i|V_{i,\varpi(\cdot)}-U_i^*|+\norm{\hat D_\varpi-\bar D}\big)\to0$ in
probability. The vectors $V_i$ are functions of $\mathcal H$ and independent randomness. Apply \eqref{eq:lln} to the
finitely many choices $a_i=g(V_{i,\varpi(\cdot)})e_a$, then replace $V_i$ by $U_i^*$ and use \eqref{eq:Eu},
which gives $n^{-1}\sum_i|U_{i,a}-(p_a/\bar p_A)U^*_{i,A}|\to0$. Since $\muh^+\to\xi_-$, we get \eqref{eq:soft}, and
$\hat p\to\bar p$ is the case $g(v)=v$.
\end{proof}

\subsection{Removing the randomness}\label{subsec:derandom}

The estimator uses randomness for the choice of spare relations and centres. If the relations are unordered sets, as in the
introduction, it also lists the members of each relation in random order. Conditionally on the isomorphism class of
the network, its labelling by $1,\dots,n$ is uniform, and this can serve as the source of randomness.

Order the distinct labelled networks in the isomorphism class of $G$ and let $G$ be the one with index
$\mathsf j\in\{0,\dots,\mathsf N-1\}$. By exchangeability $\mathsf j$ is uniform given the class. Fix for each labelled
network a permutation that carries a canonical representative to it. The labels $\sigma$, pulled back to the
representative, are independent of $\mathsf j$ given the class, again by exchangeability. With high probability
$\log\mathsf N\ge cn\log n$. Indeed, for a fixed type the number $d$ of components that consist of a single relation of this
type has mean at least $cn$ and, by the Efron--Stein inequality, variance $O(n)$; if we fix one vertex in each of these
components and permute the vertices in a second slot among them, we obtain at least $d!$ distinct networks in the same
class.

The number of possible outcomes of all random choices, made on the canonical representative, is at most
$C^{|G|}m_0n^{m_0}$, whose logarithm is $O(n)+n^{7/8}\log n=o(n\log n)$ since $|G|=O(n)$ with high probability. Divide
$[0,1]$ into intervals according to the desired law of the outcomes, and select the outcome whose interval contains
$(\mathsf j+\frac12)/\mathsf N$. Its conditional law given the class differs from the desired one in total variation by at
most the number of outcomes divided by $\mathsf N$, which tends to zero. Carry the resulting output back to $G$. All criteria
above are invariant under renumbering, and the proof applied to every candidate that passes the test, so the output has the
asserted properties. This completes the proof of Theorem~\ref{thm:soft} for Poisson networks; the transfer to simple networks is
Lemma~\ref{lem:simple}(iii) in Appendix~\ref{app:simple}.\qed

\begin{remark}\label{rem:arrays}
Theorem~\ref{thm:soft} remains true if in the network with $n$ vertices the tables are $\varkappa_b^{(n)}D_b$ with factors $\varkappa_b^{(n)}\le1$ that tend to one. In
Lemma~\ref{lem:train} the upper bound \eqref{eq:highprobe} does not change, because the increments of the divergence in a field direction are non-decreasing in every density. In
\eqref{eq:lowprobe} replace $s$ by $s\min_b\varkappa_b^{(n)}$, which still tends to $1$ from below. The partition $\V_{1-}$ is equitable for the rescaled tables too, and the rest of the proof
is the same.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:recovery}\textup{(a)}]
Let $\bar f_A=\sum_{a\in A}(p_a/\bar p_A)f(a)$ for the classes $A$ of $\V_{t-}$ and suppose $\bar f\ne0$. By \eqref{eq:soft}
with $g(v)=v$, $n^{-1}\sum_if(\sigma_i)V_i\to\mathsf C\bar f\ne0$ after a permutation of the classes. Choose $d\in[0,1]^m$
outside the finitely many hyperplanes $\{d:d\cdot\varpi(\mathsf C\bar f)=0\}$, where $\varpi$ runs through the
permutations of coordinates, and let $x_i=d\cdot V_i\in[0,1]$. Then $S_n(x)>\eps$ with probability tending to one for every
$\eps<\min_\varpi|d\cdot\varpi(\mathsf C\bar f)|$.

If $t_n\to t$, choose a fixed $a<t$ with $\V_{a-}=\V_{t-}$ and keep each relation with probability $a/t_n$; the result is a
network of density $a$, to which the argument applies.
\end{proof}

The vectors $\mathsf C_{A,\cdot}/\bar p_A$, which by \eqref{eq:soft} are the mean values of $V_i$ over the vertices of class
$A$, are distinct for distinct classes, because $\mathsf C$ is invertible. So for almost every $d$ a single score
$x_i=d\cdot V_i$ separates all classes at the same time.

\section{Critical densities}\label{sec:critical}

Let $t>0$. If $\V_{t-}\ne\V_t$, a network of density exactly $t$ need not resemble either of the two
canonical laws $\xi_{t-}$ and $\xi_t$; its empirical message law may fluctuate between them. We therefore study networks of
density $t-A/\sqrt n$ and $t+A/\sqrt n$. By Theorem~\ref{thm:rate} and convexity the energy of the message law is close to
$H(\xi_{t-})$ on one side and to $H(\xi_t)$ on the other, when $A$ is large, and Lemma~\ref{lem:gap} identifies the laws
from their energies. The laws of the networks at these densities have bounded likelihood ratios in $L^2$ with respect to the
one at $t$, so statements of positive probability can be carried back. The results of this section hold for every $t>0$, but they
are of interest mainly if $\V_{t-}\ne\V_t$.

There is one obstacle. In a symmetric model the posterior vector of a single vertex given the network alone is
uninformative, because the names of the classes are not determined. We break this symmetry with a small number of marks, of
which an estimator cannot dispose. In \S\ref{subsec:hide}--\ref{subsec:align} we show that marks simulated by the
estimator serve the same purpose.

Throughout this section networks are Poisson networks; simple networks are treated at the end of Appendix~\ref{app:simple}.

\subsection{Posteriors with few marks}

Let $r_n\to t$. Consider a network of density $r_n$ and, in addition, marks $\mathcal Z$ with field $z\nse$, where $z$ is
uniform on $[n^{-3/4},2n^{-3/4}]$ and known. Let $U_i$ be the posterior vectors given the network, $z$ and $\mathcal Z$, and
$\muh_n$ their empirical law. As in Lemma~\ref{lem:train}, with $z_0=n^{-3/4}$, we have $\E\Er(\bra\cdot)\le Cn^{-1/4}$,
and \eqref{eq:lln} holds for all weights that depend on these data and on independent randomness.

\begin{lemma}\label{lem:sandwich}
Every limit in distribution $\mu$ of the random laws $\muh_n$ satisfies almost surely
\begin{equation}\label{eq:sandwich}
  K_{t,0}\,\mu=\mu,\qquad\xi_{t-}\pe\mu\pe\xi_t .
\end{equation}
\end{lemma}

\begin{proof}
Integrating the second derivative in $z$ shows that the quantity $\beta_n$ of Lemma~\ref{lem:delete}, with $\zeta_0=\nse$, has
average $O((nz_0)^{-1/2})=O(n^{-1/8})$. So Lemma~\ref{lem:delete}(iii) gives $K_{t,0}\mu=\mu$; the mean of $\mu$ is $p$ by the
law of large numbers.

\step{Upper bound.} Add marks of the same kind so that the total field is $z'\nse$ with $z'$ uniform on $[x_n,2x_n]$, where
$x_n\downarrow0$ slowly. Let $U_i'$ be the new posterior vectors and $\muh_n'$ their empirical law. For fixed small $x$ the
argument leading to \eqref{eq:lowprobe} and \eqref{eq:highprobe}, with increments $c_*x\,\delta_h$ and $\sqrt x\,\delta_h$
and without hidden stars, gives
\[
  \Lambda_h(\xi_t)-o(1)\le\E\Lambda_h(\muh_n')\le\frac{F(t,\sqrt x\,\delta_h)-F(t,0)}{\sqrt x}+C\sqrt x+o(1)
\]
as $n\to\infty$. By Proposition~\ref{prop:canonical}(ii) the right side tends to $\Lambda_h(\xi_t)$ as $x\downarrow0$. As in
Lemma~\ref{lem:train}, the upper bound can be applied to the random law $\muh_n'$, so $\muh_n'\to\xi_t$ in probability if
$x_n\to0$ slowly enough. For bounded continuous $g$ apply \eqref{eq:lln} with the weights $g(U_i)$ to both sets of data and
subtract:
\[
  \frac1n\sum_ig(U_i)(U_i'-U_i)\to0\quad\text{in probability.}
\]
A joint limit of the empirical laws of $(U_i,U_i')$ is therefore a martingale coupling of $\mu$ and $\xi_t$.

\step{Lower bound.} Fix $a<t$ and keep each relation with probability $a/r_n$. Apply the estimator of
Theorem~\ref{thm:soft} to the resulting network of density $a$, and for each of the finitely many assignments of class names
lift $V_i$ to $\tilde V_i=\J V_i\in\Delta$ with the lift belonging to $\V_{a-}$. By \eqref{eq:soft}, for at least one assignment
the joint empirical law of $(\tilde V_i,\sigma_i)$ is close to
\begin{equation}\label{eq:jointV}
  \xi_{a-}(dv)\,v_b\qquad(v\in\Delta,\ b\in[q]).
\end{equation}
The marks $\mathcal Z$ allow us to select it. If $N_{ij}$ is the number of marks of type $j$ at $i$ and
$\mathsf q_{aj}=w^{(j)}_a/q$ their rates, then
$(nz)^{-1}\sum_{i,j}N_{ij}(\mathsf q^{-1})_{jb}\,\delta_{\tilde V_i}$ is an unbiased estimator of the joint empirical law, with
variance $O((nz)^{-1})\to0$ for each test function. Choose the assignment for which it is closest to \eqref{eq:jointV}. The
weights $g(\tilde V_i)$ are functions of the data and of independent randomness, so \eqref{eq:lln} gives
\[
  \frac1n\sum_ig(\tilde V_i)(U_i-e_{\sigma_i})\to0,\qquad\text{while}\qquad
  \frac1n\sum_ig(\tilde V_i)(e_{\sigma_i}-\tilde V_i)\to0
\]
by \eqref{eq:jointV}. A joint limit of the empirical laws of $(\tilde V_i,U_i)$ is a martingale coupling of $\xi_{a-}$ and $\mu$.
Let $a\uparrow t$ along a countable sequence.
\end{proof}

\begin{lemma}\label{lem:sides}
Let $\dist$ be a metric for weak convergence on $\Pp$. For every $\delta>0$ there is a $C_\delta$ such that for all $A\ge1$
\begin{align*}
  \limsup_n\P\big(\dist(\muh_n,\xi_{t-})\ge\delta\big)&\le C_\delta/A&&\text{if }r_n=t-A/\sqrt n,\\
  \limsup_n\P\big(\dist(\muh_n,\xi_t)\ge\delta\big)&\le C_\delta/A&&\text{if }r_n=t+A/\sqrt n.
\end{align*}
If $r_n\to t$ and $\sqrt n(r_n-t)\to-\infty$, respectively $+\infty$, then $\muh_n$ converges in probability to $\xi_{t-}$,
respectively to $\xi_t$.
\end{lemma}

\begin{proof}
Let $\bar f_n(r)$ be the divergence per vertex of the network of density $r$ together with $\mathcal Z$, averaged over $z$. It is
convex in $r$, and $|\bar f_n-F|\le C/\sqrt n$ near $t$ by Theorem~\ref{thm:rate}, since the marks contribute $O(n^{-3/4})$. By
\eqref{eq:d2} and Lemma~\ref{lem:slots}, $\bar f_n'(r_n)=\E H(\muh_n)+o(1)$. Comparing slopes with secants ending at $t$,
\begin{equation}\label{eq:secants}
\begin{split}
  \limsup_n\E H(\muh_n)&\le\partial^-F(t)+\frac{2C}A=H(\xi_{t-})+\frac{2C}A\qquad(r_n=t-A/\sqrt n),\\
  \liminf_n\E H(\muh_n)&\ge\partial^+F(t)-\frac{2C}A=H(\xi_t)-\frac{2C}A\qquad(r_n=t+A/\sqrt n).
\end{split}
\end{equation}
The set of laws satisfying \eqref{eq:sandwich} is compact, and on it $H(\mu)>H(\xi_{t-})$ unless $\mu=\xi_{t-}$, by
Lemma~\ref{lem:gap}. So there is an $\epsilon(\delta)>0$ with $H(\mu)\ge H(\xi_{t-})+\epsilon(\delta)$ for all $\mu$ in this set at
distance at least $\delta$ from $\xi_{t-}$. Markov's inequality gives the first claim; the second is the same. If
$\sqrt n|r_n-t|\to\infty$ the error terms in \eqref{eq:secants} tend to zero.
\end{proof}

\subsection{Impossibility}\label{subsec:impossible}

\begin{lemma}\label{lem:transfer}
Let $\P_r$ be the joint law of the labels and the Poisson network of density $r$. Then
\begin{equation}\label{eq:L2}
  \int\Big(\frac{d\P_r}{d\P_s}\Big)^2d\P_s\le\exp\Big\{\frac{n(r-s)^2}{s}\sum_bc_b\max W_b\Big\}.
\end{equation}
So if $s_n$ tends to a positive limit, $\sqrt n(r_n-s_n)$ is bounded and $\P_{s_n}(E_n)$ is bounded below, then so is $\P_{r_n}(E_n)$.
\end{lemma}

\begin{proof}
Given the labels, the counts are independent Poisson variables with means $r\lambda$ and $s\lambda$, and the second moment of the
density of $\Pois(r\lambda)$ with respect to $\Pois(s\lambda)$ is $\exp\{(r-s)^2\lambda/s\}$. Sum over all tuples. The last claim
follows from the Cauchy--Schwarz inequality with the roles of $r$ and $s$ exchanged.
\end{proof}

\begin{proposition}\label{prop:impossible}
Let $\sum_ap_af(a)=0$ and $t_n\to t$.
\begin{enumerate}
\item If $f$ has mean zero on every class of $\V_t$, then $\sup_x\E_{t_n}S_n(x)\to0$.
\item Let $f$ have mean zero on every class of $\V_{t-}$ and let $\eps>0$. If $\sqrt n(t_n-t)\to-\infty$, then
  $\sup_x\P_{t_n}(S_n(x)>\eps)\to0$. If $\sqrt n(t_n-t)$ is bounded, then $\limsup_n\sup_x\P_{t_n}(S_n(x)>\eps)<1$.
\end{enumerate}
Here the suprema are over all scores, which may depend on the model and on additional independent randomness. The statements
remain true if $S_n(x)$ is replaced by the maximum over a bounded number of scores $x$ and of functions $f$ with the stated property.
\end{proposition}

\begin{proof}
For each $n$ let $x$ be a score for which the supremum is almost attained. It is a function of the network, so by \eqref{eq:lln}
\[
  S_n(x)\le\int|f\cdot u|\,\muh_n(du)+o_{\P}(1).
\]
In (i) we have $f\cdot u=0$ for $\xi_t$-almost all $u$, because $u=\J\Pj u$ for the partition $\V_t$. By convexity of
$u\mapsto|f\cdot u|$ and \eqref{eq:sandwich} the same is true for every limit $\mu$ of $\muh_n$. So the integral tends to zero in
probability, and $S_n$ is bounded. In (ii) we have $\int|f\cdot u|\,d\xi_{t-}=0$. By Lemma~\ref{lem:sides} the integral tends to
zero if $\sqrt n(t_n-t)\to-\infty$, and for $r_n=t-A/\sqrt n$ with a fixed large $A$ we get
$\liminf_n\P_{r_n}(S_n(x)\le\eps)\ge\frac12$ for every sequence of scores. By Lemma~\ref{lem:transfer} the probability of failure
is bounded below also at $t_n$ if $\sqrt n(t_n-t)$ is bounded. For a bounded number of pairs $(x,f)$ the integrals refer to the same
law $\muh_n$, so all of them are small at the same time.
\end{proof}

\subsection{Hiding fewer than \texorpdfstring{$\sqrt n$}{root n} stars}\label{subsec:hide}

We now turn to the positive results at and to the right of $t$. Let $f$ have a non-zero mean on some class of $\V_t$. An estimator
that could see the marks $\mathcal Z$ would use the posterior vectors $U_i$. We show that it can use instead posterior vectors
computed from simulated marks. To compare the two, we need observations that neither of them has used, and these must be
concealed in a network of the original law.

Fix $\gamma>0$ and let
\begin{equation}\label{eq:bias}
  \mathsf b_a=\sum_{b,j}c_b\,W_b(p,\dots,e_a\text{ in slot }j,\dots,p),\qquad\omega_a=e^{\gamma\mathsf b_a},\qquad
  M=\lfloor n^{3/8}\rfloor .
\end{equation}
To a network of density $r_n$ add the following. Given the labels, choose successively $M$ distinct centres, each with probability
proportional to $\omega_{\sigma_i}$ among the remaining vertices. For each centre $i$, each $b$ and each slot $j$ add independent
relations in which $i$ fills slot $j$, with null rate $\gamma c_b$, uniformly random other members and true likelihood ratio $W_b$.
Let $J'$ be uniform in $\{1,\dots,M\}$, and let $\mathcal H_1$ consist of the network, the first $J'-1$ centres with their added
stars, $J'$, and $z$.

\begin{lemma}\label{lem:hide}
From a network of density $r_n$ alone one can produce, using independent randomness, a random object $\mathcal H_1'$ whose
underlying network, with the added relations included, is the given one, and such that the joint laws of
$(\mathcal H_1',\sigma,\mathcal Z)$ and $(\mathcal H_1,\sigma,\mathcal Z)$ have total variation distance $o(1)$.
\end{lemma}

\begin{proof}
Fix the labels and $J'=j+1$. Let $S$ be the set of the first $j$ centres and $k_S(I)$ the number of members of $I$ in $S$. With the
added relations included, the count at $(b,I)$ has mean
\begin{equation}\label{eq:merged}
  \frac{nc_bW_b(\sigma_I)}{(n)_{k_b}}\big(r_n+\gamma k_S(I)\big).
\end{equation}
Average over $S$ and compare with the original network. With an independent copy $T$ of $S$, the second moment of the density is
\[
  \E_{S,T}\exp\Big\{\sum_{b,I}\frac{\gamma^2nc_bW_b(\sigma_I)}{r_n(n)_{k_b}}k_S(I)k_T(I)\Big\}
  \le e^{Cj^2/n}\,\E_{S,T}\,e^{C|S\cap T|}=1+O(M^2/n).
\]
Equal slots contribute multiples of $|S\cap T|$ and different slots at most $Cj^2/n$; given $S$, each centre of $T$ lies in
$S$ with probability at most $Cj/n$. So including the added relations changes the joint law of the labels and the network by
$o(1)$ in total variation.

It remains to recover the centres and their stars. Given the labels and the merged network $G'$, the ordered list of centres has
probability proportional to
\[
  \prod_{h\le j}\frac{\omega_{\sigma_{i_h}}}{\sum_{i\ne i_1,\dots,i_{h-1}}\omega_{\sigma_i}}\;
  \exp\Big\{-\gamma\sum_{i\in S}\mathsf b_i^{(n)}\Big\}\prod_{b,I}\Big(1+\frac{\gamma k_S(I)}{r_n}\Big)^{G'_{b,I}},
\]
where $\mathsf b_i^{(n)}$ is the sum in \eqref{eq:bias} with averages over tuples of other vertices in place of averages over $p$.
Since $|\mathsf b_i^{(n)}-\mathsf b_{\sigma_i}|\le C(|\hat p-p|+1/n)$, with $\hat p$ the label frequencies, the logarithm of the first
two factors is constant up to $O(M|\hat p-p|+M^2/n)=o_{\P}(1)$. This is the reason for the choice of $\omega$. So we may sample the
list with probability proportional to the last product alone, which depends only on $G'$. Given the list, each relation at $I$ is
assigned to the original network or to one of the centres among its members with probabilities proportional to $r_n$ and
$\gamma$; this does not involve the labels. The marks are conditionally independent of everything given the labels.
\end{proof}

Total variation distance $\delta$ between joint laws bounds the mean total variation distance of conditional laws by $2\delta$. So
statements about posteriors given $\mathcal H_1$ and $\mathcal Z$, including those about samples from these posteriors, may be
proved in either experiment. In particular \eqref{eq:lln}, \eqref{eq:sandwich} and Lemma~\ref{lem:sides} hold for $\mathcal H_1$ in
place of the network.

\subsection{Two posteriors agree on visible classes}\label{subsec:align}

Given $\mathcal H_1$, let $\mathcal Z'$ be sampled from the conditional law of $\mathcal Z$, independently of $\mathcal Z$, of the labels
and of all other data. Let $U_i=U_i(\mathcal H_1,\mathcal Z)$ be the posterior vectors given $(\mathcal H_1,\mathcal Z)$, and let
$U_i'=U_i(\mathcal H_1,\mathcal Z')$ be the same functions with $\mathcal Z'$ in place of $\mathcal Z$. So $U_i'$ is what the posterior would
be if $\mathcal Z'$ were the true marks. Let $\lambda$ be a limit in distribution of the joint empirical law of the pairs $(U_i,U_i')$.

\begin{lemma}\label{lem:align}
If both marginals of $\lambda$ equal $\xi_t$ almost surely, then almost surely there is a permutation $\varpi$ of the classes of $\V_t$
with $\Pj u'=\varpi\,\Pj u$ for $\lambda$-almost all $(u,u')$.
\end{lemma}

\begin{proof}
Let $\mathcal D$ be the next centre $i_{J'}$ with its added star. By the chain rule and the choice of $J'$, the mutual information
between $\mathcal D$ and $\mathcal Z$ given $\mathcal H_1$ is at most the mutual information between $\mathcal Z$ and all data divided by
$M$, hence at most $2n^{1/4}\log q/M=o(1)$. So the predictive law of $\mathcal D$ given $(\mathcal H_1,\mathcal Z)$ differs by $o(1)$ in mean
total variation from the one given $\mathcal H_1$ alone. Since $(\mathcal H_1,\mathcal Z')$ has the same law as $(\mathcal H_1,\mathcal Z)$, this
is also true if $\mathcal Z'$ is inserted for $\mathcal Z$ in the first law. So the two predictive laws differ by $o(1)$.

Compare the generating functions of the star on the event that the next centre is $i$. These events are disjoint for different $i$, so
the sum over $i$ of the absolute differences is at most twice the total variation distance. Given the first posterior, the centre is
$i$ with probability close to $\sum_a\omega_aU_{i,a}\big/(n\,\omega\cdot p)$. Use weights
$x_{b,j,\bm l}=\eta_{b,j}\cdot\bigotimes_l(U_l,U_l')$ on the other members, with small non-negative arrays $\eta_{b,j}$. As in the proof of
Lemma~\ref{lem:passes} the labels of the members may be replaced by their posterior vectors. In the limit we get, for
$\lambda$-almost all $(u,u')$ and all $\eta$,
\begin{equation}\label{eq:twoexp}
  \sum_a\omega_au_a\,e^{-\gamma\,\eta\cdot\bm d_a}=\sum_a\omega_au'_a\,e^{-\gamma\,\eta\cdot\bm d'_a},
\end{equation}
where
\begin{equation}\label{eq:dalign}
  \bm d_a=\Big(c_b\int W_b(u_1,\dots,e_a\text{ in slot }j,\dots)\bigotimes_{l\ne j}(u_l,u'_l)\,
      \prod_{l\ne j}\lambda(du_l,du'_l)\Big)_{b,j}
\end{equation}
and $\bm d'_a$ is the same with $W_b$ evaluated at the vectors $u'_l$. Equation \eqref{eq:twoexp} is a closed condition, and by
Lemma~\ref{lem:hide} it also holds when $\mathcal H_1$ is produced from a network.

Under both marginals $u=\J\Pj u$ for the partition $\V_t$. The components of $\bm d_a$ with all leaves in the first block are
$c_b\bar W_b(e_A,\mathsf C,\dots,\mathsf C)$ for $a\in A$, lifted to labels, with $\mathsf C=\int(\Pj u)(\Pj u)\T d\xi_t$; as after
\eqref{eq:dA}, they distinguish exactly the classes of $\V_t$. The same is true for $\bm d'_a$. Moreover, if $\bm d_a=\bm d'_{a'}$, then
summing all leaf coordinates over the first block gives $\mathsf b_a=\mathsf b_{a'}$, hence $\omega_a=\omega_{a'}$; in particular
$\omega$ is constant on classes. By the linear independence of exponentials, the two sides of \eqref{eq:twoexp} define the same measure on
exponents. Since
$\int u_a\,d\lambda=p_a>0$, there is a bijection $\varpi$ of classes such that $\bm d_a=\bm d'_{a'}$ for $a\in A$, $a'\in\varpi(A)$, and
$(\Pj u')_{\varpi(A)}=(\Pj u)_A$.
\end{proof}

\begin{proposition}\label{prop:possible}
Let $f$ have a non-zero mean on some class of $\V_t$, and let $t_n\to t$. There is an $\eps_0>0$ such that for $0<\eps\le\eps_0$
\begin{align*}
  \lim_n\,\sup_x\P_{t_n}(S_n(x)>\eps)&=1&&\text{if }\sqrt n(t_n-t)\to+\infty,\\
  \liminf_n\,\sup_x\P_{t_n}(S_n(x)>\eps)&>0&&\text{if }\sqrt n(t_n-t)\text{ is bounded.}
\end{align*}
\end{proposition}

\begin{proof}
Let $\bar f_A$ be the class means of $f$ for $\V_t$, let $\mathsf C$ be as above, choose $d\in[0,1]^{|\V_t|}$ with
$b_*=\min_\varpi|d\cdot\varpi(\mathsf C\bar f)|>0$, and let $\eps_0<b_*$. The estimator knows the model. From the network it
produces $\mathcal H_1'$, which contains $z$, by Lemma~\ref{lem:hide}, samples $\mathcal Z'$ from the conditional law given $\mathcal H_1'$, and
returns $x_i=d\cdot\Pj U_i'$. The marks $\mathcal Z$ are used in the analysis only. By \eqref{eq:lln} for the first posterior, with the weights
$\Pj U_i'$,
\[
  \frac1n\sum_if(\sigma_i)\,\Pj U_i'=\frac1n\sum_i(f\cdot U_i)\,\Pj U_i'+o_{\P}(1).
\]
Suppose that the joint empirical law of $(U_i,U_i')$ has a limit whose marginals equal $\xi_t$. By Lemma~\ref{lem:align} the limit of the
right side is $\varpi(\mathsf C\bar f)$ for some $\varpi$, and $S_n(x)$ has a limit of size at least $b_*$.

If $\sqrt n(t_n-t)\to\infty$, Lemma~\ref{lem:sides} shows that both marginals converge to $\xi_t$, and the first claim follows. Next
we claim that
\[
  \lim_{A\to\infty}\limsup_{n\to\infty}\P_{t+A/\sqrt n}\big(S_n(x)\le\eps\big)=0 .
\]
If not, there are $A_j\to\infty$ and $n_j\to\infty$ with $A_j/\sqrt{n_j}\to0$ along which the probability of failure is bounded below. But
then $\sqrt{n_j}(t+A_j/\sqrt{n_j}-t)\to\infty$, and the first claim, which holds along subsequences, gives a contradiction. So for a
fixed large $A$ the probability of success at $t+A/\sqrt n$ is at least $\frac12$ for large $n$. By Lemma~\ref{lem:transfer} it is bounded
below at every $t_n$ with $\sqrt n(t_n-t)$ bounded. For each $n$ the independent randomness of the estimator can be fixed without
decreasing the probability of success.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:recovery} and \ref{thm:window}]
For Poisson networks, part (a) of Theorem~\ref{thm:recovery} was proved in Section~\ref{sec:learning}; parts (b) and (c) are
Propositions~\ref{prop:impossible} and \ref{prop:possible} with $t_n=t$. Theorem~\ref{thm:window}(i) is Theorem~\ref{thm:rate}
together with \eqref{eq:mutual}, and (ii) is contained in the two propositions. The transfer to simple networks is
Lemma~\ref{lem:simple}.
\end{proof}

We record two consequences. First, for $a\ne a'$ and $f=\one_a/p_a-\one_{a'}/p_{a'}$ the number $S_n(x)$ is, up to $o_{\P}(1)$, the absolute
difference of the mean scores of the vertices with label $a$ and with label $a'$. This $f$ has mean zero on every class that contains
both or none of the two labels. So two labels can be told apart with probability tending to one if and only if they lie in different
classes of $\V_{t-}$, that is, if and only if $t>T_{aa'}$ in \eqref{eq:Tpair}; and they can be told apart with probability bounded away
from zero if and only if they lie in different classes of $\V_t$.

Second, what is not visible at $t$ itself emerges continuously above $t$.

\begin{corollary}\label{cor:continuous}
Let $t>0$ and let $f$ have mean zero on every class of $\V_t$. Then
\[
  \lim_{s\downarrow t}\,\limsup_{n\to\infty}\,\sup_x\E_sS_n(x)=0 ,
\]
where $\E_s$ refers to the network of density $s$ and the suprema are over all scores, which may depend on the model and on $s$.
\end{corollary}

\begin{proof}
Fix $s>t$, and for each $n$ let $x$ be a score for which the supremum is almost attained. As in the proof of
Proposition~\ref{prop:impossible}, now at the density $s$, \eqref{eq:lln}, \eqref{eq:sandwich} and convexity give
\[
  S_n(x)\le\int|f\cdot u|\,\xi_s(du)+o_{\P}(1).
\]
As $S_n$ is bounded, the upper limit in the statement is at most this integral. When $s\downarrow t$ the integral tends to
$\int|f\cdot u|\,\xi_t(du)=0$, because the canonical law is right-continuous (Proposition~\ref{prop:canonical}(i)). The bound
passes to simple networks by Lemma~\ref{lem:simple}(iv).
\end{proof}

\section{The rate \texorpdfstring{$n^{-1/2}$}{} for the parameters of the quotient}\label{sec:rootn}

The estimates $\hat p$ and $\hat D$ of Theorem~\ref{thm:soft} are consistent, but their error is governed by the unspecified
speed at which $V_i$ approaches the left canonical law. We now use the vectors $V_i$ only to tell classes apart, and measure the
parameters on relations that were not used to compute them. Notation is as in Section~\ref{sec:learning}: the density is absorbed
in the tables $D_b$, and $\J,\Pj,\bar p,\bar D_b,m$ refer to $\V_{1-}$.

\begin{theorem}\label{thm:rootn}
There is a sequence of deterministic maps, depending only on $n$, which assign to a network an integer $\hat m$, a probability vector
$\hat p$ and tables $\hat D_b$ such that for every fixed model $\P(\hat m=m)\to1$ and, after a suitable permutation of the classes,
\begin{equation}\label{eq:rootn}
  \max_A|\hat p_A-\bar p_A|+\max_{b,\bm A}|\hat D_b(\bm A)-\bar D_b(\bm A)|=O_{\P}(n^{-1/2}).
\end{equation}
Conversely, for fixed $p$, $c_b$ and $W_b$ with $\Types\ne\emptyset$, and for any sequence of estimators, the set of densities $t>0$ at
which the left side of \eqref{eq:rootn} is $o_{\P}(n^{-1/2})$ is countable.
\end{theorem}

Why is a further idea needed? Suppose we classify the vertices by means of their hidden stars. Labels in the same class have slightly
different star intensities, because the vectors $V_i$ are only approximately what they should be, and these differences vanish at an
unknown rate. For pair interactions one can average over the label at one end point and use that the partition is equitable. For
relations of three or more vertices this leaves errors that are products of deviations at the other end points, as the following
example shows. Let four labels of equal probability have classes $A=(0,0,1,1)$, let $f=(-1,1,-1,1)$ and
$W_{abc}=4+A_a+A_b+A_c+\frac12(f_af_b+f_bf_c+f_cf_a)$. Averaged over the correct proportions in the class at one end point, but with
proportions $(\frac34,\frac14)$ at the two others, the entry with all classes $0$ becomes $4+\frac18$ instead of $4$. We avoid
such errors by measuring the star intensities at \emph{all} end points of a relation simultaneously and estimating the joint
distribution of these numbers.

\begin{proof}[Proof of the upper bound for a randomised estimator]
\step{Three batches.} Estimate the number of classes on the whole network. For $j=1,\dots,\lfloor\log_2n\rfloor$ let $\delta=2^{-j}$ and
split the relations independently into a training batch with probability $s=1-\delta$, a \emph{star batch} and a \emph{final batch},
each with probability $\delta/2$. In the star batch choose for each relation one of its slots uniformly as the centre. Take the
smallest $j$ for which Theorem~\ref{thm:soft}, applied to the training batch, returns the same number of classes as for the whole
network; if there is none, return a single class and tables that vanish. Since $\V_{s-}=\V_{1-}$ for $s<1$ close to $1$, there is a smallest $j_*$ with this property, and it is selected with
probability tending to one. We analyse the procedure with the fixed value $j_*$, without conditioning on its selection. Given the
labels the three batches are independent.

Training returns vectors $V_i\in\Delta_m$ and tables $\tilde D_b$ that approximate $s\bar D_b$. Let
$\hat{\mathsf C}=n^{-1}\sum_iV_iV_i\T$, $\mathsf M_a=n^{-1}\sum_{i:\sigma_i=a}V_i\T$, and let $\mathsf M$ be the $q\times m$ matrix
with rows $\mathsf M_a$. By \eqref{eq:soft}, after a permutation of the classes, $\hat{\mathsf C}$ converges to a positive definite
matrix and $\mathsf M-\J\hat{\mathsf C}=o_{\P}(1)$. Hence
\[
  \bm d_a=\Big(\frac{\delta}{2k_b}D_b(e_a\text{ in slot }j,\mathsf M,\dots,\mathsf M)\Big)_{b,j},\qquad
  \tilde{\bm d}_A=\Big(\frac{\delta}{2k_bs}\tilde D_b(e_A\text{ in slot }j,\hat{\mathsf C},\dots,\hat{\mathsf C})\Big)_{b,j}
\]
satisfy $\max_{a\in A}|\bm d_a-\tilde{\bm d}_A|=o_{\P}(1)$, and the limits of the $\tilde{\bm d}_A$ are distinct for distinct classes, as
after \eqref{eq:dA}. On a grid of mesh $1/n$ in the unit cube choose $\eta$ maximising
$\min_{A\ne A'}|\eta\cdot(\tilde{\bm d}_A-\tilde{\bm d}_{A'})|$ (if $m=1$, any $\eta$), and put $x_a=\eta\cdot\bm d_a$, $\tilde x_A=\eta\cdot\tilde{\bm d}_A$.
There is a constant $\epsilon>0$ such that with probability tending to one
\begin{equation}\label{eq:clusters}
  \min_{A\ne A'}|\tilde x_A-\tilde x_{A'}|>10\epsilon,\qquad\max_A\max_{a\in A}|x_a-\tilde x_A|<\epsilon .
\end{equation}
The estimator does not need to know $\epsilon$ or the numbers $x_a$. So we have $q$ unknown numbers $x_a$ in $m$ separated clusters; the
distances within a cluster tend to zero at an unknown rate.

\step{Moments.} For a relation $e$ of the star batch with centre $i$ in slot $j$ let $\mathsf w(e)\in[0,1]$ be the scalar product of
$\eta_{b,j}$ with the tensor product of the vectors $V_l$ of the other members. Put $\mathsf F_{i0}=1$ and
\[
  \mathsf F_{i\alpha}=\sum_{e_1,\dots,e_\alpha}\ \prod_{r=1}^\alpha\mathsf w(e_r),
\]
where the sum is over ordered $\alpha$-tuples of distinct relations with centre $i$. Given the labels and the training batch, the stars of
different centres are independent, and by the formula for factorial moments of Poisson processes
$\E\mathsf F_{i\alpha}=(x_i^\circ)^\alpha$ with $x_i^\circ=x_{\sigma_i}+O(1/n)$; the error comes from the exclusion of repeated vertices. With the
counts $Y_{b,I}$ of the final batch define
\begin{equation}\label{eq:empmoments}
  \hat{\mathsf S}_\alpha=\frac1n\sum_i\mathsf F_{i\alpha},\qquad
  \hat{\mathsf T}_{b,\bm\alpha}=\frac{2}{\delta n}\sum_{I=(i_1,\dots,i_k)}Y_{b,I}\prod_{j=1}^{k}\mathsf F_{i_j\alpha_j}.
\end{equation}
Here $\bm\alpha=(\alpha_1,\dots,\alpha_k)$ is a multi-index. These numbers estimate the moments $\mathsf S_\alpha$ and $\mathsf T_{b,\bm\alpha}$ of the discrete measures
\begin{equation}\label{eq:target}
  \mathsf S=\sum_ap_a\delta_{x_a},\qquad
  \mathsf T_b=\sum_{a_1,\dots,a_k}D_b(a_1,\dots,a_k)\prod_jp_{a_j}\ \delta_{(x_{a_1},\dots,x_{a_k})}.
\end{equation}
Measure the error in all moments with $\alpha$, respectively all $\alpha_j$, at most $\lfloor\log_2n\rfloor$ by
\[
  \mathcal D_n=\sum_\alpha\frac{2^{-\alpha}}{\alpha!}|\hat{\mathsf S}_\alpha-\mathsf S_\alpha|
   +\sum_b\sum_{\bm\alpha}\prod_j\frac{2^{-\alpha_j}}{\alpha_j!}\,|\hat{\mathsf T}_{b,\bm\alpha}-\mathsf T_{b,\bm\alpha}|.
\]
We claim that
\begin{equation}\label{eq:momrate}
  \mathcal D_n=O_{\P}(n^{-1/2}).
\end{equation}
Let $N_i$ be the size of the star of $i$. Then $\mathsf F_{i\alpha}\le\alpha!\,2^{N_i}$, and $N_i$ has bounded exponential moments. So the
standard deviation of $\hat{\mathsf S}_\alpha$ is at most $C\alpha!/\sqrt n$. For $\hat{\mathsf T}_{b,\bm\alpha}$ first fix the stars; the variance of the
Poisson sum has expectation at most $C\prod_j(\alpha_j!)^2/n$. Its conditional mean is an average, over tuples $I$, of products of
$\mathsf F_{i_j\alpha_j}$. The products for disjoint tuples are independent, and only a fraction $O(1/n)$ of all pairs of tuples
intersect, so its variance has the same bound. This takes into account that one star may enter many relations. Finally, replacing
$x_i^\circ$ by $x_{\sigma_i}$, tuples of distinct vertices by arbitrary tuples, and label frequencies by $p$ costs at most
$C^{1+|\bm\alpha|}(1+|\bm\alpha|)(1/n+|\hat p^{\rm lab}-p|)$ with the label frequencies $\hat p^{\rm lab}$. All these bounds are summable
against the weights, which proves \eqref{eq:momrate}.

\step{Fitting.} For $1\le K,H'\le\lfloor\log_2n\rfloor$ consider measures
\[
  \mathsf S'=\sum_lu_l\,\delta_{z_l},\qquad
  \mathsf T'_b=\sum_{l_1,\dots,l_k}v_{b,l_1\dots l_k}\,\delta_{(z_{l_1},\dots,z_{l_k})}
\]
with $K$ common nodes $z_l\in[0,H']$ and weights in $[0,H']$, all coordinates on a grid of mesh $n^{-2}$. Among all $K$, $H'$, nodes
and weights choose a minimiser of
\begin{equation}\label{eq:criterion}
  K+H'+\lfloor\sqrt n\rfloor\,\mathcal D_n\big((\hat{\mathsf S},\hat{\mathsf T}),(\mathsf S',\mathsf T')\big),
\end{equation}
where $\mathcal D_n(\cdot,\cdot)$ is the above distance with the moments of $(\mathsf S',\mathsf T')$ in place of the true ones. The true
measures \eqref{eq:target}, rounded to the grid, have $K=q$ and bounded $H'$, so the minimum is $O_{\P}(1)$. Therefore
$K+H'=O_{\P}(1)$, and the distance between the fitted and the true moments is $O_{\P}(n^{-1/2})$. Assign every node $z_l$ to the nearest
$\tilde x_A$ and add up the weights:
\[
  \hat p_A=\sum_{z_l\to A}u_l,\qquad\hat t_{b,\bm A}=\sum_{z_{l_1}\to A_1,\dots,z_{l_k}\to A_k}v_{b,l_1\dots l_k}.
\]

\step{Collisions inside a cluster do not matter.} We show that
\begin{equation}\label{eq:massrate}
  \hat p_A=\bar p_A+O_{\P}(n^{-1/2}),\qquad
  \hat t_{b,\bm A}=\bar D_b(\bm A)\prod_j\bar p_{A_j}+O_{\P}(n^{-1/2}).
\end{equation}
Given a tolerated probability of failure, we may assume that $K+H'$ is at most a constant and that \eqref{eq:clusters} holds. Then the
fitted and the true measures integrate every polynomial of bounded degree with bounded coefficients to the same value up to
$O_{\P}(n^{-1/2})$; the polynomial may depend on the data and on the labels. Apply this to $\prod_a(x-x_a)^2$, in one variable or in one of
the coordinates of $\mathsf T_b$. The true integral is zero, and at a node whose distance from all $\tilde x_A$ exceeds $2\epsilon$ the
polynomial is at least $\epsilon^{2q}$. Since weights are non-negative, such nodes carry a mass $O_{\P}(n^{-1/2})$. Now let $\chi_A$ be a smooth
function that is $1$ within distance $2\epsilon$ of $\tilde x_A$ and $0$ within distance $2\epsilon$ of the other centres. Interpolate it by
Newton's formula at all $x_a$ and at all fitted nodes within $2\epsilon$ of some centre, listing each point once. Divided differences are
derivatives at intermediate points divided by factorials, so the degree and the coefficients of the interpolating polynomial $Q_A$ are
bounded, \emph{independently of the distances between nodes in the same cluster}. We have $Q_A(x_a)=\one_{\{a\in A\}}$, and $Q_A$ is the
indicator of the assignment to $A$ at the inner nodes and bounded at the others. So
\[
  \hat p_A=\int Q_A\,d\mathsf S'+O_{\P}(n^{-1/2})=\int Q_A\,d\mathsf S+O_{\P}(n^{-1/2})=\sum_{a\in A}p_a+O_{\P}(n^{-1/2}),
\]
and with the products $\prod_jQ_{A_j}(x_j)$ we get the second statement in \eqref{eq:massrate}, because by definition of the
quotient
\[
  \sum_{a_1\in A_1,\dots,a_k\in A_k}D_b(a_1,\dots,a_k)\prod_jp_{a_j}=\bar D_b(\bm A)\prod_j\bar p_{A_j} .
\]
Equitability is not used here. Normalise $\hat p$ and divide.
\end{proof}

\begin{proof}[Derandomisation]
For each network consider all outcomes of the random choices with their probabilities. If the relations are unordered sets, the order in
which the members of each relation are listed is one of these choices. Define the distance between two outputs as $1$ if
the numbers of classes differ, and otherwise as the minimum over permutations of the left side of \eqref{eq:rootn}, with the two
outputs inserted, truncated at $1$. Return an output that is the centre of a ball of minimal radius with conditional probability at
least $2/3$. If more than $2/3$ of the conditional probability lies within $r$ of the truth, then the minimal radius is at most $2r$,
the ball meets the $r$-neighbourhood of the truth, and its centre is within $3r$ of the truth. Use \eqref{eq:rootn} for the randomised
estimator and Markov's inequality with $r=C/\sqrt n$.
\end{proof}

If the outputs of Theorems~\ref{thm:soft} and \ref{thm:rootn} are needed together, as in Theorem~\ref{thm:learning}, permute the classes
of the second output so that its distance from the first estimate of $(\bar p,\bar D)$ is minimal; if the two numbers of classes differ, return a
single class. Consider the permutation that is right for the $V_i$ in \eqref{eq:soft}. After the alignment it differs from one that is right
for \eqref{eq:rootn} by an automorphism of $(\bar p,\bar D)$, with probability tending to one, since all other permutations are at a
positive distance. As \eqref{eq:rootn} does not change under automorphisms, \eqref{eq:soft} and \eqref{eq:rootn} hold for the same
permutation.

\begin{proof}[Proof of the converse]
On a ray of densities the quotient determines
\[
  \sum_b\bar D_b(\bar p,\dots,\bar p)=t\,\varkappa,\qquad\varkappa=\sum_bc_bW_b(p,\dots,p)>0 .
\]
An estimator with error $o_{\P}(n^{-1/2})$ at $t$ yields an estimator $\hat\tau_n$ of $t\varkappa$ with the same property. Let $\mathcal K$ be
a compact interval of positive densities. Given the labels, the divergence of the network of density $t$ from that of density $s$ is at
most $Cn(t-s)^2$ for $s,t\in\mathcal K$. Choose $h>0$ such that the total variation distance is at most $\frac13$ when
$\sqrt n|t-s|\le h$. For $N\in\N$ let $E_N$ be the set of all $t\in\mathcal K$ with
$\P_t(|\hat\tau_n-t\varkappa|\le h\varkappa/(8\sqrt n))\ge0.9$ for all $n\ge N$. If $E_N$ were infinite it would contain two points
$s\ne t$ so close that $n=\lfloor h^2/(t-s)^2\rfloor\ge N$. Then $\frac h2\le\sqrt n|t-s|\le h$, the two events
$|\hat\tau_n-t\varkappa|\le h\varkappa/(8\sqrt n)$ and $|\hat\tau_n-s\varkappa|\le h\varkappa/(8\sqrt n)$ are disjoint, and the total
variation distance is at least $0.8$, a contradiction. All exceptional densities in $\mathcal K$ lie in $\bigcup_NE_N$. Let
$\mathcal K$ run through countably many intervals.
\end{proof}

\section{Accuracy, successive thresholds, and what remains invisible}\label{sec:limits}

This section collects consequences of the previous ones. We determine the largest fraction of vertices that can be classified
correctly, compute a family of models in which the visible classes double at each of $r$ densities, derive the Kesten--Stigum bound for
general graphs, and show that every model has refinements that cannot be detected in a network. The last subsection contains an example in which a critical network reveals its model
without revealing anything about its vertices.

\subsection{The fraction of correctly classified vertices}

Let $m$ be the number of classes of $\V_{t-}$. For an estimator with values $\hat c_i\in[m]$ let $\mathsf A_n$ be the maximum, over
all bijections $\varpi$ from $[m]$ to the classes of $\V_{t-}$, of the fraction of vertices for which $\varpi(\hat c_i)$ is the class
of $\sigma_i$. With the projection $\Pj$ to the classes of $\V_{t-}$ put
\begin{equation}\label{eq:acc}
  \mathsf a_-=\int\max_A(\Pj u)_A\,\xi_{t-}(du),\qquad \mathsf a_+=\int\max_A(\Pj u)_A\,\xi_t(du).
\end{equation}

\begin{theorem}\label{thm:accuracy}
\begin{enumerate}
\item There is a sequence of deterministic estimators, depending on $n$ only, such that for every fixed model the returned number of
  classes is $m$ with probability tending to one and $\mathsf A_n\to\mathsf a_-$ in probability.
\item For every $\eps>0$, with suprema over all estimators, which may depend on the model,
\[
  \sup\,\P(\mathsf A_n>\mathsf a_++\eps)\to0,\qquad\limsup_n\,\sup\,\P(\mathsf A_n>\mathsf a_-+\eps)<1 .
\]
\end{enumerate}
\end{theorem}

If $F$ is differentiable at $t$, which is the case for all but countably many $t$, then $\xi_{t-}=\xi_t$ by
Theorem~\ref{thm:least}. So one algorithm that does not know the model attains the best possible accuracy for every model at all these
densities.

If the signal is strong, estimators that know the model and are optimal were constructed in \cite{MNS16} for two symmetric communities and in
\cite{CS20,CS21} for larger numbers, also without symmetry. For symmetric models this was done in \cite{GuP23a} under conditions that make the
fixed point unique. For the symmetric block model with at least three communities Q.~Gu \cite[Theorem~1.1]{Gu27} independently found the limit of the
optimal expected accuracy at every density. This includes the densities with $\xi_{t-}\ne\xi_t$, for which Theorem~\ref{thm:accuracy}
gives only bounds: there one of the maximisers is selected by a Gaussian process, and the limit is the mean accuracy of the selected law.
If there are exactly two maximisers, each of them is selected with probability $\frac12$.

\begin{proof}
(ii) Take the posterior vectors $U_i$ of Section~\ref{sec:critical}, which use in addition a few marks. By \eqref{eq:lln}, for each of
the finitely many $\varpi$ the fraction of correct labels is $n^{-1}\sum_i(\Pj U_i)_{\varpi(\hat c_i)}+o_{\P}(1)$, which is at most
$\int\max_A(\Pj u)_A\,\muh_n(du)+o_{\P}(1)$. The integrand is convex, so \eqref{eq:sandwich} gives the first claim. For the second, use
Lemma~\ref{lem:sides} at the density $t-A/\sqrt n$ with a large constant $A$ and return to $t$ with Lemma~\ref{lem:transfer}.

(i) Apply the estimator of Theorem~\ref{thm:soft} to the network induced by the first $N=n-\lfloor n^{3/4}\rfloor$ vertices, let
$\hat c_i$ be the position of the largest coordinate of $V_i$, with any fixed rule for ties, and $\hat c_i=1$ for $i>N$. The network on
$N$ vertices is a Poisson network with the densities
\[
  t_b=t\,\frac{(N-1)_{k_b-1}}{(n-1)_{k_b-1}}=t\big(1-(k_b-1)n^{-1/4}(1+o(1))\big),
\]
so \eqref{eq:soft} holds by Remark~\ref{rem:arrays}. Add marks $\mathcal Z$ as in Section~\ref{sec:critical} and let $U_i$ be the posterior
vectors given this network and the marks. Their empirical law converges to $\xi_{t-}$. Indeed, by thinning, the network lies between two
networks with common densities $r_N^\pm$ for which $\sqrt N(r_N^\pm-t)\to-\infty$; Lemma~\ref{lem:sides} applies to both, and by
\eqref{eq:lln} every limit $\mu$ satisfies $\xi_{t-}\pe\mu\pe\xi_{t-}$.

Let $U_i^*=\Pj U_i$, and let $\mathsf C$ be the matrix \eqref{eq:nu}. After a permutation of the classes, the averages of
$V_iV_i\T$, of $V_i(U_i^*)\T$ and of $U_i^*(U_i^*)\T$ over $i\le N$ all converge to $\mathsf C$ in probability: the first two by
\eqref{eq:soft} and, for the second, \eqref{eq:lln}, since $V_i$ is a function of the network. Hence
$N^{-1}\sum_i|V_i-U_i^*|^2\to0$, and by \eqref{eq:lln}, now with the weights $\one_{\{\hat c_i=A\}}$,
\[
  \mathsf A_n\ge\frac1N\sum_{i\le N}(U_i^*)_{\hat c_i}-o_{\P}(1)=\frac1N\sum_{i\le N}\max_AV_{i,A}-o_{\P}(1)\longrightarrow\mathsf a_- .
\]
For every permutation the same computation gives the upper bound $\mathsf A_n\le\mathsf a_-+o_{\P}(1)$.
\end{proof}

The reason for passing to a slightly sparser network is that $V_i$ may have two equal largest coordinates with positive probability, and at
a critical density a fixed rule for ties could be correlated with the labels in an unfavourable way. If $F$ is differentiable at $t$, this is not
necessary: then $\xi_{t-}=\xi_t$, the posterior vectors $U_i$ of the whole network have empirical laws converging to $\xi_t$ by
\eqref{eq:sandwich}, and the computation above applies with $N=n$ to the vectors $V_i$ of Theorem~\ref{thm:learning} themselves.

\subsection{Classes that double at each threshold, and the Kesten--Stigum bound}\label{subsec:doubling}

Let $q=2^r$, index the labels by $x\in\{-1,1\}^r$, let $p$ be uniform, and consider pair interactions with
\begin{equation}\label{eq:doubling}
  B_{xy}=\prod_{k=1}^r(1+\lambda_kx_ky_k),\qquad1>|\lambda_1|>\dots>|\lambda_r|>0 .
\end{equation}
Every vertex has mean degree $t$, whatever its label. Put $t_k=\lambda_k^{-2}$, $t_0=0$, $t_{r+1}=\infty$, and let $\mathcal P_j$ be the
partition of the labels according to their first $j$ coordinates.

\begin{proposition}\label{prop:doubling}
If $t_j<t\le t_{j+1}$, then $\V_{t-}=\V_t=\mathcal P_j$.
\end{proposition}

So exactly $2^j$ classes are visible. Their relative intensities are given by the product over $k\le j$ in \eqref{eq:doubling}, and the other
coordinates leave no trace in the message laws. The proof uses an inequality for binary experiments, which will be needed again for the
block model with two communities.

\begin{lemma}\label{lem:binary}
Let $X_1,\dots,X_N$ be the posterior means of a fair random sign $y$ obtained from $N$ experiments that are independent given $y$, each
invariant in law under the simultaneous change of sign of $y$ and $X_i$. Let $X$ be the posterior mean given all of them. Then
$\E X^2\le\sum_i\E X_i^2$, and the inequality is strict if with positive probability two of the $X_i$ differ from $0$ and $\pm1$.
\end{lemma}

\begin{proof}
Let $N=2$. With respect to the product of the marginal laws, the joint law of $(X_1,X_2)$ has density $1+X_1X_2$, and
$X=(X_1+X_2)/(1+X_1X_2)$. By symmetry, averaging over the sign of $X_1$,
\[
  \E X^2=\E\frac{X_1^2+X_2^2-2X_1^2X_2^2}{1-X_1^2X_2^2}
   =\E X_1^2+\E X_2^2-\E\frac{X_1^2X_2^2\,(2-X_1^2-X_2^2)}{1-X_1^2X_2^2},
\]
where $X_1,X_2$ on the right are independent and both fractions are read as $1$ if $X_1^2=X_2^2=1$. Iterate.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:doubling}]
Let $x_k$ also denote the $k$th coordinate as a function on labels. Then $Bp=\one$ and $BD_px_k=\lambda_kx_k$. The canonical laws are
unique, hence invariant under all changes of signs of coordinates, and so are the partitions $\V_{t-}$ and $\V_t$. As the group
$\{-1,1\}^r$ acts on the labels by translations, each of the two partitions consists of the cosets of a subgroup.

\step{Upper bound.} Let $t\le t_l$. We show that changing the sign of the coordinate $l$ maps every class of $\V_t$ to itself. Let
$\sigma=(x',y)$ with $y=x_l(\sigma)$ and $x'$ the other coordinates, let $U$ be the message with law $\xi_t$, and let $X=\E[y\mid U,x']$ and
$\alpha(x')=\E[X^2\mid x']$. Consider the root experiment that reproduces $\xi_t$, with the additional information $x'$ at the root. Since
$Bp=\one$, the number of messages is $\Pois(t)$ independently of the label. A child with label $(x'',y'')$ is attached with intensity
proportional to $b(x',x'')(1+\lambda_lyy'')$, where $b$ is the product over $k\ne l$ in \eqref{eq:doubling}. Its message alone gives the posterior
mean
\[
  X_i=\lambda_l\,\E\big[\E[y''\mid U_i,x'']\,\big|\,U_i,x'\big],\qquad\text{so}\qquad
  \E[X_i^2\mid x']\le\lambda_l^2\sum_{x''}2^{-(r-1)}\,b(x',x'')\,\alpha(x'')
\]
by Jensen's inequality. Given $x'$ the experiments are independent given $y$ and invariant under the change of sign. By
Lemma~\ref{lem:binary}, $\alpha(x')\le t\lambda_l^2\,2^{-(r-1)}\sum_{x''}b(x',x'')\alpha(x'')$, strictly if $\alpha(x')>0$, because then two messages with
$X_i\ne0$ occur with positive probability and $|X_i|\le|\lambda_l|<1$. Average over $x'$: since $2^{-(r-1)}\sum_{x'}b(x',x'')=1$ and
$t\lambda_l^2\le1$, we conclude $\alpha=0$. Therefore $u$ is invariant under the change of sign of the coordinate $l$ for $\xi_t$-almost all $u$, and so
is $Bu$.

\step{Lower bound.} Let $t>t_k$ and suppose that the mean of $x_k$ vanishes on every class of $\V=\V_{t-}$. The step measure of
$\xi_{t-}$ is $t\,\xi_{t-}(dw)\otimes\delta_B$. For $C=D_{w_m}B\cdots D_{w_1}B$ with $w_i\in\supp\xi_{t-}\subset\im\J$ we have $Cp\in\im\J$, hence
$x_k\T Cp=0$. So
\[
  (\one\T Cp)\,(x_k\T CD_px_k)=(\one\T Cp)\,(x_k\T CD_px_k)-(\one\T CD_px_k)\,(x_k\T Cp)
\]
is a combination of $2\times2$ minors of $C$. As $\one\T Cp\ge c|C|$, this gives $\omega(C)\ge c\,(x_k\T CD_px_k)^2/\one\T Cp$. The $w_i$ are
independent with mean $p$, so $\E\,x_k\T CD_px_k=\lambda_k^m$ and $\E\,\one\T Cp=1$, and by the Cauchy--Schwarz inequality
\[
  \int\omega(C)\,d\Gamma_{\xi_{t-}}^{\otimes m}\ge c\,t^m\,\frac{(\E\,x_k\T CD_px_k)^2}{\E\,\one\T Cp}=c\,(t\lambda_k^2)^m .
\]
This contradicts Lemma~\ref{lem:stable}. So $x_k$ has a non-zero mean on some class.

\step{Conclusion.} On the cosets of a subgroup a character is either constant on each coset or has mean zero on each coset. So for $t>t_j$ the functions
$x_1,\dots,x_j$ are constant on the classes of $\V_{t-}$, which is therefore finer than or equal to $\mathcal P_j$. For $t\le t_{j+1}$ the upper bound,
applied to all $l>j$, shows that $\V_t$ is coarser than or equal to $\mathcal P_j$. Since $\V_t$ is finer than or equal to $\V_{t-}$, all three
coincide.
\end{proof}

The argument for the lower bound is general and gives the Kesten--Stigum bound for graph models with one type of edge.

\begin{proposition}\label{prop:KSgeneral}
Let the relations be pairs of one type with the table $B$, and let $x\ne0$ be a function on the labels with $BD_px=\lambda x$, $\lambda\ne0$. Let $\rho$ be the
largest eigenvalue of $BD_p$. If $t>\rho/\lambda^2$, then $x$ has a non-zero mean on some class of $\V_{t-}$.
\end{proposition}

\begin{proof}
Suppose that the mean of $x$ vanishes on every class of $\V_{t-}$. As in the proof of Proposition~\ref{prop:doubling}, now with $x$ in place of $x_k$, we get
$\omega(C)\ge c\,(x\T CD_px)^2/\one\T Cp$ for $C=D_{w_m}B\cdots D_{w_1}B$ with $w_i\in\supp\xi_{t-}$. If the $w_i$ are independent with law $\xi_{t-}$, their
mean is $p$, so $\E\,x\T CD_px=\lambda^m\sum_ap_ax_a^2$ and $\E\,\one\T Cp=\one\T(D_pB)^mp\le C'\rho^m$. By the Cauchy--Schwarz inequality
$\int\omega(C)\,d\Gamma_{\xi_{t-}}^{\otimes m}\ge c'(t\lambda^2/\rho)^m$, which contradicts Lemma~\ref{lem:stable}.
\end{proof}

So differences in the direction $x$ become visible at the latest at the density $\rho/\lambda^2$; for efficient algorithms above such densities see
\cite{BLM18,AS18}. They may become visible earlier, and Section~\ref{sec:symmetric} shows that in the symmetric block model with at least five communities they always do.

\subsection{Undetectable refinements}\label{subsec:refine}

Two sequences of probability laws are mutually \emph{contiguous} if every sequence of events whose probability tends to zero under one of them has
the same property under the other.

\begin{proposition}\label{prop:refine}
Let $\theta$ be a model and $t>0$. Split each label $a$ into finitely many labels $(a,r)$ with arbitrary positive conditional probabilities, at least one of them into more than one.
There is an $s_0>0$ such that for $0<|s|<s_0$ there is a model $\theta_s$ on the new labels, whose tables differ by at most $|s|$ from those of $\theta$, with the following
properties at the density $t$.
\begin{enumerate}
\item No two of the new labels with the same parent $a$ are twins. If every label is split into more than one, one can choose $\theta_s$ without any twins.
\item The joint laws of the parent labels and the network under $\theta$ and $\theta_s$ are mutually contiguous. If some arity is at least three, one can
  choose $\theta_s$ such that their total variation distance tends to zero.
\item For every function $f$ of the new labels with conditional mean zero given the parent label, and every score $x$ that depends on the network and on the parent
  labels, $\E S_n(x)\to0$ under $\theta_s$. The partitions $\V_{t-}$ and $\V_t$ of $\theta_s$ consist of the preimages of the classes of the corresponding
  partitions of $\theta$.
\end{enumerate}
\end{proposition}

Here $s_0$ depends on $t$: at a fixed $s$ and a sufficiently large density the new labels become visible, by Theorem~\ref{thm:partition}(ii). The proposition shows that the number of
labels cannot be estimated consistently, even in the class of models without twins. What can be estimated is the number of classes of $\V_{t-}$.

\begin{proof}
It suffices to treat Poisson networks, because simple networks are, up to an error $o(1)$ in total variation, functions of them (Lemma~\ref{lem:simple}).
Choose numbers $w_{(a,r)}\in[-1,1]$ that are distinct for distinct $r$ and fixed $a$ and have conditional mean zero given $a$; so $w=0$ for
labels that are not split. If all labels are split, choose all these numbers distinct. Pick one type $b$, of arity $k$; of arity at least three, if possible. Replace $W_b$ by
\begin{equation}\label{eq:perturb}
  W_b(a_1,\dots,a_k)+s\prod_{j=1}^kw_{(a_j,r_j)}
\end{equation}
and do not change the other tables. This is positive for small $s$. If two new labels have parents that are equal or twins, their slices in the first slot differ by
$s$ times the difference of their numbers $w$ times a product over the other slots that does not vanish identically. If the parents are not twins, neither are the new labels for small $s$. This proves (i).

\step{Second moments.} Fix the parent labels, let $\P_0$ be the law of the network under $\theta$, and let $L_s$ be the density of its law under $\theta_s$ with
respect to $\P_0$. It is an average, over the indices $r$, of products of Poisson densities, hence an entire function of $s$. If $\sigma,\tau$ are two
independent samples of the new labels given the parent labels and $X_i=w_{\sigma_i}w_{\tau_i}$, then for complex $s$
\begin{equation}\label{eq:entire}
  \E_0|L_s|^2=\E_{\sigma,\tau}\exp\Big\{|s|^2\sum_I\frac{ntc_b}{(n)_k\,W_b(a_I)}\prod_{i\in I}X_i\Big\}.
\end{equation}
Group the tuples $I$ according to the parent labels of their members. Up to the terms with repeated indices, which are $O(n^{k-1})$ in number, the sums over the
members factorise, and the exponent is at most
\[
  C|s|^2\Big(1+\frac1n\sum_a\Big(\sum_{i:\,a_i=a}X_i\Big)^2\Big)
\]
in absolute value. The $X_i$ are independent, bounded and centred. By Hoeffding's inequality there is an $s_0>0$ such that
$\E_0|L_s|^2\le C$ for $|s|\le s_0$. So events whose probability tends to zero under $\theta$ have the same property under $\theta_s$. If $k\ge3$, the second moment of the sum
over $I$ in \eqref{eq:entire} is $O(n^{2-2k}\cdot n^k)\to0$, because in the product of two terms with different sets of members some $X_i$ appears exactly once. By uniform
integrability $\E_0L_s^2\to1$, and the total variation distance tends to zero.

\step{The reverse direction.} Let $0<s_1<s_2<s_0$ and suppose that along a subsequence there are events $E_n$ that depend on the parent labels and the network with
$\P_0(E_n)\ge c>0$ and $\P_{s_1}(E_n)\to0$. For $s_1<s<s_2$ consider the following randomised operation. Keep each relation of type $b$ with probability
$s_1/s$, and add independent relations of type $b$ with $1-s_1/s$ times the rate of $\theta$, which depends on the parent labels only. It maps $\P_s$ to $\P_{s_1}$ and $\P_0$ to
itself. So there are functions $0\le g_{n,s}\le1$ of the parent labels and the network with $\E_0g_{n,s}\ge c$ and $\E_0[L_sg_{n,s}]\to0$, and therefore
\begin{equation}\label{eq:atzero}
  \liminf_n\P_0(L_s\le\eps)\ge c\qquad\text{for all }\eps>0,\ s_1<s<s_2 .
\end{equation}
By \eqref{eq:entire} and Cauchy's integral formula the random analytic functions $z\mapsto L_z$ are tight on the disc $|z|<s_0$ for locally uniform convergence. Let $\mathcal L$ be a
limit in distribution along a further subsequence. Then $\mathcal L(0)=1$, and \eqref{eq:atzero} gives $\P(\mathcal L(s)=0)\ge c$ for every $s\in(s_1,s_2)$. By Fubini's theorem $\mathcal L$
vanishes with positive probability on a set of positive length, although it is analytic and not identically zero. This contradiction proves contiguity for
$s>0$, and the case $s<0$ is the same.

\step{Parents hide their children.} Let $f$ be as in (iii), $|f|\le1$, and $\mathsf O=n^{-1}\sum_if(\sigma_i)f(\tau_i)$. Consider two independent samples $\sigma,\tau$ from the posterior law under
$\theta_s$ given the network and the parent labels. For $\eps>0$ the probability that $|\mathsf O|>\eps$ is at most
\[
  \P_s(L_s<e^{-cn})+e^{cn}\,\E_{\sigma,\tau}\Big[\one_{\{|\mathsf O|>\eps\}}\exp\Big\{s^2\sum_I\frac{ntc_b}{(n)_k\,W_b(a_I)}\prod_{i\in I}X_i\Big\}\Big],
\]
where now $\sigma,\tau$ are independent samples from the prior law. The first term is at most $e^{-cn}$. By Hoeffding's and the Cauchy--Schwarz inequality the second expectation is
exponentially small, if $s_0$ is decreased by the factor $\sqrt2$, and we choose $c$ small enough. Hence $\mathsf O\to0$ in probability, and
\[
  \big(\E S_n(x)^2\big)^2\le\Big(\frac1{n^2}\sum_{i,j}\E\,|\bra{f(\sigma_i)f(\sigma_j)}|\Big)^2\le\frac1{n^2}\sum_{i,j}\E\bra{f(\sigma_i)f(\sigma_j)}^2=\E\,\mathsf O^2\to0 .
\]
For an arbitrary function $f$ of the new labels let $\bar f$ be its conditional mean given the parent label. The scores $S_n(x)$ for $f$ and for $\bar f$ differ by $o_{\P}(1)$. By contiguity and
Theorem~\ref{thm:recovery}, $f$ has mean zero on all classes of a visible partition of $\theta_s$ if and only if $\bar f$ has mean zero on all classes of the corresponding partition of
$\theta$. Taking for $f$ differences of normalised indicators of two labels, we obtain the last claim.
\end{proof}

\subsection{Information that is not about vertices}\label{subsec:cycles}

At a splitting density a network may reveal parameters of the model that have no counterpart at the level of labels. Compare the block model with two equal communities and
edge probabilities $6/(n-1)$ inside and $2/(n-1)$ between communities with the homogeneous random graph with edge probability $4/(n-1)$. In the notation of \eqref{eq:doubling} the
first has $r=1$, $\lambda_1=\frac12$ and $t=4=t_1$. By Proposition~\ref{prop:doubling} it has only one visible class, and no estimator finds any trace of the communities, not even with a small
positive probability. Nevertheless the two models can be distinguished with probability tending to one.

To see this, count cycles. For fixed $L$ the numbers of cycles of lengths $3\le l\le L$ converge jointly to independent Poisson variables with means
\[
  \frac{4^l+2^l}{2l}\quad\text{and}\quad\frac{4^l}{2l}
\]
in the two models: the expected number is $(2l)^{-1}\tr(4B D_p)^l$ up to $o(1)$, and in the joint factorial moments overlapping cycles contribute $O(1/n)$. Weight each cycle of length $l$ with
$2^{-l}$. The means of the sums for the two models differ by $\sum_{l\le L}\frac1{2l}$, which tends to infinity with $L$, and the variances are of the same order as this difference. So a
threshold half way between the two means separates the models with error probabilities tending to zero if $L\to\infty$ slowly.

In Section~\ref{sec:contiguity} we show that for pair interactions such a phenomenon is confined to splitting densities, and that even there the network reveals nothing beyond the quotient $\theta/\V_{t+}$. In the example this is the model itself.

\section{Symmetric models}\label{sec:symmetric}

We specialise to models that are invariant under all permutations of the labels and prove Theorems~\ref{thm:sbm} and \ref{thm:higher}, except for the limit of large degrees,
which is the subject of Section~\ref{sec:dense}. Let $o=(1/q,\dots,1/q)$ be the uniform label law and $\Pi=I-\one\one\T/q$. For each $r$ in a finite set of arities there is one type of
relations; a set $I$ of $r$ vertices is joined with probability
\begin{equation}\label{eq:samecolour}
\begin{gathered}
  t\,d_r\,W_r(\sigma_I)\Big/\binom{n-1}{r-1},\qquad d_r>0,\qquad-\frac1{q^{r-1}-1}<\lambda_r<1,\\
  W_r(u_1,\dots,u_r)=1+\lambda_r\Big(q^{r-1}\sum_{a=1}^q\prod_{j=1}^ru_{j,a}-1\Big).
\end{gathered}
\end{equation}
So the probability is $td_r(1+(q^{r-1}-1)\lambda_r)/\binom{n-1}{r-1}$ if all labels in $I$ agree and $td_r(1-\lambda_r)/\binom{n-1}{r-1}$ otherwise, and a vertex has on average $td_r$ relations of arity
$r$, whatever its label. We normalise the null model in the same way, that is, $c_r=d_r/r$; compared with the null model of the introduction this changes $F$ by a linear function of $t$, which is the same for the model and its quotients, so the visible partitions do not change. The signs of the $\lambda_r$ may be different, and we assume that at least one of them is not zero. Put
\begin{equation}\label{eq:DKS}
  D_{\rm KS}=\sum_r(r-1)\,d_r\lambda_r^2,\qquad t_{\rm KS}=1/D_{\rm KS}.
\end{equation}

\subsection{One threshold}

\begin{proposition}\label{prop:onethreshold}
For the model \eqref{eq:samecolour} each of the partitions $\V_{t-}$, $\V_t$ consists either of one class or of $q$ classes. Moreover
\begin{align*}
  |\V_{t-}|=q&\iff F(t)>0,\\
  |\V_t|=q&\iff F'(t+)>0\iff\text{there is a fixed point $\mu\ne\delta_o$ at $t$ with $\Phi_t(\mu)\ge0$.}
\end{align*}
The number $t_*=\inf\{t:F(t)>0\}$ is positive and finite.
\end{proposition}

\begin{proof}
The canonical laws are unique, hence invariant under permutations of the labels, and so are the two partitions. This leaves only the two trivial partitions. The one-class
partition is equitable, and its quotient has the tables $W_r(o,\dots,o)=1$, so its function $F$ vanishes identically. Now use Theorem~\ref{thm:partition}: the one-class partition is the coarsest one with the required property if and only if
$F(t)=0$, respectively $F(t)=F'(t+)=0$. As $F$ is convex and non-negative with $F(0)=0$, the second condition is equivalent to $F'(t+)=0$.

We have $H(\mu)>0$ for $\mu\ne\delta_o$. Indeed, averaging $W_r$ over all but two slots gives $1+\lambda_r(q\,u_1\cdot u_2-1)$, so for some $c>0$
\begin{equation}\label{eq:Hlower}
  H(\mu)\ge c\int\Big(u_1\cdot u_2-\frac1q\Big)^2\mu(du_1)\mu(du_2)=c\,\Big\lVert\int(u-o)(u-o)\T\mu(du)\Big\rVert_F^2 .
\end{equation}
If $F'(t+)=H(\xi_t)>0$, then $\xi_t\ne\delta_o$ is a fixed point with potential $F(t)\ge0$. Conversely let $\mu\ne\delta_o$ be a fixed point with $\Phi_t(\mu)\ge0$. As for \eqref{eq:supportt}, we get $F(s)\ge\Phi_t(\mu)+(s-t)H(\mu)$ for $s>t$. If $F(t)=0$ this implies
$F'(t+)\ge H(\mu)>0$, and if $F(t)>0$ then $F'(t+)>0$ by convexity.

For small $t$ the operator $K_t$ is a contraction by Lemma~\ref{lem:linear}, $\delta_o$ is its only fixed point and $F(t)=\Phi_t(\delta_o)=0$. By \eqref{eq:mutual}, $F(t)\ge tH(\pi)-\log q$, which is positive for large $t$.
\end{proof}

\subsection{Accuracy and overlaps}\label{subsec:overlap}

The success of an estimator is usually measured by the \emph{accuracy}
\begin{equation}\label{eq:An}
  A_n=\max_{\varpi\in S_q}\frac1n\#\{i:\hat\sigma_i=\varpi(\sigma_i)\}
\end{equation}
of a labelling $\hat\sigma$. It carries the same information as the scores of Theorem~\ref{thm:recovery}.

\begin{lemma}\label{lem:accuracy}
Let $\hat R_{ab}=n^{-1}\#\{i:\sigma_i=a,\hat\sigma_i=b\}$. Then $c_q\norm{\Pi\hat R\Pi}_F\le A_n-\frac1q\le\sqrt q\,\norm{\Pi\hat R\Pi}_F$. If $x\in[-1,1]^n$ is a score with $S_n(x)>\eps$ for some centred $f$ with $|f|\le1$, and if, independently for all $i$,
$\hat\sigma_i=1$ with probability $(1+x_i)/2$ and $\hat\sigma_i=2$ otherwise, then $\norm{\Pi\hat R\Pi}_F\ge c\,\eps-o_{\P}(1)$.
\end{lemma}

\begin{proof}
Since the rows and columns of a permutation matrix $P$ have sum one, $A_n-\frac1q=\max_P\bra{P,\hat R}_F-\frac1q=\max_P\bra{P,\Pi\hat R\Pi}_F$. This gives the upper bound. The average of all permutation matrices is $\one\one\T/q$, which is
orthogonal to $\Pi\hat R\Pi$; so the maximum is non-negative, and if it is zero then all products vanish. Exchanging two rows we see that then all alternating sums over $2\times2$ blocks are zero, and $\Pi\hat R\Pi=0$. The lower bound follows by
compactness and homogeneity. For the last claim note that $f\T\hat R(e_1-e_2)=f\T\Pi\hat R\Pi(e_1-e_2)$ differs from $n^{-1}\sum_ix_if(\sigma_i)$ by $o_{\P}(1)$.
\end{proof}

The entries of $\Pi\hat R$ are of the form $n^{-1}\sum_if_a(\sigma_i)\one_{\{\hat\sigma_i=b\}}$ with $f_a=\one_a-\frac1q$. So $A_n>\frac1q+\eta$ implies that one of finitely many numbers $S_n$ exceeds a constant, and Proposition~\ref{prop:impossible} covers their maximum. Hence Theorems~\ref{thm:recovery} and \ref{thm:window} hold for symmetric models with
the events $\{A_n>\frac1q+\eta\}$ in place of $\{S_n(x)>\eps\}$.

The energy can also be expressed by overlaps. Let $\tau$ be a sample from the posterior law, independent of the true labels $\sigma$ given the network, let $R_{ab}=n^{-1}\#\{i:\sigma_i=a,\tau_i=b\}$, and let $\varrho_a$ and $\varrho_b'$ be the row and column sums of $R$. For a tuple $I$ of $r$ indices drawn with replacement, the mean
of $\big(q^{r-1}\one_{\{\sigma\text{ constant on }I\}}-1\big)\big(q^{r-1}\one_{\{\tau\text{ constant on }I\}}-1\big)$ is
\begin{equation}\label{eq:BRdef}
  \mathsf Q_r(R)=q^{2r-2}\sum_{a,b}R_{ab}^r-q^{r-1}\Big(\sum_a\varrho_a^r+\sum_b\varrho_b'^{\,r}\Big)+1 .
\end{equation}
So $\E\big(\bra{W_r(\sigma_I)}-1\big)^2=\lambda_r^2\big(\E\,\mathsf Q_r(R)+O(1/n)\big)$ for a random tuple of distinct vertices, with a constant that depends only on $q$ and $r$. Let $R^0$ be the matrix with all entries $q^{-2}$. From $v^r-u^r-ru^{r-1}(v-u)\ge(r-1)u^{r-2}(v-u)^2$ and a Taylor expansion of the terms with the row and column sums
\begin{equation}\label{eq:BR}
  c\norm{R-R^0}^2-C\big(|\varrho-o|^2+|\varrho'-o|^2\big)\le\mathsf Q_r(R)\le C\norm{R-R^0}^2 ,
\end{equation}
where $\norm\cdot$ is the Frobenius norm.

\begin{remark}\label{rem:direct}
For symmetric models this gives a short way from Theorem~\ref{thm:rate} to the recovery threshold, in the sense of positive probability, and to its window; it avoids Section~\ref{sec:learning} and most of Section~\ref{sec:critical}. Put $\mathsf s_n=\E\norm{\Pi R\Pi}_F^2$. By \eqref{eq:d2} and \eqref{eq:BR} the slope $\partial_tf_n$ is comparable to $\mathsf s_n$ up to an error $O(1/n)$. If $\mathsf s_n\ge c$, then
$\hat\sigma=\tau$ recovers a part of the labels with positive probability. Conversely, with $C_{ij}(\sigma)=q\one_{\{\sigma_i=\sigma_j\}}-1$, every estimator satisfies
\[
  q^2\,\E\norm{\Pi\hat R\Pi}_F^2=\frac1{n^2}\sum_{i,j}\E\big[\bra{C_{ij}}\,C_{ij}(\hat\sigma)\big]\le q\Big(\frac1{n^2}\sum_{i,j}\E\bra{C_{ij}}^2\Big)^{1/2}=q^2\,\mathsf s_n^{1/2} .
\]
Let $F'(t_*+)>0$. Since $f_n$ is convex, $F=0$ on $[0,t_*]$ and $|f_n-F|\le Cn^{-1/2}$, we have $\mathsf s_n\le C/A$ at the density $t_*-A/\sqrt n$ and $\mathsf s_n\ge c$ at $t_*+A/\sqrt n$, if $A$ is large. So at the first density every estimator satisfies $\norm{\Pi\hat R\Pi}_F\le\eps$ with probability at least $\frac12$, if $A\ge A(\eps)$, and at the second one $\hat\sigma=\tau$ satisfies
$\norm{\Pi R\Pi}_F\ge c$ with probability at least $c$. By Lemma~\ref{lem:transfer} these events, with the same estimators, also have probabilities bounded below at $t_*$.
\end{remark}

\subsection{The expansion near the trivial fixed point}\label{subsec:expansion}

For a law $\mu$ that is invariant under permutations of the labels let
\[
  x(\mu)=\frac q{q-1}\int|u-o|_2^2\,\mu(du)\in[0,1],\qquad x_4(\mu)=\int|u-o|_2^4\,\mu(du).
\]
Its covariance matrix is $x(\mu)\,\Pi/q$. An expansion of the recursion in powers of $x(\mu)$ is a well-known tool, which goes back to Sly \cite{Sly11}; for $r=2$ the coefficient below is contained in \cite{MSS23}, and for $q=2$ in \cite{GP24}. There it decides about reconstruction on trees. To draw
conclusions for networks we add a few marks. Let $\nse$ be the noise measure \eqref{eq:noise} with parameter $\varsigma$.

\begin{lemma}\label{lem:expansion}
Let $t$ be bounded and $0\le\vartheta\le1$. Put $x=x(\mu)$, $x_4=x_4(\mu)$, and let $x',x_4'$ be the same quantities for $K_{t,\vartheta\nse}\,\mu$. Then, with $D_4=\sum_r(r-1)d_r\lambda_r^4$ and
\begin{equation}\label{eq:B2}
  B_2(t)=\frac{q-4}2\,(tD_{\rm KS})^2+t\sum_rd_r\binom{r-1}2\lambda_r^2\,(q-2-2\lambda_r),
\end{equation}
we have
\begin{equation}\label{eq:expansion}
\begin{split}
  x_4'&=tD_4\,x_4+O(x^2+\vartheta),\\
  x'&=tD_{\rm KS}\,x+\varsigma^2\vartheta+B_2(t)\,x^2+O\big(x^3+x\sqrt{x\,x_4}+x\vartheta+\vartheta^2\big).
\end{split}
\end{equation}
\end{lemma}

\begin{proof}
Let first $\vartheta=0$. Fix the numbers of relations of the root under the null measure, and let $m$ be the total number of other members. Then $x'$ and $x_4'$ are expectations of functions $G(u_1,\dots,u_m)$ of independent reports, namely of $Z$ times a polynomial in $z/Z$.
All derivatives of $G$ up to order six are at most $C^{1+m}$. Write the law of each report as $\mu=\delta_o+(\mu-\delta_o)$ and expand. Since $\mu-\delta_o$ has mass zero and mean zero, a term with $j$ factors $\mu-\delta_o$ is at most
$C^{1+m}x^j$. The term without such a factor vanishes. If only one report differs from $o$, say $u_1=o+v$ in a relation of arity $r$, then $Z=1$ and the posterior is $o+\lambda_rv$. Summing over all slots we obtain the linear terms.

Let two reports $o+v$ and $o+v'$ differ from $o$. If they belong to different relations, of arities $r$ and $r'$, put $a=\lambda_r$, $a'=\lambda_{r'}$ and $c_*=aa'$; if they belong to the same relation, put $a=a'=c_*=\lambda_r$. A computation gives in both cases
\[
  Z=1+qc_*\,v\cdot v',\qquad z-Zo=av+a'v'+qc_*\,\Pi(v\had v').
\]
In the expectation of $\frac q{q-1}|z-Zo|^2/Z$ with respect to two factors $\mu-\delta_o$ only terms of degree at least two in both $v$ and $v'$ survive. Those of degree exactly two in both are
\[
  \frac q{q-1}\,\E\big[q^2c_*^2\,|\Pi(v\had v')|^2-2qc_*aa'(v\cdot v')^2\big]=\big[(q-2)c_*^2-2c_*aa'\big]x^2 ,
\]
because $\E(v\cdot v')^2=(q-1)x^2/q^2$ and $\E|\Pi(v\had v')|^2=(q-1)(q-2)x^2/q^3$. The other terms are $O(x\,\E|v|^3)=O(x\sqrt{x\,x_4})$. The mean number of unordered pairs in different relations, weighted with $a^2a'^2$, is $\frac12(tD_{\rm KS})^2$, and pairs in the same relation contribute the second term
of \eqref{eq:B2}. Terms with three or more factors are $O(x^3)$. For the fourth power all terms with two or more factors are $O(x^2)$.

Finally, without marks the previous computation applies. One mark and no informative report contribute $x'=\varsigma^2$, one mark together with the reports changes the result by $O(x\vartheta)$, and two or more marks have probability $O(\vartheta^2)$.
\end{proof}

\begin{proposition}\label{prop:KS}
\begin{enumerate}
\item We have $t_*\le t_{\rm KS}$. If $t_*<t_{\rm KS}$, then $F'(t_*+)>0$.
\item If
\begin{equation}\label{eq:strict}
  q-4+\frac1{D_{\rm KS}}\sum_r(r-1)(r-2)\,d_r\lambda_r^2\,(q-2-2\lambda_r)>0,
\end{equation}
  then $t_*<t_{\rm KS}$. This is the case for $q\ge5$, whatever the arities and the signs, and for $q=4$ if some $\lambda_r$ with $r\ge3$ is not zero.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $s>t_{\rm KS}$. For $\vartheta>0$ the canonical law at $(s,\vartheta\nse)$ has $x>0$, and \eqref{eq:expansion} gives
\[
  0=(sD_{\rm KS}-1)x+\varsigma^2\vartheta+O\big((x+\vartheta)^2\big).
\]
So $x$ cannot tend to zero as $\vartheta\downarrow0$. By right-continuity of the canonical law, $\xi_s\ne\delta_o$, and $F'(s+)=H(\xi_s)>0$. Hence $F>0$ on $(s,\infty)$, and $t_*\le t_{\rm KS}$. Let $t_*<t_{\rm KS}$ and $s\downarrow t_*$. The laws $\xi_s$ are not trivial, and
\eqref{eq:expansion} with $\vartheta=0$ gives $1-sD_{\rm KS}=O(x(\xi_s))$. So $x(\xi_s)$ is bounded below, $\xi_{t_*}\ne\delta_o$ and $F'(t_*+)=H(\xi_{t_*})>0$.

(ii) The left side of \eqref{eq:strict} is $2B_2(t_{\rm KS})$; let $2g=B_2(t_{\rm KS})>0$. For small $\epsilon>0$ let
\[
  s=(1-2\epsilon)\,t_{\rm KS},\qquad T=(1-\epsilon)\,t_{\rm KS},\qquad\vartheta=C_*\epsilon^2,
\]
and let $\mu$ be the canonical law at $(s,\vartheta\nse)$, $x=x(\mu)$. Since $|\lambda_r|<1$, $D_4<D_{\rm KS}$, and the first line of \eqref{eq:expansion} gives $x_4(\mu)\le C(x^2+\vartheta)$. So the error in the second line is $o(x^2+\vartheta)$ when $x\to0$ and $\epsilon\to0$, and
\[
  0\ge gx^2-2\epsilon x+\tfrac12\varsigma^2C_*\epsilon^2 .
\]
If $C_*>2/(g\varsigma^2)$ this is impossible. Hence $x$ stays above a positive constant as $\epsilon\downarrow0$, and so does $H(\mu)$ by \eqref{eq:Hlower}. Removing the marks changes $F$ by at most $C\vartheta$, and by \eqref{eq:supportt}
\[
  F(T)\ge F(T,\vartheta\nse)-C\vartheta\ge(T-s)H(\mu)-C\vartheta\ge c\,\epsilon-C\,C_*\epsilon^2>0
\]
for small $\epsilon$. So $t_*<T<t_{\rm KS}$. For $q\ge5$ we have $q-2-2\lambda_r>0$. For $q=4$ the factors $q-2-2\lambda_r=2(1-\lambda_r)$ are positive.
\end{proof}

For the block model the inequality $d_*<\lambda^{-2}$, $q\ge5$, was proved independently in \cite[Corollary~1.2]{Gu27}.

If $r\ge2$ is the only arity, \eqref{eq:strict} reads $q-4+(r-2)(q-2-2\lambda)>0$. For $q=3$ it holds if $\lambda<\frac{r-3}{2(r-2)}$, $r\ge3$, and for $q=2$ it never holds.

\subsection{Comparison with the Poisson tree}\label{subsec:trees}

The fixed points are bounded from above by the law of the posterior of the root of a Poisson tree when the labels at a large distance are revealed. Therefore known theorems on reconstruction on trees exclude non-trivial fixed points. That non-reconstruction on the Poisson tree excludes recovery in the network was proved in \cite{MNS15} for two communities and in
\cite[Theorem~2.1]{MSS23} for $q$ communities; for relations of one arity $r\ge3$ see \cite[Section~1.2]{GP24} and the thesis of Y.~Gu cited there. The following short argument covers several arities at the same time and shows that there is only one fixed point.

\begin{proposition}\label{prop:trees}
For the model \eqref{eq:samecolour} consider the Poisson tree in which the root has label law $o$, each vertex is the parent in a $\Pois(td_r)$ number of relations of each arity $r$, and the labels of the other $r-1$ members of a relation whose parent has label $a$ have the
joint law $q^{1-r}W_r(e_a,\cdot,\dots,\cdot)$.
\begin{enumerate}
\item If the labels at distance $j$ give no information on the label of the root in the limit $j\to\infty$, then $\delta_o$ is the only fixed point at $t$; in particular $F(t)=F'(t+)=0$, and $t\le t_*$.
\item This is the case if $t\sum_r(r-1)d_r|\lambda_r|\le1$. Hence $t_*\ge\big(\sum_r(r-1)d_r|\lambda_r|\big)^{-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Given the tree and the labels at distance $j$, the posterior vector of the root has law $K_t^j\pi$. For a fixed point $\mu$ we have $\mu=K_t^j\mu\pe K_t^j\pi$, and the right side tends to $\delta_o$.

(ii) If the parent of a relation of arity $r$ has the label $a$, the joint law of the labels of the other $r-1$ members is $(1-\lambda_r)q^{1-r}+\lambda_r\one_{\{\text{all labels equal }a\}}$. For two labels $a\ne a'$ of the parent these laws have total variation distance $|\lambda_r|$. So they can be coupled such that the labels of the members coincide with probability
$1-|\lambda_r|$, and otherwise one copy has the label $a$ at all $r-1$ members and the other copy the label $a'$. Now take two copies of the process on the same tree with different labels at the root. Below each vertex at which the copies differ use this coupling, independently for its relations; below each vertex at which they agree let them agree. The vertices at which
the copies differ form a Galton--Watson tree, in which the number of offspring has mean $t\sum_r(r-1)d_r|\lambda_r|\le1$ and is not constant. This tree is finite almost surely. So the two joint laws of the tree and the labels at distance $j$, given different labels at the root, have total variation distance tending to zero as $j\to\infty$.
\end{proof}

The coupling in (ii) is a standard tool for reconstruction on trees. For graphs the bound $d_*\ge1/|\lambda|$ is derived in this way in the working paper \cite{PL26}; for $\lambda>0$ and relations of one arity another proof is in \cite{ITC26}. For graphs it is weaker than a theorem of Y.~Gu and Polyanskiy \cite[Theorem~7]{GuP23c}: for both signs of $\lambda$ nothing can be recovered if the
product of $d$ and the contraction coefficient of the relative entropy for one edge is less than one, and this coefficient is smaller than $|\lambda|$. For a further improvement see \cite{ITC26b}.

\begin{corollary}\label{cor:qsmall}
Let $r=2$ be the only arity and $d_2=1$, so that $t_{\rm KS}=\lambda^{-2}$. In each of the following cases $t_*=t_{\rm KS}$ and $F'(t_*+)=0$: $q=2$; $q=3$; $q=4$ and $\lambda>0$; $q=4$, $\lambda<0$ and $\lambda^{-2}\ge d_0$ with a universal constant $d_0$.
\end{corollary}

\begin{proof}
For $q=2$ the table is $1+\lambda xy$ with $x,y\in\{-1,1\}$, and the claim is Proposition~\ref{prop:doubling} with $r=1$. In the other cases there is no reconstruction on the Poisson tree of mean degree $t$ if $t\lambda^2\le1$. This was proved for $q=3$ in \cite[Theorem~1.1]{OpenAI3} and for $q=4$, $\lambda>0$ in
\cite[Theorem~1.1]{OpenAI4}; for large $t$ and $q\in\{3,4\}$, both signs, it is due to Mossel, Sly and Sohn \cite[Theorem~1.12]{MSS23}. Now $t_*\ge t_{\rm KS}$ follows from Proposition~\ref{prop:trees}(i), and $t_*\le t_{\rm KS}$ from Proposition~\ref{prop:KS}.
\end{proof}

For $q=4$ and $\lambda<0$ the threshold can be smaller than $t_{\rm KS}$ when the degree is small \cite{AS18}.

\begin{proof}[Proof of Theorems~\ref{thm:sbm} and \ref{thm:higher}]
Let $|\V_{t-}|$ and $|\V_t|$ be given by Proposition~\ref{prop:onethreshold} and combine Theorems~\ref{thm:recovery} and \ref{thm:window} with Lemma~\ref{lem:accuracy}. For $t>t_*$ both partitions separate all labels. For $t<t_*$ they have one class. At $t=t_*$ we have $F(t_*)=0$ by continuity, and
$|\V_{t_*}|=q$ if and only if $F'(t_*+)>0$; by Proposition~\ref{prop:KS} this is so if $t_*<t_{\rm KS}$. The statements about $t_{\rm KS}$ are contained in Proposition~\ref{prop:KS} and Corollary~\ref{cor:qsmall}, the lower bounds for $d_*$ and $t_*$ in Proposition~\ref{prop:trees}(ii), and the limits for
$\lambda\to0$ in Theorem~\ref{thm:dense} and Theorem~\ref{thm:arity}.
\end{proof}

\subsection{Balanced communities}\label{subsec:balanced}

Many authors prefer communities of equal size to independent labels. For symmetric models all results carry over. The reason is that a sparse network has many isolated vertices, and these can absorb deviations of order $\sqrt n$ of the community sizes. We state this fact for an arbitrary model, because it is used again in Section~\ref{sec:contiguity}.

Let $N$ be the vector of the numbers of vertices with the labels $1,\dots,q$ in a model with label law $p$. Let $C_1$ exceed all entries of the tables $tW_b$, and generate the Poisson network of density $t$ as follows. Let $G^+$ be the network whose counts at all tuples have the means $nc_bC_1/(n)_{k_b}$; it is independent of the labels. Keep each relation of $G^+$ at a tuple $I$ with probability
$tW_b(\sigma_I)/C_1$. If $\mathsf U$ is the set of the vertices that belong to relations of $G^+$, then the network depends on the labels only through $\sigma_{\mathsf U}=(\sigma_i)_{i\in\mathsf U}$.

\begin{lemma}\label{lem:sizes}
There is a $c_2>0$ with $\P\big(|\mathsf U|\le(1-c_2)n\big)\to1$. Let $|\mathsf U|\le(1-c_2)n$ and $|N^0-np|\le\mathsf R\sqrt n$. Given $G^+$, the law of $\sigma_{\mathsf U}$ conditioned on $N=N^0$ has a density $\mathsf g$ with respect to the law of $\sigma_{\mathsf U}$ for independent labels. For large $n$ we have $\mathsf g\le C(\mathsf R)$, and $\mathsf g\ge c(\mathsf R,\mathsf R')>0$ whenever the vector
$N^{\mathsf U}$ of the label counts in $\mathsf U$ satisfies $\big|N^{\mathsf U}-|\mathsf U|\,p\big|\le\mathsf R'\sqrt n$. The constants are uniform for bounded $t$.
\end{lemma}

\begin{proof}
The number of isolated vertices of $G^+$ has a mean of order $n$ and, by the Efron--Stein inequality, variance $O(n)$. With $k=|\mathsf U|$ the density is
\[
  \mathsf g=\P\big({\rm Mult}(n-k,p)=N^0-N^{\mathsf U}\big)\big/\P\big({\rm Mult}(n,p)=N^0\big).
\]
By the local limit theorem the denominator is at least $c(\mathsf R)\,n^{-(q-1)/2}$ and the numerator at most $C\,n^{-(q-1)/2}$. Under the last condition $|N^0-N^{\mathsf U}-(n-k)p|\le(\mathsf R+\mathsf R')\sqrt n$, and the numerator is at least $c(\mathsf R,\mathsf R')\,n^{-(q-1)/2}$; the denominator is at most $C\,n^{-(q-1)/2}$.
\end{proof}

\begin{theorem}\label{thm:balanced}
Let the label vector of the model \eqref{eq:samecolour} be random with a law that is invariant under permutations of the vertices, and suppose that the vector $N$ of community sizes satisfies
\begin{equation}\label{eq:balanced}
  \E\,|N-n\,o|=O(\sqrt n).
\end{equation}
Then Theorems~\ref{thm:sbm}, \ref{thm:higher} and \ref{thm:window} hold for this model, with the same function $F$ and the same number $t_*$.
\end{theorem}

This includes the uniform distribution on all label vectors whose community sizes differ by at most one.

\begin{proof}
By Lemma~\ref{lem:simple}, whose proof is conditional on the labels, we may consider Poisson networks. Quantities without a prime refer to independent labels, those with a prime to the new label law.

\step{Divergences.} Choose $N$ and $N'$ independently, match as many vertices as possible within each community, match the others arbitrarily, and apply a random permutation of the vertices. This couples the two label vectors so that the expected number of vertices with different labels is $O(\sqrt n)$, and then
the networks so that the expected number of differing relations is $O(\sqrt n)$. Let $\ell,\ell'$ be the logarithms of the two likelihood ratios with respect to the same null model. Adding or removing one relation changes each of them by at most a constant. Since
$\E'\ell=\E'\ell'-D(\P'\,\Vert\,\P)\le\E'\ell'$, we get $\E\ell\le\E'\ell+C\sqrt n\le\E'\ell'+C\sqrt n$, and by symmetry
\begin{equation}\label{eq:divclose}
  |nf_n'(t)-nf_n(t)|\le C\sqrt n .
\end{equation}
The divergences given the labels also change by $O(\sqrt n)$ only. So Theorem~\ref{thm:window}(i) carries over.

\step{Recovery.} Let $x$ be a score and let $|N^0-n\,o|\le\mathsf R\sqrt n$. Given $G^+$, the network, $\sigma_{\mathsf U}$ and $x$, the labels outside $\mathsf U$ are independent with law $o$; if we condition on $N=N^0$, they are a uniformly random arrangement of the labels counted by $N^0-N^{\mathsf U}$. In both cases the conditional variance of
$n^{-1}\sum_{i\notin\mathsf U}x_if(\sigma_i)$ is $O(1/n)$. Its conditional mean is zero, respectively at most $Cn^{-1}\big|N^0-N^{\mathsf U}-(n-|\mathsf U|)\,o\big|=O_{\P}(n^{-1/2})$, by Lemma~\ref{lem:sizes}. So under both laws $S_n(x)$ differs by $o_{\P}(1)$, uniformly in $x$, from a function of $G^+$, the network, $\sigma_{\mathsf U}$ and $x$ alone, to which Lemma~\ref{lem:sizes}
applies. Let $0<\eps_1<\eps_2$. We obtain
\[
  \P\big(S_n(x)>\eps_2\mid N=N^0\big)\le C(\mathsf R)\,\P\big(S_n(x)>\eps_1\big)+o(1),
\]
and if $\P(S_n(x)>\eps_2)\ge c_0>0$, then $\P(S_n(x)>\eps_1\mid N=N^0)\ge c(\mathsf R,c_0)>0$ for large $n$. The same is true for the events $\{S_n(x)\le\eps_1\}$ and $\{S_n(x)\le\eps_2\}$ with the roles of $\eps_1$ and $\eps_2$ exchanged. Given $N'=N^0$ the new label vector has the law of independent labels conditioned on $N=N^0$, and by \eqref{eq:balanced} $|N'-n\,o|\le\mathsf R\sqrt n$ with probability at least $1-C/\mathsf R$.
So probabilities that tend to zero or to one, or stay away from zero or from one, for all small $\eps$ and independent labels, have the same property for the new label law. This applies to finitely many scores at the same time and hence to the events $\{A_n>\frac1q+\eta\}$.
\end{proof}

\subsection{The threshold curve of the block model}\label{subsec:curve}

Let $r=2$ be the only arity, $d_2=1$, and write $d$ for the density and $d_*(q,\lambda)$ for $t_*$. Edges have the probabilities $a/(n-1)$ inside and $b/(n-1)$ between communities, where
\begin{equation}\label{eq:ab}
  d=\frac{a+(q-1)b}q,\qquad\lambda=\frac{a-b}{a+(q-1)b},\qquad\lambda d=\frac{a-b}q .
\end{equation}
For $\lambda>0$ two simple operations order the models: superposition of independent edges, and thinning.

\begin{proposition}\label{prop:curve}
Let $q\ge2$ and $0<\lambda<1$.
\begin{enumerate}
\item The function $\lambda\mapsto d_*(q,\lambda)$ is continuous, $\lambda\mapsto\lambda d_*(q,\lambda)$ is non-increasing, and $1/\lambda\le d_*(q,\lambda)\le1/\lambda^2$.
\item For $b>0$ let $a_*(b)$ be the infimum of all $a>b$ with $F>0$. Then $F>0$ if and only if $a>a_*(b)$, and for $0<b<b'$
\begin{equation}\label{eq:curve}
  a_*(b)+(b'-b)\le a_*(b')\le\frac{b'}b\,a_*(b),\qquad b+q\le a_*(b)\le b+\frac q2\big(1+\sqrt{1+4b}\big).
\end{equation}
  In particular $a_*(b)\to q$ as $b\downarrow0$.
\end{enumerate}
\end{proposition}

The bound $d_*\ge1/\lambda$ has a simple meaning: if two communities can be recognised, then the excess degree $\lambda d=(a-b)/q$ towards the own community is at least one. The bound is sharp as $b\to0$, when the network becomes a union of $q$ independent random graphs of mean degree $a/q$.

\begin{proof}
The bounds for $d_*$ are Propositions~\ref{prop:trees}(ii) and \ref{prop:KS}(i). Let $D_n(a,b)$ be the divergence of the Poisson network from the null model with the same mean degree. Adding to both independent edges with mean $\gamma/(n-1)$ for every pair, or deleting edges independently with probability $1-\theta$ in both, does not increase the divergence. So
\begin{equation}\label{eq:processing}
  D_n(a+\gamma,b+\gamma)\le D_n(a,b),\qquad D_n(\theta a,\theta b)\le D_n(a,b)\qquad(\gamma\ge0,\ 0\le\theta\le1).
\end{equation}
The first operation preserves $\lambda d$ and decreases $\lambda$. Hence $F_{\lambda'}(d')\le F_\lambda(d)$ if $\lambda'<\lambda$ and $\lambda'd'=\lambda d$, where $F_\lambda$ is the function $F$ of the model with parameter $\lambda$, and $\lambda d_*(q,\lambda)$ is non-increasing. For $a'>a>b$ the choice $\theta=(a-b)/(a'-b)$, $\gamma=(1-\theta)b$ leads from $(a',b)$ to
$(a,b)$; so for fixed $b$ the function $F$ is non-decreasing in $a$. The first two inequalities in \eqref{eq:curve} follow from \eqref{eq:processing} with $\gamma=b'-b$ and $\theta=b/b'$.

\step{Continuity.} Let $\lambda_k\to\lambda$. As $F$ depends continuously on all parameters, $\limsup d_*(q,\lambda_k)\le d_*(q,\lambda)$. Suppose that $d_*(q,\lambda_k)\to\delta<d_*(q,\lambda)\le\lambda^{-2}$. Then there are fixed points $\mu_k\ne\delta_o$ with non-negative potential at $\lambda_k$ and densities converging to $\delta$. By
\eqref{eq:expansion}, $x(\mu_k)$ is bounded below. A limit point is a non-trivial fixed point with non-negative potential at $(\lambda,\delta)$, so $d_*(q,\lambda)\le\delta$ by Proposition~\ref{prop:onethreshold}, a contradiction.

\step{Bounds for $a_*$.} By continuity the pair $(a_*(b),b)$ corresponds to parameters with $d=d_*(q,\lambda)$. Now $\lambda d_*\ge1$ means $a_*(b)-b\ge q$, and $\lambda^2d_*\le1$ means $(a_*-b)^2\le q(a_*+(q-1)b)$; solve the quadratic inequality for $a_*-b$.
\end{proof}

\begin{remark}[Formal verification]\label{rem:lean}
For simple graphs with one type of edge, that is, for a single symmetric table $B$ of arity two with positive entries, the main theorems have been formally verified in Lean~4 with the library Mathlib.
For an arbitrary model of this kind the following statements are covered: the limit formula for the divergence (the first statement of Theorem~\ref{thm:limit}, without fields); the existence of the partitions $\V_{t-}$ and $\V_t$, the chain \eqref{eq:chainV} and the finite number of splitting densities (Theorem~\ref{thm:partition}); all parts of Theorem~\ref{thm:recovery}; Theorem~\ref{thm:learning}(i), including the optimality of the rate; the estimate of the divergence with the uniform error $O(n^{-1/2})$ in Theorem~\ref{thm:window}(i); and Theorem~\ref{thm:contig}.
For the symmetric block model with $q\ge5$ and $\lambda>0$ Theorem~\ref{thm:sbm} is covered, including the strict inequality $d_*<\lambda^{-2}$, the lower bound $d_*\ge1/\lambda$ and the statement about the critical point. The development shows that $\lambda^2d_*(q,\lambda)$ has a limit in $(0,1)$ as $\lambda\downarrow0$, but it does not identify this limit with the Gaussian variational problem of Section~\ref{sec:dense}.

Of the theorems of the introduction the following parts have not been formalised: everything about relations of several types or among more than two vertices; the values of $\V_{t-}$ and $\V_t$ for small and for large $t$ in Theorem~\ref{thm:partition}, and the bound $|\Tw|-|\mathcal P_0|$ that follows from them (the development proves that there are fewer splitting densities than labels); Theorem~\ref{thm:learning}(ii); the estimate of the mutual information in Theorem~\ref{thm:window}(i); Theorem~\ref{thm:window}(ii); and the cases $q\le4$ or $\lambda<0$ of Theorem~\ref{thm:sbm}, as well as communities of equal size.

The formal proof follows a different route in several places; in particular it replaces the smoothing of \S\ref{subsec:contact} by a comparison of discrete experiments. The limit formula for a general table and a single arity has been formalised independently in \cite{Eri26}. So has the recovery threshold of the symmetric block model for all $q\ge2$, without the critical density; there the impossibility below the threshold is derived from a theorem of \cite{MSS25}, which enters as a hypothesis. The results of \cite{ITC26} have been checked in Lean by their authors, with two theorems and the numerical inequalities as hypotheses. Our code is available at \url{https://github.com/rook1ess/swarm-proofs}, in the directory \path{networks/visible-partition}. Two short files there state the theorems listed above together with all definitions, apart from the limit formula for an arbitrary model. The proofs are checked by Lean~4.36.0 and use no axioms beyond \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
\end{remark}

\section{Large degrees}\label{sec:dense}

When the degrees are large and the relations weak, the messages become Gaussian and the threshold is given by a maximisation over one real variable. This leads to an explicit classification of the models whose
threshold equals the Kesten--Stigum value. We consider a single arity $r\ge2$ and $q\ge2$ communities, write $d$ for the density and $F_\lambda(d)$, $d_*(q,r,\lambda)$ for the function $F$ and the threshold $t_*$ of the model \eqref{eq:samecolour} with $d_r=1$, $\lambda_r=\lambda$.
We let $\lambda\to0$ from either side; the number $n$ of vertices has tended to infinity before.

\subsection{The Gaussian limit}

For $0\le x\le1$ let
\begin{equation}\label{eq:Pr}
  P_r(x)=\frac{(1+(q-1)x)^r+(q-1)(1-x)^r}q-1,\qquad\rho=\rho_\tau(x)=\frac{\tau\,P_r'(x)}{r(q-1)} .
\end{equation}
Let $g=(g_1,\dots,g_q)$ be a centred Gaussian vector with $\E g_ag_b=\rho(q\one_{\{a=b\}}-1)$, and
\begin{equation}\label{eq:psiG}
  \psi_G(\rho)=\E\Lambda\Big(\frac1q\sum_ae^{g_a-(q-1)\rho/2}\Big),\qquad
  \mathcal F(\tau)=\max_{0\le x\le1}\Big[\psi_G(\rho)-\frac\tau{2r}\big(xP_r'(x)-P_r(x)\big)\Big] .
\end{equation}
So $\psi_G$ is the divergence of a Gaussian observation of the label with signal strength $\rho$. Put $\tau_{q,r}=\inf\{\tau>0:\mathcal F(\tau)>0\}$. For $r=2$ we have $P_2(x)=(q-1)x^2$ and $\rho=\tau x$, and the bracket is
$\psi_G(\tau x)-\frac{q-1}4\tau x^2$. In this case \eqref{eq:psiG} is, for symmetric overlaps, the formula of \cite{LM19} for the corresponding Gaussian model; for block models whose degrees tend to infinity slowly with $n$ such a formula was proved in \cite{RMV19}. That $\tau_{q,2}<1$ for $q\ge5$ was predicted by an analysis of the same function in \cite{LKZ17}. For $r\ge3$ compare the formulas for spiked tensors in \cite{LMLKZ17}.

\begin{theorem}\label{thm:dense}
For bounded $\tau$ we have $|F_\lambda(\tau/\lambda^2)-\mathcal F(\tau)|\le C|\lambda|$ as $\lambda\to0$, where $C$ depends on $q$, $r$ and the bound for $\tau$, and
\begin{equation}\label{eq:denselimit}
  \lim_{\lambda\to0}\lambda^2\,d_*(q,r,\lambda)=\tau_{q,r}\in\Big(0,\frac1{r-1}\Big].
\end{equation}
If $\tau_{q,r}<1/(r-1)$, the difference is $O(|\lambda|)$. For $r=2$ and $q\ge5$ the curve \eqref{eq:curve} satisfies
\[
  a_*(b)=b+q\sqrt{\tau_{q,2}\,b}+O(1)\qquad(b\to\infty).
\]
\end{theorem}

Since $t_{\rm KS}=1/((r-1)\lambda^2)$, the number $(r-1)\tau_{q,r}$ is the limiting ratio of the threshold and the Kesten--Stigum value. Table~\ref{tab:tau} and Figure~\ref{fig:thresholds} show numerical values.

\begin{table}[t]
\centering\small
\begin{tabular}{r@{\hspace{2em}}ccccc}
\toprule
$q$ & $r=2$ & $r=3$ & $r=4$ & $r=5$ & $r=6$\\
\midrule
2 & 1 & 1 & 1 & 1 & 1\\
3 & 1 & 1 & 0.848 & 0.511 & 0.263\\
4 & 1 & 0.861 & 0.485 & 0.211 & 0.080\\
5 & 0.982 & 0.681 & 0.296 & 0.101 & 0.031\\
6 & 0.945 & 0.543 & 0.193 & 0.055 & 0.014\\
8 & 0.859 & 0.366 & 0.096 & 0.020 & 0.004\\
10 & 0.781 & 0.263 & 0.055 & 0.009 & 0.001\\
20 & 0.537 & 0.088 & 0.009 & 0.001 & $6\cdot10^{-5}$\\
\bottomrule
\end{tabular}
\caption{The ratio $(r-1)\,\tau_{q,r}$ of the recovery threshold and the Kesten--Stigum value at large degrees. The entries $1$ are exact, by Theorem~\ref{thm:classify}; the others are floating-point values from the ancillary file \texttt{gaussian\_thresholds.py} and are not used in proofs.}
\label{tab:tau}
\end{table}

\begin{figure}[t]
\centering
\definecolor{bA}{HTML}{84B9F3}\definecolor{bB}{HTML}{519CED}\definecolor{bC}{HTML}{2370CD}\definecolor{bD}{HTML}{0F4A96}\definecolor{bE}{HTML}{0A2A55}
\definecolor{wA}{HTML}{E9A07C}\definecolor{wB}{HTML}{D1693A}\definecolor{wC}{HTML}{A04518}\definecolor{wD}{HTML}{5F2609}
\begin{tikzpicture}
\pgfplotsset{every axis/.append style={height=6.0cm,font=\footnotesize,axis line style={black!45},tick style={black!45},
  major grid style={black!9,line width=.3pt},grid=major,clip=false}}
\begin{axis}[name=left,width=7.1cm,xmin=0,xmax=1,ymin=.5,ymax=1.03,xtick={0,.2,.4,.6,.8,1},ytick={.5,.6,.7,.8,.9,1},
  xlabel={$\lambda$},yticklabel pos=right,title={$\lambda^2\hat d(q,\lambda)$},title style={yshift=-3pt}]
\addplot[black!55,dashed,line width=.7pt,domain=0:1]{1};
\addplot[black!55,densely dotted,line width=.7pt,domain=.5:1]{x};
\node[black!65,anchor=east,inner sep=3pt] at (axis cs:.60,.60) {lower bound};
\addplot[bA,line width=1.1pt,smooth] coordinates {(0,.9820)(.1,.9884)(.2,.9918)(.3,.9940)(.4,.9955)(.5,.9967)(.6,.9976)(.7,.9984)(.8,.9990)(.9,.9995)(1,1)};
\addplot[bB,line width=1.1pt,smooth] coordinates {(0,.9447)(.1,.9640)(.2,.9747)(.3,.9815)(.4,.9863)(.5,.9898)(.6,.9927)(.7,.9949)(.8,.9968)(.9,.9985)(1,1)};
\addplot[bC,line width=1.1pt,smooth] coordinates {(0,.8594)(.1,.9074)(.2,.9342)(.3,.9516)(.4,.9639)(.5,.9732)(.6,.9805)(.7,.9866)(.8,.9916)(.9,.9960)(1,1)};
\addplot[bD,line width=1.1pt,smooth] coordinates {(0,.7815)(.1,.8548)(.2,.8963)(.3,.9234)(.4,.9426)(.5,.9572)(.6,.9687)(.7,.9784)(.8,.9865)(.9,.9937)(1,1)};
\addplot[bE,line width=1.1pt,smooth] coordinates {(0,.5370)(.1,.6876)(.2,.7717)(.3,.8279)(.4,.8688)(.5,.9008)(.6,.9267)(.7,.9489)(.8,.9678)(.9,.9846)(1,1)};
\node[anchor=east,inner sep=3pt] at (axis cs:0,.985) {$q=5$};
\node[anchor=east,inner sep=3pt] at (axis cs:0,.943) {$q=6$};
\node[anchor=east,inner sep=3pt] at (axis cs:0,.8594) {$q=8$};
\node[anchor=east,inner sep=3pt] at (axis cs:0,.7815) {$q=10$};
\node[anchor=east,inner sep=3pt] at (axis cs:0,.5370) {$q=20$};
\end{axis}
\begin{axis}[at={(left.east)},anchor=west,xshift=2.1cm,width=7.1cm,xmin=2,xmax=12,ymin=0,ymax=1.06,xtick={2,4,6,8,10,12},ytick={0,.2,.4,.6,.8,1},
  xlabel={$q$},title={$(r-1)\,\tau_{q,r}$},title style={yshift=-3pt},
  legend style={draw=none,fill=none,at={(.97,.64)},anchor=north east,font=\footnotesize,row sep=-1pt},legend cell align=left,
  every axis plot/.append style={line width=1.1pt,mark=*,mark size=1.5pt,mark options={draw=white,line width=.35pt}}]
\addplot[wA] coordinates {(2,1)(3,1)(4,1)(5,.9820)(6,.9447)(7,.9020)(8,.8594)(9,.8190)(10,.7815)(11,.7470)(12,.7153)};
\addplot[wB] coordinates {(2,1)(3,1)(4,.8609)(5,.6815)(6,.5435)(7,.4418)(8,.3659)(9,.3082)(10,.2633)(11,.2278)(12,.1992)};
\addplot[wC] coordinates {(2,1)(3,.8479)(4,.4855)(5,.2959)(6,.1930)(7,.1330)(8,.0957)(9,.0712)(10,.0545)(11,.0428)(12,.0342)};
\addplot[wD] coordinates {(2,1)(3,.5106)(4,.2106)(5,.1013)(6,.0547)(7,.0322)(8,.0202)(9,.0133)(10,.0092)(11,.0065)(12,.0048)};
\legend{$r=2$,$r=3$,$r=4$,$r=5$}
\end{axis}
\end{tikzpicture}
\caption{Left: assortative block models. The curves show, in units of the Kesten--Stigum value $\lambda^{-2}$ (dashed line), the density $\hat d(q,\lambda)$ at which the Bethe potential vanishes on the branch of symmetric solutions that starts at the trivial one; at $\lambda=0$ they start at $\tau_{q,2}$. We expect that
$\hat d=d_*$, but we have not excluded that other solutions have a larger potential. The dotted line is the lower bound $\lambda\le\lambda^2d_*$ of Theorem~\ref{thm:sbm}(iii); better bounds are known, see \S\ref{subsec:trees}. Right: the limit of the threshold for large degrees in units of the Kesten--Stigum value, for relations among $r$ vertices. Both panels show floating-point values without rigorous error bounds.}
\label{fig:thresholds}
\end{figure}

\begin{proof}[Proof of the first claim]
Let $\nu$ be a law on $\Delta$ that is invariant under permutations of the labels, with $x=x(\nu)$ as in \S\ref{subsec:expansion}, so that $\E V_aV_b=q^{-2}(1+x(q\one_{\{a=b\}}-1))$ for $V\sim\nu$. Let $V_1,\dots,V_{r-1}$ be independent with law $\nu$ and $Y_a=q^{r-1}\prod_jV_{j,a}-1$. Then $W_r(e_a,V_1,\dots,V_{r-1})=1+\lambda Y_a$,
$\E Y_a=0$ and
\begin{equation}\label{eq:Ycov}
  \tau\,\E Y_aY_b=\tau\big[(1+x(q\one_{\{a=b\}}-1))^{r-1}-1\big]=\rho\,(q\one_{\{a=b\}}-1)+\tau P_{r-1}(x).
\end{equation}
Similarly the mean of $((W_r-1)/\lambda)^2$ for $r$ independent arguments is $P_r(x)$.

\step{The potential.} At density $d=\tau/\lambda^2$ the vector of the logarithms of the likelihoods at the root is a Poisson sum of independent jumps $(\log(1+\lambda Y_a))_a$ of size $O(\lambda)$. Let $\Sigma$ be the matrix \eqref{eq:Ycov} and $\mathsf m_a=-\frac12\Sigma_{aa}$. The first two moments of the jumps, multiplied by
$d$, are $\mathsf m+O(\lambda)$ and $\Sigma+O(\lambda)$, and the third absolute moment is $O(\lambda)$. Replace the Poisson sum gradually by a Gaussian vector: let $Y_s$ be the sum of a Poisson sum with intensity $(1-s)d$ and an independent Gaussian vector with mean $s\mathsf m$ and covariance $s\Sigma$. All exponential moments of $Y_s$ are bounded. For the test function
$\mathsf A(y)=\Lambda(q^{-1}\sum_ae^{y_a})$, whose derivatives grow at most exponentially, a Taylor expansion of the jumps and Gaussian integration by parts show that $\frac d{ds}\E\mathsf A(Y_s)=O(\lambda)$. The constant part $\tau P_{r-1}(x)$ of the covariance multiplies all likelihoods by the same log-normal variable of mean one and adds
$\frac12\tau P_{r-1}(x)$ to the divergence. Since $P_r(x)-P_{r-1}(x)=xP_r'(x)/r$,
\begin{equation}\label{eq:potdense}
  \Phi_d(\nu)=\psi_G(\rho)+\frac\tau2P_{r-1}(x)-\frac{\tau(r-1)}{2r}P_r(x)+O(\lambda)=\psi_G(\rho)-\frac\tau{2r}\big(xP_r'(x)-P_r(x)\big)+O(\lambda),
\end{equation}
uniformly in $\nu$. The maximiser $\xi_d$ is invariant under permutations, so $F_\lambda(d)\le\mathcal F(\tau)+C|\lambda|$.

\step{Lower bound.} The right side of \eqref{eq:potdense} cannot be realised directly, because $\nu$ need not be a fixed point. Given $x\in[0,1]$ let $\nu=(1-x)\delta_o+x\pi$, and consider for $0\le s\le1$ the network of density $sd$ with the field $(1-s)d\,M(\nu)$. Let $y$ be the parameter $x(\mub_n)$ for this network. The mean of the overlap matrix $R$ of \S\ref{subsec:overlap} has the entries
$q^{-2}(1+y(q\one_{\{a=b\}}-1))$. Since $\Lambda(1+v)=\frac12v^2+O(v^3)$, and since $\E\,\mathsf Q_r(R)\ge P_r(y)-C/n$ by Jensen's inequality, the derivative of $f_n$ in the density, multiplied by $d$, is at least
$\frac\tau{2r}P_r(y)-C(|\lambda|+\frac1n)$. The derivative in the field, multiplied by $d$, is the energy of a relation in which one member reports with a law of parameter $y$ and the others with law $\nu$, that is, by \eqref{eq:Ycov},
\[
  \frac\tau2\Big[P_r(x)+\frac{(y-x)P_r'(x)}r\Big]+O(\lambda).
\]
Since $P_r$ is convex on $[0,1]$, the difference of the two is at least $-\frac{\tau(r-1)}{2r}P_r(x)-C(|\lambda|+\frac1n)$. Integrate over $s$, starting from the value $\psi(dM(\nu))$ at $s=0$, and compare with \eqref{eq:potdense}.
\end{proof}

To pass from functions to thresholds we need a lower bound for the slope of $F_\lambda$ behind the threshold that is uniform as $\lambda\to0$.

\begin{lemma}\label{lem:slope}
There are $\lambda_0,c>0$, depending on $q$ and $r$, such that for $0<|\lambda|\le\lambda_0$, $F_\lambda(s)>0$ and $u=\lambda^2s<\frac1{r-1}$,
\begin{equation}\label{eq:slope}
  F_\lambda(s')\ge F_\lambda(s)+c\,\lambda^2\big(1-(r-1)u\big)^2(s'-s)\qquad(s'\ge s).
\end{equation}
\end{lemma}

\begin{proof}
Consider the network of density $s$, and let $\sigma$, $\tau$, $R$ be as in \S\ref{subsec:overlap}. Denote the likelihood ratio of the network with respect to the null model by $L$, and the one given the labels $\sigma$ by $L_\sigma$. The joint law of the network, $\sigma$ and $\tau$ has the density $L_\sigma L_\tau/L$ with respect to the null model and two independent
vectors of independent labels. For two label vectors with the overlap matrix $R$ the mean of $L_\sigma L_\tau$ under the null model is $\exp\{\frac{nu}r\mathsf Q_r(R)+O(1)\}$, and two independent label vectors have this overlap matrix with probability at most $e^{-nD(R\Vert R^0)}$. Moreover $L\ge e^{nF_\lambda(s)/2}$ with probability tending to one, by Theorem~\ref{thm:limit} and \eqref{eq:varn}. So
the probability that $R$ lies in a set $\mathcal U$ is at most
\[
  o(1)+e^{-nF_\lambda(s)/2}\sum_{R\in\mathcal U}\exp\Big\{n\Big[\frac ur\,\mathsf Q_r(R)-D(R\,\Vert\,R^0)\Big]+O(1)\Big\},
\]
where the sum is over at most $(n+1)^{q^2}$ matrices. By Taylor expansion at $R^0$, with $Y=R-R^0$,
\[
  \frac ur\,\mathsf Q_r(R)\le\frac{q^2}2(r-1)u\norm{\Pi Y\Pi}^2+C\norm Y^3,\qquad D(R\,\Vert\,R^0)\ge\frac{q^2}2\norm Y^2-C\norm Y^3 .
\]
So the exponent is at most $O(1)$ if $\norm Y\le c(1-(r-1)u)$ with a small constant $c$. Hence $\norm Y\ge c(1-(r-1)u)$ with probability tending to one. By \eqref{eq:d2}, the lower bound in \eqref{eq:BR} and the law of large numbers for the row and column sums, $\partial_tf_n(s)\ge c'\lambda^2(1-(r-1)u)^2$ for large $n$. So $F_\lambda'(s+)\ge c'\lambda^2(1-(r-1)u)^2$, and $F_\lambda$ is convex.
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:dense}]
The coefficients of $P_r$ are non-negative and those of order $0$ and $1$ vanish, so $xP_r'-P_r\ge\frac12xP_r'=\frac{r(q-1)}{2\tau}x\rho$. Also $\psi_G(\rho)\le C\rho^2$, and $\rho\le C\tau x$. So for small $\tau$ the bracket in \eqref{eq:psiG} is at most $\rho\,(C\rho-\frac{q-1}4x)\le0$, and $\tau_{q,r}>0$. For $x\to0$ we have $\rho=(r-1)\tau x+O(x^2)$,
$\psi_G(\rho)=\frac{q-1}4\rho^2+O(\rho^3)$, and the bracket equals
\begin{equation}\label{eq:quad}
  \tfrac{q-1}4(r-1)\tau\big((r-1)\tau-1\big)x^2+O(x^3).
\end{equation}
Hence $\tau_{q,r}\le\frac1{r-1}$.

Let $G_\lambda(u)=F_\lambda(u/\lambda^2)$; by the first part $G_\lambda\to\mathcal F$ locally uniformly. The functions $G_\lambda$ are convex, non-negative and vanish at $0$. So the same is true for $\mathcal F$, and $\mathcal F>0$ on $(\tau_{q,r},\infty)$. If $v>\tau_{q,r}$, then $G_\lambda(v)>0$ for small $\lambda$; so the limit superior of $\lambda^2d_*$ is at most $\tau_{q,r}$. If its limit inferior were smaller, there would be fixed $u<v<\tau_{q,r}$ with $G_\lambda(u)>0$ for a sequence $\lambda\to0$, and
Lemma~\ref{lem:slope} would contradict $\mathcal F(v)=0$. Let $\tau_{q,r}<v_0<\frac1{r-1}$. On $[0,v_0]$ the slope of $G_\lambda$ behind its zero set is at least a constant $c_0$, and the same holds for $\mathcal F$. Together with $|G_\lambda-\mathcal F|\le C|\lambda|$ this gives $|\lambda^2d_*-\tau_{q,r}|\le C|\lambda|/c_0$.

Let $r=2$, $q\ge5$; then $\tau_{q,2}<1$ by \eqref{eq:cubic} below. On the curve put $s=a_*(b)-b$. By \eqref{eq:curve} $s=O(\sqrt b)$, so $\lambda=s/(s+qb)=O(b^{-1/2})$, and $s^2/(q(s+qb))=\lambda^2d_*=\tau_{q,2}+O(b^{-1/2})$. Solve for $s$.
\end{proof}

\subsection{Which thresholds are of Kesten--Stigum type?}

At $\tau=\frac1{r-1}$ the quadratic term in \eqref{eq:quad} vanishes. The next term decides in most cases.

\begin{theorem}\label{thm:classify}
We have $\tau_{q,r}=\frac1{r-1}$ if and only if $r=2$ and $q\le4$, or $r=3$ and $q\le3$, or $4\le r\le6$ and $q=2$. Moreover, for given $q$, $r$ and for all sufficiently small $|\lambda|$:
\begin{enumerate}
\item if $(q,r)$ is not in this list, then $d_*(q,r,\lambda)<t_{\rm KS}$;
\item if $(q,r)$ is in the list and $(q,r)\ne(3,3)$, then $d_*(q,r,\lambda)=t_{\rm KS}$, and nothing can be recovered at $t_{\rm KS}$;
\item if $q=r=3$, the statement of \textup{(ii)} holds for $\lambda>0$, whereas $d_*(3,3,\lambda)<t_{\rm KS}$ for every $\lambda<0$.
\end{enumerate}
\end{theorem}

Here ``nothing can be recovered'' means $A_n\to\frac1q$ in probability for every estimator. For $q=2$ statement (i), that is the case $r\ge7$, is contained in \cite[Corollary~3]{GP24}, and (ii) for $r\ge3$ is \cite[Theorem~1]{GP24}; for $r=3,4$ it holds without a condition on the degree, by \cite{GuP23b} for $\lambda>0$ and by \cite{Gu26} for both signs. The case $q=r=3$, $\lambda>0$ is new; it was left open in
\cite{ITC26}. Statement (i) for $q\ge3$ and $\lambda>0$ overlaps with \cite{ITC26}, and for $r=2$ and $q\ge5$ it is contained in \cite{Gu27}, as explained in \S\ref{subsec:related}.

\begin{proof}[Proof, except for $q=r=3$ and $\lambda>0$]
Let $V=\frac1q\sum_ae^{g_a-(q-1)\rho/2}-1$. Then
\begin{align*}
  \E V^2&=\frac{e^{(q-1)\rho}+(q-1)e^{-\rho}}q-1=\frac{q-1}2\rho^2+\frac{(q-1)(q-2)}6\rho^3+O(\rho^4),\\
  \E V^3&=(q-1)\rho^3+o(\rho^3);
\end{align*}
for the second formula use $V=\frac\rho2(\chi^2_{q-1}-(q-1))+O(\rho^{3/2})$ in $L^4$, where $\chi^2_{q-1}$ has a chi-square law, whose third central moment is $8(q-1)$. As $\Lambda(1+v)=\frac{v^2}2-\frac{v^3}6+O(v^4)$, $\psi_G(\rho)=\frac{q-1}4\rho^2+\frac{(q-1)(q-4)}{12}\rho^3+o(\rho^3)$. Insert
$\rho=x+\frac12(r-2)(q-2)x^2+O(x^3)$, valid for $\tau=\frac1{r-1}$, and the coefficients of $P_r$. At $\tau=\frac1{r-1}$ the bracket in \eqref{eq:psiG} equals
\begin{equation}\label{eq:cubic}
  \frac{q-1}{12}\big[q-4+(r-2)(q-2)\big]x^3+o(x^3).
\end{equation}
This is positive for small $x$ if $q\ge5$, if $q=4$ and $r\ge3$, and if $q=3$ and $r\ge4$. For $q=2$ and $r\ge7$ take $x=1$: since $\psi_G(\rho)>\frac{q-1}2\rho-\log q$, the bracket is larger than $\frac{\tau}{2r}(q^{r-1}-1)-\log q$, see \eqref{eq:bracket} below, and at $\tau=\frac1{r-1}$ this is positive if
$2^{r-1}-1>2r(r-1)\log2$, which holds for $r=7$ and then for all larger $r$. In all these cases $\mathcal F(\frac1{r-1})>0$, hence $\tau_{q,r}<\frac1{r-1}$ by continuity, and (i) follows from Theorem~\ref{thm:dense}.

For $q=r=2$ statement (ii) is contained in Corollary~\ref{cor:qsmall}. In the other cases of (ii) there is no reconstruction on the Poisson tree of Proposition~\ref{prop:trees} if $(r-1)d\lambda^2\le1$ and $d$ is large enough, for both signs of $\lambda$: for $r=2$, $q\in\{3,4\}$ this is \cite[Theorem~1.12]{MSS23}, and for $q=2$, $3\le r\le6$ it is \cite[Theorem~5]{GP24}. So Propositions~\ref{prop:trees}(i)
and \ref{prop:KS} give (ii), and $\tau_{q,r}=\frac1{r-1}$ by Theorem~\ref{thm:dense}. Finally for $q=r=3$ condition \eqref{eq:strict} reads $-2\lambda>0$.
\end{proof}

\begin{theorem}\label{thm:three}
There is a $\lambda_0>0$ such that $d_*(3,3,\lambda)=\frac1{2\lambda^2}$ and $F_\lambda'\big(\frac1{2\lambda^2}+\big)=0$ for $0<\lambda<\lambda_0$.
\end{theorem}

In this case the cubic coefficient in \eqref{eq:cubic} vanishes at $\lambda=0$, and the decision is made by a term of fourth order and by the first correction in $\lambda$. Both have the favourable sign when $\lambda>0$. Away from $x=0$ we need an inequality for the function
\begin{equation}\label{eq:Xrho}
  X(\rho)=\E\mathsf f(p_\rho),\qquad\mathsf f(p)=\tfrac12\Big(3\sum_ip_i^2-1\Big),
\end{equation}
where $p_\rho$ is the posterior vector of a uniform label on $\{1,2,3\}$ after the Gaussian observation with signal strength $\rho$.

\begin{lemma}[computer assisted]\label{lem:certificate}
$X\big(x+\frac{x^2}2\big)<x$ for $0<x\le1$. Moreover $X(\rho)=\rho-\frac{\rho^2}2-\frac{\rho^3}2+O(\rho^4)$ as $\rho\to0$.
\end{lemma}

The proof is given in Appendix~\ref{app:certificate}. It uses the derivatives of $X$ and the evaluation of $X$ at $289$ points in integer arithmetic with rigorous error bounds.

\begin{proof}[Proof of Theorem~\ref{thm:three}]
Let $\lambda>0$, $d=\frac1{2\lambda^2}$, and let $\mu$ be a fixed point at $d$ that is invariant under permutations, $x=x(\mu)$, $x_4=x_4(\mu)$. We show that $x=0$ if $\lambda$ is small. Then the canonical law at $d$ is trivial, $F_\lambda'(d+)=H(\xi_d)=0$, and Proposition~\ref{prop:KS}(i) gives $d_*=t_{\rm KS}$.

\step{A generator.} Let the relations of the root arrive at the times of a Poisson process on $[0,1]$. Each brings two independent reports $o+v,o+v'\sim\mu$, hence the likelihood vector $w=\one+\lambda Y$ with $Y_a=3(v_a+v_a')+9v_av_a'$. Since $\E Y=0$, the posterior vector $p$ of the root changes only at arrivals, and its law at time $1$, started from $o$, is $K_d\mu=\mu$. For smooth $h$ the
generator of this Markov process is
\[
  \mathcal A h(p)=d\,\E\big[M\,(h(T_wp)-h(p))\big],\qquad M=p\cdot w,\quad T_wp=\frac{p\had w}M .
\]
Let $\mathcal L$ be the generator of the posterior process of the Gaussian observation in the time $\rho$,
\begin{equation}\label{eq:L}
  \mathcal Lh(p)=\frac32\sum_{i,j}p_ip_j\Big(\one_{\{i=j\}}-p_i-p_j+\sum_kp_k^2\Big)\partial_{ij}h(p).
\end{equation}
Write $\Theta=\diag p-pp\T$. Then $T_wp-p=\lambda\Theta Y/M$, and $M\cdot(\lambda\Theta Y/M)$ has mean zero. By \eqref{eq:Ycov} with $r=q=3$ and $\tau=\frac12$, $d\lambda^2\,\E YY\T=\rho(3I-\one\one\T)+x^2\one\one\T$ with $\rho=x+\frac{x^2}2$, and $\Theta\one=0$. Expanding to second and third order we obtain for every fixed $k$
\begin{equation}\label{eq:Abounds}
  \norm{\mathcal Ah}_{C^k}\le C_kx\norm h_{C^{k+2}},\qquad
  \norm{(\mathcal A-\rho\mathcal L)h}_{C^k}\le C_k\lambda\,\E|Y|^3\,\norm h_{C^{k+3}} .
\end{equation}

\step{$x\to0$.} Suppose that there are $\lambda\downarrow0$ and fixed points with $x>0$. If $x\to x_0>0$ along a subsequence, the Gaussian approximation in the proof of Theorem~\ref{thm:dense}, applied to the test function $y\mapsto\frac13\sum_ie^{y_i}\,\mathsf f(e^y/\sum_ie^{y_i})$, gives $x_0=X(x_0+\frac{x_0^2}2)$, which contradicts
Lemma~\ref{lem:certificate}. So $x\to0$.

\step{Small $x$.} Let $h(p)=|p-o|^4$. Expanding the semigroup once and using \eqref{eq:Abounds}, $x_4=\mathcal Ah(o)+O(x^2)\le Cd\,\E|\lambda Y|^4+Cx^2\le C\lambda^2(x_4+x^2)+Cx^2$, so $x_4\le Cx^2$ and $\E|Y|^3\le Cx^{3/2}$. Therefore $\mathcal A^j\mathsf f(o)=\rho^j\mathcal L^j\mathsf f(o)+O(\lambda x^{j+1/2})$ for $j=2,3$ and $\norm{\mathcal A^4\mathsf f}_\infty=O(x^4)$. For $j=1$ we compute more precisely. With
$b=3v\cdot v'$ and $V=v+v'+3\Pi(v\had v')$ we have $M=1+\lambda b$ and $T_wo-o=\lambda V/M$, so
\begin{equation}\label{eq:Af}
  \mathcal A\mathsf f(o)=\frac12\,\E\frac{\frac32|V|^2}{1+\lambda b}=\rho-\lambda x^2+O(\lambda x^{5/2}+\lambda^2x^2).
\end{equation}
Indeed $\frac32\E|V|^2=2x+x^2$, and $\frac32\E[b|V|^2]=2x^2+O(x^{5/2})$, where the main term is $9\,\E(v\cdot v')^2$ with $\E(v\cdot v')^2=\frac29x^2$. By the derivatives of $X$ in Lemma~\ref{lem:certificate}, $\mathcal L^j\mathsf f(o)=1,-1,-3$ for $j=1,2,3$. The expansion of the semigroup to third order gives
\[
  x=\mathcal A\mathsf f(o)+\tfrac12\mathcal A^2\mathsf f(o)+\tfrac16\mathcal A^3\mathsf f(o)+O(x^4)
   =\rho-\frac{\rho^2}2-\frac{\rho^3}2-\lambda x^2+o(x^3+\lambda x^2)=x-x^3-\lambda x^2+o(x^3+\lambda x^2).
\]
For small $x>0$ and $\lambda>0$ this is impossible.
\end{proof}

\subsection{Relations among many vertices}

\begin{theorem}\label{thm:arity}
For every fixed $q\ge2$,
\begin{equation}\label{eq:arity}
  \tau_{q,r}\sim\frac{2r\log q}{q^{r-1}-1}\qquad(r\to\infty).
\end{equation}
\end{theorem}

For $q=2$ the upper bound is due to Y.~Gu and Pandey \cite{GP24}, whose lower bound was smaller by a factor of order $r$. The right side has a simple interpretation: it is the value at which the divergence of the network from the null model, given the labels, equals the entropy of the labels.

\begin{proof}
Let $I_G(\rho)=\frac{q-1}2\rho-\psi_G(\rho)$, the mutual information between the label and the Gaussian observation; $0<I_G(\rho)<\log q$ for $\rho>0$. The bracket in \eqref{eq:psiG} can be written as
\begin{equation}\label{eq:bracket}
  \frac\tau{2r}\big[P_r(x)+(1-x)P_r'(x)\big]-I_G(\rho).
\end{equation}
At $x=1$ it is larger than $\frac\tau{2r}(q^{r-1}-1)-\log q$. Hence $\tau_{q,r}\le U_r:=2r\log q/(q^{r-1}-1)$.

For the lower bound take for each $r$ a $\tau\le U_r$ with $\mathcal F(\tau)>0$ and an $x>0$ for which the bracket is positive. We show first that $x\to1$ as $r\to\infty$. Put $\mathsf a=1+(q-1)x$ and $\mathsf b=1-x$, so that $P_r'(x)=\frac{r(q-1)}q(\mathsf a^{r-1}-\mathsf b^{r-1})$. By the mean value theorem $\rho\le\tau(r-1)x\,\mathsf a^{r-2}$. If $x\le1-\epsilon$, then
$\mathsf a\le q-(q-1)\epsilon$ and $\rho/x\to0$; but we saw that the bracket is at most $\rho(C\rho-\frac{q-1}4x)$, which is negative in this case.

Now $P_r+1$ is the average of $\mathsf a^{r-1}$ and $\mathsf b^{r-1}$ with the weights $\mathsf a/q$ and $(q-1)\mathsf b/q$. Therefore $P_r\le\mathsf a^{r-1}-1\le\mathsf a^{r-1}-\mathsf b^{r-1}=\frac q{r(q-1)}P_r'$, and positivity of \eqref{eq:bracket} gives
\[
  \frac{I_G(\rho)}\rho<\frac{q-1}2\Big(1-x+\frac q{r(q-1)}\Big)\longrightarrow0 .
\]
The quotient on the left is bounded below on bounded intervals, since its limit at zero is $\frac{q-1}2$. So $\rho\to\infty$ and $I_G(\rho)\to\log q$. By convexity $P_r(x)+(1-x)P_r'(x)\le P_r(1)=q^{r-1}-1$, and we conclude that $\tau/U_r\ge I_G(\rho)/\log q\to1$.
\end{proof}

\section{When the network carries no trace of finer classes}\label{sec:contiguity}

Theorem~\ref{thm:recovery} says that vertices cannot be assigned to classes finer than those of $\V_{t-}$ with high probability. Could the network nevertheless show that finer classes exist? At a splitting density it may, as
we saw in \S\ref{subsec:cycles}. In this section we prove Theorem~\ref{thm:contig}: for pair interactions the network is always contiguous to the network of the quotient $\theta/\V_{t+}$, whose classes are those that are visible immediately above the density $t$.

To simplify the notation we assume that there is a single type, with a symmetric positive matrix $B$; so $c=\frac12$, $W=B$, $M(\mu)$ is the law of $Bu$, and $H=H^*$. For a pair $\{i,j\}$ the mean number of edges is $tB_{\sigma_i\sigma_j}/(n-1)$. For several types of pairs the same proof applies: a step of the recursion uses one of several matrices $B_b$, and one sums over $b$ in
the definition of $M$, in Lemma~\ref{lem:strictstable}, and wherever a sum over pairs $i<j$ occurs; the energy is still a quadratic form. Let $\V=\V_{t+}$ be the common value of $\V_{s'}$ for $s'>t$ close to $t$. Let $m$ be the number of its classes, $\J,\Pj,\bar p,\bar B$ the objects that belong to $\V$, and
\begin{equation}\label{eq:Bcirc}
  B^\circ=B-\Pj\T\bar B\Pj,\qquad\text{so that}\quad B^\circ\J=0,
\end{equation}
because $\V$ is equitable. Write $\mathbf P_n$ and $\mathbf Q_n$ for the laws of the Poisson networks of density $t$ for $\theta$ and for $\theta/\V$, without labels.

\subsection{Consequences}

Before the proof we note two corollaries of Theorem~\ref{thm:contig}. First, let $T$ be a parameter, that is, a function of the model with values in a metric space, for which there is an estimator that is consistent in every fixed model. Then $T(\theta)=T(\theta/\V_{t+})$. If $t$ is not a splitting density, $\V_{t+}=\V_{t-}$; so nothing but the visible quotient can be estimated, and the
visible quotient itself can be estimated by Theorem~\ref{thm:rootn}. Second, for the symmetric block model the threshold for recovery is also the threshold for the existence of a consistent test. This is a theorem of Mossel, Sly and Sohn \cite{MSS25}, who treat a large class of models in which nothing is visible below the threshold, including relations among several vertices; for $q=2$ see \cite{MNS15}, and for
$\lambda<0$ \cite{COEJ18}. Above the threshold their test is consistent along subsequences; for the whole sequence see also \cite[Corollary~3]{Eri26}. We state the result because Theorem~\ref{thm:contig} gives a different proof.

\begin{corollary}\label{cor:testing}
Let $q\ge2$, $\lambda\ne0$, and compare the block model of Theorem~\ref{thm:sbm} with the homogeneous random graph with edge probability $d/(n-1)$.
\begin{enumerate}
\item If $d<d_*(q,\lambda)$, then the two sequences of random graphs are mutually contiguous, and the divergence of the block model from the homogeneous graph is bounded.
\item If $d>d_*(q,\lambda)$, there is a test that distinguishes them with error probabilities tending to zero.
\end{enumerate}
\end{corollary}

\begin{proof}
For $d<d_*$ we have $\V_{d-}=\V_{d+}=\{[q]\}$ by Proposition~\ref{prop:onethreshold}, and the quotient is the homogeneous graph. For $d>d_*$ the number of classes $\hat m$ of Theorem~\ref{thm:soft} tends to $q$ in the block model and to $1$ in the homogeneous graph.
\end{proof}

The new content of Theorem~\ref{thm:contig} is the case in which some classes are visible and others are not. Then second moment methods are not available, and neither is a product measure with which one could compare.

\subsection{Strict stability}

Let $s>t$ be such that $\V_{s'}=\V$ for all $s'\in(t,s]$ and for $s'$ in a neighbourhood of $s$, and such that the convex function $F$ and the non-decreasing function $s'\mapsto\int|u|_2^2\,\xi_{s'}(du)$ are differentiable at $s$. Put $\nu=\xi_s$. By Theorem~\ref{thm:least} $\nu$ is the only maximiser at $s$, and
$\supp\nu\subset\im\J$.

\begin{lemma}\label{lem:strictstable}
Let $w_1,w_2,\dots$ be independent with law $\nu$ and $C_k=D_{w_k}B\cdots D_{w_1}B$. There are constants $C$ and $\varrho<1$ with $s^k\,\E\,\omega(C_k)\le C\varrho^k$.
\end{lemma}

\begin{proof}
Conjugation with $D_p^{1/2}$ turns $D_wB$, $w\in\im\J$, into the product of a diagonal matrix that is constant on classes and $D_p^{1/2}BD_p^{1/2}$. As $\V$ is equitable, both factors preserve the span of the vectors $(\sqrt{p_a}\one_{\{a\in A\}})_a$ and its orthogonal complement. So $C_k$ is conjugate to a direct sum
$C_k^{\sf v}\oplus C_k^{\sf h}$ of a visible and a hidden part, and $C_k^{\sf v}$ is conjugate to $\bar C_k=D_{\Pj w_k}\bar B\cdots D_{\Pj w_1}\bar B$. Since $|C_k|\le C|C_kp|$ and $C_kp\in\im\J$, the norms of $C_k$ and $\bar C_k$ are comparable. Expanding $\wedge^2C_k$ we find
\begin{equation}\label{eq:visiblehidden}
  c\Big(\omega(\bar C_k)+\frac{\norm{C_k^{\sf h}}^2}{|C_k|}\Big)\le\omega(C_k)\le C\Big(\omega(\bar C_k)+\frac{\norm{C_k^{\sf h}}^2}{|C_k|}\Big).
\end{equation}

\step{The hidden part.} Let $s'>s$ be another density with $\V_{s'}=\V$. By Lemma~\ref{lem:stable} and \eqref{eq:visiblehidden} the mean of $\norm{C_k^{\sf h}}_F^2/(\one\T C_kp)$ under $\xi_{s'}^{\otimes k}$ grows at most like $s'^{-k}e^{o(k)}$. This function is convex in each $w_i\in\im\J$ separately, being a quadratic form divided
by a positive linear one. As $\nu\pe\xi_{s'}$, its mean under $\nu^{\otimes k}$ is not larger. So $s^k\,\E\norm{C_k^{\sf h}}^2/|C_k|\le(s/s')^ke^{o(k)}$.

\step{The visible part.} Let $h\downarrow0$, $\bar\nu=\Pj_\#\nu$ and $\bar\nu_h=\Pj_\#\xi_{s+h}$, fixed points of the quotient. By \eqref{eq:Kdiff} for the quotient,
\[
  \bar\nu_h-\bar\nu=\mathcal S^*_{\Gamma_h}(\bar\nu_h-\bar\nu)+(K_{s+h}\bar\nu_h-K_s\bar\nu_h),\qquad\Gamma_h\to s\,\bar\nu\otimes\delta_{\bar B}.
\]
Both terms are non-negative on convex functions. Iterate, apply this to $\mathsf g(v)=|v|_2^2$ and divide by $h$. The left side stays bounded: by a martingale coupling it is at most $Ch^{-1}\int|u|_2^2\,d(\xi_{s+h}-\xi_s)$, and $\int|u|_2^2\,d\xi_{s'}$ is differentiable at $s$. Hence
$\sum_ks^k\,\E\,\Xi(T_{\bar C_k}\mathsf g)<\infty$, where $\Xi$ is the derivative of $K_{s'}\bar\nu$ in $s'$ at $s$. Differentiating the Poisson series,
\[
  \Xi(g)=\E\Big[(w\T\bar Bv)\big(g(w')-g(w)-\nabla g(w)\cdot(w'-w)\big)\Big],\qquad w'=\frac{D_w\bar Bv}{w\T\bar Bv},\quad v,w\sim\bar\nu\text{ independent}.
\]
We claim that $\Xi(T_{\bar C}\mathsf g)\ge c\,\omega(\bar C)$ for all products $\bar C=\bar C_k$, with $c$ independent of $k$. Let $|\bar C|=1$. The vector $\mathsf a=\bar C\T\one$ has entries bounded below, and for a row $\mathsf b$ of $\bar C$ the contribution to $\Xi(T_{\bar C}\mathsf g)$ is the mean of
\[
  (w\T\bar Bv)\,(\mathsf a\cdot w')\Big(\frac{\mathsf b\cdot w'}{\mathsf a\cdot w'}-\frac{\mathsf b\cdot w}{\mathsf a\cdot w}\Big)^2 .
\]
It does not change if a multiple of $\mathsf a$ is added to $\mathsf b$. If it vanishes, the quotient $\mathsf b\cdot w/\mathsf a\cdot w$ does not change when a message from $\supp\bar\nu$ is added. Since $\supp\bar\nu$ is the closure of the points that are obtained from the posterior without messages by adding messages, the quotient is constant on
$\supp\bar\nu$, which spans $\R^m$; so $\mathsf b$ is a multiple of $\mathsf a$. By compactness the contribution is at least $c$ times the squared distance of $\mathsf b$ from $\R\mathsf a$, and the sum over the rows is at least $c\norm{\wedge^2\bar C}^2$. This proves the claim. Therefore $s^k\E\,\omega(\bar C_k)\to0$. Since $|\bar C\bar C'|\ge c|\bar C||\bar C'|$ for
products of this form, $\omega(\bar C\bar C')\le C\omega(\bar C)\omega(\bar C')$, and the decay is exponential.
\end{proof}

\subsection{Exchanging edges for marks}

Let $\tau=M(\nu)$, a measure on vectors that are constant on classes, and let $\mathfrak m$ be a probability measure on a compact set of such vectors with positive entries; we fix it in \S\ref{subsec:expo}. Consider networks of density $x\in[0,s]$ with the field $y'\tau+z\,\mathfrak m$. On the path $y'=s-x$, $z=0$ edges are gradually replaced by marks that carry the same
messages.

\begin{lemma}\label{lem:path}
There are an open set $\mathcal U\subset\R^3$ that contains all points $(x,s-x,0)$ with $0\le x\le s$, and constants $C$ and $\varrho<1$, such that the following holds for all $(x,y',z)\in\mathcal U$ with non-negative coordinates.
\begin{enumerate}
\item The set $\Mx$ at the density $x$ and the field $y'\tau+z\,\mathfrak m$ consists of one law $\nu(x,y',z)$. It is supported in $\im\J$ and depends continuously on the parameters, and $\nu(x,s-x,0)=\nu$. Its projection is the unique maximiser for the quotient, and $F$ has the same value for $\theta$ and for
  $\theta/\V$.
\item Lemma~\ref{lem:strictstable} holds with $x$ and $\nu(x,y',z)$ in place of $s$ and $\nu$, and with the constants $C$ and $\varrho$.
\item $\big|\int g\,d\nu(x,s-x,z)-\int g\,d\nu\big|\le Cz\sup\norm{\nabla^2g}$ for all $g\in C^2$.
\end{enumerate}
The same is true if $B$ is replaced by $B-\gamma\one\one\T$ with a sufficiently small $\gamma\ge0$, and $\nu$ by the corresponding maximiser at $s$.
\end{lemma}

\begin{proof}
\step{On the path.} In the proof of Theorem~\ref{thm:least} take $\alpha=\nu$. Since $\nu$ is the only maximiser at $s$, the limit $\mu$ there equals $\nu$, and it was shown that the function $G$ vanishes:
\begin{equation}\label{eq:pathvalue}
  F\big(x,(s-x)\tau\big)=\psi(s\tau)-x\,H(\nu)=\Phi_{x,(s-x)\tau}(\nu)\qquad(0\le x\le s).
\end{equation}
So $\nu$ is a maximiser at every point of the path. Let $0<x<s$ and let $\alpha\ne\nu$ be another maximiser there, with $\alpha\pe\nu$ or $\nu\pe\alpha$. If $x$ increases by $h$, messages of law $M(\nu)$ are replaced by messages of law $M(\alpha)$, so $\alpha$ becomes a super- or subsolution, and as in \eqref{eq:Gslope}
\[
  F\big(x+h,(s-x-h)\tau\big)-\Phi_{x+h,(s-x-h)\tau}(\nu)\ge h\big[H(\alpha)-H(\nu)-\Lambda_{M(\nu)}(\alpha-\nu)\big]+o(h)>0
\]
by Lemma~\ref{lem:gap}, which contradicts \eqref{eq:pathvalue}; for pairs the expression in brackets is a quadratic form in $\alpha-\nu$, so the order of the two laws does not matter. By Theorem~\ref{thm:least} the smallest maximiser is comparable with $\nu$; so it equals $\nu$. Hence the canonical law is comparable with $\nu$ and also equals $\nu$, and by Theorem~\ref{thm:least} there is no other maximiser.

\step{Near the path.} On measures of mass zero and mean zero consider $\norm\eta_{(2)}=\sup\{|\int g\,d\eta|:\norm{\nabla^2g}\le1\}$, which metrises weak convergence on $\Pp$. For $\mathsf x=Cv/|Cv|$ the second derivative of $T_Cg$ at $v$ in the direction $e$ is
$|Cv|^{-1}\nabla^2g(\mathsf x)[e',e']$ with $e'=(I-\mathsf x\one\T)Ce$, and $|e'|\le C'\norm{\wedge^2C}/|C|$. So $\norm{\nabla^2T_Cg}\le C'\omega(C)\sup\norm{\nabla^2g}$. By \eqref{eq:Kdiff} and Lemma~\ref{lem:strictstable}, with step measures of mass $x\le s$, some fixed power of $K$ contracts $\norm\cdot_{(2)}$ by the factor $\frac12$ near $\nu$, for all parameters near
the path, also if $B$ is slightly changed: for a fixed number of steps all expectations are continuous. So near $\nu$ there is at most one fixed point. The function $F$ is Lipschitz in the entries of $B$, because $f_n$ is, uniformly in $n$: one more edge changes the logarithm of the likelihood ratio by a bounded amount. So $\Mx$ is upper semicontinuous in all parameters including $B$, near the
path all maximisers are close to $\nu$, and $\Mx$ has one element. The same applies to the quotient; the lift of its maximiser, as in Lemma~\ref{lem:support}(iii), is a fixed point near $\nu$, hence equal to the maximiser of $\theta$. This gives (i); (ii) follows by continuity and submultiplicativity, and (iii) from the contraction, because a field of mass $z$ changes $K\nu$ by $O(z)$
in the norm $\norm\cdot_{(2)}$.

\step{Smaller matrices.} Let $B_\gamma=B-\gamma\one\one\T$. The partition $\V$ is equitable for $B_\gamma$ as well. For small $\gamma$ there is one maximiser $\nu_\gamma$ at $(s,0)$, and it is close to $\nu$. Let $\tau_\gamma$ be the law of $B_\gamma u$, $u\sim\nu_\gamma$. The points $(x,(s-x)\tau_\gamma)$ with the matrix $B_\gamma$ are close to the path, and $\nu_\gamma$ is a fixed point at
each of them. So all that was proved near the path holds near these points, with $\nu_\gamma$ in place of $\nu$.
\end{proof}

\subsection{Exponential bounds}\label{subsec:expo}

Let $\mathfrak m$ be a purely atomic probability measure on a box in $(0,\infty)^m$ whose atoms span $\R^m$, are dense in a neighbourhood of $\one$ and are not atoms of $\tau$. In this section squares $|\cdot|^2$ of vectors refer to the Euclidean norm. We regard vectors in $\R^m$ as functions on $[q]$ that are constant on classes. Fix $b>0$ small, such that $(x,s-x,z)\in\mathcal U$ for $0\le x\le s$, $0\le z\le2b$. For $0<z\le b$ let $\mathcal Y=\mathcal Y(x,z)$ be the
network of density $x$ together with marks with the field $(s-x)\tau+z\,\mathfrak m$. Given the classes, the marks have the same law for $\theta$ and for $\theta/\V$. We write $\mathbf P$ and $\mathbf Q$ for the laws of the labels and $\mathcal Y$ in the two models and $X_i=e_{A(\sigma_i)}\in\R^m$ for the indicator of the class of $i$. Let $U_i$ and $V_i$ be the
posterior means of $X_i$ given $\mathcal Y$ under $\mathbf P$ and $\mathbf Q$, and $\mathsf K^{\mathbf P},\mathsf K^{\mathbf Q}$ the posterior covariance matrices of $(X_1,\dots,X_n)$, with blocks $\mathsf K_{ij}$. Let $\bar\nu_{x,z}$ be the projection of $\nu(x,s-x,z)$.

\begin{lemma}\label{lem:expo}
Let $0<a<b$. For every $\epsilon>0$ there is a $c_\epsilon>0$ such that for large $n$, $0\le x\le t$, $a\le z\le b$ and $\mathbf S\in\{\mathbf P,\mathbf Q\}$ each of the following events has $\mathbf S$-probability at most $e^{-c_\epsilon n}$. Here $W_i=\E_{\mathbf S}[X_i\mid\mathcal Y]$.
\begin{enumerate}
\item The distance of $n^{-1}\sum_i\delta_{W_i}$ from $\bar\nu_{x,z}$, in a fixed metric for weak convergence, exceeds $\epsilon$.
\item $\big|n^{-1}\sum_ig_i\cdot(X_i-W_i)\big|>\epsilon$, where the $g_i$ are functions of $\mathcal Y$ and of randomness independent of the labels given $\mathcal Y$, with $|g_i|\le1$; $c_\epsilon$ does not depend on them.
\item $\norm{\mathsf K^{\mathbf S}}_{\rm op}>\epsilon n$.
\end{enumerate}
Moreover $\mathbf P\big(n^{-1}\sum_i|\E_{\mathbf P}[\varphi(\sigma_i)\mid\mathcal Y]|^2>\epsilon\big)\le e^{-c_\epsilon n}$ for every $\varphi:[q]\to[-1,1]$ with mean zero on all classes of $\V$. All this remains true if $\mathcal Y$ contains additional marks with fields on $\Bx$ whose mass tends to zero as $n\to\infty$.
\end{lemma}

The proof uses only Lemma~\ref{lem:path}(i). So the lemma also holds for the network of density $x$ with the field $y'\tau+z\,\mathfrak m$, uniformly for $(x,y',z)$ in a compact subset of $\mathcal U$ with $x,y'\ge0$ and $z>0$, with the projection of $\nu(x,y',z)$ in place of $\bar\nu_{x,z}$. This is used in Appendix~\ref{app:inside}.

\begin{proof}
Let $\ell_{\mathbf S}$ be the logarithm of the likelihood ratio of $\mathcal Y$ with respect to the null model. Given the labels it is a function of independent Poisson variables that changes by at most $C$ with every relation or mark, and the conditional mean changes by at most $C$ if one label is changed. So
$\mathbf S(|\ell_{\mathbf S}/n-F|>\epsilon)\le e^{-cn}$, where $F$ is the limit, which is the same in both models.

Let $\mathbf T$ be a sequence of laws of labels, data and additional randomness with $D(\mathbf T\,\Vert\,\mathbf S)=o(n)$, along a sequence of parameters that converges to $(x,z)$. Put $u_i=\E_{\mathbf S}[e_{\sigma_i}\mid\mathcal Y]$ and $u_i^*=\E_{\mathbf T}[e_{\sigma_i}\mid\mathcal Y]$, where $\mathcal Y$ includes the additional randomness, and $\mu=\nu(x,s-x,z)$. For $\mathbf S=\mathbf Q$ labels are to be read as classes, and $\mu$ as its projection. We show that
\begin{equation}\label{eq:tilt}
  \limsup_n\frac1n\sum_i\E_{\mathbf T}\Lambda(h\cdot u_i^*)\le\Lambda_h(\mu)\quad(h\in\Bx),\qquad
  \frac1n\sum_i\E_{\mathbf T}|X_i^*-W_i|^2\to0,
\end{equation}
with $X_i^*=\E_{\mathbf T}[X_i\mid\mathcal Y]$, and that the first relation holds with equality if $h$ is an atom of $\mathfrak m$.

\step{Forward.} Add marks with field $\delta\cdot\delta_h$, generated from the labels as in the model. Then $D(\mathbf T\,\Vert\,\mathbf S)$ does not change. The mean of the increment of $\ell_{\mathbf S}$ under $\mathbf T$, divided by $n$, converges to the increment of $F$, because a cost $o(n)$ preserves exponential bounds. This mean is the divergence of the predictive law of
the new marks under $\mathbf T$ from the null law minus the divergence of this predictive law from the one under $\mathbf S$. The second term is $o(n)$, and the first is at least $n\delta$ times the average of $\E_{\mathbf T}\Lambda(h\cdot u_i^*)$, as in \eqref{eq:forward}. Divide by $n\delta$ and let $n\to\infty$, $\delta\downarrow0$; the right derivative of $F$ is $\Lambda_h(\mu)$.

\step{Backward.} Let $h$ be an atom. Select each mark of type $h$ with probability $\delta/(z\,\mathfrak m(\{h\}))$ and give the selected marks independent uniform times in $[0,\delta]$. Let $\mathcal Y_-$ be the network and the marks without the selected marks and without the additional randomness, and $Z_i(r)$ the mean of $h\cdot e_{\sigma_i}$ under $\mathbf S$ given $\mathcal Y_-$ and the selected marks before time $r$. As in
\eqref{eq:backward},
\[
  \ell_{\mathbf S}(\mathcal Y)-\ell_{\mathbf S}(\mathcal Y_-)=\mathcal N+\sum_i\int_0^\delta\big[(h\cdot e_{\sigma_i})\log Z_i(r)-Z_i(r)+1\big]dr ,
\]
where $\mathcal N$ is a martingale with bounded jumps and $\log\E_{\mathbf S}e^{\kappa\mathcal N}\le Cn\kappa^2$ for small $\kappa$; by the entropy inequality $\E_{\mathbf T}\mathcal N=o(n)$. Under $\mathbf T$ we may replace $h\cdot e_{\sigma_i}$ by $h\cdot u_i^*$. With ${\rm Br}(u,v)=u\log\frac uv-u+v$ we have $u\log v-v+1=\Lambda(u)-{\rm Br}(u,v)$, and the left derivative of $F$ is
also $\Lambda_h(\mu)$: removing a field $r\delta_h$ gives a canonical law between those for $z-r/\mathfrak m(\{h\})$ and for $z$, and these are continuous in $z$. So
\[
  \frac1n\sum_i\E_{\mathbf T}\Lambda(h\cdot u_i^*)-\frac1{n\delta}\sum_i\int_0^\delta\E_{\mathbf T}{\rm Br}(h\cdot u_i^*,Z_i(r))\,dr\ \ge\ \Lambda_h(\mu)-o(1)
\]
as first $n\to\infty$ and then $\delta\downarrow0$.
Together with the forward part this gives equality in \eqref{eq:tilt} and $(n\delta)^{-1}\sum_i\int_0^\delta\E_{\mathbf T}(h\cdot u_i^*-Z_i(r))^2dr\to0$. Now let $\mathbf T^0$ have the same law of $\mathcal Y$ as $\mathbf T$ and the posterior law of $\mathbf S$ for the labels. Then $D(\mathbf T^0\,\Vert\,\mathbf S)=o(n)$, and the same conclusion holds with $u_i$ in place of
$u_i^*$ and with the same $Z_i(r)$. So $n^{-1}\sum_i\E_{\mathbf T}(h\cdot(u_i^*-u_i))^2\to0$. Since the atoms span $\R^m$, this proves \eqref{eq:tilt}; applied to $\mathbf T^0$, \eqref{eq:tilt} holds for the $u_i$ as well.

\step{Conclusion.} If one of the events had $\mathbf S$-probability at least $e^{-o(n)}$ along a subsequence, let $\mathbf T$ be $\mathbf S$ conditioned on it; then $D(\mathbf T\,\Vert\,\mathbf S)=o(n)$. For (i) it suffices to consider deviations of finitely many probes $\Lambda_h$ with atoms $h$ near $\one$, in one direction, and \eqref{eq:tilt} for $u_i$ gives a contradiction. For (ii),
after splitting according to the sign, $\epsilon\le|\E_{\mathbf T}n^{-1}\sum_ig_i\cdot(X_i^*-W_i)|\to0$. For the last statement take $h=\one\pm\frac12\varphi$; then $\Lambda_h(\mu)=\Lambda(1)=0$, and \eqref{eq:tilt} for $u_i$ contradicts the event. Finally, if $\norm{\mathsf K^{\mathbf S}}_{\rm op}>\epsilon n$ let $v$ be a unit eigenvector for the largest eigenvalue. Its blocks satisfy
$|v_i|\le C/(\epsilon\sqrt n)$. Given $\mathcal Y$, the variable in (ii) with $g_i=\epsilon\sqrt n\,v_i/C$ is bounded and has a variance at least $c\,\epsilon^3$; so it exceeds a constant with probability bounded below, and (iii) follows from (ii).
\end{proof}

If $\mathcal Y^-$ is obtained from $\mathcal Y$ by deleting each mark of the field $z\,\mathfrak m$ independently with probability $\delta/z$, and $W_i^-$ are the corresponding posterior vectors, then for every $\epsilon>0$ and sufficiently small $\delta>0$
\begin{equation}\label{eq:training}
  \mathbf S\Big(\frac1n\sum_i|W_i-W_i^-|^2>\epsilon\Big)\le e^{-c_\epsilon n}.
\end{equation}
Indeed the averages of $|W_i|^2$ and $|W_i^-|^2$ are close by (i) and continuity, and the average of $W_i^-\cdot(W_i-W_i^-)$ is small by (ii), applied to both sets of data with the weights $W_i^-$.

\subsection{The divergence along the path}

Let $\mathsf D(x,z)$ be the divergence of the law of $\mathcal Y(x,z)$ under $\mathbf P$ from its law under $\mathbf Q$. Comparing the joint laws of labels and data we see that $\mathsf D\le Cn$, and $\mathsf D(0,z)=0$, because without edges the two models coincide. An event $E$ that depends on $\mathcal Y$ satisfies
\begin{equation}\label{eq:badevents}
  \mathbf P(E)\le\frac{\mathsf D+\log2}{\log(1/\mathbf Q(E))} .
\end{equation}
So the exceptional events of Lemma~\ref{lem:expo} for $\mathbf S=\mathbf Q$ have $\mathbf P$-probability at most $C_\epsilon(1+\mathsf D)/n$. This is just enough for what follows. Let $\E$ be the expectation under $\mathbf P$, and
\begin{equation}\label{eq:Jn}
  J_n(x,z)=\frac1n\sum_{i<j}\E\big(e_{ij}\big)^2,\qquad e_{ij}=\E\big[B^\circ_{\sigma_i\sigma_j}\mid\mathcal Y\big].
\end{equation}

\begin{proposition}\label{prop:Dineq}
There is a constant $C_0$, and for all $0<a<b$ and $0<\epsilon<1$ there is a constant $C_\epsilon=C_{\epsilon,a}$ such that for all large $n$
\begin{equation}\label{eq:Dineq}
  \partial_x\mathsf D\le(C_0z+\epsilon)\,\partial_z\mathsf D+C_\epsilon\,(1+\mathsf D+J_n)+\frac{C_\epsilon}n\,\partial_z^2\mathsf D\qquad(0\le x\le t,\ a\le z\le b).
\end{equation}
\end{proposition}

\begin{proof}
Put $\delta_i=U_i-V_i$. We write $C$ for constants that do not depend on $\epsilon$; in each step $\epsilon$ is an arbitrary small number.

\step{First derivatives.} Let $\hat b_{ij}=\E_{\mathbf P}[B_{\sigma_i\sigma_j}\mid\mathcal Y]$ and $\hat q_{ij}=\E_{\mathbf Q}[\bar B_{A_iA_j}\mid\mathcal Y]$. By the chain rule
\begin{equation}\label{eq:Dfirst}
\begin{split}
  \partial_z\mathsf D&=\sum_i\E\int{\rm Br}(h\cdot U_i,h\cdot V_i)\,\mathfrak m(dh)\ \asymp\ \E\sum_i|\delta_i|^2,\\
  \partial_x\mathsf D&=\frac1{n-1}\sum_{i<j}\E\,{\rm Br}(\hat b_{ij},\hat q_{ij})-\mathsf T,\qquad\mathsf T=\sum_i\E\int{\rm Br}(U_i\cdot\bar Bw,V_i\cdot\bar Bw)\,\bar\nu(dw).
\end{split}
\end{equation}
The last term comes from the decrease of the field $(s-x)\tau$.

\step{Second derivative.} We have
\begin{equation}\label{eq:Dzz}
  \partial_z^2\mathsf D\ge c_1\,\E\norm{\mathsf K^{\mathbf P}-\mathsf K^{\mathbf Q}}_F^2-\epsilon n\,\partial_z\mathsf D-C_\epsilon n(1+\mathsf D).
\end{equation}
To see this let $I=(i,h)$ and $I'=(j,h')$ stand for a vertex and a mark, $\mathsf p_I=h\cdot U_i$, $\mathsf r_I=h\cdot V_i$, $\mathsf d_I=\mathsf p_I-\mathsf r_I$, and let $\alpha,\beta$ be the numbers $h\T\mathsf K_{ij}h'$ for $\mathbf P$ and $\mathbf Q$. When a mark $I'$ arrives, $\mathsf p_I$ and $\mathsf r_I$ jump by $\alpha/\mathsf p_{I'}$ and $\beta/\mathsf r_{I'}$; between arrivals they have
compensating drifts. The function ${\rm Br}(\mathsf p,\mathsf r)=\mathsf r\Lambda(\mathsf p/\mathsf r)$ has the derivative $-(\mathsf p-\mathsf r)/\mathsf r$ in $\mathsf r$, and its remainder after the first order Taylor polynomial is
$\mathsf r'{\rm Br}(\mathsf p'/\mathsf r',\mathsf p/\mathsf r)$. Therefore, with sums that include integrals over $\mathfrak m$ and primes for the values after the jump,
\[
  \partial_z^2\mathsf D=\E\Big[-\sum_{I,I'}\frac{\mathsf d_I\,\mathsf d_{I'}\,\beta}{\mathsf r_I\,\mathsf r_{I'}}+\sum_{I,I'}\mathsf p_{I'}\,\mathsf r_I'\,{\rm Br}\Big(\frac{\mathsf p_I'}{\mathsf r_I'},\frac{\mathsf p_I}{\mathsf r_I}\Big)\Big].
\]
The first sum is a quadratic form of $\mathsf K^{\mathbf Q}$ and at most $C\norm{\mathsf K^{\mathbf Q}}_{\rm op}\sum_i|\delta_i|^2$. In the second sum $\mathsf p_I'/\mathsf r_I'-\mathsf p_I/\mathsf r_I$ equals $(\alpha-\beta)/(\mathsf p_{I'}\mathsf r_I')$ up to an error $C(|\mathsf d_I|+|\mathsf d_{I'}|)|\beta|$, so each term is at least
$c(\alpha-\beta)^2-C(\mathsf d_I^2+\mathsf d_{I'}^2)\beta^2$. As $\sum_j\norm{\mathsf K_{ij}^{\mathbf Q}}^2\le C\norm{\mathsf K^{\mathbf Q}}_{\rm op}$ and the atoms span $\R^m$, we get \eqref{eq:Dzz} with $C\norm{\mathsf K^{\mathbf Q}}_{\rm op}\sum_i|\delta_i|^2$ as error. Use Lemma~\ref{lem:expo}(iii) and, on the exceptional event, the trivial bound $Cn^2$ and
\eqref{eq:badevents}.

\step{Calibration.} For every continuous $g$ on $\Delta_m^2$ with values in $\R^m$, with $C_\epsilon$ depending also on $g$,
\begin{equation}\label{eq:calib}
  \frac1n\E\Big(\sum_i\delta_i\cdot g(U_i,V_i)\Big)^2\le\epsilon\,\partial_z\mathsf D+C_\epsilon(1+\mathsf D).
\end{equation}
Delete marks as for \eqref{eq:training} and let $g_i^-=g(U_i^-,V_i^-)$. By \eqref{eq:training}, uniform continuity, and \eqref{eq:badevents} on the exceptional events, we may replace $g(U_i,V_i)$ by $g_i^-$ at the cost of $\epsilon\,\partial_z\mathsf D+C_\epsilon(1+\mathsf D)$. From the deleted marks at $i$ form a linear statistic $\mathsf t_i$ whose mean, given the label, is
$X_i$ in both models. For $\mathbf S\in\{\mathbf P,\mathbf Q\}$, with $W_i=U_i$, respectively $V_i$, Jensen's inequality gives
\[
  \log\E_{\mathbf S}\exp\{\kappa\,\mathsf L_{\mathbf S}\}\le C_\epsilon n\kappa^2\quad(|\kappa|\le c_\epsilon),\qquad\mathsf L_{\mathbf S}=\sum_ig_i^-\cdot(W_i-\mathsf t_i).
\]
So $\mathsf L_{\mathbf S}/\sqrt n$, truncated at $\pm C\sqrt n$, has a Gaussian tail under $\mathbf S$. By the entropy inequality the second moment of the truncated $\mathsf L_{\mathbf Q}/\sqrt n$ under $\mathbf P$ is at most $C_\epsilon(1+\mathsf D)$. Since $\mathsf L_{\mathbf P}-\mathsf L_{\mathbf Q}=\sum_i\delta_i\cdot g_i^-$ is at most $Cn$ in absolute value, \eqref{eq:calib} follows.

\step{From joint to marginal predictions.} Let $a_{ij}=U_i\T\bar BU_j$, $b_{ij}=V_i\T\bar BV_j$. By \eqref{eq:Bcirc}
\[
  \hat b_{ij}=a_{ij}+\tr(\bar B\mathsf K_{ji}^{\mathbf P})+e_{ij},\qquad\hat q_{ij}=b_{ij}+\tr(\bar B\mathsf K_{ji}^{\mathbf Q}).
\]
Write ${\rm Br}(u,v)=(u-v)^2\mathsf k(u,v)$ with a smooth positive function $\mathsf k$. We have $|a_{ij}-b_{ij}|\le C(|\delta_i|+|\delta_j|)$, and
$\sum_j\norm{\mathsf K_{ij}}\le C(n\norm{\mathsf K}_{\rm op})^{1/2}$, which is at most $\epsilon n$ outside exceptional events. Hence
\begin{equation}\label{eq:joint}
  \frac1{n-1}\sum_{i<j}\E\,{\rm Br}(\hat b_{ij},\hat q_{ij})\le\frac1{n-1}\sum_{i<j}\E\,{\rm Br}(a_{ij},b_{ij})+\epsilon\,\partial_z\mathsf D+C_\epsilon\Big(1+\mathsf D+J_n+\frac1n\E\norm{\mathsf K^{\mathbf P}-\mathsf K^{\mathbf Q}}_F^2\Big).
\end{equation}

\step{The main term.} Consider
\[
  \mathsf l_{ij}={\rm Br}(U_i\T\bar BU_j,V_i\T\bar BV_j)-{\rm Br}(U_i\T\bar BU_j,V_i\T\bar BU_j)-{\rm Br}(U_i\T\bar BU_j,U_i\T\bar BV_j).
\]
Since ${\rm Br}(u,u)=0$, this is a mixed second difference in $V_i$ and $V_j$ for fixed $U_i,U_j$, so $\mathsf l_{ij}=\delta_i\T\mathsf A(U_i,V_i,U_j,V_j)\,\delta_j$ with a continuous matrix function $\mathsf A$. Approximate $\mathsf A$ uniformly by a finite sum of products $g(U_i,V_i)\,g'(U_j,V_j)\T$ and use \eqref{eq:calib}; then
\[
  \frac1n\E\sum_{i<j}\mathsf l_{ij}\le\epsilon\,\partial_z\mathsf D+C_\epsilon(1+\mathsf D).
\]
The two other terms together give, up to $O(1)$, at most
\[
  \frac1n\sum_{i,j}\E\,{\rm Br}(U_i\T\bar BU_j,V_i\T\bar BU_j)=\sum_i\E\int{\rm Br}(U_i\T\bar Bw,V_i\T\bar Bw)\,\hat{\mathsf m}(dw)
\]
with the empirical law $\hat{\mathsf m}$ of the $U_j$. As functions of $w$ the integrands, divided by $|\delta_i|^2$, are bounded in $C^2$. By Lemma~\ref{lem:expo}(i) for $\mathbf P$ we may replace $\hat{\mathsf m}$ by $\bar\nu_{x,z}$ at the cost of $\epsilon\,\partial_z\mathsf D+o(1)$, and by Lemma~\ref{lem:path}(iii) $\bar\nu_{x,z}$ by $\bar\nu$
at the cost of $C_0z\,\partial_z\mathsf D$. The result is $\mathsf T$. So
\begin{equation}\label{eq:main}
  \frac1{n-1}\sum_{i<j}\E\,{\rm Br}(a_{ij},b_{ij})\le\mathsf T+(C_0z+\epsilon)\,\partial_z\mathsf D+C_\epsilon(1+\mathsf D).
\end{equation}
In \eqref{eq:Dfirst} the term $\mathsf T$ cancels. Combine \eqref{eq:joint}, \eqref{eq:main} and \eqref{eq:Dzz}; choose the accuracy in \eqref{eq:Dzz} last.
\end{proof}

It is essential that $\mathsf T$ appears in \eqref{eq:main} with the constant one. This is the reason for replacing edges by marks that carry the \emph{same} messages.

\begin{proposition}\label{prop:Jbound}
For $0<a<b$ we have $\sup_n\sup\{J_n(x,z):0\le x\le t,\ a\le z\le b\}<\infty$.
\end{proposition}

This is a bound of the order $n^{-1}$ for the mean square correlation of two vertices inside the classes, under the true model only. The proof is given in Appendix~\ref{app:inside}.

\begin{proof}[Proof of $D(\mathbf P_n\,\Vert\,\mathbf Q_n)=O(1)$]
Let $\kappa=C_0+1$, $a=\frac14be^{-\kappa t}$ and $\epsilon<a$, and let $\mathsf w$ be a smooth probability density supported in $(\frac b2,b)$. Put
\[
  \mathsf I(x)=\int\mathsf w(r)\,\mathsf D(x,re^{-\kappa x})\,dr .
\]
When \eqref{eq:Dineq} is inserted in $\mathsf I'(x)$, the coefficient of $\partial_z\mathsf D\ge0$ is $C_0z+\epsilon-\kappa z<0$, and this term can be dropped. The term with $\partial_z^2\mathsf D$ is integrated by parts twice; since $\mathsf D\le Cn$, it contributes $O(1)$. So $\mathsf I'\le C(1+\mathsf I)$ by Proposition~\ref{prop:Jbound}, and $\mathsf I(0)=0$. Hence
$\mathsf I(t)\le C$. Forgetting the marks does not increase the divergence.
\end{proof}

\subsection{From one direction to both}\label{subsec:reverse}

Since $D(\mathbf P_n\,\Vert\,\mathbf Q_n)$ is bounded, \eqref{eq:badevents} shows that events whose probability tends to zero under $\mathbf Q_n$ have the same property under $\mathbf P_n$. We now prove the converse. The idea is to start from a slightly more informative pair of networks, for which the same direction is already known, and to use that added noise spreads probability.

By Lemma~\ref{lem:path} the argument above applies as well to the matrix $B-\gamma\one\one\T$ with a small $\gamma>0$ and to every end point $t'<s$ in place of $t$. Here $\mathfrak m$ is chosen after $\gamma$, on the same box and such that its atoms are not atoms of $\tau_\gamma$; the bound for $\gamma$ in Lemma~\ref{lem:path} depends only on this box. Fix such $\gamma>0$ and $t'\in(t,s)$, and let $\mathbf P_n'$, $\mathbf Q_n'$ be the laws of the networks with the means $t'(B_{ab}-\gamma)/(n-1)$ and $t'(\bar B_{AA'}-\gamma)/(n-1)$. Keep each edge with probability $t/t'$ and add
independent edges with mean $t\gamma/(n-1)$ for every pair. This defines a Markov kernel $\mathfrak k(G',\cdot)$ that maps $\mathbf P_n'$ to $\mathbf P_n$ and $\mathbf Q_n'$ to $\mathbf Q_n$.

Let $\mathbf Q_n(E_n)\ge c_0>0$ along a subsequence. We show that $\mathbf P_n(E_n)$ is bounded below. We may assume that $E_n$ is invariant under permutations of the vertices: otherwise let $\mathsf f_n$ be the average of $\one_{E_n}$ over all permutations and replace $E_n$ by $\{\mathsf f_n\ge c_0/2\}$ and $c_0$ by $c_0/2$. It is enough to prove
\begin{equation}\label{eq:spread}
  \lim_{\eta\downarrow0}\limsup_n\mathbf Q_n'\big(\mathfrak k(G',E_n)\le\eta\big)=0 .
\end{equation}
Indeed, events of small $\mathbf Q_n'$-probability have small $\mathbf P_n'$-probability. So \eqref{eq:spread} implies that for some $\eta>0$ and all large $n$ the event $\{\mathfrak k(G',E_n)\le\eta\}$ has $\mathbf P_n'$-probability at most $\frac12$, and then $\mathbf P_n(E_n)\ge\eta/2$.

\step{Typical class sizes.} Let $N$ be the vector of class sizes under $\mathbf Q_n$. We claim that for every $\mathsf R<\infty$ there is a number $c(\mathsf R)>0$ such that, for large $n$,
\[
  \mathbf Q_n(E_n\mid N=N^0)\ge c(\mathsf R)\qquad\text{whenever }|N^0-n\bar p|\le\mathsf R\sqrt n .
\]
Apply Lemma~\ref{lem:sizes} to the model $\theta/\V$, whose labels are the classes. In its notation consider the event that $E_n$ occurs, $|\mathsf U|\le(1-c_2)n$ and $\big|N^{\mathsf U}-|\mathsf U|\,\bar p\big|\le\mathsf R'\sqrt n$. If $\mathsf R'$ is large, its probability for independent classes is at least $c_0/2$ for all large $n$, and conditioning on $N=N^0$
decreases it at most by the factor $c(\mathsf R,\mathsf R')$.

\step{Noise.} Let $\bm A$ denote the classes of all vertices, drawn under $\mathbf Q_n'$, and $(G',G)$ the two networks coupled by $\mathfrak k$. Given $\bm A$, the pairs of counts $(G'_{ij},G_{ij})$ are independent for different pairs of vertices. Each consists of two Poisson variables with a common part, whose mean is at most $\varrho_0<1$ times the means of both variables. By the reverse
hypercontractive inequality of Mossel, Oleszkiewicz and Sen \cite{MOS13} for product spaces,
\begin{equation}\label{eq:mos}
  \P(G'\in\mathcal E',\,G\in\mathcal E\mid\bm A)\ge\big[\P(G'\in\mathcal E'\mid\bm A)\,\P(G\in\mathcal E\mid\bm A)\big]^{\mathsf q},\qquad\mathsf q=\frac1{1-\sqrt{\varrho_0}} .
\end{equation}
Let us explain how this follows. For a product space and the operator $T$ that resamples each coordinate independently with probability $1-\varrho_0$ they prove $\norm{Tg}_{q_0}\ge\norm g_{p_0}$ for $g\ge0$ and $q_0<p_0<1$ with $(1-q_0)/(1-p_0)\le1/\varrho_0$. Take $p_0=1-\sqrt{\varrho_0}$ and $q_0=p_0/(p_0-1)$, and use the reverse H\"older inequality. This is \eqref{eq:mos} on the product space. Dividing
the means into small Bernoulli variables we obtain it for pairs of Poisson variables with equal means, whose common part has $\varrho_0$ times this mean. In general, if the common part of a pair has mean $\kappa$, both variables contain such a pair with means $\kappa/\varrho_0$, and the remaining parts are independent; condition on them and use Jensen's inequality.

Let $\mathcal E'=\{G':\mathfrak k(G',E_n)\le\eta\}$ and $\mathsf u=\P(\mathcal E'\mid\bm A)$. Since $\mathfrak k$ does not depend on $\bm A$, the left side of \eqref{eq:mos} with $\mathcal E=E_n$ is at most $\eta\,\mathsf u$. If the class sizes are within $\mathsf R\sqrt n$ of $n\bar p$, the invariance of $E_n$ and the previous step give $\P(G\in E_n\mid\bm A)\ge c(\mathsf R)$. So
$\mathsf u^{\mathsf q-1}\le\eta\,c(\mathsf R)^{-\mathsf q}$, which tends to zero with $\eta$. As $\mathsf R$ is arbitrary, \eqref{eq:spread} follows.

This proves Theorem~\ref{thm:contig} for Poisson networks. For simple networks apply Lemma~\ref{lem:simple}(ii). The divergence of the indicators of positive counts is not larger, and replacing their means $1-e^{-x}$ by $x$ changes it by $O(1)$, because \eqref{eq:edit} also holds when the reference law is a mixture, as shown in the proof of Lemma~\ref{lem:simple}(i).\qed

\section{Open problems}\label{sec:open}

\begin{enumerate}[label=\textup{\arabic*.},itemsep=5pt,leftmargin=1.8em]
\item \emph{Vanishing probabilities.} We assumed that all tables are positive. Tables with zeros describe planted colourings and constraint satisfaction problems, and for one type of relations the formula for $F$ holds for them as well \cite{Eri26}. Positivity is used here in three places: a single relation changes the logarithm of the likelihood ratio by a bounded amount (Section~\ref{sec:finite}), products of matrices approach
  rank one exponentially fast (Section~\ref{sec:paths}), and every class has positive posterior probability. We expect that the description of the visible partitions extends, with suitable conditions on the supports of the tables.
\item \emph{Contiguity for relations among several vertices.} Is Theorem~\ref{thm:contig} true without the assumption that all relations are pairs? The exchange of relations for marks works, but the energy is then no longer quadratic, and the differential inequality \eqref{eq:Dineq} is lost. If nothing is visible, contiguity is known for a large class of models \cite{MSS25}.
\item \emph{Inside the critical window.} Let $f$ be as in Theorem~\ref{thm:recovery}(b). Does the optimal probability of success converge when $\sqrt n\,(t_n-t)\to b$, and what is the limit as a function of $b$? Our results only show that it stays away from $0$ and $1$. For the symmetric block model with at least three communities and a fixed density, that is for $b=0$, Q.~Gu \cite{Gu27} determines the limit of the optimal expected accuracy: one of the maximising fixed points is selected by a Gaussian process, and if there are exactly two of them, each is selected
with probability $\frac12$. That paper also contains the limit of the centred mean of the logarithm of the likelihood ratio, divided by $\sqrt n$, for every $b$. It is open whether one of the maximisers is selected in this way in general models, for every $b$, and for the probability in Theorem~\ref{thm:recovery}(b).
\item \emph{What can be estimated at a splitting density?} The example in \S\ref{subsec:cycles} shows that at such a density the network can reveal parameters which are not functions of the visible quotient. For graphs they are functions of $\theta/\V_{t+}$, by Theorem~\ref{thm:contig}. Describe all of them.
\item \emph{Computing time.} Our estimators are not efficient. For symmetric models it is conjectured that no polynomial algorithm succeeds below the Kesten--Stigum threshold. For a general model one can ask for the finest partition that is visible to polynomial algorithms. Proposition~\ref{prop:KSgeneral} suggests to compare $\V_{t-}$ with the partition that one obtains
  by successive linear thresholds, in which the classes that are already visible are used as side information.
\item \emph{Many labels.} How do the splitting densities behave when the number of labels grows with $n$, and what replaces the finest visible partition for a continuous space of labels, that is, for sparse networks sampled from a kernel?
\item \emph{Small degrees and $q=4$.} Determine for which $\lambda\in(-\frac13,0)$ the threshold of the block model with four communities is smaller than $\lambda^{-2}$. On Poisson trees the corresponding question for reconstruction is expected to have its transition at the mean degree $((18+\sqrt{226})/7)^2\approx22.3$ \cite{RTSZ19,MSS23}.
\end{enumerate}

\appendix
\section{The limit theorem}\label{app:limit}

We prove $\lim_nf_n(t,y)=F(t,y)$ and Lemma~\ref{lem:trade}. From Sections~\ref{sec:partitions} and \ref{sec:finite} we use
only Lemma~\ref{lem:halfline}, the estimates of \S\ref{subsec:delete}--\ref{subsec:compress} (from the proof of Lemma~\ref{lem:X} everything
before the last sentence) and inequality \eqref{eq:forward}. Their proofs do not depend on the limit theorem. By
the equicontinuity noted after Lemma~\ref{lem:deriv}, pointwise convergence suffices.

\subsection{Layered networks}\label{subsec:layers}

Let $\mathsf Z\ge1$ and consider layers $z=1,\dots,\mathsf Z$ of $n$ vertices each, with independent labels of law $p$. For a type $b$ and a tuple
$\bm z=(z_1,\dots,z_{k_b})$ of layers let $a_b(\bm z)\ge0$ be a coefficient. Given the labels, each tuple $I$ of distinct vertices with $i_j$ in
layer $z_j$ carries an independent count with mean $n^{1-k_b}a_b(\bm z)W_b(\sigma_I)$; in the null model the mean is $n^{1-k_b}a_b(\bm z)$.
The vertices of layer $z$ receive marks with a field $y_z$. Let $f_n^{\rm lay}$ be the divergence from the null model divided by $n$, not by
$n\mathsf Z$. For $\mathsf Z=1$ and $a_b=tc_bn^{k_b}/(n)_{k_b}=tc_b(1+O(1/n))$ this is the network of Section~\ref{sec:formula}.

To every field we add $s\,\nse$ with a common $s\in[0,d]$, where $d>0$ is fixed. Let $\muh_z$ be the empirical law of the posterior vectors in layer
$z$, let $\mub_z=\E\muh_z$, and for laws $\rho_1,\dots,\rho_{k_b}$ on $\Delta$ put
$\mathsf I_b(\rho_1,\dots,\rho_{k_b})=\int\Lambda(W_b)\,d\rho_1\cdots d\rho_{k_b}$.

\begin{lemma}\label{lem:decouple}
Let $\mathsf Z$, $d$ and bounds for the coefficients and fields be fixed. The logarithm $\ell_n$ of the likelihood ratio satisfies
\begin{equation}\label{eq:varn}
  \Var\ell_n\le Cn .
\end{equation}
As $n\to\infty$, uniformly in the coefficients and fields,
\begin{equation}\label{eq:decouple}
  \int_0^d\E\,W_1(\muh_z,\mub_z)\,ds\to0,\qquad
  \int_0^d\Big|\frac{\partial f_n^{\rm lay}}{\partial a_b(\bm z)}-\mathsf I_b(\mub_{z_1},\dots,\mub_{z_{k_b}})\Big|ds\to0 .
\end{equation}
\end{lemma}

\begin{proof}
Order the vertices and generate the data from independent blocks, one for each vertex: block $i$ contains the label of $i$ and the randomness from which, given all labels, its marks and the
counts of all tuples with smallest element $i$ are produced. The logarithm $\ell_n^{-i}$ of the likelihood ratio after deletion of $i$ and its relations does not depend on block $i$, and
$|\ell_n-\ell_n^{-i}|\le C(1+k_i)$, where $k_i$ is the number of relations and marks of $i$. The Efron--Stein inequality gives \eqref{eq:varn}.

Let $\Er$ be the sum \eqref{eq:Edef} over the vertices of all layers, divided by $n^2$. The proof of Lemma~\ref{lem:second} uses only marks, so
$n\,\E\Er\le C\partial_s^2f_n^{\rm lay}$, and $n\,\E\Er$ bounds the second derivative for an additional field in one layer. Since $\partial_sf_n^{\rm lay}$ is bounded,
\begin{equation}\label{eq:Eint}
  \int_0^d\E\Er\,ds\le C/n .
\end{equation}
Let $h\in\Bx$ and add to layer $z$ marks with field $u\delta_h$. By \eqref{eq:forward} the increment $\Delta\ell$ of the logarithm of the likelihood ratio has conditional mean at least
$nu\,\Lambda_h(\muh_z)$ given the old data, and its variance is $O(n)$ by \eqref{eq:varn}. Its mean is $n$ times the increment of $f_n^{\rm lay}$, hence at most
$nu\,\big(\Lambda_h(\mub_z)+\int_0^u\partial^2\!f_n^{\rm lay}\,dv\big)$, with second derivatives in the direction of the new field. So the positive part of
$\Lambda_h(\muh_z)-\Lambda_h(\mub_z)$ has mean at most $C/(u\sqrt n)+\int_0^u\partial^2\!f_n^{\rm lay}dv$, and the variable is centred. Integrate over $s$ and use \eqref{eq:Eint} for each $v$:
\[
  \int_0^d\E\,|\Lambda_h(\muh_z)-\Lambda_h(\mub_z)|\,ds\le C\Big(\frac1{u\sqrt n}+u\Big),
\]
and take $u=n^{-1/4}$. The mean vector of $\muh_z$ differs from $p$ by $O(n^{-1/2})$ in $L^2$. Since the means and the probes $\Lambda_h$ with $h$ near $\one$ determine a law on
$\Delta$, the first claim in \eqref{eq:decouple} follows by compactness.

As in \eqref{eq:d2} the derivative in $a_b(\bm z)$ is the average of $\E\,\Lambda(\bra{W_b(\sigma_I)})$ over the tuples $I$ with layers $\bm z$, up to $O(1/n)$. Lemma~\ref{lem:slots} holds for
indices in prescribed layers: if at least two factors are centred, apply the Cauchy--Schwarz inequality to two of the averages over a layer and bound the others. So the derivative equals
$\E\,\mathsf I_b(\muh_{z_1},\dots,\muh_{z_{k_b}})$ up to $C((\E\Er)^{1/2}+1/n)$, and we use \eqref{eq:Eint} and the first claim.
\end{proof}

\begin{lemma}\label{lem:local}
Let $m^{(0)}_z=\delta_p$ and let $m^{(j+1)}_z$ be the law of the posterior vector of a vertex in layer $z$ that receives marks with its field and, for every $b$, every slot $i$ and
every $\bm z$ with $z_i=z$, Poisson messages with intensity $a_b(\bm z)$ through slot $i$ of a relation of type $b$ whose other members report independently with the laws
$m^{(j)}_{z_r}$, $r\ne i$. Then every weak limit point $\mu$ of $\mub_z$ as $n\to\infty$ satisfies $m_z^{(j)}\pe\mu$ for all $j$.
\end{lemma}

\begin{proof}
Explore the relations and marks around a vertex of layer $z$ up to distance $j$. The number of explored vertices is tight, the label frequencies of the unexplored vertices tend to $p$, and a
vertex is met twice with probability $O(1/n)$. Hence the joint law of the label of the root and the neighbourhood, without the other labels, converges in total variation to that of a multi-type
Poisson tree. In the tree each child reports the posterior vector computed from its own subtree, so the posterior law of the root is $m_z^{(j)}$. The posterior vector given all data
has a larger law than the one given the neighbourhood.
\end{proof}

\subsection{Upper bound}

Apply Lemma~\ref{lem:decouple} to one layer, with the field $y+s\nse$. Let $X_n(s)$ be the quantity \eqref{eq:Xdef} at $(t,y+s\nse)$. Since $\kappa_n\le C\,\partial_s^2f_n$ by Lemma~\ref{lem:second}, we have
$\int_0^dX_n(s)^2ds\to0$. In the proof of Lemma~\ref{lem:X} it was shown, before the limit theorem was used, that
$\limsup_n\mathsf G_n(s)\le\Phi_{t,y+s\nse}(\mu)$ for
\[
  \mathsf G_n(s)=n f_n(t,y+s\nse)-(n-1)f_{n-1}(t,y+s\nse)
\]
along any sequence for which $X_n(s)\to0$ and $\mub_n\to\mu$; by \eqref{eq:X} the limit $\mu$ is then a fixed point, so the right side is at most $F(t,y+s\nse)$. Every subsequence contains a further one along
which $X_n(s)\to0$ for almost all $s$. Since $\mathsf G_n$ is bounded, Fatou's lemma gives
\[
  \limsup_n\frac1d\int_0^d\mathsf G_n(s)\,ds\le\sup_{0\le s\le d}F(t,y+s\nse).
\]
The sum of $\mathsf G_j(s)$ over $j\le n$ is $nf_n(t,y+s\nse)$ up to a constant, and $f_n$ is non-decreasing in $s$. So $\limsup_nf_n(t,y)$ is bounded by the same supremum. Let $d\downarrow0$. Limit points of
maximisers at $y+s\nse$ are fixed points at $y$, and $\Phi$ is continuous; hence $\limsup_nf_n(t,y)\le F(t,y)$.

\subsection{Lower bound}\label{subsec:lower}

Let $\alpha\in\Mx_{t,y}$, and let $(m_z)_{z\in\Z}$ and $\mu_w$ be as in Section~\ref{sec:partitions}. Put
\[
  C_b(\bm z)=c_b\sum_{x\in\Z}\prod_{j=1}^{k_b}J(z_j-x)\qquad(\bm z\in\Z^{k_b}),
\]
and call $\bm z$ \emph{interior} if $1\le z_j\le\mathsf Z$ for all $j$. For $0\le a\le t$ let $\mathcal N_a$ be the layered network with the following relations and marks.
\begin{itemize}
\item Relations have the coefficients $a\,C_b(\bm z)$ for interior $\bm z$.
\item For every $b$, every $\bm z$ and every slot $j$ with $1\le z_j\le\mathsf Z$ the vertices of layer $z_j$ receive marks that imitate messages through slot $j$ from members reporting independently with the laws
  $m_{z_i}$, $i\ne j$. Their intensity is $(t-a)C_b(\bm z)$ if $\bm z$ is interior, and $t\,C_b(\bm z)$ otherwise.
\item All vertices receive marks with field $y+s\nse$.
\end{itemize}
So relations are gradually exchanged for marks that report the profile $m$, and relations that would leave the system are always replaced. Let $\mathsf g_n(a)$ be $f_n^{\rm lay}$ for $\mathcal N_a$, averaged over $s\in[0,d]$.

At $a=0$ there are no relations, the field in layer $z$ is $y+tM_z[m]+s\nse$, and
\begin{equation}\label{eq:gzero}
  \mathsf g_n(0)\ge\sum_{z=1}^{\mathsf Z}\psi\big(y+tM_z[m]\big).
\end{equation}
By \eqref{eq:decouple}, $\mathsf g_n'(a)$ is, up to an error that tends to zero uniformly in $a$, the average over $s$ of
\begin{equation}\label{eq:brackets}
  \sum_b\sum_{\bm z\text{ interior}}C_b(\bm z)\Big[\mathsf I_b(\mub_{z_1},\dots,\mub_{z_{k_b}})
   -\sum_j\mathsf I_b(m_{z_1},\dots,\mub_{z_j}\text{ in slot }j,\dots,m_{z_{k_b}})\Big].
\end{equation}
For all $a$ and $s$, every limit point of $\mub_z$ dominates $m_z$. To see this, compare the recursion in Lemma~\ref{lem:local} with the iteration that defines the profile $m$: by induction the message law at layer $z$ after $j$ steps is at least
$m_z^{(j)}$, because both the real messages and the imitated ones can be degraded to messages from members with the laws $m_{z_i}^{(j)}$, and the marks $s\nse$ can be ignored. Now increase the arguments of
$\mathsf I_b(m_{z_1},\dots,m_{z_{k_b}})$ to the limits of the $\mub_{z_j}$ one after the other. By Lemma~\ref{lem:mixed} each increment is at least the increment that one obtains when all other arguments are equal to the $m_{z_i}$. Hence
the limit inferior of the bracket in \eqref{eq:brackets} is at least $-(k_b-1)\,\mathsf I_b(m_{z_1},\dots,m_{z_{k_b}})$. Since $\Lambda\ge0$ we may add all tuples $\bm z$ that have a centre $x$ in
$\{2-w,\dots,\mathsf Z\}$. Together with \eqref{eq:gzero} and Fatou's lemma,
\begin{equation}\label{eq:laylower}
  \liminf_n\mathsf g_n(t)\ \ge\ \sum_{z=1}^{\mathsf Z}\psi\big(y+tM_z[m]\big)-t\sum_{x=2-w}^{\mathsf Z}H^*(m[x]).
\end{equation}

On the other hand $\mathcal N_t$ is almost a collection of $\mathsf Z$ independent copies of the original network:
\begin{equation}\label{eq:layupper}
  \mathsf g_n(t)\le\mathsf Z\,f_n(t,y)+C(w+\mathsf Zd)+o(1)\qquad(n\to\infty),
\end{equation}
with $C$ independent of $\mathsf Z$, $w$ and $d$. Indeed, in $\mathcal N_t$ imitated messages occur only in the $2w$ layers closest to the ends; removing them changes $f_n^{\rm lay}$ by $O(w)$. Next close the layers to a cycle: replacing $C_b$ by the
coefficients $C_b^{\rm per}$ defined by the same formula with $x,z_j\in\Z/\mathsf Z$ adds relations of total intensity $O(w)$. Finally interpolate linearly between $C_b^{\rm per}(\bm z)$ and
$C_b^{\rm ind}(\bm z)=c_b\one_{\{z_1=\dots=z_{k_b}\}}$. All these coefficients are invariant under rotations of the cycle, so all $\mub_z$ coincide, and the sums over $\bm z$ of $C_b^{\rm per}$ and $C_b^{\rm ind}$ are both $\mathsf Zc_b$. By
\eqref{eq:decouple} the derivative of $f_n^{\rm lay}$ along the interpolation tends to zero in $L^1(ds)$. For $C_b^{\rm ind}$ the layers are independent copies of the original network, up to factors $1+O(1/n)$ in the coefficients, which change $f_n^{\rm lay}$ by
$O(1/n)$, and up to the field $s\nse$, which changes it by $O(\mathsf Zd)$.

Divide \eqref{eq:laylower} and \eqref{eq:layupper} by $\mathsf Z$ and let $\mathsf Z\to\infty$. As $m_z\to\mu_w$, we get $\liminf_nf_n(t,y)\ge\Phi_{t,y}(\mu_w)-Cd$. Let $d\downarrow0$ and then $w\to\infty$; by Lemma~\ref{lem:halfline}
$\Phi_{t,y}(\mu_w)\to\Phi_{t,y}(\alpha)=F(t,y)$. This completes the proof of Theorem~\ref{thm:limit}.\qed

\subsection{Proof of Lemma~\ref{lem:trade}}\label{subsec:trade}

Let $0\le a\le t$, $y'=y+(t-a)M(\mu_w)$ and let $\gamma\ge0$ be a further field. Add $\gamma$ to all layers of $\mathcal N_a$ and take $s=0$. We claim that
\begin{equation}\label{eq:laylimit}
  \lim_{\mathsf Z\to\infty}\lim_{n\to\infty}\mathsf Z^{-1}f_n^{\rm lay}=F(a,y'+\gamma),
\end{equation}
where the inner limit is to be read as limit superior or limit inferior. The field of imitated messages in layer $z$ converges weakly to $(t-a)M(\mu_w)$ as the distance of $z$ to both ends tends to infinity. Since the derivative of $f_n^{\rm lay}$ in the field of one layer
is a bounded and uniformly Lipschitz function on $\Bx$, we may replace all fields by $y'+\gamma$ at a cost that is $o(1)$ per layer as $\mathsf Z\to\infty$. The remaining steps are those in the proof of \eqref{eq:layupper}, now as equalities: closing the layers to a cycle costs
$O(w/\mathsf Z)$ per layer, and the interpolation to independent layers costs $o(1)$ as $n\to\infty$ after adding a field $s\nse$, $s\in[0,d]$, whose effect is $O(d)$ per layer. For independent layers apply Theorem~\ref{thm:limit}.

Take $\gamma=r\,\mathfrak m$ with $r>0$ and a probability measure $\mathfrak m=\sum_i\mathfrak m_i\delta_{h_i}$ as in Proposition~\ref{prop:canonical}(iv), and let $\rho=\mathsf Z^{-1}\sum_z\mub_z$ for this network. The derivative of $\mathsf Z^{-1}f_n^{\rm lay}$ in the direction $\delta_{h_i}$, applied to all
layers, is $\Lambda_{h_i}(\rho)$. It lies between backward and forward difference quotients, whose limits are those of $F(a,\,\cdot\,)$ at $y'+r\mathfrak m$ by \eqref{eq:laylimit}. So the last part of the proof of Proposition~\ref{prop:canonical} applies without change, and $\rho\to\xi(a,y')$ when
successively $n\to\infty$, $\mathsf Z\to\infty$ and $r\downarrow0$. On the other hand the limit points of $\mub_z$ as $n\to\infty$ dominate $m_z$, as shown after \eqref{eq:brackets}. Hence the limit points of $\rho$ dominate $\mathsf Z^{-1}\sum_{z\le\mathsf Z}m_z$, which converges to $\mu_w$ as $\mathsf Z\to\infty$. This
proves $\xi(a,y')\succeq\mu_w$.\qed

\section{From Poisson networks to simple networks}\label{app:simple}

Consider a model as in the introduction and the Poisson network \eqref{eq:poisson} with $c_b=1/k_b$ and $W_b=B_b$. If we forget the order in which the members of a
relation are listed, which carries no information, a set $I$ of $k_b$ distinct vertices has a count of type $b$ that is Poisson with mean
\[
  \lambda_IB_b(\sigma_I),\qquad\lambda_I=t\Big/\binom{n-1}{k_b-1}=O(n^{1-k_b}),
\]
and in the simple network \eqref{eq:model} it is an indicator with the same mean. There are $O(n^{k_b})$ sets, so the sums of $\lambda_I$, $\lambda_I^2$ and $\lambda_I^3$ over all types and sets are
$O(n)$, $O(1)$ and $O(n^{-1})$.

\begin{lemma}\label{lem:simple}
Let $t$ stay in a compact interval.
\begin{enumerate}
\item The divergences from the null models of the Poisson network and of the simple network differ by $O(1)$, and so do the mutual informations between the labels and the network.
\item The joint law of the labels and of the indicators of positive counts in the Poisson network has total variation distance $O(n^{-1/2})$ from the joint law of the labels and the simple
  network.
\item If an event that depends on the labels and the network has probability at least $1-\delta$ for the Poisson network, it has probability at least $1-C\delta-o(1)$ for the simple network,
  considered as a network in which all counts are at most one.
\item Let the model be known. For every estimator for Poisson networks there is an estimator for simple networks, and conversely, such that, for every event defined by the labels and the output, the probabilities
  $\pi^{\rm P}$ and $\pi^{\rm s}$ for the two networks satisfy $\pi^{\rm s}\ge c\,\pi^{\rm P}-o(1)$, respectively $\pi^{\rm P}\ge\pi^{\rm s}-o(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(ii) Given the labels, compare independent indicators with means $x$ and $1-e^{-x}$, where $x=\lambda_IB_b(\sigma_I)$. The relative entropy is $O(\lambda_I^3)$. Sum and use Pinsker's inequality.

(iii) Given any labels, the probability that all counts are at most one is $\prod(1+x)e^{-x}\ge\exp(-\sum x^2/2)\ge c$. Under this condition the indicators are independent with means $x/(1+x)$, and as in (ii) the
conditional law is at total variation distance $o(1)$ from the simple network.

(i) The divergence of the Poisson network exceeds that of its indicators by the conditional divergence of the counts given the indicators, which is at most
$C\sum_I\lambda_I\cdot\lambda_I=O(1)$, also given the labels. It remains to change the parameters of independent indicators. Let $D_r$ be the divergence, from a product of Bernoulli laws with parameters
$\nu_I(r)$, of the mixture over the labels of products of Bernoulli laws with parameters $x_I(r,\sigma)$, and assume that all ratios of parameters are bounded and that the derivatives
$\dot x_I$ and $\dot\nu_I$ in $r$ are at most $\delta_I$ in absolute value. Differentiating we get
\begin{equation}\label{eq:edit}
  \Big|\frac{dD_r}{dr}\Big|\le C\sum_I\delta_I ,
\end{equation}
because changing one indicator, for given values of the others, changes the logarithm of the likelihood ratio by a bounded amount: its predicted mean is an average of the $x_I(r,\sigma)$. The same bound holds if the reference law is itself a mixture of products of Bernoulli laws with parameters comparable to $\lambda_I$. Then the derivative of the logarithm of its
density is a posterior mean of $\sum_I\dot\nu_I\big(\frac{G_I}{\nu_I}-\frac{1-G_I}{1-\nu_I}\big)$, where $G_I$ are the indicators, and its mean is at most $C\sum_I\delta_I$. With
$\delta_I=C\lambda_I^2$ this connects the indicators of the Poisson network with the simple network, for the mixture and also given the labels. The mutual information is the difference of the divergence given the labels and the divergence of the mixture.

(iv) For simple networks as input of an estimator, use the indicators of a Poisson network and (ii). Conversely, given a simple network, replace each relation at $I$ by a random number of relations, distributed as a
Poisson variable with mean $\bar\lambda_I=\lambda_I\max B_b$ conditioned to be positive. Given the labels and the indicators, the true multiplicities of a Poisson network have a density with respect to these simulated ones; the
factor for a count $j\ge1$ is
\[
  \Big(\frac x{\bar\lambda_I}\Big)^j\,\frac{e^{\bar\lambda_I}-1}{e^x-1}\le\frac{e^{\bar\lambda_I}-1}{\bar\lambda_I}\le e^{\bar\lambda_I}.
\]
There are $O(n)$ relations except with exponentially small probability, and $\bar\lambda_I=O(1/n)$, so the product of these factors is bounded. Apply the given estimator to the network with simulated multiplicities and use (ii).
\end{proof}

With this lemma all statements of the introduction pass from Poisson networks to simple ones. Part (i) of Theorem~\ref{thm:window} and the existence and the value of the limit $F$ follow from (i). Convergence in probability, bounds
$O_{\P}(n^{-1/2})$ and all statements that a probability tends to one follow from (iii), where the same estimator is used for both networks, also if it is randomised or knows the model. The statements that an optimal probability is bounded away from zero follow from the
first part of (iv), and all impossibility statements from its second part. Mutual contiguity and convergence of total variation distances follow from (ii), because the indicators are a function of the Poisson network.

\begin{remark}[Other conventions]\label{rem:conventions}
The estimate \eqref{eq:edit} holds for Poisson variables as well, and for null rates that vary along the path. So the divergence and the mutual information change by $O(1)$ if the absolute changes of the null rates and of the true rates, summed over all
tuples, are $O(1)$ and all ratios of true and null rates stay in a fixed compact subset of $(0,\infty)$. For example, one may replace $\binom{n-1}{k-1}$ by $n^{k-1}/(k-1)!$, or admit relations on all $n^{k_b}$ ordered tuples, including those with repeated
vertices, with means $n^{1-k_b}tc_bW_b(\sigma_I)$. In the latter case the additional tuples have total null intensity $O(1)$. This is the convention of \cite{Eri26}.
\end{remark}

\section{Computing \texorpdfstring{$F$}{F} and the thresholds}\label{app:recursion}

The definition \eqref{eq:F} involves fixed points in an infinite-dimensional space. We show that $F(T,y)$ is the limit of values that are obtained by finitely many finite-dimensional minimisations, with an explicit error. For symmetric models this yields intervals of
prescribed length that contain the threshold $t_*$. No claim of efficiency is made.

\subsection{A finite recursion}

Let $\varepsilon>0$, let $w_1,\dots,w_m$ be an $\varepsilon$-net of $\Bx$ for the maximum norm, and let $\mathcal Q$ be the set of all probability laws supported on a finite $\varepsilon$-net of $\Delta$ for the norm $|\cdot|$; their means are not restricted. Put
\begin{gather*}
  B_0=\max_{[l,L]}\Lambda,\quad L_0=\max(|\log l|,|\log L|),\quad B_*=\Big(1+R+\sum_bc_b\Big)B_0,\quad E=2R(1+L)L_0\,\varepsilon,\\
  \mathsf A(v)=\min_{\alpha\in\mathcal Q}\Big\{H(\alpha)+R\max\big(0,\max_j(v_j-\Lambda_{w_j}(\alpha))\big)\Big\}\qquad(v\in\R^m).
\end{gather*}
Let $T>0$, $\delta=T/N$ with $N\in\N$, and for $x\in R\delta\,\Z_{\ge0}^m$ define $u_0(x)=\psi\big(y+\sum_jx_j\delta_{w_j}\big)$ and
\begin{equation}\label{eq:recursion}
  u_{i+1}(x)=\min_{\alpha\in\mathcal Q}\Big[\delta H(\alpha)+\max_{0\le j\le m}\big\{u_i(x+R\delta b_j)-R\delta\,\Lambda_{w_j}(\alpha)\big\}\Big],
\end{equation}
where $b_1,\dots,b_m$ are the unit vectors, $b_0=0$, and $\Lambda_{w_0}:=0$.

\begin{theorem}\label{thm:recursion}
$\displaystyle|F(T,y)-u_N(0)|\le TE+\Big((1+R^2)T+\tfrac12(m+1)B_*^2\Big)\sqrt\delta .$
\end{theorem}

\begin{proof}
\step{The function $\mathsf A$.} It is non-decreasing in each variable. For every probability law $\mu$ on $\Delta$,
\begin{equation}\label{eq:Aclose}
  \big|\mathsf A\big((\Lambda_{w_j}(\mu))_j\big)-H(\mu)\big|\le E .
\end{equation}
Indeed, replacing the slots of a relation one after the other we can write $H(\mu)-H(\alpha)=\int\Lambda_w(\mu-\alpha)\,\mathsf N(dw)$ with a positive measure $\mathsf N$ on $\Bx$ of mass $R$, and $w\mapsto\Lambda_w(\mu-\alpha)$ has Lipschitz constant $2L_0$; this gives the lower bound for $\mathsf A$.
For the upper bound take for $\alpha$ the law obtained from $\mu$ by moving each point to the net, which changes $H$ by at most $RLL_0\varepsilon$ and each probe by at most $LL_0\varepsilon$.

One step of \eqref{eq:recursion} is $u_{i+1}=u_i+\delta\,\mathsf A((\nabla_ju_i)_j)$ with forward difference quotients of step $R\delta$. The map $u_i\mapsto u_{i+1}$ is monotone and commutes with translations and with the addition of constants, so all increments of $u_i$ in a positive direction $h$ lie between $0$ and
$B_0|h|$, as for $u_0$. Hence $0\le u_{i+1}-u_i\le\delta B_*$.

\step{Upper bound for $F$.} Let $\eta=\sqrt\delta$ and $r=(1+R^2)\sqrt\delta$. Write $y_x=y+\sum_jx_j\delta_{w_j}$. Maximise
\begin{equation}\label{eq:doubling-upper}
  F(t,y_x)-u_i(z)-(E+r)t-\frac{(t-i\delta)^2+|x-z|_2^2}{2\eta}
\end{equation}
over $0\le t\le T$, $x\in[0,\infty)^m$, $0\le i\le N$ and $z\in R\delta\,\Z_{\ge0}^m$ with $|z|\le(N-i)R\delta$. The maximum is attained, because $F$ grows at most linearly. Suppose first that $t>0$ and $i>0$ at a maximum point, and put $p_t=(t-i\delta)/\eta$, $p=(x-z)/\eta$. Let $\mu=\xi(t,y_x)$. Moving $t$ to the left and using \eqref{eq:supportt},
we get $E+r+p_t\le H(\mu)$; moving $x$ in positive directions and using Proposition~\ref{prop:canonical}(ii), $p_j\ge\Lambda_{w_j}(\mu)$. By \eqref{eq:Aclose}, $p_t+r\le\mathsf A(p)$. On the other hand, a comparison with the point $(i-1,z+R\delta b_j)$ gives
\[
  u_{i-1}(z+R\delta b_j)\ge u_i(z)-\delta p_t+R\delta p_j-\frac{(1+R^2)\delta^2}{2\eta}\qquad(0\le j\le m,\ p_0:=0),
\]
and inserting this in \eqref{eq:recursion} we find $p_t\ge\mathsf A(p)-\frac r2$, a contradiction. So $t=0$ or $i=0$ at every maximum point. Since $F(t,y_x)\le u_0(x)+tB_*$, $u_i\ge u_0$, and by the bounds for the increments of $u_0$, the maximum is at most $\frac12(m+1)B_*^2\eta$. Consider the point
$t=T$, $i=N$, $x=z=0$.

\step{Lower bound for $F$.} Here we use finite networks, since $F$ need not be differentiable. For $a_0>0$ let $v_n(t,x)$ be the average of $f_n(t,y_x+s\nse)$ over $s\in[0,a_0]$ and $\bar\mu$ the average of the laws $\mub_n$. By \eqref{eq:decouple}, by the inequality $\mathcal J\ge0$ in Corollary~\ref{cor:chain} and by \eqref{eq:Aclose},
\[
  \partial_tv_n\ge H(\bar\mu)-e_n\ge\mathsf A\big((\partial_{x_j}v_n)_j\big)-E-e_n
\]
on bounded sets, with $e_n\to0$. Maximise $u_i(z)-v_n(t,x)-(E+r+e_n)t-\big((t-i\delta)^2+|x-z|_2^2\big)/(2\eta)$. At a maximum point with $t>0$, $i>0$ put $p_t=(i\delta-t)/\eta$, $p=(z-x)/\eta$. Now $\partial_{x_j}v_n\ge p_j$ and $\partial_tv_n\le p_t-E-r-e_n$, so $p_t\ge\mathsf A(p)+r$, while the comparison of grid points gives
$p_t\le\mathsf A(p)+\frac r2$. The boundary is treated as before. Let $n\to\infty$ and $a_0\downarrow0$.
\end{proof}

If $y$ has finite support, $u_0$ is a sum over Poisson variables and can be computed with an explicit error, which is not amplified by the recursion.

\subsection{An interval for the threshold of a symmetric model}

For the model \eqref{eq:samecolour} let $L$ be the largest entry of the tables $W_r$, $D_0=\sum_r\frac{r-1}rd_r\lambda_r^2$, and
\[
  M_3=\sum_{r\ge3}\frac{d_r\lambda_r^2}r\binom r3\big(q^{2r-2}+2q^{r+1/2}\big),\qquad C_3=q^2+\frac{2M_3}{q^2D_{\rm KS}} .
\]

\begin{proposition}\label{prop:bracket}
\begin{enumerate}
\item If $F(s)>0$ and $s<t_{\rm KS}$, then for $v\ge s$
\[
  F(v)\ge F(s)+\mathsf c(s)\,(v-s),\qquad\mathsf c(s)=\frac{q^2D_0}{2L}\Big(\frac{1-sD_{\rm KS}}{C_3}\Big)^2 .
\]
\item Let $N\ge2$, $\Delta_N=1/(ND_{\rm KS})$ and $e=q^2D_0\Delta_N/(8LC_3^2N^2)$. Let $\hat F_j$ be numbers with $|\hat F_j-F(j\Delta_N)|\le e$ for $1\le j<N$, and let $j_0$ be the smallest $j$ with $\hat F_j>e$, or $j_0=N$ if there is none. Then
\[
  \max(0,j_0-2)\,\Delta_N\le t_*\le j_0\,\Delta_N .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) This is Lemma~\ref{lem:slope} with explicit constants. For several arities the exponent there contains $s\,\mathsf Q(R)$ with $\mathsf Q(R)=\sum_r\frac{d_r\lambda_r^2}r\mathsf Q_r(R)$, see \eqref{eq:BRdef}. With $Y=R-R^0$ we have
\[
  \mathsf Q(R)\le\frac{q^2D_{\rm KS}}2\norm{\Pi Y\Pi}^2+M_3\norm Y^3,\qquad D(R\,\Vert\,R^0)\ge\frac{q^2\norm Y^2}{2(1+q^2\norm Y)},
\]
by Taylor's formula and by $\Lambda(x)\ge(x-1)^2/(2\max(1,x))$. So $s\,\mathsf Q(R)\le D(R\,\Vert\,R^0)$ if $\norm Y\le(1-sD_{\rm KS})/C_3$. As in the proof of Lemma~\ref{lem:slope} the overlap matrix $R$ lies outside this ball with probability tending to one, and $\partial_tf_n\ge\frac{q^2D_0}{2L}\E\norm Y^2-O(\frac1n)$ by
\eqref{eq:d2} and the inequality before \eqref{eq:BR}. Use convexity.

(ii) If $\hat F_{j_0}>e$, then $F(j_0\Delta_N)>0$ and $t_*\le j_0\Delta_N$; if there is no such index use $t_*\le t_{\rm KS}=N\Delta_N$. Suppose $t_*<(j_0-2)\Delta_N$ and let $j=j_0-1$. For $s\in(t_*,(j-1)\Delta_N)$ we have $1-sD_{\rm KS}\ge2/N$, so by (i) $F(j\Delta_N)\ge\mathsf c(s)\Delta_N\ge16e$, and $\hat F_j>e$, a contradiction.
\end{proof}

\section{The inequality for three communities and triples}\label{app:certificate}

We prove Lemma~\ref{lem:certificate}. Put $g(x)=x-X\big(x+\frac{x^2}2\big)$. We have to show that $g>0$ on $(0,1]$. The arithmetic below was carried out by the ancillary file \texttt{three\_communities.py}, which uses only integers of the programming language Python, rounds all
quotients, square roots and exponentials outwards, and runs in a few seconds.

\step{Derivatives.} Observe the label continuously in the time $\rho$: $dY=\sqrt3\,e_\sigma\,d\rho+dB$ with a Brownian motion $B$ in $\R^3$. The value $Y_\rho/\sqrt\rho$ is the Gaussian observation with signal strength $\rho$. The posterior vector $p_\rho\propto e^{\sqrt3\,Y_\rho}$ is a martingale with quadratic variation
$3(\diag p-pp\T)^2d\rho$, so it is a diffusion with the generator $\mathcal L$ in \eqref{eq:L}, started from $o$, and $X^{(j)}(\rho)=\E\,\mathcal L^j\mathsf f(p_\rho)$. The operator maps a monomial $p^{\bm\alpha}$ of degree $n$ to the product of $p^{\bm\alpha}$ and
\[
  \tfrac32\Big[\sum_i\alpha_i(\alpha_i-1)-2(n-1)\sum_i\alpha_ip_i+n(n-1)\sum_ip_i^2\Big].
\]
Homogenise with $\sum_ip_i=1$. The coefficients of a homogeneous polynomial of degree $n$, divided by the multinomial coefficients, bound its absolute value on the simplex. Exact rational arithmetic gives
\begin{equation}\label{eq:table}
  \begin{array}{r|rrrr}
   j&1&2&3&4\\\hline
   \mathcal L^j\mathsf f(o)&1&-1&-3&111\\
   \sup_\Delta|\mathcal L^j\mathsf f|\le&3&22&445&18021
  \end{array}
\end{equation}
This proves the expansion of $X$ in Lemma~\ref{lem:certificate}. By the chain rule $g(0)=g'(0)=g''(0)=0$, $g'''(0)=6$, and
\[
  |g''''(x)|\le18021(1+x)^4+6\cdot445\,(1+x)^2+3\cdot22 ,
\]
which is at most $300000$ on $[0,1]$ and at most $21000$ on $[0,2^{-12}]$. So $g(x)\ge x^3-\frac{21000}{24}x^4>0$ for $0<x\le2^{-12}$.

\step{Values of $X$.} Since $\E\sum_ip_i^2=\E p_\sigma$, we have $X=\frac12(3P-1)$ with $P=\E[p_1\mid\sigma=1]$. Given $\sigma=1$, the logarithms of the likelihood ratios of the other two labels are jointly Gaussian with mean $-3\rho$, variance $6\rho$ and covariance $3\rho$. Hence
\begin{equation}\label{eq:P}
  P=\E\,\frac1{1+e^{-3\rho+\sqrt{9\rho/2}\,z}\big(e^{\sqrt{3\rho/2}\,w}+e^{-\sqrt{3\rho/2}\,w}\big)}
\end{equation}
with independent standard normal variables $z,w$. Approximate the double integral by the sum over the points $z=i/11$, $w=j/7$ with $|z|,|w|\le10$, with weights given by the normal density and the area of a cell. \emph{The error is less than $10^{-15}$ for $0\le\rho\le\frac32$.} To see this, fix one variable and consider the integrand, including the normal density, as a function
of the other one in a strip of half-width $\alpha$, where $\alpha=\frac35$ for $z$ and $\alpha=1$ for $w$. In the strip the exponents have imaginary parts at most $\sqrt{27/4}\cdot\frac35<\frac\pi2$ and $\frac32<\frac\pi2$; so the denominator has real part at least $1$, and the integral of the absolute value over a boundary line is at most $e^{\alpha^2/2}$. For such a function the
difference between the integral and the infinite sum with step $h$ is at most $2e^{\alpha^2/2}/(e^{2\pi\alpha/h}-1)$, as one sees by writing the sum over translates as a Fourier series and shifting the line of integration. In both cases $2\pi\alpha/h>40$ and $e^{40}>10^{17}$. Apply this first in $z$ and then, for each $z$ in the grid, in $w$; the weights in $z$ have sum less than $2$. The part of the
sum with $|z|>10$ or $|w|>10$ is less than $10^{-20}$.

\step{Between the nodes.} Divide each interval $[2^{-k},2^{1-k}]$, $1\le k\le12$, into eight segments $[a,a+\ell]$ of equal length. Interpolate $g$ on a segment by the cubic polynomial with the nodes $a$, $a+\frac\ell3$, $a+\frac{2\ell}3$, $a+\ell$. With the values $g_0,\dots,g_3$ at the nodes, its Bernstein coefficients are
\[
  g_0,\qquad\tfrac16(-5g_0+18g_1-9g_2+2g_3),\qquad\tfrac16(2g_0-9g_1+18g_2-5g_3),\qquad g_3 .
\]
The interpolation error is at most $\frac{300000}{24}\big(\frac\ell3\big)^4$, because $|u(u-1)(u-2)(u-3)|\le1$ on $[0,3]$. The program computes intervals for $g$ at the $289$ nodes and checks for each of the $96$ segments that all four coefficients exceed the interpolation error by more than $a^3/32$. So $g>0$ on $[2^{-12},1]$.\qed

\section{Correlations inside the classes}\label{app:inside}

We prove Proposition~\ref{prop:Jbound}. Only the true model $\mathbf P$ occurs. Since $J_n$ is an average of squares of conditional expectations, it does not decrease when data are added. The set of parameters $(x,s-x,z)$ with $0\le x\le t$, $a\le z\le b$ is compact, so there are finitely many points of $\mathcal U$ such that every point of this set is smaller, in each
coordinate, than one of them. Therefore it suffices to bound $J_n$ for \emph{fixed} parameters $(x,y',z_0)\in\mathcal U$ with $x>0$ and $z_0>0$. As before we write the proof for one type of relations. Squares $|\cdot|^2$ of vectors refer to the Euclidean norm, while $|v|$ is the sum of the entries of a non-negative vector.

Fix $z_1>z_0$ such that $(x,y',z)\in\mathcal U$ for $z_0\le z\le z_1$. From now on $z\in[z_0,z_1]$, and $\nu'=\nu(x,y',z)$ for the current value of $z$. So $\nu'$ and the objects $\mathsf f$, $\mathsf F$, $\dist$, $\mathcal K$ below depend on $z$. By Lemma~\ref{lem:path} and compactness all constants are uniform in $z$.

\subsection{Hidden coordinates}

Let $\varphi=(\varphi_1,\dots,\varphi_{q-m}):[q]\to\R^{q-m}$, where each $\varphi_k$ vanishes outside one class and has mean zero on it with respect to $p$, and these functions together with the indicators of the classes form a basis of all functions on $[q]$. For $v\in\R^q$ put $\bar v=\Pj v$ and $v^{\sf h}=\sum_av_a\varphi(a)$. Then $v\mapsto(\bar v,v^{\sf h})$ is an
isomorphism, $v\in\im\J$ if and only if $v^{\sf h}=0$, and by \eqref{eq:Bcirc} there is a matrix $\Theta$ with $B^\circ_{ab}=\varphi(a)\T\Theta\varphi(b)$. For $w\in\im\J$
\begin{equation}\label{eq:hidden}
  \Pj(D_wBv)=D_{\bar w}\bar B\bar v,\qquad(D_wBv)^{\sf h}=N(w)\,v^{\sf h},\qquad N(w)=\sum_aw_a\varphi(a)\varphi(a)\T\Theta .
\end{equation}
Let $w_1,w_2,\dots$ be independent with law $\nu'$, $N_k=N(w_k)\cdots N(w_1)$ and $\bar C_k=D_{\bar w_k}\bar B\cdots D_{\bar w_1}\bar B$. As in \eqref{eq:visiblehidden}, Lemma~\ref{lem:path}(ii) implies for some $\varrho<1$
\begin{equation}\label{eq:hiddendecay}
  x^k\,\E\frac{\norm{N_k}^2}{|\bar C_k|}\le C\varrho^k,\qquad x^k\,\E\frac{\norm{N_k}\,\norm{\wedge^2\bar C_k}}{|\bar C_k|^2}\le C\varrho^k .
\end{equation}

Besides the class marks with the field $y'\tau+z\,\mathfrak m$ we add \emph{hidden marks} with the field $\vartheta\chi$, where $\chi=\sum_{k,\pm}\delta_{\one\pm\eta\varphi_k}$, $\eta$ is so small that all entries lie between $\frac12$ and $\frac32$, and
\[
  \vartheta\in[\vartheta_0,4\vartheta_0],\qquad\vartheta_0=n^{-1/2}.
\]
Let $U_i\in\Delta$ be the posterior vectors of the \emph{labels} given all data $\mathcal Y$; so $\bar U_i$ is the vector that was called $U_i$ in Section~\ref{sec:contiguity}. We have $U_i^{\sf h}=\bra{\varphi(\sigma_i)}$. Let
\[
  \mathsf M=\frac1n\sum_i|U_i^{\sf h}|^2,\qquad\mathsf e=\E\Er(\bra\cdot)+\frac1n .
\]
All statements are for large $n$, uniformly in $z$ and $\vartheta$.

\subsection{A one-step inequality}

Let $\varrho<\varrho_1<1$ and $\mathsf f_0(v)=|v^{\sf h}|^2/|v|$. By \eqref{eq:hiddendecay} the series
\[
  \mathsf f(v)=\sum_{k\ge0}\varrho_1^{-k}\,x^k\,\E\,\mathsf f_0(D_{w_k}B\cdots D_{w_1}Bv)
\]
converges, and $x\int\mathsf f(D_wBv)\,\nu'(dw)\le\varrho_1\mathsf f(v)$. Moreover $\mathsf f(v)=(v^{\sf h})\T G(\bar v)\,v^{\sf h}$ where $G$ is smooth, positive definite and homogeneous of degree $-1$; so $\mathsf f$ is comparable to $|v^{\sf h}|^2$ on $\Delta$. Let
\[
  \mathsf F=\frac1n\sum_i\mathsf f(U_i),\qquad\mathfrak s(g)=\frac1n\sum_ig(\bar U_i)\cdot U_i^{\sf h}\quad(g:\Delta_m\to\R^{q-m}),
\]
and let $\norm{\mathfrak s}$ be the norm of $\mathfrak s$ as a functional on $C^{m+2}(\Delta_m)$. Let $\dist$ be the distance between the empirical law of the $\bar U_i$ and $\bar\nu'=\Pj_\#\nu'$, in a metric of the form $\dist^2=\sum_j\kappa_j|\int g_j\,d(\cdot)|^2$ with $\sum\kappa_j<\infty$ and $\norm{g_j}_{C^1}\le1$.

Delete a vertex $i$ as in \S\ref{subsec:delete}. The quantities $\mathsf F^-$, $\mathfrak s^-$, $\dist^-$ are computed from $\mathcal Y^{-i}$, with the normalisation $\frac1n$. Let
\[
  \mathsf{err}^-=(\mathsf F^-)^2+\Er(\bra\cdot^{-i})+\bra{D_i^2}^{-i}+n^{-2},\qquad
  \mathcal Kg(\bar v)=x\int N(w)\T g\big(D_{\bar w}\bar B\bar v/|D_{\bar w}\bar B\bar v|\big)\,\nu'(dw).
\]

\begin{lemma}\label{lem:onestep}
For every $\delta>0$ there is an $\epsilon>0$ such that, for large $n$, if $\dist^-\le\epsilon$ and $\norm g_{C^1}\le1$,
\begin{align}
  \E[\mathsf f(U_i)\mid\mathcal Y^{-i}]&\le(\varrho_1+C\delta)\,\mathsf F^-+C\norm{\mathfrak s^-}^2+C_\delta\,\mathsf{err}^-+C\vartheta,\label{eq:onestepa}\\
  \big|\E[g(\bar U_i)\cdot U_i^{\sf h}\mid\mathcal Y^{-i}]-\mathfrak s^-(\mathcal Kg)\big|&\le C\big(\delta\sqrt{\mathsf F^-}+\sqrt{\mathsf{err}^-}+\vartheta\big).\label{eq:onestepb}
\end{align}
Furthermore $\Delta_i^2:=\frac1n\sum_{j\ne i}|U_j-U_j^{-i}|^2+\frac1n$ satisfies $\E\Delta_i^2\le C\mathsf e$, and $\E\Er(\bra\cdot^{-i})\le C\mathsf e$.
\end{lemma}

\begin{proof}
The last two statements are \eqref{eq:stardens} and Lemma~\ref{lem:delete}(i), whose proofs give them with $\mathsf e$ in place of $\beta_n^2$. Let $\bm z_a$ be the average over $\bra\cdot^{-i}$ of $p_a$ times the star likelihood \eqref{eq:star}. Then $U_i=\bm z/|\bm z|$, and $\E[\Psi(U_i)\mid\mathcal Y^{-i}]=\E_0\Psi(\bm z)$ for functions $\Psi$ that are homogeneous of degree one.
Hidden marks at $i$ occur with probability $O(\vartheta)$, and we may assume that there are none. Let $\mathsf n$ be the number of edges at $i$, let $j_1,\dots,j_{\mathsf n}$ be their other end points, let $k_i$ be the number of edges and marks at $i$, and write $v_l=U^{-i}_{j_l}$. Replace in $\bm z$ the labels $e_{\sigma_{j_l}}$ by $v_l$, the exponent by its value for the label frequencies $p$, and omit all products of two or more hidden vectors $v_l^{\sf h}$. This
gives a vector $\hat{\bm z}$ with
\[
  \Pj\hat{\bm z}=\mathsf c\had\prod_l\bar B\bar v_l,\qquad\hat{\bm z}^{\sf h}=\sum_lN\big(w^{(l)}\big)\,v_l^{\sf h},\qquad\bar w^{(l)}=\mathsf c\had\prod_{l'\ne l}\bar B\bar v_{l'},\quad w^{(l)}=\J\bar w^{(l)},
\]
where $\mathsf c$ contains the prior, the exponent and the class marks. By Lemma~\ref{lem:slots} the mean square of $\bm z-\hat{\bm z}$ is at most $C\,\mathsf{err}^-$, also with a weight $C^{1+k_i}$, because $k_i$ has exponential moments; the term $(\mathsf F^-)^2$ comes from the omitted products. Since $\mathsf f$ is quadratic in the hidden coordinates,
$|\mathsf f(\bm z)-\mathsf f(\hat{\bm z})|\le\delta|\hat{\bm z}^{\sf h}|^2+C_\delta C^{1+k_i}|\bm z-\hat{\bm z}|^2$, and $\E_0|\hat{\bm z}^{\sf h}|^2\le C\mathsf F^-$.

It remains to compute $\E_0\,\mathsf f(\hat{\bm z})$. In the quadratic form $(\hat{\bm z}^{\sf h})\T G(\Pj\hat{\bm z})\hat{\bm z}^{\sf h}$ the diagonal terms give, by the Mecke formula and up to a factor $1+O(1/n)$, $\frac1n\sum_jx\int\mathsf f(D_wBU_j^{-i})\,\nu''(dw)$, where $\nu''$ is the law of the root when the messages come from the empirical law of the $\bar U_j^{-i}$. If $\dist^-\le\epsilon$, then
$\nu''$ is close to $\nu'$, since $\nu'$ is a fixed point for the same field, and the diagonal terms are at most $(\varrho_1+C\delta)\mathsf F^-$. The terms with $l\ne l'$ are of the form $\frac1{n^2}\sum_{j,j'}(U_j^{\sf h})\T\mathsf G(\bar U_j,\bar U_{j'})\,U_{j'}^{\sf h}$ with a smooth kernel $\mathsf G$, all quantities computed without $i$, hence at most $C\norm{\mathfrak s^-}^2$. This proves \eqref{eq:onestepa};
\eqref{eq:onestepb} is the same computation for a function that is linear in the hidden coordinates.
\end{proof}

\subsection{Weighted moments}

Let $\epsilon,\epsilon_1,C_1$ be positive constants and
\[
  \mathsf w_0=\big(1-\dist/\epsilon\big)_+^2\big(1-\sqrt{\mathsf F/\epsilon_1}\big)_+^2,\qquad\mathsf w_1=\big(\sqrt{\mathsf F}-\sqrt{C_1\vartheta}\big)_+^2\;\mathsf w_0 .
\]

\begin{lemma}\label{lem:weights}
For suitable $\epsilon,\epsilon_1,C_1$ we have $\E[\mathsf F\,\mathsf w_0]\le C(\vartheta+\mathsf e)$ and $\E[\mathsf F\,\mathsf w_1]\le C\,\mathsf e$.
\end{lemma}

\begin{proof}
In this proof $C$ does not depend on $\delta,\epsilon,\epsilon_1$, and $C_\delta$ depends on $\delta$ only. $C_*$ may depend on all of them; it occurs only in front of $\mathsf e$ and of terms that contain $\Delta_i$. We choose first $\delta$, then $\epsilon$ according to Lemma~\ref{lem:onestep}, then $\epsilon_1$, and finally $C_1$.

Let $\mathsf w$ be one of the two weights. The function $\sqrt{\mathsf f}$ is Lipschitz on $\Delta$, so $\sqrt{\mathsf F}$, $\dist$, $\mathfrak s(g)$, $\sqrt{\mathsf w}$ and $\sqrt{\mathsf F\mathsf w}$ change by at most $C_*\Delta_i$ when $i$ is deleted, uniformly in $\vartheta$. In particular $\mathsf w\le(1+\delta)\mathsf w^-+C_*\Delta_i^2$, and conversely, and the same is true for
$\mathsf F\mathsf w$. We shall use that $\mathsf F^-\le\epsilon_1$ and $\dist^-\le\epsilon$ where $\mathsf w^->0$.

\step{First order moments.} We claim that
\begin{equation}\label{eq:firstmoments}
  \E\big[\mathsf w\norm{\mathfrak s}^2\big]\le C(\delta+\epsilon_1)\,\E[\mathsf F\mathsf w]+C\vartheta^2\,\E\mathsf w+C_*\,\mathsf e .
\end{equation}
The operator $\mathcal K$ maps constants to constants. By the second bound in \eqref{eq:hiddendecay} its powers decrease exponentially on $C^{m+2}$ modulo constants, because the derivatives of $\bar v\mapsto\bar C_k\bar v/|\bar C_k\bar v|$ are $O(\norm{\wedge^2\bar C_k}/|\bar C_k|^2)$. For a constant $g$ we have $\E|\mathfrak s(g)|^2\le C/n$, since $\mathfrak s(g)$ is the posterior mean of
an average of centred functions of independent labels. So it suffices to estimate $\mathsf r=\mathfrak s(g)-\mathfrak s(\mathcal Kg)$; an expansion of $g$ in a Fourier series reduces the supremum over $g$ to countably many $g$ with $\norm g_{C^1}\le1$ and summable weights. Write $\mathsf r=\frac1n\sum_i(\mathsf r_i'+\mathsf r_i'')$ with
$\mathsf r_i'=g(\bar U_i)\cdot U_i^{\sf h}-\E[g(\bar U_i)\cdot U_i^{\sf h}\mid\mathcal Y^{-i}]$. By \eqref{eq:onestepb}, and because $\mathfrak s(\mathcal Kg)$ changes by $O(\Delta_i)$,
\[
  \E[\mathsf w|\mathsf r_i''|^2]\le C(\delta+\epsilon_1)\,\E[\mathsf F\mathsf w]+C\vartheta^2\,\E\mathsf w+C_*\,\mathsf e .
\]
As $\mathsf r_i'$ has conditional mean zero given $\mathcal Y^{-i}$,
\[
  \E[\mathsf w\,\mathsf r\,\mathsf r_i']=\E\big[(\mathsf w\,\mathsf r-\mathsf w^-\mathsf r^-)\,\mathsf r_i'\big]\le C_*\,\E\big[(\sqrt{\mathsf w}\,\Delta_i+\Delta_i^2)|\mathsf r_i'|\big]\le\delta\,\E[\mathsf w|\mathsf r_i'|^2]+C_*\,\mathsf e,
\]
and the average of $\E[\mathsf w|\mathsf r_i'|^2]$ over $i$ is at most $C\,\E[\mathsf F\mathsf w]+C_*\mathsf e$. Insert both bounds in $\E[\mathsf w\,\mathsf r^2]$ and absorb a part of the left side.

\step{Second order moments.} By exchangeability, \eqref{eq:onestepa} and \eqref{eq:firstmoments} for the network without $i$,
\begin{align*}
  \E[\mathsf F\mathsf w]=\frac1n\sum_i\E[\mathsf f(U_i)\mathsf w]
  &\le(1+\delta)\,\frac1n\sum_i\E\big[\mathsf w^-\,\E[\mathsf f(U_i)\mid\mathcal Y^{-i}]\big]+C_*\mathsf e\\
  &\le\big(\varrho_1+C\delta+C_\delta\epsilon_1\big)\E[\mathsf F\mathsf w]+C\vartheta\,\E\mathsf w^-+C_*\mathsf e .
\end{align*}
For small $\delta$ and then small $\epsilon_1$ the first term can be absorbed. For $\mathsf w=\mathsf w_0$ this is the first claim. For $\mathsf w=\mathsf w_1$ we have $\mathsf F^-\ge C_1\vartheta$ where $\mathsf w^->0$; so $\vartheta\,\mathsf w^-\le\mathsf F^-\mathsf w^-/C_1$, and for large $C_1$ this term is absorbed as well.
\end{proof}

\subsection{Conclusion}

Marks turn correlations into gains of information. If marks with the likelihood vector $h$ are added at $j$, $\E|U_i^{\sf h}|^2$ grows at the rate $\E\big[|\Cov(\varphi(\sigma_i),h\cdot e_{\sigma_j})|^2/(h\cdot U_j)\big]$. Hence, with $X_j=e_{A(\sigma_j)}$ and posterior covariances,
\begin{gather*}
  \partial_z\,\E\mathsf M\ge\frac cn\sum_{i,j}\E\norm{\Cov(\varphi(\sigma_i),X_j)}^2,\qquad
  \partial_\vartheta\,\E\mathsf M\ge\frac cn\sum_{i,j}\E\norm{\Cov(\varphi(\sigma_i),\varphi(\sigma_j))}^2,\\
  \partial_z^2f_n\ge\frac cn\sum_{i,j}\E\norm{\Cov(X_i,X_j)}^2 .
\end{gather*}
Let $\avg$ denote the average over $z\in[z_0,z_1]$ and $\vartheta\in[\vartheta_1,2\vartheta_1]$, where $\vartheta_0\le\vartheta_1\le2\vartheta_0$. Integrating, and using that $\E\mathsf M$ is non-decreasing in $\vartheta$,
\begin{equation}\label{eq:avE}
  \avg\,\mathsf e\le\frac Cn+\frac C{n\vartheta_1}\,\avg_z\,\E\mathsf M(z,2\vartheta_1).
\end{equation}
First let $\vartheta_1=2\vartheta_0$ and use only $\mathsf M\le C$; then $\avg\mathsf e\le C/(n\vartheta_0)=C\vartheta_0$. By Lemma~\ref{lem:expo} and the remark following it, $\mathsf w_0\ge\frac1{16}$ except with exponentially small probability. So Lemma~\ref{lem:weights} gives $\avg\E\mathsf M\le C\vartheta_0$ on $[2\vartheta_0,4\vartheta_0]$, and by monotonicity
$\avg_z\E\mathsf M(z,2\vartheta_0)\le C\vartheta_0$. Now take $\vartheta_1=\vartheta_0$ in \eqref{eq:avE}: we obtain
\[
  \avg\,\mathsf e\le C/n .
\]
On the event $\mathsf F\le4C_1\vartheta$ we have $\mathsf M^2\le C\vartheta^2\le C/n$, and on its complement, if $\mathsf w_0\ge\frac1{16}$, $\mathsf M^2\le C\,\mathsf F\,\mathsf w_1$. By the second claim of Lemma~\ref{lem:weights}, $\avg\E\mathsf M^2\le C/n$. Altogether
\[
  \avg\frac1{n^2}\sum_{i,j}\E\big\lVert\bra{\varphi(\sigma_i)\varphi(\sigma_j)\T}\big\rVert^2
   \le2\,\avg\frac1{n^2}\sum_{i,j}\E\norm{\Cov(\varphi(\sigma_i),\varphi(\sigma_j))}^2+2\,\avg\E\mathsf M^2\le\frac Cn .
\]
The left side does not decrease when data are added. So the bound holds for $z=z_0$ and without hidden marks, and $J_n\le C$ because $e_{ij}=\tr\big(\Theta\bra{\varphi(\sigma_j)\varphi(\sigma_i)\T}\big)$.\qed

\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
\section*{Use of AI systems}
This work was carried out with AI systems in a multi-agent environment that was set up and directed by the author. The results on assortative block models (Theorem~\ref{thm:sbm} for $\lambda>0$) and on the visible partitions of graphs (Theorem~\ref{thm:contig}, and Theorems~\ref{thm:partition} and \ref{thm:recovery}--\ref{thm:window} for relations among pairs),
together with their proofs, were found by a group of agents: Claude Opus~5.6 and Claude Fable~5.2 (Anthropic) and GPT~Astra~6.3 (OpenAI). The extension to relations among several vertices (Theorem~\ref{thm:higher}) and the general theory, in which relations of several types occur together, were worked out by GPT~Astra~6.3 and checked by independent instances of Claude Opus~5.6.
The Lean development described in Remark~\ref{rem:lean} was written by GPT~Astra~6.3 and Claude Opus~5.6. Claude Opus~5.6 drafted the text; while writing, it extended Theorem~\ref{thm:contig} to splitting densities and found the argument for communities of equal size in \S\ref{subsec:balanced}. The author is responsible for the content.

\bibliographystyle{amsalpha}
\bibliography{refs}
\end{document}